\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate
\fi
\hypersetup{pdftitle={Prescribed BKL oscillations in vacuum spacetimes without local symmetries}}
\newtheorem{principaltheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\allowdisplaybreaks[2]
\newcommand{\contentsheading}[1]{\par\smallskip\noindent{\itshape #1}\par\nobreak}
\newcommand{\contentsgroup}[1]{\addtocontents{toc}{\protect\contentsheading{#1}}}
\title[Prescribed BKL oscillations in vacuum]{Prescribed BKL oscillations in vacuum spacetimes\\ without local symmetries}
\date{}
\begin{document}
\begin{abstract}
We construct vacuum spacetimes in three space dimensions
with prescribed infinite sequences of BKL eras. We realize
every irrational Kasner parameter of finite irrationality
exponent and some Liouville numbers. For each history we
prescribe three analytic functions of three variables and
two of two variables. A conformal germ distinguishes the
members of this family. Every past inextendible causal curve
from an open set reads the same history from a Weyl invariant
and has no endpoint in any continuous Lorentzian extension.
For almost every parameter the limiting geometries include
all Kasner and vacuum Bianchi II metrics and exhibit full
shifts on arbitrarily many symbols. We compute the transition
law. On a fixed three-torus we realize the histories on
smooth curves of constant mean curvature data approaching
Kasner. In one spacetime, normal observers from a set of
arbitrarily large relative volume can have pairwise distinct
histories with product Gauss frequencies. We control the
loss of analyticity by summing the speeds of incidence
at the transitions.
\end{abstract}
\maketitle
\raggedbottom
\setcounter{tocdepth}{1}
\vspace{-1.3\baselineskip}
\tableofcontents
\newpage
\section{A singularity with a prescribed history}

Towards its singularity a nonflat vacuum Kasner universe
contracts in two directions and expands in the third.
Belinskii, Khalatnikov and Lifshitz \cite{BKL,BKL2}
proposed that near a spacelike vacuum singularity each
small region goes through many such regimes. Spatial
curvature repeatedly changes the rates of contraction
as the distance light can travel in the remaining time
tends to zero.

In three space dimensions we prescribe the entire sequence
of changes in vacuum. The same sequence can occur throughout
an open set without local symmetries. Even for a fixed
sequence the metrics depend on three free functions of the
three spatial coordinates. In one compact universe normal
observers from a set of arbitrarily large relative volume
can see pairwise different sequences.

\subsection{Counting the transitions}

The Kasner metric is $-\dd t^2+\sum_i t^{2p_i}(\dd x^i)^2$
with $\sum p_i=\sum p_i^2=1$. For distinct exponents in increasing order write
\[
             (p_1,p_2,p_3)=\frac{(-u,1+u,u(1+u))}{1+u+u^2},
                            \qquad u>1 .
\]
In the BKL description the next parameter is $u-1$ for
$u>2$ and $1/(u-1)$ for $1<u<2$. The second case ends an
\emph{era}. Thus for irrational $u_1=[d_1;d_2,d_3,\ldots]$
the first parameter of era $j$ is $u_j=[d_j;d_{j+1},\ldots]$
and the era lasts $d_j$ transitions. We write $q_j$ for
the denominator of the $j$th convergent.

We count transitions by a complex scalar. In any orthonormal
observer frame let $\mathcal W$ be the electric part plus
$i$ times the magnetic part of the Weyl tensor and set
\begin{equation}\label{eq:signals}
     \mathcal I=\tr\mathcal W^2,\qquad
     S=6(\tr\mathcal W^3)^2/\mathcal I^3 .
\end{equation}
Following \cite{Tidal}, count a crossing of $(-\infty,0)$ by
the speciality index $S$ \cite{BC,Bini} as a \emph{passage} and a
crossing of $(1,\infty)$ as an \emph{era ending}. Both rules
are independent of orientation. The \emph{record} counts
passages up to the first ending from the marked surface and
between successive endings, going to the past. We use fixed
units inside logarithms.

We call $u_1$ or its string \emph{admissible} if
\begin{equation}\label{eq:admissible}
           \limsup_{j\to\infty}
                 \frac{\log\log q_{j+1}}{\log\log q_j}<\infty .
\end{equation}
This includes every irrational number of finite irrationality
exponent and some Liouville numbers. The excluded set has
Hausdorff dimension zero (Section~\ref{sec:arithmetic}).

\begin{principaltheorem}[Prescribed oscillations]\label{thm:main}
For each admissible $u_1$ there are analytic vacuum
data on a cube with a past development as follows.
\begin{enumerate}
\item Every past inextendible causal curve from an inner
cube reads $d_1,d_2,\ldots$ by transverse crossings of
spacelike graphs. At a passage the ratio of largest to
smallest Weyl eigenvalue modulus is $u+o(1)$ for the
prescribed incoming $u$. Its integer part counts exactly
the passages left in the era, including the current one.
\item Along each curve $|\mathcal I|\to\infty$ and the
diameter of its remaining causal past tends to zero in
the initial labels. At the singular end the curve has no
accumulation point in any continuous Lorentzian extension. Every transverse
Jacobi volume along a timelike geodesic tends to zero,
as does every screen area on a null geodesic.
On each causal geodesic the remaining affine length $\tau$
satisfies $\log\log(1/\tau)=2\log q_j+O(1)$ at the end of era $j$.
\item A positive scalar $k_{\rm W}$ formed from the Weyl
tensor and its first derivative increases to infinity with
timelike gradient. Along any sequence of points $p$ tending to
the singular end, the metrics
$k_{\rm W}(p)^2\mathbf g$ have smooth pointed subsequential
limits in the charts of Proposition~\ref{prop:limits}.
Every such limit is Kasner or vacuum Bianchi II. Both
nonflat Kasner and Bianchi II limits occur on every curve.
\item The oscillatory region admits only the identity
as a local conformal map. For each history one may freely
prescribe three small analytic functions of three spatial
variables and two of two variables as in
Theorem~\ref{thm:freedom}. For common bounds \eqref{eq:power},
initial scale and choice of windows per string, a conformal
germ determines all five functions and the whole string.
The functions are independent also modulo infinitesimal
conformal changes.
\end{enumerate}
\end{principaltheorem}

The Weyl principal observer $u_{\rm W}$ is the past unit
observer for whom the electric and magnetic Weyl tensors
commute. Put $k_{\rm W}=-\operatorname{div}u_{\rm W}$.
On the levels of $k_{\rm W}$ let $K$ denote the shape operator and
put $\mathcal C=-3\Scal/(2(\tr K)^2)$,
using the scalar curvature of the level. On every curve
of Theorem~\ref{thm:main},
\[
          \liminf\mathcal C=0,\qquad
          \limsup\mathcal C\ge3/4 .
\]
Equality in the second bound characterizes a tail of ones.
The next possible value is $6/7$, for a tail of twos.
For fixed $k_*>0$ we can arrange exactly one excursion
of $\mathcal C$ above $(\log(k_{\rm W}/k_*))^{-2}$ per passage
on every such curve. Its height exceeds $4/7$ precisely for the last passage
of an era, also recognized by $S<-4$ at the crossing.
Along a principal observer the expansion alone as a
function of proper time suffices for the count
(Corollary~\ref{cor:realrecord}).

\subsection{From a single record to the full dynamics}

When all the digits are one, the observer
repeatedly sees a transition with the same limiting incident
Kasner exponents. Allowing just one more digit already gives
records with no limiting rate of eras. We describe both
the return between events in spacetime and its limits at
the singularity.

\begin{principaltheorem}[Symbolic dynamics and typical histories]\label{cor:main}
For every $m\ge2$ the full one-sided shift on $m$ symbols
embeds continuously as a space of prescribed strings in
the analytic initial data, jointly with the five functions
of Theorem~\ref{thm:main}.
It is a continuous factor of the return between successive
first passages of eras on the germs of $S$ along causal
geodesics. The return has a compact extension with entropy
$\log m$. For fixed spatial functions, using one normal
geodesic per string, two real curvature readings suffice
to realize this compact return in the plane. Using digits
$m+1,\ldots,2m$ as the alphabet, a single real reading
suffices.

For Lebesgue almost every $u_1$, along each individual
geodesic of Theorem~\ref{thm:main} the following hold.
\begin{enumerate}
\item All finite words occur with their Gauss frequencies.
By time $T=\log\log(1/\tau)$ the number of completed
eras is asymptotic to $(6\log 2/\pi^2)T$. The number of
passages after removing the longest era observed so far
is asymptotic to $(6/\pi^2)T\log T$.
\item The pointed limits comprise the whole Kasner family
and every phase of every vacuum Bianchi II transition.
The limiting sequences of normalized first-passage geometries
contain copies of all finite full shifts, also two-sided,
and have infinite topological entropy.
\item The eigenvalues of $K/\tr K$ accumulate on the whole
disk $\sum\lambda_i=1,\ \sum\lambda_i^2\le1$ modulo permutations.
In the clock $\dd\Xi=(-\Scal)_+\,\dd\log k_{\rm W}/\tr(K^2)$
their limiting distribution is the image modulo permutations
of the probability
\[
     \frac{\dd\lambda_1\,\dd\lambda_2}
           {\pi^2(1-\lambda_1)(1-\lambda_2)(1-\lambda_3)}.
\]
\item Sampling $S$ at any spacing $\Delta>0$ in $T$,
$\Xi$ or $\Theta=\log\log(k_{\rm W}/k_*)$ gives a mixing
limit process of entropy $\Delta$ per reading. The same
entropy is obtained from $|S|$ alone and in $\Xi$ even
from $\mathcal C$ alone. Recording just whether one of
these real signals exceeds $c$, for any $0<c<1$, still
gives positive entropy. Its rate per unit time tends
to one as $\Delta\downarrow0$.
\end{enumerate}
With $T$ replaced by $\Theta$ or $\Xi$, the counts,
geometric limits and sampling laws hold along every past
inextendible causal curve of Theorem~\ref{thm:main}.
\end{principaltheorem}

Corollary~\ref{cor:shortdelay} uses $|S-c|^2$ just
before the passage, with delays proportional to the inverse
square of the crossing speed of $S$ in affine time. We can
also schedule the delays by era number.

Three readings with generic \emph{fixed} delays and
offsets still determine the subsequent signal up to
conjugation. The return on their closure has zero entropy.
Adding the current $S$ separates limiting states and restores
entropy $\log m$ in $\mathbb R^4$ (Theorem~\ref{thm:finite}
and Corollary~\ref{cor:entropy}).

The smallest $\limsup\mathcal C$ compatible with a record
without a periodic tail is $c_*\simeq0.871314$, given by
a period-doubling sequence. Under the restriction
$\limsup\mathcal C\le c$, positive entropy of the limiting
sequences on a single geodesic is possible precisely for
$c>c_*$. The maximal exponential growth rate of the number
of recurrent words per unit $T$ equals the Hausdorff
dimension of the set of parameters satisfying the restriction
(Theorem~\ref{thm:peakentropy}).

Theorem~\ref{cor:main} uses Lebesgue measure on the
prescribed parameter. We next vary it by changing regular
Cauchy data and by moving the observer in a single spacetime.

\subsection{Initial data on a three-torus}

Use induced volume and take the second fundamental form
$K$ to be half the Lie derivative of the spatial metric
along the past unit normal. For a past
inextendible curve $\gamma$ define its endpoint by the set
$I^+(\gamma)=\bigcup_{p\in\gamma}I^+(p)$ in the maximal
globally hyperbolic development. This definition only
involves the chronological relation. We use proper time
as affine parameter on timelike geodesics.

\begin{principaltheorem}[Compact universes]\label{thm:overview}
The following realizations are possible with smooth vacuum
data on a three-torus. Fix any $\epsilon>0$.
\begin{enumerate}
\item For any admissible string every past inextendible
causal curve from a common connected open set of volume fraction greater
than $1-\epsilon$ can be made to read that string. One can
also prescribe finitely many independent strings on disjoint
open sets.
\item On any fixed rectangular torus take a compact parameter
interval $I\subset(1,\infty)$. There is a sequence of smooth
curves of data with $\tr K=-1$ and the volume of the
fixed torus, converging in joint $C^\infty$ to the Kasner
data at $t=1$ over $I$. On every curve the parameter is
exactly the volume average of $\kappa_3/\kappa_2$,
where $\kappa_3<\kappa_2<0$ are the negative eigenvalues of
$K$. Each admissible $u_1\in I$ is realized at its own parameter
on every sufficiently late curve, for each initial velocity
on open sets of volume fraction tending to one. The sets
may depend on velocity. All five functions in
Theorem~\ref{thm:main} remain free on these curves.
\item Arbitrarily close in $C^\infty$ to any diagonal Kasner
data at $t=1$ on a fixed rectangular torus, a single initial
surface with
$\tr K=-1$ has a compact subset of volume fraction greater
than $1-\epsilon$ with the following property. Its past
normal geodesics have the typical behaviour of
Theorem~\ref{cor:main} and pairwise distinct records.
Each is the unique normal from the entire surface to its
singular endpoint. The parameter as a function of starting
position extends smoothly with all positive order
derivatives zero on this set. Its distribution has no
atoms and has support of Hausdorff dimension zero.
For every finite list of distinct such observers the
joint frequencies of words at common era numbers are
the products of the Gauss frequencies.
\end{enumerate}
Along all the indicated curves $|\mathcal I|\to\infty$.
None has an accumulation point at the singular end in
any continuous Lorentzian extension. The geodesics have finite
past affine length and vanishing Jacobi volumes or areas.
On an open neighbourhood of the
indicated portions from the first passage onwards there
are no local conformal identifications except the identity.
In~(2) at each realized parameter and in~(3) the maximal
development also has trivial global conformal group.
\end{principaltheorem}

In~(1) the momentum constraint prevents critical points of
$|\mathcal I|$ on each passage in our analytic regions.
A passage chosen continuously along all normals of a
compact Cauchy surface must have one
(Proposition~\ref{prop:compactcut}).

In part~(2), even without marking the Cauchy surface, the
light cones of the maximal development distinguish the
admitted parameter and the five functions. Their variations
are independent modulo infinitesimal diffeomorphisms and
conformal changes (Corollary~\ref{cor:calibrated}).

Suppose in~(2) we require a common starting box for all
causal curves, as in~(1), with their first passages in
a single contractible region. For periods $L_i$ the sharp
upper bound on its limiting volume fraction is
\[
              \prod_i\left(1-\frac{2}{L_i(1-p_i)}\right)_+ .
\]
The two margins in direction $i$ are the Kasner light
travel distances to the singularity. For an arbitrary compact
starting set one can require all loops of first passages
to have zero winding precisely when the set enlarged by
all timelike Kasner displacements contains no loop winding
around the torus (Theorem~\ref{thm:horizons}).

In part~(3) the normal starting positions give spatial
coordinates for the endpoints. Theorem~\ref{thm:continuum}
includes timelike and null populations with bounded endpoint
densities in these coordinates. On all three populations
two records agree precisely for equal chronological futures.
Sample $|S|$ at fixed intervals in $\Theta$ and record just
whether it exceeds the median in this clock. The disagreement
frequency is zero at the same endpoint and $1/2$ at different
endpoints (Corollary~\ref{cor:binary}).

Every word recurs along each such observer. Yet the number
of distinct length-$n$ prefixes across all these observers
can grow more slowly than any prescribed divergent sequence
(Corollary~\ref{cor:slow}). On the initial surface the
boundary of the set where the first $n$ counts are regular
has two-dimensional measure tending to infinity
(Proposition~\ref{prop:separation}).

The histories in~(3) may be confined to any measurable set
having the reference parameter in its measure support.
Stability under general vacuum perturbations remains open.

\subsection{Time and curvature}

The weight in $\Xi$ comes from the evolution of the
logarithmic scale factors. At a curvature transition the
volume component of their velocity decreases in
modulus by precisely the factor by which the Kasner map
expands angles, to a summable error in the logarithm.
The clock $\Xi$ measures this accumulated expansion.
It gives the same irrationality exponent $\mu_{\rm irr}$
of $u_1$ as a measurement of tidal compression. On every
causal geodesic, for an open dense set of transverse Jacobi
data with volume or area $V_J$,
\[
     \liminf\frac{\Xi}{\Theta}
      =\liminf\frac{\log\log(1/V_J)}{\log\log(1/\tau)}
      =\frac{1}{\mu_{\rm irr}-1}
\]
by Theorem~\ref{thm:curvaturetime} and
Corollary~\ref{cor:jacobiarithmetic}. Both ratios have
upper limit one, even for the admissible Liouville numbers
where the lower limit vanishes. Bounded digits are
characterized by $V_J=O(\tau^\epsilon)$ for some $\epsilon>0$.

The transition law of Theorem~\ref{cor:main} sees the
interior of the disk. For almost every prescribed parameter,
sampling at equal intervals of $T$ gives a law concentrated
on the Kasner circle. The signal $S$ accumulates on the whole Riemann sphere but spends
only finite $T$ time outside any neighbourhood of $[0,1]$.
At the first passage of era $j$ a single measurement of
$S$ to absolute accuracy $(\log(|\mathcal I|/I_*))^{-b}$,
with $I_*,b>0$ fixed, determines $(b+o(1))j$ consecutive
digits starting at $j$ (Theorem~\ref{thm:prediction}).

Through each point of an inner analytic region there is
a unique geodesic maximizing the remaining proper time.
On it the quotient $\log|\mathcal I|/\log(1/\tau)$ tends
to four. Along every other geodesic its accumulation set
is $[2,3]$ for almost every prescribed parameter.
For this second class the energy $E_{\rm W}$ relative to the Weyl principal
observer diverges, with
\[
              \operatorname{Acc}(\tau E_{\rm W} k_{\rm W})
                             =[1/2,13/8]
\]
by Theorem~\ref{thm:affine}. This product measures the
remaining affine length in local units. Its upper extreme
occurs inside a Bianchi II transition.

For almost every parameter the Kasner distribution depends
on the class of observer in $T$ and is common to all observers
in $\Theta$. The growth quotient along a given geodesic
has the same distribution in both clocks
(Theorem~\ref{thm:occupation}).

At each spacing the stationary processes of $S$ in
Theorem~\ref{cor:main} are measurably isomorphic. In
$\Xi$ two consecutive exact readings in the limit process
almost surely determine the entire future signal. Even
for $|S|$ or $\mathcal C$ a finite block suffices, of
length depending on the state. Power averages distinguish
the clocks. For example
the mean of $|S|^{4/3}$ is finite in $T$ and $\Theta$
and infinite in $\Xi$. At exceptional spacings even
$|S|^{1/3}$ has unbounded sample averages in every clock.
In the universe of Theorem~\ref{thm:overview}(3) there
are product laws in all three clocks and spatial sampling
on common curvature levels gives the time distribution
on a set of readings of density one
(Theorem~\ref{thm:joint}).

\subsection{Related work}

The relation between oscillations of the normalized expansion
rates and spatial localization is discussed in
\cite[Sec.~2.2]{RingData}. In vacuum Bianchi IX,
Ringstr\"om's attractor theorem \cite{Ring} describes approach
to the type I and II sets. B\'eguin \cite{Beg} obtains
aperiodic behaviour by attraction to orbits of the Kasner map.
Reiterer and Trubowitz \cite{RT} construct solutions of types
VIII and IX with quantitative transfer estimates, allowing
polynomial growth of the digits in the era index. For
statistics of the Bianchi IX flow see \cite{LiIX}. The
statistical study of the ideal dynamics goes back to
\cite{LLK,Sinai}. The Hamiltonian description
\cite{DHN,DL} distinguishes spatial curvature transitions
from changes in the ordering of the axes. Damour and
de Buyl \cite{DdB} formulate an asymptotic system in which
the diagonal variables keep oscillating while the triangular
coframe and its conjugate momenta converge.

For spatially inhomogeneous vacuum models, Berger and
Moncrief \cite{BM} generated exact solutions with a spatial
$U(1)$ symmetry from Mixmaster solutions. Numerical work
includes torus symmetry \cite{BIW} and simulations without
imposed symmetry \cite{Garfinkle}. Li \cite{LiG} analyzes
nonlinear bounces and instability for Gowdy data. The two
real cuts of the speciality index and a counting law in
proper time arise in the study of oscillatory solutions
with two commuting spatial symmetries \cite{Tidal}.

The construction of vacuum singularities without symmetry
by Fournodavlos and Luk \cite{FL} prescribes a limiting
Kasner regime at each point. See also the localized
construction of Athanasiou and Fournodavlos \cite{AF}.
Fournodavlos, Rodnianski and Speck \cite{FRS} prove
stability of Kasner formation in the subcritical regime,
including polarized $U(1)$ vacuum solutions in three space
dimensions. In unrestricted vacuum in this dimension the
linearized equations have a growing Taub mode \cite{Pet}.
Here spatial curvature must be allowed to grow repeatedly,
through changes in the ordering of the axes and arbitrarily
close approaches to the flat Kasner metric.

For a fixed nonflat Kasner spacetime, Miethke \cite{Miethke}
rules out continuous extension using the expanding direction.
Here all three spatial scales contract along a sequence
of slices. Instead, we test a flat-space identity for
the time separations of four events. In the limit it
would force a vanishing tidal tensor along a timelike or
null geodesic of a nonflat Kasner metric with distinct
exponents.

\subsection{The mechanism of the construction}

The main difficulty comes from a spatial derivative of
the coframe. Its square drives a curvature transition.
Varying that term in the action gives a second spatial
derivative in the momentum equation which need not be
small during the transition. Its signed time integral is
a spatial differential operator applied to a change in
velocity. We use this identity twice, first to solve for
the asymptotes of the transitions and then to estimate
the error in the evolution between them.

In the Lorentzian space of logarithmic scale factors the
ideal velocity and the leading intercept of each straight
flight are both null. The velocity scale, the intercept
scale and the
displacement perpendicular to the two null vectors carry
the three independent functions. The curvature reflection is determined by the Reeb
field of a contact form on space. This gives an exact
conservation law for the momentum constraints of the
straight flights. Two integrations in one spatial variable
on the first flight suffice to satisfy them for the entire
history. Thus smooth dependence on the initial Kasner
parameter requires control of only finitely many reflections
at a time, even with all five spatial functions free.

Section~\ref{sec:cuts} identifies the two crossings for a
single transition. Sections~\ref{sec:equations}--\ref{sec:evolution} construct
the metric from the singular end. The key summation
\eqref{eq:speedsum} bounds the total incident speed over
all future reflections by the present velocity. We charge
the loss of spatial analyticity at a single reflection to
its incident speed. Near simultaneous reflections we keep
the exchanging axes in one matrix and recover the triangular
variables at the far end by estimating its minors.

Sections~\ref{sec:observers}--\ref{sec:principal} locate
the crossings in the resulting spacetime and derive the
geometric limits and distributions.
Section~\ref{sec:profile} recovers the record and the
spatial data from a conformal germ. Together with
the collapse of Jacobi volumes in Theorem~\ref{thm:strong}
this proves Theorem~\ref{thm:main}. For
Theorem~\ref{cor:main} combine the counts in
Section~\ref{sec:gauss}, Corollaries~\ref{cor:alllimits}
and \ref{cor:disk} and Theorem~\ref{thm:transitionlaw}
with the return maps of Section~\ref{sec:coding} and the
sampling Theorems~\ref{thm:sampling} and \ref{thm:bit}.
Sections~\ref{sec:accuracy}--\ref{sec:occupation} derive
the prediction and growth laws.

Theorem~\ref{thm:overview} follows from
Theorems~\ref{thm:compact}, \ref{thm:curve}, \ref{thm:continuum}
and \ref{thm:joint}. We first solve the constraints outside
prescribed regions of a torus. Variations in three balls
cancel the integral obstructions at Kasner data.
Inside the resulting regions, absence of Killing fields
permits localized deformations by the theorem of Chru\'sciel
and Delay \cite{CD}. As the remaining optical distance
decreases we can change the history on finer spatial grids.
For normals to the original surface we vary exterior data
to control the focusing of the geodesics at the singular end.

\section{Reading the curvature transitions}\label{sec:cuts}

The matrix $\mathcal W$ in \eqref{eq:signals} represents the
Weyl operator on self-dual two-forms, up to a convention for
sign and conjugation. An oriented change of observer acts
by similarity. Thus both scalars in \eqref{eq:signals} can
be computed in the normal frame even for an observer moving
at arbitrarily high speed. We first locate the two crossings
in a single Bianchi II transition, then estimate how small a
perturbation preserves them as the exponents degenerate.

\subsection{One curvature pulse}

Measure curvature in a local length unit, so that the scaled matrix
is $W$. In the corresponding orthonormal frame let the scaled
second fundamental form and the only nonzero scaled spatial bracket
of the model be
\begin{equation}\label{eq:taubshape}
 U_0=\tfrac12\operatorname{diag}(-p,p-A,p-B),\qquad
 [e_2,e_3]_{\rm scaled}=c e_1,\qquad
 p=a\tanh t,\quad c=\pm a\,\operatorname{sech} t .
\end{equation}
In this section $a>0$, $A=au$, $B=a/u$, $u>1$.
The two scalar letters $A,B$ are local to the spectral calculation.
The last two axes can be
interchanged. The incoming Kasner parameter is $u$, the ratio of
the larger to the smaller positive exponent. The variable $t$
increases towards the singularity and is zero at the peak.

The scaled spatial Ricci tensor is $\tfrac12 c^2\diag(1,-1,-1)$.
To this the Gauss equation adds $(\tr U_0)U_0-U_0^2$ to give the electric
part. Writing $b_i$ for the diagonal of $U_0$, the curl in the
Codazzi equation gives the magnetic part
\[
 \tfrac c2\operatorname{diag}
 (b_2+b_3-2b_1,b_1-b_3,b_1-b_2)
\]
up to orientation. Indeed the only connection coefficients come
from the three distinct indices in the Koszul formula, with modulus
$|c|/2$. Using $p^2+c^2=AB$ the three eigenvalues are
\begin{equation}\label{eq:weyleig}
 W_1=-W_2-W_3,\qquad W_2=\tfrac14 z(z-B),\qquad
 W_3=\tfrac14 z(z-A),\qquad z=p-ic .
\end{equation}
A translation of the argument gives a particularly simple form of
the eigenvalue ratio. For $c>0$,
\begin{equation}\label{eq:phase}
 h=t-\log\frac{u+1}{u-1},\qquad
 \mu=\frac{W_3}{W_2}=-u(\tanh h+i\operatorname{sech}h).
\end{equation}
This follows by inserting $z/a=(e^t-i)/(e^t+i)$.
For $c<0$ conjugate the formula. The trace quotient is
\[
 S_0=\frac{27\mu^2(1+\mu)^2}{4(1+\mu+\mu^2)^3}.
\]
Set $X_0=|\mu|^2=u^2$, $Y_0=|1+\mu|^2=1+u^2-2u\tanh h$ and
$D_0=|1+\mu+\mu^2|^2$. Expansion gives
\begin{align}
 2D_0&=(X_0-Y_0)^2+(X_0-1)^2+(Y_0-1)^2,\nonumber\\
 4D_0^3\operatorname{Im} S_0
  &=27\operatorname{Im}\mu\,(X_0-Y_0)(X_0-1)(Y_0-1)
                              (X_0Y_0+X_0+Y_0).\label{eq:imS}
\end{align}
Thus the passage and era events, in order, are
\begin{align}
 \tanh h_{\rm p}&=1/(2u),&
 S_{\rm p}&=-\frac{27u^4}{4(u^2-1)^3},&& u>1,\nonumber\\
 \tanh h_{\rm e}&=u/2,&
 S_{\rm e}&=\frac{27u^2}{4(u^2-1)^3},&& 1<u<2 .\label{eq:twoevents}
\end{align}
At the first event the moduli of the three eigenvalues have ratios
$u:1:u$. A reading below $-4$ there predicts the second event.

\begin{lemma}\label{lem:inverse}
For any trace-free complex Weyl matrix at which
$\mathcal I\ne0$ and $S<0$ is real, let $v$ be the ratio of the
largest to the smallest eigenvalue modulus. The two largest
moduli agree, $v>1$, and
\begin{equation}\label{eq:inverse}
           S=\Phi(v)=-\frac{27v^4}{4(v^2-1)^3}.
\end{equation}
Thus the single real value $S$ determines $v$.
\end{lemma}

\begin{proof}
All eigenvalues are nonzero, since otherwise the cubic trace
vanishes. Their ratio $\mu$ as above cannot be real, since
$1+\mu+\mu^2$ is then positive. Equation \eqref{eq:imS} is
algebraic for arbitrary complex $\mu$ with
$X_0=|\mu|^2,\ Y_0=|1+\mu|^2$. Therefore two moduli agree.
Relabel so these are the first and third. Then
$X_0=Y_0$, $\operatorname{Re}\mu=-1/2$ and
$\mu(1+\mu)=-X_0$. Hence $S=27 X_0^2/(4(1-X_0)^3)$ and
$X_0>1$. Finally $\Phi$ increases strictly from $-\infty$ to
zero on $(1,\infty)$.
\end{proof}

\subsection{Separation of the readings}

\begin{lemma}\label{lem:cuts}
For $u>1$, $u\ne2$, put $H=2+u+(u-1)^{-1}+|u-2|^{-1}$.
There is an absolute $K$ with the following property. On any
interval containing $[-K\log H,K\log H]$, suppose a complex signal
is within $H^{-K}$ of $S_0$ in $C^1$ in $t$. Then it has precisely
the crossings in \eqref{eq:twoevents}, all transverse, with the same
classification at $-4$. Its crossing times differ from the model
times by at most the $C^0$ error times a fixed power of $H$.
The same assertion holds on imposing the closeness on
$W/a^2$ in \eqref{eq:weyleig}, after increasing $K$.
\end{lemma}

\begin{proof}
Here a lower bound by an inverse power allows a fixed positive
factor, absorbed by increasing the exponent. First $|W_2|/a^2\ge
(1-1/u)/4$ and $2D_0\ge(u^2-1)^2$. Since
$\tr W^2=2W_2^2(1+\mu+\mu^2)$, taking the quotient and its first
derivative costs at most a fixed power of $H$. The same formulas
bound two model derivatives by a power of $H$.

At either root in \eqref{eq:twoevents}, $1-\tanh^2 h$ is bounded
below by an inverse power. When both roots are present, their
separation in $\tanh h$ is $(u^2-1)/(2u)$. Equation \eqref{eq:imS}
therefore bounds the absolute derivative of the imaginary part
from below by an inverse power at each root. The same holds for
the distances of the real readings to the relevant thresholds.
For the thresholds $-4$ and $1$, use
\begin{align*}
 4+S_{\rm p}&=\frac{(u^2-4)(16u^4-11u^2+4)}{4(u^2-1)^3},\\
 S_{\rm e}-1&=\frac{(4-u^2)(2u^2+1)^2}{4(u^2-1)^3}.
\end{align*}
The derivative bounds give disjoint intervals of radius an inverse
power about the roots on which monotonicity and the strict real
inequalities persist. The imaginary parts at the two ends of each
interval have opposite signs and modulus at least an inverse power.

At $h=\pm\infty$ the signal lies strictly between zero and one,
at distance at least an inverse power from both, by
\[
 1-S_0=\frac{(\mu-1)^2(\mu+2)^2(2\mu+1)^2}{4(1+\mu+\mu^2)^3},
 \qquad \mu=\mp u .
\]
This margin persists for $|h|>C\log H$ with $C$ sufficiently large,
since $|\mu-(\mp u)|\le 3u e^{-|h|}$. On the remaining compact
interval $\operatorname{sech} h$ and the derivative of $\tanh h$
are at least inverse powers. Off the root intervals all factors in
\eqref{eq:imS} are then separated from zero by inverse powers,
using $Y_0-1\ge u(u-2)$ when $u>2$. These estimates prove the
assertion, including the displacement bound by the mean value theorem.
\end{proof}

\contentsgroup{Constructing the vacuum metric}
\section{Three spatial directions}\label{sec:equations}

Write the spatial labels in the order $(y,z,x)$, use zero shift,
and let $s$ increase towards the singularity. We use the triangular
coframe and densitized lapse of the Hamiltonian description of the
cosmological billiard \cite{DHN}. All coefficients, including the
densitized lapse $\nu$, may depend on all four coordinates.
Fix a positive analytic density
$\dd\mu=\alpha(y,z,x)\,\dd y\,\dd z\,\dd x$ on the label space.
We measure volume relative to this density. Put
\begin{align}
 \mathbf g&=-N^2\dd s^2+\gamma,\qquad
 \gamma=\sum_{a=1}^3 e^{2\ell_a}(\sigma^a)^2,\qquad
 N=\nu e^L,\quad L=\ell_1+\ell_2+\ell_3-\log\alpha, \label{eq:metric}\\
 \begin{pmatrix}\sigma^1\\ \sigma^2\\ \sigma^3\end{pmatrix}
 &= C\begin{pmatrix}\dd y\\\dd z\\\dd x\end{pmatrix},
 \qquad C=\begin{pmatrix}1&q&f\\0&1&w\\0&0&1\end{pmatrix}.
 \nonumber
\end{align}
Thus $\dd\operatorname{vol}_\gamma=e^L\dd\mu$. The choice
of $\alpha$ will allow different velocities at the same
Kasner exponents. The letter $C$ in a matrix identity denotes
the coframe matrix.
Our three linear forms and the metric on logarithmic scales are
\begin{equation}\label{eq:roots}
 X=\ell_3-\ell_2,\qquad Y=\ell_2-\ell_1,\qquad Z=2\ell_1,
 \qquad G=I-\mathbf 1\mathbf 1^t,\qquad
 G^{-1}=I-\tfrac12\mathbf 1\mathbf 1^t .
\end{equation}
Here $\mathbf 1=(1,1,1)^t$. Raising a linear form with $G^{-1}$ is
denoted by a sharp. Each of $X,Y,Z$ has square two and
$X(Z^\sharp)=0$. The spatial vectors dual to the unscaled coframe are
\[
 B_1=\partial_y,\quad B_2=U=\partial_z-q\partial_y,\quad
 B_3=T=D-wU,\quad D=\partial_x-f\partial_y .
\]
One coefficient of their brackets plays a distinguished role,
\begin{equation}\label{eq:Q}
 \alpha Q=Dq-Uf,\qquad [U,T]=\alpha Q\partial_y-(Uw)U .
\end{equation}
The independence of $Q$ from $w$ will allow rotation in the $23$ plane
even at the height of a curvature transition.

\subsection{The exact Hamiltonian}
Use the canonical pairs relative to $\dd\mu$
\[
 (\ell,2Gv),\quad (q,P_q),\quad (w,P_w),\quad (f,P_f),
 \qquad m=P_q+wP_f .
\]
Thus $v$ is a velocity in the local time $\nu\,\dd s$. Write
$\chi=(\ell,q,w,f)$, and use $\partial$ for coordinate spatial
derivatives.

\begin{lemma}\label{lem:ham}
With $\nu$ prescribed, the six spatial equations $\Ric^{(4)}_{ij}=0$
are Hamilton's equations for the density
\begin{align}
 \mathcal H
 &=\nu\left[\mathcal T+\tfrac12 e^{2Z}Q^2+
                       e^{2(Y+Z)}\mathcal R_0\right],\label{eq:ham}\\
 \mathcal T
 &=v^tGv+\tfrac12\left(e^{2Y}m^2+e^{2X}P_w^2+
                                     e^{2(X+Y)}P_f^2\right). \nonumber
\end{align}
The remainder $\mathcal R_0$ is a polynomial in
$e^X,e^Y,q,w,f,\partial\chi,\partial\log\nu$ with coefficients
depending analytically on $\alpha$ and its first derivatives.
Its contribution to the momentum equations retains the factor
$\nu e^{2(Y+Z)}$, is affine in second spatial derivatives of
$\chi,\log\nu$, and contains no derivatives of momenta. The position
equations are
\begin{equation}\label{eq:kinematics}
 \frac1\nu\partial_s(\ell,q,w,f)
    =(v,e^{2Y}m,e^{2X}P_w,w e^{2Y}m+e^{2(X+Y)}P_f).
\end{equation}
The contribution of $\nu e^{2Z}Q^2/2$ to
$\partial_s(v,P_q,P_w,P_f)$ is
\begin{equation}\label{eq:impulse}
 \left(-\tfrac12 Z^\sharp Q\,F,\ \frac{(D-2f_y)F}{\alpha},\ 0,\
                    -\frac{(U-2q_y)F}{\alpha}\right),\qquad F=\nu e^{2Z}Q .
\end{equation}
\end{lemma}

\begin{proof}
Let $K=\gamma^{-1}\partial_s\gamma/(2N)$ and
$V=e^L K$. Up to boundary terms the Einstein--Hilbert
action has density relative to $\dd s\,\dd\mu$
\[
 \nu\left[\tr(V^2)-(\tr V)^2+e^{2L}\Scal_\gamma\right].
\]
Varying $\gamma$ at fixed $\nu$ also varies $N$ by
$N\tr(\gamma^{-1}\delta\gamma)/2$. With $\mathfrak G$ the
Einstein tensor the equations are
$\mathfrak G_{ij}=\gamma_{ij}\mathfrak G_{ss}/N^2$,
equivalently $\Ric^{(4)}_{ij}=0$ by taking a trace.
In the $\sigma$ coframe, the mixed matrix $V$ is
\begin{equation}\label{eq:V}
 CVC^{-1}=
 \begin{pmatrix}
 v_1&e^{2Y}m/2&e^{2(X+Y)}P_f/2\\
 m/2&v_2&e^{2X}P_w/2\\
 P_f/2&P_w/2&v_3
 \end{pmatrix}.
\end{equation}
Indeed, the upper entries of $(\partial_s C)C^{-1}/\nu$ are
$q_s/\nu,(f_s-wq_s)/\nu,w_s/\nu$ in positions $12,13,23$.
Symmetrizing in the diagonal metric gives \eqref{eq:V} with
\eqref{eq:kinematics}. The kinetic term is quadratic in the velocities
and equals $\nu\mathcal T$. Differentiating in the original velocities
gives the four displayed momenta, in particular $P_q=m-wP_f$.
The Legendre transform therefore leaves the kinetic expression unchanged.

For the potential let $e_a=e^{-\ell_a} B_a$, $\omega^a=e^{\ell_a}\sigma^a$,
$D_a=e^L e_a$, and $c_{ab}^d=e^L\omega^d([e_a,e_b])$.
With $\varrho=e^{Y+Z}/\alpha=e^{\ell_1+\ell_2}/\alpha$ one has
\begin{equation}\label{eq:frame}
 (D_1,D_2,D_3)=\varrho(e^{X+Y}B_1,e^X U,T).
\end{equation}
The bracket rows, with the output index running across the page, are
\begin{align*}
 c_{12}&=\varrho e^X(U\ell_1-q_y,-e^Y\partial_y\ell_2,0),\\
 c_{13}&=\varrho(T\ell_1-f_y+wq_y,-e^Y w_y,-e^{X+Y}\partial_y\ell_3),\\
 c_{23}&=(e^Z Q,\varrho(T\ell_2-Uw),-\varrho e^X U\ell_3).
\end{align*}
For $t_a=\sum_b c_{ab}^b$, contraction of the Koszul formula gives
\begin{align}
 e^{2L}\Scal_\gamma
 &=-\tfrac14\sum_{a,b,d}(c_{ab}^d)^2
   -\tfrac12\sum_{a,b,d} c_{ab}^d c_{ad}^b \nonumber\\
 &\quad -\sum_a t_a^2+2\sum_a(D_a t_a-t_a D_a L).
 \label{eq:scalar}
\end{align}
For example, inserting
$2e^L\langle\nabla_{e_a}e_b,e_d\rangle
=c_{ab}^d-c_{bd}^a+c_{da}^b$ gives the last sum from the two
connection derivatives. Since $\operatorname{div}_{\mu}
D_a=-t_a$, integration against $\nu$ replaces the second line
by $\sum_a(t_a^2-2t_a D_a\log N)$. The square of $c_{23}^1$
contributes $-e^{2Z}Q^2/2$. Its only possible partners in the second
sum are $c_{21}^3=0$ and $c_{31}^2=\varrho e^Y w_y$.
Hence every remaining term is divisible by $\varrho^2$ in the indicated
variables. This proves the potential formula with the sign reversed
in the Hamiltonian. Differentiating an exponential preserves its factor.
Finally, variation of $Q$ at fixed $w$ gives
$\alpha\,\delta Q=(D+f_y)\delta q-(U+q_y)\delta f$.
The density cancels before taking the two formal adjoints in
coordinate volume. Dividing by $\alpha$ gives \eqref{eq:impulse}.
\end{proof}

\subsection{Recovering the constraints at the singular end}
It is useful to solve the spatial equations on finite intervals
with freely specified terminal data. Only their limit has to obey
the constraints. We give a criterion for that limit.

\begin{lemma}\label{lem:bianchi}
Suppose the spatial equations of Lemma~\ref{lem:ham} hold on a half
line with a fixed complex polydisc of spatial analyticity. Suppose
$|\nu|+|\nu^{-1}|\le C(1+s)^{b_0}$ there for some $b_0\ge0$ and
$N^2\gamma^{-1}$ decays faster than every inverse power of $s$.
Set $n=\alpha/\nu$ and, in the original coordinate basis, put
\[
            \mathfrak h=n^2\mathfrak G_{ss},\qquad
            \mathfrak m_i=n\mathfrak G_{si}.
\]
Suppose $N^2\gamma^{-1}\mathfrak m$ has the same rapid
decay and $(\mathfrak h,\mathfrak m)\to0$
along a common sequence of slices, uniformly on this polydisc.
Then the metric is vacuum.
\end{lemma}

\begin{proof}
With $\mathfrak G_{ij}=\gamma_{ij}\mathfrak G_{ss}/N^2$,
the contracted Bianchi identity in divergence form reads
\[
 \partial_\mu\big(\sqrt{|\mathbf g|}\,\mathfrak G^\mu{}_\alpha\big)
 =\tfrac12\sqrt{|\mathbf g|}\,\mathfrak G^{\mu\beta}
       \partial_\alpha\mathbf g_{\mu\beta}
 =\mathfrak G_{ss}\partial_\alpha n .
\]
Consequently
\begin{equation}\label{eq:density}
 \partial_s\mathfrak h=n\partial_i(N^2\gamma^{ij}\mathfrak m_j),
 \qquad
 \partial_s\mathfrak m_i=n\partial_i(\mathfrak h/n^2).
\end{equation}
On a smaller disc the first right hand side has rapid
decay by Cauchy's inequality on the product. Integrating
from the given sequence gives rapid decay of $\mathfrak h$.
The second equation then gives the same for $\mathfrak m$.

For clarity, choose $s$ large, $p=3b_0+2$, and set
$Y=(s^p\mathfrak h,\mathfrak m)$. The diagonal term $p/s$ on the
first component generates a contraction in the direction of decreasing
$s$. In the second equation the operator on $Y_1$ is
$s^{-p}n\partial_i(n^{-2}\,\cdot\,)$, with coefficients bounded by
$C s^{-2}$ on a fixed inner disc by Cauchy's inequality. The first
equation has the same bound since its spatial coefficient decays
faster than any power, also after differentiation on this disc.
Duhamel's formula from infinity
therefore bounds $\|Y(s)\|_a$ by
\[
  \frac{C}{b-a}\int_s^\infty t^{-2}\|Y(t)\|_b\,\dd t
\]
for supremum norms on concentric polydiscs of radii $a<b$. Iterate
over $k$ equal subdivisions of this gap. Time ordering gives a bound
$\sup_{t\ge s}\|Y(t)\|_b(Ck/((b-a)s))^k/k!$, which tends to zero
for large fixed $s$. Uniqueness on finite intervals follows by
the same argument locally. Spatial analytic continuation gives the
claim on the original real domain.
\end{proof}

We record the constraint expressions used below. The Gauss and
Codazzi equations give
\begin{align}
 2\mathfrak h/\alpha^2 &= e^{2L}\Scal_\gamma-\mathcal T,\label{eq:gauss}\\
 \mathfrak m_i/\alpha
 &=\alpha^{-1}\partial_j\big[\alpha(V^j{}_i-\delta^j_i\tr V)\big]
    -(Gv)\cdot\partial_i\ell \nonumber\\
 &\hspace{16mm}-\tfrac12(P_q\partial_iq+P_w\partial_iw+P_f\partial_if).
 \label{eq:codazzi}
\end{align}
In \eqref{eq:gauss} the scalar curvature is the pointwise
expression \eqref{eq:scalar}, before integration by parts.
For \eqref{eq:codazzi} use
$\sqrt{\det\gamma}=\alpha e^L$ in the divergence.
The last two terms are minus one half of
$\tr((V-I\tr V)\gamma^{-1}\partial_i\gamma)$,
by the same polarization as in \eqref{eq:V}. In particular the
momentum constraint involves no negative powers of the three
exponential variables.

\section{The two ends of a Kasner flight}\label{sec:itinerary}

We use straight lines to prescribe the successive transitions.
There are two parameters on such a line. Its velocity encodes the
future digits and its intercept encodes the past digits. Keeping
both makes it possible to control a very small angle of incidence
even when the wall in question is never reached.

\subsection{The range of parameters}\label{sec:arithmetic}

Let $p_j/q_j=[d_1;\ldots,d_j]$ in lowest terms, with
$p_0=1,\ q_0=0,\ q_1=1$. We assume that for some $C,\sigma\ge2$,
\begin{equation}\label{eq:power}
     \log(1+d_j)\le\big(\log(C(2+q_{j-1}))\big)^\sigma
                                    \qquad(j\ge1).
\end{equation}
By $q_{j+1}=d_{j+1}q_j+q_{j-1}$ this is equivalent, allowing
the constants to vary, to admissibility in the introduction.
In particular any fixed number of neighbouring denominators
are bounded by quasipolynomials in one another. Here a
quasipolynomial bound in $x$ means an upper bound of the
form $\exp((\log x)^b)$ for some fixed $b$ and large $x$.
These bounds are closed under finite products and compositions.

For comparison the irrationality exponent is the supremum of
$m$ for which $|u_1-p/q|<q^{-m}$ infinitely often. It satisfies
\begin{equation}\label{eq:irrationality}
           \mu_{\rm irr}=1+\limsup_j\frac{\log q_{j+1}}{\log q_j}.
\end{equation}
Indeed the fractional linear formula with $t=1/u_{j+1}$ reads
\begin{equation}\label{eq:cylinder}
   u_1=\frac{p_j+t p_{j-1}}{q_j+t q_{j-1}},\qquad
           \left|\frac{\dd u_1}{\dd t}\right|
                     =\frac1{(q_j+t q_{j-1})^2}.
\end{equation}
Thus the distance to the convergent is between
$1/(q_j(q_{j+1}+q_j))$ and $1/(q_j q_{j+1})$. For any other
reduced fraction $p/q$, choosing $q_j\le2q<q_{j+1}$ gives
distance at least $1/(2qq_j)$ by subtraction, unless
$p/q=p_j/q_j$. This proves \eqref{eq:irrationality}.
In particular all parameters of finite irrationality exponent
satisfy \eqref{eq:power}. The remaining irrationals have
Hausdorff dimension zero. In each bounded interval they lie
within $q^{-m}$ of fractions of denominator $q$ infinitely
often for every $m$. There are $O(q)$ candidate numerators,
and $\sum q^{1-mh}$ converges for $mh>2$.

For the statistical results we will also use
\begin{equation}\label{eq:digits}
                \log(1+d_j)=o(\log(2+q_{j-1})).
\end{equation}
This holds for Lebesgue almost every parameter. On any
cylinder of fixed preceding digits the conditional Lebesgue
probability of $d_j\ge k$ is at most $4/k$ for $j\ge2$, by
\eqref{eq:cylinder} applied to $j-1$. Take $k=j^2$, sum,
and use the Fibonacci lower bound on the denominators.

\subsection{The era rule}

Fix $C,\sigma$ in \eqref{eq:power}.
All constants and the choice of a sufficiently large initial scale
$R_1$ can be made uniform for fixed $C,\sigma$. The scale in era
$j$ is
\begin{equation}\label{eq:R}
 R_j=R_1\prod_{i=2}^j u_i^2
      =R_1(q_j+q_{j-1}/u_{j+1})^2
\end{equation}
by the recursion for the denominators. It grows at least by a
factor of four every two eras.

Write $\langle a,b\rangle=a^tGb$ and $s_r a=a-r(a)r^\sharp$
for reflection in a root $r$. Temporarily retaining the names
of the three axes, prescribe the position and incoming velocity at
a curvature collision by
\begin{equation}\label{eq:big}
 p=(0,-b,-c),\qquad
 v=R^{-1}(u,-1-u,-u(1+u)),\qquad u^2 b+c=R ,
\end{equation}
where $R=R_j$ and $u$ starts at $u_j$. Take $c=2b$ at the
first collision. Then $\langle v,v\rangle=0$,
$\langle p,v\rangle=-1$. Set $s=bc=-\langle p,p\rangle/2$.
Reflection in $Z$ gives the outgoing velocity
$R^{-1}(-u,u-1,-u(u-1))$. The second axis reaches zero after
time $Rb/(u-1)$, with the other two depths, in order,
\[
                      b_*=\frac{ub}{u-1},\qquad c_*=c+ub .
\]
For $u>2$ the next data are $(u-1,R,b_*,c_*)$ in axis
order $(2,1,3)$. For $1<u<2$ they are
$(1/(u-1),R/(u-1)^2,c_*,b_*)$ in order $(2,3,1)$.
This is exactly the era rule and gives the multiplier in
\eqref{eq:R}. The time identity persists since
$\partial_s\langle p,p\rangle=-2$.

The second parameter $\xi=c/(ub)$ increases by one on a
subtraction and becomes $1/(1+\xi)$ at an era change. Thus, with
$\xi_j$ its value at the first collision in era $j$,
\begin{equation}\label{eq:past}
 \xi_1=2/u_1,\qquad \xi_{j+1}=\frac1{d_j+\xi_j},\qquad
 b=\frac{R}{u(u+\xi)},\quad c=\frac{R\xi}{u+\xi}.
\end{equation}
In particular, if $h_i=q_i+\xi_2(p_i-d_1q_i)$, then
\begin{equation}\label{eq:dualdenom}
 \xi_{j+1}=h_{j-1}/h_j,\quad q_j\le h_j\le 2q_j,\quad
 \left|\xi_{j+1}-q_{j-1}/q_j\right|=\frac{\xi_2}{q_jh_j}
                                           \qquad(j\ge1).
\end{equation}
Indeed $h_0=\xi_2$, $h_1=1$ and the continuant recursion
gives the first formula. Use $0\le p_j-d_1 q_j\le q_j$
and the determinant of the two convergents for the others.

During an era $D_0=u+\xi=u_j+\xi_j$ is constant. In
particular $\lambda=R/D_0^2\asymp R_{j-1}$, with $R_0=R_1$.
On the flight \emph{after} the collision, before permuting the
axes, the whole line $p=A+sv$ is given by
\begin{equation}\label{eq:dual}
       A=\lambda(\xi,-1-\xi,-\xi(1+\xi)),\qquad
       v=R^{-1}(-u,u-1,-u(u-1)).
\end{equation}
This follows by evaluating at $s=bc$.

Sort $p$ in decreasing order. An interchange of adjacent
coordinates is a reflection in $Y$ or $X$, and the reflection
of the largest coordinate at zero is in $Z$. We call all three
kinds of reflection hits. In a simultaneous reversal of three
lines use either order $XYX,YXY$, and at a simultaneous $X,Z$
use either order. The speed $a=r(v)$ immediately before a hit
of $r$ is positive. Reflect the intercept and the velocity,
as well as the unit normal $\eta$ to their plane, at each hit.
This preserves
\begin{equation}\label{eq:nullpair}
 \langle A,A\rangle=\langle v,v\rangle=0,\quad
 \langle A,v\rangle=-1,\quad
 \langle\eta,A\rangle=\langle\eta,v\rangle=0,\quad
 \langle\eta,\eta\rangle=1 .
\end{equation}
One can take $(GA)\times(Gv)/\sqrt2$ initially. We use a fixed
choice of sign. There are at most three interchanges per flight.

\subsection{Size of a flight}\label{sec:powers}

We shall measure size by the increasing radius $\rho=\sqrt s$.
Write
\[
    P=-\sum_i p_i,\qquad M=-\min_i p_i,\qquad P_2=P-M .
\]
The sum $P_2$ of the two least depths controls spatial
derivatives. On a flight let $n$ be the number of curvature
collisions so far, using $n=1$ on the initial piece. The number
of all hits so far is at most $4n$. Either value of $n$ at a
collision can be used in estimates.

At every scale, independently of $C,\sigma$, use the width
\[
      \mathfrak r=\mathfrak r(\rho)
                     =\exp\big((\log\log\rho)^2\big).
\]
It changes by a factor $1+o(1)$ on doubling $\rho$.
For every fixed $a,b>0$,
\begin{equation}\label{eq:margin}
      (\log\rho)^b\ll\mathfrak r^a\ll\exp((\log\rho)^{1/b}),
\end{equation}
where both ratios tend to zero. Thus $\exp(-c\mathfrak r^a)$
absorbs any quasipolynomial loss. This separation will allow
the next era to be longer than every power of the previous
denominator.

\begin{lemma}\label{lem:radial}
On a flight in era $j$ the sizes $R_j$ and $\rho$ admit
quasipolynomial bounds in each other. Everywhere
\begin{align}
  \rho\lesssim P,\qquad
  P_2 &\asymp s/P\gtrsim \mathfrak r^{20},\qquad
                n\lesssim\rho\,\mathfrak r^{-20},\label{eq:sums}\\
 |A|+s|v|+\rho|\eta|&\lesssim P,\qquad |v|\gtrsim 1/P.
 \label{eq:radial}
\end{align}
Both $P$ and $P_2$ increase. For each of the six forms
$r(p)=2p_i,\ p_i-p_j$ $(i<j)$, on each flight,
\begin{equation}\label{eq:grazing}
              |r(A)|\gtrsim n\mathfrak r^{20}.
\end{equation}
The reciprocals of $|r(v)|$, $|v_i+v_j|$ $(i\ne j)$
have quasipolynomial bounds. At a hit of speed $a$,
\begin{equation}\label{eq:angle}
       n\mathfrak r^{20}\lesssim sa\le\rho,\qquad
                               |r(\eta)|\le\sqrt2 .
\end{equation}
\end{lemma}

\begin{proof}
Write $Q_i=q_i$ for $i\ge1$ and $Q_i=1$ for $i\le0$.
After $k$ subtractions in era $j$, $\xi=\xi_j+k$. We have
\begin{equation}\label{eq:entrybounds}
  n\lesssim Q_{j-1}+k,\quad
  \min(\xi,|1-\xi|)\gtrsim Q_{j-3}/Q_{j-1},\quad
             \lambda\asymp R_1 Q_{j-1}^2 .
\end{equation}
Indeed $d_i\le q_i$ for $i\ge2$ and the denominators at
least double every two steps. Use
$\xi_j\asymp Q_{j-2}/Q_{j-1}$ from \eqref{eq:dualdenom}
and, if $d_{j-1}=1$, use $1-\xi_j=\xi_{j-1}/(1+\xi_{j-1})$.
The initial $\xi_1$ is separated from zero and one by
the bounds on the first three digits.

At the collision
\[
 b=\lambda D_0/u,\quad c=\lambda D_0\xi,\quad
     \rho=\lambda D_0\sqrt{\xi/u},\qquad
 P_2=\min(b,c)\gtrsim R_1 Q_{j-1}Q_{j-2}.
\]
Since all velocity pair sums are negative, $P$ and
$P_2$ increase, so this last bound persists on the
flight. The identity $s=\sum_{i<j}p_i p_j$ gives
$s\asymp P P_2$. Consequently
\begin{equation}\label{eq:pastscale}
 R_1 Q_{j-1}\lesssim\rho\le R_{j+1},\qquad
 \log\rho\lesssim(\log(2+R_1 Q_{j-3}))^{\sigma^4}
\end{equation}
by \eqref{eq:power} and the next collision formula.
Thus $R_1Q_{j-3}$ dominates every fixed power of
$\mathfrak r$. This proves the size comparisons and
the lower bound on $P_2$. For the velocity reciprocals
use \eqref{eq:dual}. The distances of $u$ from one and two
are at least $1/(u_{j+1}u_{j+2})$ since its fractional
part is $1/u_{j+1}$. Both factors have quasipolynomial bounds.

The two null vectors $A,v$ have negative
coordinate sums, so $|A|+s|v|\lesssim P$. Pairing $p$ with $v$
gives $|v|\gtrsim1/P$. For $\eta$ use its orthogonality to the
timelike vector $p$. In coordinates for which the form is
$-|t|^2+|z|^2$ this gives $|\eta|\lesssim |p|/\sqrt s$.

The absolute values of the six projections of $A/\lambda$
in \eqref{eq:dual}, omitting factors two, are
\[
  \xi,\quad 1+\xi,\quad \xi(1+\xi),\quad
  1+2\xi,\quad \xi(2+\xi),\quad |1-\xi^2|.
\]
For $\xi\le2$ multiply the lower bound in \eqref{eq:entrybounds}
by $\lambda$ to get $\gtrsim R_1Q_{j-1}Q_{j-3}$.
For $\xi\ge2$ each projection of $A$ is
$\gtrsim R_1 Q_{j-1}^2 \xi$. Both bounds give
\eqref{eq:grazing}, also for $\lambda\xi$.
On the short incoming piece at the first hit the intercept
divided by $\lambda$ is $(-\xi_1,\xi_1-1,\xi_1(1-\xi_1))$.
The first three digits separate $u_1$ also from $4$, so
the six projections there satisfy the same bound. The squared norm of the raised
form in \eqref{eq:nullpair} gives
\begin{equation}\label{eq:normalangle}
 2=2s\,r(v)^2-2r(v)r(p)+r(\eta)^2 .
\end{equation}
At a hit $sa=|r(A)|$, so \eqref{eq:angle} follows. It gives
also the upper bound on $n$ at each collision and hence
throughout, since $\rho\mathfrak r^{-20}$ increases.
\end{proof}

Henceforth polynomial and quasipolynomial bounds refer to
$\rho$ unless specified. We denote $O(\exp(-cD))$ for some
$c>0$ by $\mathcal E_D$, and abbreviate
$\mathcal E_{\mathfrak r}$ to $\mathcal E$. Constants in
these estimates may decrease after multiplication by
quasipolynomial factors, by \eqref{eq:margin}. Under
\eqref{eq:digits}, throughout era $j$,
\begin{equation}\label{eq:subpower}
 \rho,\ P,\ P_2=R_j^{1+o(1)},\qquad
         n=R_j^{o(1)},\qquad |r(v)|=R_j^{-1+o(1)} .
\end{equation}
Indeed any fixed number of neighbouring digits and scale ratios
are then $R_j^{o(1)}$, and the sum of all preceding digits has
the same bound. Use the formulas above at both ends and the
monotonicities. For bounded digits the first and last estimates
hold with constant factors, and $n=O(\log\rho)$.

\section{Separating the active terms}\label{sec:windows}

A hit will be replaced by a smooth pulse. The width of a pulse
is of order $1/a$, which can be very large. A first consequence
of \eqref{eq:grazing} is that whenever a wall is close, its
intersection with the extended line is local in time. Indeed
if $|r(p)|\le n\mathfrak r^{5}$ then
$s|r(v)|\gtrsim n\mathfrak r^{20}$. A second consequence will be
that one can centre all the pulses by a single change of time
even after very many translations of the line.

\subsection{Which walls can be close?}

Call $-r(p)$ the depth of a wall on the sorted line. On any
interval of length $o(s)$ around $s$, the relative change of $P$
is $o(1)$ by \eqref{eq:radial}, and all three coordinates change
by $o(P)$. When $X,Y$ are both $o(P)$ we have $P\asymp\rho$,
since all three coordinates are close. The same holds for $X,Z$
since the two lower coordinates are then close and the top one
small. In contrast, $-(Y+Z)=P_2$.

Write $s_i,\rho_i,a_i$ for the time, radius and speed of hit $i$
and $\mathfrak r_i=\mathfrak r(\rho_i)$.
Group an interchange $X$ with a curvature hit if their times
differ by at most
\begin{equation}\label{eq:group}
     \chi B_i(a_i^{-1}+a_l^{-1}),\qquad
       B_i=n_i\mathfrak r_i^{3},\qquad 1\le\chi\le2 ,
\end{equation}
where $i$ denotes the curvature hit, $n_i$ counts it and $l$
is the other hit on an adjacent flight. On each flight test
the remaining swaps by the same rule using the earlier time.
As soon as two of them are grouped include the entire reversal
of three lines. The choice of $\chi$ may vary between tests.

\begin{lemma}\label{lem:groups}
The groups are single hits, pairs $X,Z$, or reversals. For
a single hit use a window about $s_i$ of half length
$\mathfrak r_i/a_i$. For a multiple group take its curvature
hit, or any one of the three swaps in a reversal, as centre
$s_*$. Use half length
\[
             n_*\mathfrak r_*^{5}\sum_{i\ {\rm in\ group}}a_i^{-1}.
\]
The windows have length $O(s\mathfrak r^{-15})$ and remain
disjoint on multiplying their half lengths by four. The
following depth bounds hold up to positive constant factors.
\begin{equation}\label{eq:windows}
\begin{array}{c|ccc}
 &\text{active roots}&\text{active depth at ends}&
                 \text{inactive depth throughout}\\ \hline
 \text{single}&X,\ Y\ \text{or}\ Z&\mathfrak r&\mathfrak r^{3}\\
 \text{pair}&X,Z&n\mathfrak r^{5}&\rho\\
 \text{reversal}&X,Y&n\mathfrak r^{5}&\rho\\
 \text{gap}&\varnothing&\text{---}&\mathfrak r
\end{array}
\end{equation}
In a multiple window $P\asymp\rho$, and the change of any
coordinate and the spread of the exchanging coordinates
are $O(\rho\,\mathfrak r^{-15})$. There are $O(\log\rho)$ multiple
windows up to radius $\rho$.
\end{lemma}

\begin{proof}
By \eqref{eq:angle} the right side of \eqref{eq:group} is
$o(\max(s_i,s_l))$, using also that $\mathfrak r^3/s$
decreases if the earlier time is $s_l$. Thus grouped
times are comparable. If
$X,Z$ satisfy the test, then at the collision both roots are
$o(P)$, so $P\asymp\rho$. In this $o(s)$ neighbourhood the
top stays separated from the two lower axes, and reflects once.
The lower slope difference is unchanged by this reflection,
so there is only one interchange. One may use the intersection
of the extended lower lines in the test. In fact, if that
intersection passes the test, at the $Z$ hit
$|X(p)|\le 2 B_i(1+|X(v)|/a_i)$. Since $s_i a_i\gg B_i$
by \eqref{eq:angle}, \eqref{eq:grazing} gives
$s_i|X(v)|\gtrsim n_i\mathfrak r_i^{20}$. Thus the intersection
is local and is an actual interchange.

Two close swaps imply that all three lines have nearly
equal values and $P\asymp\rho$. The third crossing lies within
$O(B_i\sum a_l^{-1})$ of them. Indeed, index the lines in
order of increasing slope, with consecutive differences
$b_1,b_2>0$. The three intersection times satisfy
\[
       T_{13}=(b_1 T_{12}+b_2 T_{23})/(b_1+b_2).
\]
If the two given times are the outside ones there is nothing
to prove. If they are $T_{12},T_{13}$ and $b_2\ge b_1$, their
separation controls the whole spread up to a factor two. If
$b_2<b_1$, the remaining pair differs by $O(B_i)$ at $T_{12}$.
Thus $s b_2\gtrsim n\mathfrak r^{20}$ by \eqref{eq:grazing},
and division by $b_2$ gives the claimed bound. The case
using $T_{23}$ is symmetric. All three intersections therefore
occur on this flight, since all coordinates have depth of
order $\rho$ in this $o(s)$ neighbourhood.

In either case \eqref{eq:angle} gives the asserted window
length. The velocity bound $|v|\lesssim1/\rho$ there gives
the interior estimates. At the ends each exchanging pair is
separated by at least a fixed fraction of the half length
times its speed difference, since the spread in times is
$o(1)$ times this length. The same holds for $Z$ and its
speed in a pair. There can be no other hits within $o(s)$
of a multiple group. Also every multiple group uses an $X$.
When $\xi\ge1$ and $u>2$, the third line in \eqref{eq:dual}
starts below the others and descends faster than either.
Only the first and last flights of an era can therefore
contain $X$, giving the asserted count.

For a single hit $i$ of $r$, consider either adjacent line
and put
\[
         J_i=r(\eta)/r(v),\qquad \eta_i^\perp=\eta-J_i v .
\]
Both $J_i$ and $\eta_i^\perp$ are unchanged across the hit.
For each other simple root $q$ we claim the stronger estimate
\begin{equation}\label{eq:clearance}
  -q(p(s_i))\gtrsim\mathfrak r_i^{3}
        \left(1+\frac{|q(v)|}{a_i}+n_i|q(\eta_i^\perp)|\right).
\end{equation}
When $P\le10\rho$ the depth is in fact
$\gtrsim B_i(1+|q(v)|/a_i)$. Otherwise, for a sufficiently
small constant in this bound, the two roots would both be
$o(\rho)$ by \eqref{eq:angle} and $|v|\lesssim1/\rho$.
They must be $X,Y$ or $X,Z$. As above
$s|q(v)|\gtrsim n\mathfrak r^{20}$ by \eqref{eq:grazing},
so the extended intersection with $q$ is local, at distance
at most a small constant times $B_i(1/a_i+1/|q(v)|)$.
It is an actual hit in the indicated pair or set of swaps,
contrary to the grouping rule. Now use $|\eta|\lesssim1$
and $|J_i|\le\sqrt2/a_i$.

If $P>10\rho$, $X$ has depth comparable to $P$, and
\eqref{eq:clearance} for it follows from \eqref{eq:radial},
\eqref{eq:angle} and $|\eta_i^\perp|\lesssim P/(s a_i)$.
At a $Z$ hit, in the order of \eqref{eq:big},
\begin{equation}\label{eq:impact}
          \eta_i^\perp=\pm(0,1/u,-u)/\sqrt2 .
\end{equation}
Indeed it is orthogonal to $v$, has first coordinate zero
and squared norm one. The second and third absolute velocities
divided by $a_i$ are $O(1)$ and $O(u)$, respectively.
For the $Y$ bound use
\[
 b,c\gtrsim\mathfrak r^{20},\qquad
       ub=\lambda D_0,\qquad c/u\ge\lambda\xi ,
\]
where the last two quantities are $\gtrsim n\mathfrak r^{20}$
by the proof of \eqref{eq:grazing}. Finally, at a $Y$ hit
the top two coordinates agree and $-Z(p)=P_2\asymp s/P$.
Here
\[
 |v_1+v_2|\lesssim 1/P,\qquad
 |(\eta_i^\perp)_1|=|v_1+v_2|/(\sqrt2 a_i).
\]
The first follows from $1=\sum_j(-p_j)|\sum_{k\ne j}v_k|$
and $-p_3\asymp P$. For the second use the equal first two
components, orthogonality to $v$ and unit norm. Together with
$2|v_1|\le a_i+|v_1+v_2|$ these give the remaining bound.

Equation \eqref{eq:clearance} keeps all other walls away
through the fourfold enlargement on either side. In particular,
for consecutive single hits their separation dominates both
half lengths. The active depth is linear on each side, giving
\eqref{eq:windows}. In a gap the depths are affine. For
decreasing depth use the far endpoint. For increasing depth
use the near endpoint until $s$ doubles. Thereafter depth
$\le\mathfrak r$ would imply $s|r(v)|\gtrsim n\mathfrak r^{20}$
by \eqref{eq:grazing}, whereas the increase alone is at least
$s|r(v)|/2$. This proves the gap assertion. The first curvature
hit with $c=2b$ is single. Extend its incoming line to the
first left endpoint.
\end{proof}

These coincidences cannot be excluded just by bounding the
digits. For $u_1=\sqrt2$ one has $b_*=c_*$ at the second
curvature collision. For $u_1=1+1/v$ with
$v=(2+\sqrt{19})/5$ the three lines meet on the second
flight. In fact the condition there is
$\xi_2=(2-v)/(2v-1)$, or $5v^2-4v-3=0$.

\subsection{The sum of the speeds of incidence}\label{sec:lines}

We prescribe the data on every gap between windows. The
velocities there will be $v$ in \eqref{eq:nullpair}. To see
how a large number of reflections can be harmless, consider
first three polynomials in this velocity,
\begin{equation}\label{eq:cofree}
   q^0=2(\textstyle\sum v_i+v_1),\qquad
   w^0=2(v_1+v_2),\qquad f^0=4v_1^2 .
\end{equation}
Substitution of $s_r v$ gives the increments
\begin{equation}\label{eq:upper}
 \begin{array}{c|ccc|c}
     &\Delta q^0&\Delta w^0&\Delta f^0&\Delta\sum v_i\\ \hline
    X&0&2a&0&0\\
    Y&2a&0&2aw^0&0\\
    Z&0&0&0&a .
 \end{array}
\end{equation}
By nullity $w^0q^0-f^0=(w^0)^2$. The three columns for
$q^0,w^0,\sum v_i$ increase to zero since
$|v|\lesssim P/s\lesssim\mathfrak r^{-20}$. Thus
\begin{equation}\label{eq:speedsum}
     \sum_{\text{future hits }i} a_i
       =-\tfrac12(q^0+w^0)-\sum v_i\lesssim\mathfrak r^{-20}.
\end{equation}
In particular, a spatial derivative multiplied by the speed
of incidence can be summed through even the longest eras.

\subsection{The changes at a reflection}

Use the following changes at a hit, oriented towards the singularity. Only the indicated frame
entries and momenta change.
\begin{equation}\label{eq:freechange}
 \begin{aligned}
 X:\quad &\Delta w=2a/P_w,\\
 Y:\quad &(\Delta q,\Delta f,\Delta P_w)=(1,w,-P_f)\,2a/m,\\
 Z:\quad &\alpha\binom{\Delta P_q}{\Delta P_f}
            =\binom{D-2f_y}{-U+2q_y}\left(\frac{2a}{Q}\right).
 \end{aligned}
\end{equation}
The quantities on each right hand side are unchanged in
the step. Thus the inverse subtracts that same expression.
These are the integrals of the leading equations through
the reflection, as we verify in Section~\ref{sec:smooth}.
For now take either allowed order at coincident hits.

For a hit in $r=X,Y,Z$ let $k_r=P_w,m,Q$, respectively.
It stays constant through \eqref{eq:freechange}. The
smoothed position with incoming affine asymptote $l$ and
potential $k_r^2 e^{2r}/2$ is
\[
       l-\tfrac12 r^\sharp\log\left(1+
                  k_r^2\exp(2r(l))/(2a)^2\right),\qquad a=r(v)>0 .
\]
Consequently start a displacement $D$ at zero on the first
flight and update it by
\begin{equation}\label{eq:offset}
    D_+=s_rD_-+r^\sharp\log(2a/k_r),\qquad
    D=d_A A+d_v v+d_\eta\eta .
\end{equation}
In particular $F=F_0+d_A$ is the coefficient of $A$ if we
start it at $F_0$.

\subsection{A constraint preserved by every reflection}\label{sec:contact}

For a straight piece let $\mathcal V$ be the endomorphism
obtained by dropping the strict upper entries in \eqref{eq:V},
thus
\[
     C\mathcal V C^{-1}
       =\begin{pmatrix}
         v_1&0&0\\ m/2&v_2&0\\P_f/2&P_w/2&v_3
         \end{pmatrix}.
\]
By \eqref{eq:offset} we have $\Delta F=a\log(2a/k_r)$.
The expression in \eqref{eq:codazzi} with these upper
entries removed takes the form
\begin{equation}\label{eq:freemomentum}
 \mathcal M_i=\alpha^{-1}\partial_j
  [\alpha(\mathcal V^j{}_i-\delta^j_i\tr\mathcal V)]
   +\partial_i F-\tfrac12(P_q\partial_i q+
                        P_f\partial_i f+P_w\partial_i w).
\end{equation}
Indeed the pairing of $v$ with the spatial differential of
the position is $-\dd F$ by \eqref{eq:nullpair}. Here $v$
is constant in space, though the position need not be.
For asymptotic constraints in Iwasawa variables see
Damour and de Buyl \cite{DdB}.

\begin{lemma}\label{lem:contact}
Every step \eqref{eq:freechange}, \eqref{eq:offset} preserves
$\mathcal M$. At $X,Y$ the endomorphism $\mathcal V$ is
unchanged. At $Z$ it changes by
\begin{equation}\label{eq:reeb}
        \Delta\mathcal V=a(I-2\mathcal R\otimes\beta),\qquad
               \beta=\sigma^1/\sqrt Q ,
\end{equation}
where $\mathcal R$ is the Reeb field of the contact form
$\beta$, specified by $\beta(\mathcal R)=1$ and
$\iota_{\mathcal R}\dd\beta=0$.
\end{lemma}

\begin{proof}
For a swap of $i,i+1$ the coframe is left multiplied by
$I+\delta e_{i,i+1}$, $\delta=2a/k_r$. This matrix conjugates
the old lower triangular matrix to the new one by
\eqref{eq:freechange}. The one-form in parentheses in
\eqref{eq:freemomentum} changes by $k_r\,\dd\delta$, cancelling
the change in $\dd F$.

For $Z$ we have $\beta\wedge\dd\beta=-\dd\mu$ in the
orientation $(y,z,x)$. Setting $r=1/Q$ gives
\[
  \frac{\mathcal R}{\sqrt Q}
    =\partial_y-\frac{(D-2f_y)r}{2\alpha}\,U
                   +\frac{(U-2q_y)r}{2\alpha}\,D
\]
by evaluation against $\beta,\dd\beta$. Thus
\eqref{eq:reeb} is exactly \eqref{eq:freechange} with
$v$ reflected. The field $\mathcal R$ preserves $\beta$
by Cartan's formula and hence preserves $\dd\mu$.
The change in the divergence in \eqref{eq:freemomentum}
is therefore
\[
    -2a\mathcal R^j\partial_j\beta_i
    =-2a\mathcal R^j\partial_i\beta_j
    =a\partial_i\log Q+
         \tfrac12(\Delta P_q\,\partial_i q+\Delta P_f\,\partial_i f).
\]
This cancels the other two changes.
\end{proof}

\subsection{Free spatial data on the first flight}\label{sec:free}

On a fixed small spatial polydisc about zero prescribe
three bounded holomorphic functions
\begin{equation}\label{eq:profiles}
                      \alpha,\qquad F_0,\qquad B
\end{equation}
real on the real domain and uniformly close to $1,1+x/2,0$,
respectively. A fixed decrease of radius is understood when
bounding derivatives. The first is the density in
\eqref{eq:metric}. The other two multiply $A$ and $\eta$ in
the initial position. We leave the coefficient of $v$ open.
Also take two small analytic functions $G_1,G_2$ on the
corresponding bidisc in $y,z$.

Use $q=x,\ w=f=0$ on the first flight. To solve
$\mathcal M=0$ write $h_i=v_i-\sum v_j$, $U_e=\partial_z-x\partial_y$
and $(p_q,p_w,p_f)=\alpha(P_q,P_w,P_f)$ there. Then
\begin{align}
 p_q&=2(\alpha\partial_x F_0+h_3\partial_x\alpha),\nonumber\\
 \partial_x p_f&=-2(\alpha\partial_y F_0+h_1\partial_y\alpha)-U_e p_q,
 \label{eq:balance}\\
 \partial_x p_w&=-2(\alpha U_e F_0+h_2 U_e\alpha)-p_f,\qquad
                 (p_f,p_w)|_{x=0}=(G_1,1+G_2).\nonumber
\end{align}
Indeed the strictly lower terms in the moving matrix give
$(H,xH+p_f+\partial_x p_w,0)/2$ in the coordinate divergence
before division by $\alpha$, with $H=U_e p_q+\partial_xp_f$.
The diagonal contributes $(h_1\partial_y\alpha,
xh_1\partial_y\alpha+h_2 U_e\alpha,h_3\partial_x\alpha)$.
This proves the formulas by \eqref{eq:freemomentum}.
Two successive primitives give the initial momenta. They
are close to $(1,1,0)$. By Lemma~\ref{lem:contact} this
one choice solves the constraints of the free motion forever.

\begin{lemma}\label{lem:frameatend}
The coframe and momenta determined by \eqref{eq:freechange}
remain close to the initial data on a fixed smaller polydisc
and have limits there. The differences from the limits are
$O(\sum_{\rm future}a_i)$, including first derivatives of the
coframe. The limits also determine the entire recursion uniquely
among such analytic solutions.
\end{lemma}

\begin{proof}
Append $\partial(q,w,f)$ to the six variables, giving a
vector $Z_{\rm f}$. By \eqref{eq:Q}, differentiating the
first two changes and using the last one expresses each
step as $a$ times an analytic function of $Z_{\rm f}$ and
the spatial coordinates, affine in $\partial Z_{\rm f}$.
Only $m,P_w,Q,\alpha$ have to be inverted. All are close
to one.

For the difference from the initial data let
$z(r)$ be the sum of the absolute Taylor coefficients at
zero weighted by $r^{\rm degree}$, summed over components.
Use radii in a fixed interior interval. As long as $z$ is
small the norm of the increment at radius $r$ is bounded by
\[
                       Ca(1+\partial_r z(r)).
\]
Indeed the norm is submultiplicative, inversion uses the
geometric series and the sum of the norms of the derivatives
is $\partial_r z(r)$. The fixed data and their derivatives
have bounded norms on these radii, with the denominators
close to one in norm by Cauchy's inequality. Since
$z(r)+Ca\partial_r z(r)\le z(r+Ca)$, the new norm at $r$
is bounded by the old one at $r+Ca$ plus $Ca$.
Equation \eqref{eq:speedsum} makes both the loss of radius
and the accumulated differences small.

On slightly smaller discs all first derivatives are now
uniformly bounded. The same argument for the difference of
two solutions bounds the new norm by $1+Ca$ times the old
one at $r+Ca$, on increasing $C$. The increments are summable
there, giving limits and the claimed tail bounds.
In reverse time the same difference estimate from arbitrarily
late hits proves uniqueness for given limits. It suffices to
start sufficiently late for the losses to fit on one smaller
disc and use convergence in Taylor norm there. This argument
applies also to the linearized recursion with zero terminal
variation. Throughout, the appended derivatives agree with the
actual derivatives by construction.

\end{proof}

Write $C_\infty$ for the limiting coframe and use bars
for the entries of $C C_\infty^{-1}$. Thus
\[
  \bar q=q-q_\infty,\quad \bar w=w-w_\infty,\quad
                \bar f=f-f_\infty-w_\infty\bar q .
\]
We need estimates even for very small entries. On the real
domain we have
\begin{equation}\label{eq:signs}
  -\bar q\asymp -q^0,\qquad -\bar w\asymp-w^0,\qquad
  \bar f\asymp f^0,\qquad
                 \bar w\bar q-\bar f\asymp(w^0)^2 .
\end{equation}
Indeed the positive increments of $w,q$ are comparable with
those of $w^0,q^0$ in \eqref{eq:upper}. Sum to infinity and
then use
\[
    \bar f=-\sum_Y \bar w_Y\Delta q_Y,\qquad
    \bar w\bar q-\bar f=\sum_{X<Y}\Delta w_X\,\Delta q_Y ,
\]
where $\bar w_Y$ is the value at that hit and the double sum
uses future hits in the indicated order. The corresponding
sums for \eqref{eq:upper} are $f^0$ and $(w^0)^2$.

In fact all three limiting momenta are visible in the first
two orders of approach of the coframe. With
$p=P_{w,\infty}$, $d=P_{f,\infty}$ and $m_e=m_\infty$ we have
\begin{equation}\label{eq:secondmoment}
       \bar q=q^0(1/m_e+o(1)),\qquad
       \bar w=\frac{w^0}{p}+(w^0)^2
                          \left(\frac{d}{p^2m_e}+o(1)\right).
\end{equation}
Indeed $\Delta P_w=-P_f\Delta q$ on a $Y$ hit, so
\[
  \bar w-\frac{w^0}{p}
      =\sum_{X<Y}4a_X a_Y
          \frac{P_f(Y)}{p P_w(X)m(Y)} .
\]
The nonnegative weights sum to $(w^0)^2$. The fractions
converge uniformly on a smaller complex disc, also under
small complex variations of the data. For this expansion
it suffices that $m_e,p$ are nonzero.

\subsection{Size of the translations}

In \eqref{eq:offset}, $D$ is a vector in the space of
logarithmic scales. Pairing with the outgoing basis gives increments
$a\log(2a/k_r)$ and $-sa\log(2a/k_r)$ for the first two
coefficients. The third has modulus at most
$\sqrt2|\log(2a/k_r)|$. Thus by \eqref{eq:angle}
\[
             |d_v|\lesssim n\rho\log\rho,\qquad
             |d_\eta|\lesssim n\log\rho .
\]
In particular $d_A$ has a limit $d_\infty$. In fact
$|\log(2a_i/k_{r_i})|\lesssim\log\rho_i$.
Sum $a_i\log\rho_i$ by parts using \eqref{eq:speedsum}.
The integral of $\mathfrak r^{-20}$ in $\dd\log\rho$
from $\rho$ to infinity is $O(\mathfrak r^{-20}\log\rho)$
since $\mathfrak r^{-20}(\log\rho)^2$ decreases. Hence
\begin{equation}\label{eq:offsetsize}
 |d_A-d_\infty|+|d_v|/s+|d_\eta|/\rho
                     \lesssim\mathfrak r^{-20}\log\rho .
\end{equation}
In particular $\sup |d_A|\to0$ as $R_1\to\infty$.
The same summation gives $\sum a_i\log^2(2a_i)\lesssim 1$.

Set $F_\infty=F_0+d_\infty$. All data on a given free
piece, including $F_0+d_A$, are obtained using only preceding
hits and the incoming parameter. This will give smooth
dependence on the prescribed parameter even when the
limiting coframe varies.

A useful explicit choice, called the \emph{polynomial family},
is
\begin{equation}\label{eq:polynomial}
   \alpha=1,\qquad F_0=1+x/2,\qquad G_1=G_2=0 .
\end{equation}
Then \eqref{eq:balance} and \eqref{eq:freechange} give
\[
    (P_q,P_w,P_f)=(1,1,0),\qquad
             (\bar q,\bar w,\bar f)=(q^0,w^0,f^0).
\]
Indeed $Q=1$ and the last impulse in \eqref{eq:freechange}
vanishes identically. In this family $d_\infty$ is the
spatial constant $\sum_i a_i\log(2a_i)$.

\subsection{A common time for the pulses}\label{sec:clockchoice}

On each straight piece set
\begin{equation}\label{eq:clock}
   l=F_0 A+\vartheta v+D+B\eta,\qquad \nu=\partial_s\vartheta .
\end{equation}
The coefficient $F_0+d_A$ of $A$ thus tends to $F_\infty$.
The clock $\vartheta$ will keep each pulse in the same
window throughout the spatial disc.

For an individual hit $i$ the choice
\begin{equation}\label{eq:centre}
    \Theta_i=(F_0+d_A)s_i-d_v-d_\eta J_i,
                   \qquad J_i=r_i(\eta)/r_i(v)
\end{equation}
would put the free line through its wall at $B=0$.
Take the coefficients immediately before the hit.
The corresponding choice immediately after differs by
$O(\log\rho_i/a_i)$ by \eqref{eq:offset}. For a multiple
window take the central hit and use the coefficients at entry
to the group in \eqref{eq:centre}. The quotient $J_i$ for
that hit is calculated on extending the incident lines,
following the labelled axes. It is unchanged under transport
of the vectors and form by the intervening reflections.
Denote the chosen value for any window by $\Theta_*$.

First take $\vartheta$ piecewise affine. On the doubled
window prescribe
\begin{equation}\label{eq:plateau}
                    \vartheta=\Theta_*+s-s_* .
\end{equation}
Interpolate linearly between these pieces, extending the
first one to the left. The slopes differ from one by
$O(|F_\infty-1|)+o(1)$ uniformly for large $R_1$. To prove this,
take two consecutive hits $i,l$ in different groups, and
calculate \eqref{eq:centre} for both on their common line.
The difference from slope $F_0+d_A$ between the two is,
in modulus,
\[
 \left|d_\eta\frac{J_l-J_i}{s_l-s_i}\right|
       =\left|d_\eta\frac{r_l(\eta_i^\perp)}{r_l(p(s_i))}\right|.
\]
If either hit is single use \eqref{eq:clearance} there,
interchanging $i,l$ as needed. If both groups are multiple
their separation is comparable to the larger time, since
every multiple group exhausts the hits in its $o(s)$
neighbourhood. Use $|d_\eta J_i|\lesssim
s_i\mathfrak r_i^{-20}\log\rho_i$ and the same for $l$.
Passing to the chosen centre in each group costs $o(1)$
times the half length in both time and clock value.
For a multiple group this follows from the spread bound
$O(n\mathfrak r^{3}\sum 1/a_i)$, the increments in
\eqref{eq:offset} and $|d_\eta|\lesssim n\log\rho$.
The fourfold separation proves the slope assertion also
between the doubled windows.

Use the convolution of this function on the real line with
$\pi^{-1/2}e^{-s^2}$ as the actual clock. Then $|\nu-1|<1/4$.
Within each original window \eqref{eq:plateau} holds with
error $O(e^{-\rho_*^2})$, including all fixed derivatives,
by the slope bound and the Gaussian tail. Indeed the half
length is at least $\rho_*\mathfrak r_*$. We will also use
\begin{equation}\label{eq:clockerror}
 |\vartheta-F_\infty s|\lesssim s\mathfrak r^{-10}.
\end{equation}
This holds at the centres by \eqref{eq:centre},
\eqref{eq:angle} and \eqref{eq:offsetsize}, and on the doubled
windows by their lengths. Linear interpolation preserves
the bound since $s\mathfrak r^{-10}$ increases and its
ratio to $s$ decreases. Indeed each weighted endpoint term
is at most the bound at the intermediate time. Convolution
changes it by at most an additive constant.

Here are the resulting estimates for the free lines.
On the extended incident line of a single hit the position
at the centre is, up to the Gaussian error,
\begin{equation}\label{eq:wallerror}
       (F_0+d_A)p(s_*)+d_\eta\eta_*^\perp+B\eta .
\end{equation}
In particular the active imaginary part is bounded by
$\sqrt2\|B\|+o(1)$. The same holds for $Z$ in a pair.
For the outgoing extension the added imaginary part has
modulus at most $2|\arg k_r|$, uniformly small by the
choice in \eqref{eq:profiles}.
Equation \eqref{eq:clearance} shows that at a single window
the inactive depths in real part are comparable to the
prescribed ones even on extending either line across the hit.
For the term $B\eta$ use $|J_i|\le\sqrt2/a_i$ and the
definition of $\eta_i^\perp$. The active root at each end
on its own side has depth comparable to $\mathfrak r$.

In a multiple window the true extent in time of the group
is negligible compared with its half length. On either
incident or outgoing extension evaluate each active crossing
form at its own intersection time. Its real part differs
from zero by at most
\[
   O\left(n\log\rho+
   |r(v)|\,n\mathfrak r^{3}\sum_i a_i^{-1}\right)
\]
by \eqref{eq:centre} and the spread estimate. This is
$o(1)$ times its speed times the half length. Thus the ends
are separated in the prescribed order with depths comparable
to the ideal ones. All position changes within this window
are $O(\rho\,\mathfrak r^{-15})$ on the extended lines.
The inactive depths are comparable to $\rho$.

Finally, in a gap each real root on the free line varies
monotonically, with derivative between fixed positive
multiples of the corresponding signed derivative on the
straight path. Comparison at the endpoint of lesser depth
therefore gives comparable depths throughout. In particular
on triangular intervals, on the indicated sides of the hits,
\begin{equation}\label{eq:depthscale}
  -\operatorname{Re}\sum l_i\asymp P,\qquad
         -\operatorname{Re}(l_i+l_j)\gtrsim P_2\quad(i\ne j).
\end{equation}
In a single window this persists on either extension since
the active depth changes by $O(\mathfrak r)$ and $P_2$ is
much larger.

\section{Analytic estimates on a common spatial domain}\label{sec:analytic}

The small quantity that controls the loss of spatial radius is the
coefficient of a derivative in the equation for the rescaled error.
The growth of a spatially constant error can be much faster. We give
the estimate with constants independent of the available width.

Write $D_a=\{z\in\mathbb C^3:\max |z_j|<a\}$ and use supremum norms
on these polydiscs, with the maximum norm on vectors.
Time $t$ is elapsed time from either end of an
interval, so that all the bounds below apply in both directions.

\begin{lemma}\label{lem:analytic}
On $0\le t\le T$ consider the system
\begin{equation}\label{eq:error}
 E_t=F(t,z,E)+\sum_{j=1}^3 M_j(t,z,E)\partial_j E,\qquad E(0)=0 .
\end{equation}
On $D_{a+h}\times\{|E|<1\}$ suppose the coefficients are holomorphic
in $(z,E)$, continuous in $t$, with continuous bounds
\[
 |F(t,z,0)|\le f(t),\qquad |\partial_E F|\le b(t),\qquad
 \sum_j |M_j|\le d(t).
\]
There is a constant $C$ depending only on the number of components
such that, if
\[
 C\int_0^T d(t)\,\dd t<h/4,\qquad
 A=C\exp\left(C\int_0^T b(t)\,\dd t\right)\int_0^T f(t)\,\dd t
       <1/C ,
\]
there is a solution on $D_a$ of norm at most $A$. It is unique
among locally bounded spatially holomorphic solutions taking values
in the unit ball. It is real for real data and holomorphic in any
auxiliary complex parameter for which the hypotheses hold locally
uniformly. For analytic coefficients the solution is locally
analytic also in time.
\end{lemma}

\begin{proof}
Centre a Taylor series at \emph{each} $z_0\in D_a$. On the polydisc
of radius $r\le h/2$ about this point use the norm
$|V|_r=\sum_{\alpha,i}|V_{i,\alpha}|r^{|\alpha|}$ of the series
in $z-z_0$. For an analytic coefficient bounded by $B$ on the
larger spatial disc and the unit ball in the unknowns, the norm
of the coefficient of $E^\beta$ is at most
$8 B\,2^{|\beta|}$, by Cauchy's inequality. Thus, as long as
$|E|_r$ is small, substitution gives bounds $C(f+b|E|_r)$ and
$Cd$ for the two terms before spatial differentiation. This uses
submultiplicativity and the expansion of $F-F(t,z,0)$ obtained
by integrating $\partial_E F$ on the segment from $0$ to $E$.

Project the full right hand side of \eqref{eq:error} to degree at
most $m$ after taking all derivatives and products, and use this
ordinary differential equation for a polynomial $E_m$. Projection
has norm at most one. Since
$\sum_j|\partial_j E_m|_r=\partial_r|E_m|_r$, the upper right
derivative satisfies
\[
 D^+|E_m|_r\le C(f+b|E_m|_r)+(r'+Cd)\partial_r|E_m|_r .
\]
Take $r(0)=h/2$, $r'=-Cd$. The bound $A$ follows by integration
and ensures continuation up to $T$, with $r\ge h/4$.
On strictly smaller discs spatial derivatives are bounded,
the polynomials are equicontinuous in time and the discarded
tails of the right hand side tend uniformly to zero, by evaluating
the right hand side first at an intermediate radius. Compactness
and the integral equation give the asserted solution.

For uniqueness subtract two solutions on a strictly interior
polydisc on a compact time interval. Their difference satisfies
a linear first order system with bounded analytic coefficients,
using an interior bound on the gradient of one solution. If the
difference vanishes initially, iterate its time integral $k$ times
across $k$ equal subdivisions of an interior radius gap $h_1\le1$.
The supremum on the smaller disc is bounded by the larger supremum
times $(C_1 k t/h_1)^k/k!$. This tends to zero for sufficiently
short times, and the argument repeats. Uniqueness on intersections
glues the local constructions. For parameter dependence apply the
same compactness argument on interior parameter discs to the
holomorphic finite systems and use uniqueness of the limit.
The Cauchy--Kowalevski theorem on small discs about individual
events and the same uniqueness argument give time analyticity.
\end{proof}

When gradients of position variables are appended to make a system
first order, we differentiate the position equations, which contain
no spatial derivatives. The appended equations can be taken to be
the spatial derivatives of these right hand sides. Integration
then identifies the extra unknowns with the actual gradients.

\section{Evolution through changes of frame}\label{sec:blocks}

Two axes of a rapidly contracting metric can exchange places
during a curvature pulse. On the real domain a triangular coframe
remains available. Its holomorphic continuation can have poles
very close to that domain if the exchange occurs at different
times at different places. We keep the full metric on the axes
that exchange places, and only take pivots at the two ends.
The shape of this metric then solves a constant matrix equation
to leading order.

Use the notation
\[
             \theta=\rho\,\mathfrak r^{-10}=o(\rho).
\]
By Lemma~\ref{lem:groups} this quantity controls the logarithm
of the distortion within a multiple window. Thus any fixed
number of factors $\exp(C\theta)$ can be absorbed in
an error $\mathcal E_\rho$. A spatial Cauchy estimate on a margin
comparable to $\rho^{-3}$ costs just a power of $\rho$.

\subsection{Keeping two or three axes together}

The spatial Ricci equations in a fixed spatial basis read
\begin{equation}\label{eq:adm}
 \partial_s\gamma=2\nu\gamma V,\qquad
 \partial_s V=e^L\left(\nabla^\sharp\nabla N-N\Ric^\sharp_\gamma\right).
\end{equation}
Indeed the derivative of the determinant cancels the term
$(\tr K)K$ in the mixed evolution of $K$. For the reversal of
three lines take $k=e^{-2(L+\log\alpha)/3}\gamma$ and $M=V$.
For an $X,Z$ pair put
\begin{equation}\label{eq:split}
 \gamma=e^{2\ell_1}(\dd y+q\,\dd z+f\,\dd x)^2+
             e^b k_{AB}\dd x^A\dd x^B,\qquad
 b=\ell_2+\ell_3,\quad (x^2,x^3)=(z,x).
\end{equation}
In both cases $\det k=1$. In the second case put $h=e^b k$,
$\chi_0=(q,f)^t$, $\pi=(P_q,P_f)^t$, $v_1=\partial_s\ell_1/\nu$ and
$M=h^{-1}\partial_s h/(2\nu)$. In the coframe of
\eqref{eq:split} the mixed velocity is
\begin{equation}\label{eq:mixedpair}
 \begin{pmatrix}
    v_1& e^{-2\ell_1}\pi^t h/2\\ \pi/2&M
 \end{pmatrix},\qquad
               \partial_s\chi_0=\nu e^{-2\ell_1}h\pi .
\end{equation}
This follows either from \eqref{eq:V} or by differentiation.
Write $d=3$ or $2$ for the block size,
$M^\circ=M-I\tr M/d$.

\begin{lemma}\label{lem:chart}
For the reversal, on dropping terms of order $\mathcal E_\rho$,
the equations are
\[
    \partial_s L=\tr M,\qquad \partial_s M=0,\qquad
    \partial_s k=2k M^\circ .
\]
For the pair the equations to the same accuracy are
\begin{align}
 \partial_s(\ell_1,b)&=(v_1,\tr M),&
 \partial_s(v_1,M)&=\tfrac12 e^{4\ell_1}Q^2(-1,I),\nonumber\\
 \partial_s k&=2k M^\circ,&
 \partial_s\chi_0&=0,\nonumber\\
 \alpha\partial_s\pi&=\binom{D-2f_y}{-U+2q_y}(e^{4\ell_1}Q).
 \label{eq:pair}
\end{align}
Here and below this estimate is used with
$|k|+|k^{-1}|\le\exp(C\theta)$,
$\operatorname{Re}L\le -c\rho$ for the reversal, and
$\operatorname{Re} b\le -c\rho$,
$|\ell_1|\le C\theta$ for the pair. The remaining variables,
including $L,b$, are polynomially bounded. Spatial jets through
order two may be as large as $\exp(C\theta)$.
The omitted terms are analytic, affine in second spatial derivatives
of positions, with no spatial derivatives in the position equations.
The $\mathcal E_\rho$ bound applies also to their coefficients and
first derivatives in the fields and jets.
\end{lemma}

\begin{proof}
In the reversal, \eqref{eq:adm} gives a factor $\nu e^{4L/3}$
in the force, with the remaining expression polynomial in
$k,k^{-1}$, derivatives of $k,L,\log\nu$ and bounded
analytic coefficients from $\alpha$. The kinematic equations are exact with the factor $\nu$.
We use \eqref{eq:plateau} in suppressing it.

For the pair use the spatial frame
\[
 e^{-\ell_1}\partial_y,\qquad e^{-b/2} U,\qquad e^{-b/2}D
\]
with metric $\operatorname{diag}(1,k)$. After multiplication by
$e^L$ each directional derivative carries $e^b/\alpha$ or
$e^{\ell_1+b/2}/\alpha$.
In the scaled brackets only the coefficient $e^{2\ell_1}Q$ of
the first vector in the last bracket and its negative escape
these factors. The Koszul formula for the scaled connection also
contains derivatives of $k$, each with one of the small factors.
In the scaled curvature, differentiating a connection brings
another scaled derivative, including when differentiating $e^{-L}$.
Consequently, up to $\mathcal E_\rho$, the scaled spatial Ricci
endomorphism and scalar are
\[
 e^{2L}\Ric^\sharp_\gamma
     =\tfrac12 e^{4\ell_1}Q^2\operatorname{diag}(1,-1,-1),
 \qquad e^{2L}\Scal_\gamma=-\tfrac12 e^{4\ell_1}Q^2 .
\]
For these algebraic terms one may set $k=I$ by a
determinant-one change of the last two axes at the point.
The formulas extend over the complex numbers by the same
contraction. The scaled Hessian $e^{2L}N^{-1}\nabla^\sharp\nabla N$
is $\mathcal E_\rho$. The two diagonal blocks are unaffected by
undoing the two scalar frame rescalings. The change in the
coframe of \eqref{eq:mixedpair} adds a commutator with upper
row $(0,\partial_s\chi_0^t)$, of order $\mathcal E_\rho$.

For the lower left block, reversing the frame rescalings
could lose the small factor. Instead vary the action in
$\chi_0$. In the kinetic term the only dependence is through
\[
       \frac{e^{2\ell_1}}{2\nu}
                    (\partial_s\chi_0)^t h^{-1}\partial_s\chi_0
\]
by \eqref{eq:mixedpair}. The conjugate momentum is precisely
$\pi$. In the potential integrate the connection derivatives
by parts, as in \eqref{eq:scalar}. Every term except the square
of the bracket $e^{2\ell_1}Q$ still contains a factor
$e^b$ or $e^{\ell_1+b/2}$. In fact the integration moves a
scaled spatial derivative to $\nu$, the coefficients of the
frame, the volume or $k^{\pm1}$, preserving its small
factor. The expressions are polynomial in the split frame
coefficients, $k^{\pm1}$ and first derivatives after the
indicated exponential factors have been extracted. Varying
$\chi_0$ preserves those factors even in the Euler derivative,
which takes one more spatial derivative. Thus the only
leading term is the variation of $-\nu e^{4\ell_1}Q^2/2$,
already computed in \eqref{eq:impulse}. This gives the last
line of \eqref{eq:pair}, with uniform estimates even at
complex points where $k_{11}=0$.

For use in complex neighbourhoods one can treat inverse matrices
as algebraic inverses. The formulas just given extend off the
symmetric, determinant-one data by using the displayed principal
parts and the remainders containing small factors. They
give analytic expressions there whenever the matrices are
invertible. This convention only serves to estimate errors.
Starting on metric data, local analytic uniqueness and
\eqref{eq:adm} preserve the identities, including symmetry and
self-adjointness. Equivalently the identities hold on a short
interval by Cauchy--Kowalevski and continue by analyticity in time.
\end{proof}

\subsection{Recovering the triangular data at the other end}

We give the endpoint calculation for both directions at once.
Use elapsed time $t=\epsilon(s-s_{\rm in})$, $\epsilon=\pm1$,
and reverse the signs of all momenta and velocities, including
$M$, when $\epsilon=-1$. In these variables the equations have
the same form. The free lines below use \eqref{eq:plateau} exactly in a window.
The resulting endpoint change relative to \eqref{eq:clock}
is $\mathcal E_\rho$.

At a multiple window, solve the indicated principal equations
from the actual incoming data. The two-dimensional block has a
common change of logarithmic scale due to the $Z$ pulse.
Strip off this change for the next calculation. More precisely
the full block metric with incoming triangular matrix $T$ and
logarithms $l_i$ is
\begin{equation}\label{eq:exponential}
  e^{2\psi(t)}T^t D_l\exp(2t M_0)T,\qquad
  D_l=\operatorname{diag}(e^{2l_i}),\qquad
  M_0=T M(0)T^{-1}.
\end{equation}
Here $\psi=0$ for the reversal and
$\psi=(b(t)-b(0)-t\tr M(0))/2$ for the pair.
Indeed $M^\circ$ is constant. The diagonal entries of $M_0$
are the incoming block velocities $v_i$. Its lower entries are
those in \eqref{eq:V} restricted to the block, and
$D_l M_0=M_0^t D_l$.

\begin{lemma}\label{lem:pivots}
On the free data \eqref{eq:freechange}, \eqref{eq:clock}, the shape
evolution in \eqref{eq:exponential} gives, up to $\mathcal E_{\mathfrak r^{5}}$
at the far end, the frame changes of \eqref{eq:offset} and
\eqref{eq:freechange}, or their inverses. At both ends one restores
the common scale separately. The endpoint operations on the
block, including velocity and triangular momenta, are holomorphic
and polynomially bounded on a ball of radius $\rho^{-C}$ about the
free input in triangular data, for some fixed $C$. This assertion
concerns the block part with the common scalar changes added in
logarithms. Inside the window $k,k^{-1}$ have bounds
$\exp(C\theta)$ on the same ball.
\end{lemma}

\begin{proof}
Number the axes of the block locally from $1$ to $d$.
The velocities increase strictly in this order in the direction
of travel, with gaps $\gtrsim\rho^{-2}$ by \eqref{eq:angle}. In the reference matrix
obtained by setting the upper entries to zero the first
subdiagonal is close to $\epsilon/2$ and the second, if
present, is small, by Lemma~\ref{lem:frameatend}.
All upper entries of the actual matrix are $\mathcal E_{\mathfrak r^{5}}$
at input. Let $L_i$ be left eigenvectors with entry $i$ equal
to one and eigenvalues $\lambda_i$ near $v_i$. Neglecting the
upper entries changes the eigenvectors by $\mathcal E_{\mathfrak r^{5}}$
and $\lambda_i=v_i+\mathcal E_{\mathfrak r^{5}}$. Indeed on circles
of radius one quarter of the smallest reference gap around
the reference diagonal entries the triangular resolvent
is polynomially bounded. The resolvent identity gives the
assertions, also for right eigenvectors, on a sufficiently
small inverse polynomial ball. Use the spectral projections
on the $i$th coordinate vectors and normalize. Each $v_i$
here is the diagonal of the actual input.

Write $z_i$ for the corresponding right column, normalized at
entry $i$. By self-adjointness $z_i=e^{2l_i}D_l^{-1}L_i^t$.
For the triangular approximation $L_i z_i=1$ by opposite
supports, so this pairing is $1+\mathcal E_{\mathfrak r^{5}}$ also for
perturbed data. Thus the metric stripped of $e^{2\psi}$ is
\begin{equation}\label{eq:minors}
 \sum_i\frac{\exp(2l_i+2t\lambda_i)}{L_i z_i}
                  (L_i T)^t(L_i T).
\end{equation}
The ratios of initial scales in the block and the exponentials
of velocity differences times the window length are at most
$\exp(C\theta)$ in either direction. This proves the
interior bound for the determinant-normalized matrix and its
inverse without taking any pivots.

At the other end the real parts of $l_i+t\lambda_i$ increase
in the indicated order with gaps $\gtrsim\mathfrak r^{5}$.
This is the outgoing ordering of the extended lines proved
after \eqref{eq:wallerror}. In a pair the common change
$\psi$ cancels in these gaps. The polynomially small input
errors preserve the separation. In a leading principal minor of order $j$
the unique dominant term in Cauchy--Binet therefore uses
the last $j$ rows of $L_i T$, provided their minor in the
first $j$ columns is bounded below by an inverse power.
In two dimensions with lower entry $p/2$ and diagonal
gap $c=v_2-v_1$ the first pivot is $p/(2c)$. In dimension
three denote the strict lower entries in positions $21,32,31$
by $m/2,p/2,d/2$, including the direction sign. Put
\begin{equation}\label{eq:swapvars}
 b_0=v_2-v_1,\quad c=v_3-v_2,\quad g=b_0+c,\quad
 H=mp+2cd,\quad K=mp-2b_0d .
\end{equation}
The eigenrows of the triangular approximation are
\[
  \begin{pmatrix}
  1&0&0\\ m/(2b_0)&1&0\\ H/(4cg)&p/(2c)&1
  \end{pmatrix}.
\]
The first pivot and the minor from rows $3,2$ in that
order are $H/(4cg)$ and $-K/(4b_0g)$. Both $H,K$ are
uniformly close to one. The polynomial lower bounds persist
on reducing the input ball, since the row perturbations are
bounded by a polynomial times the input change plus
$\mathcal E_{\mathfrak r^{5}}$. Multiplication by $T$ preserves these minors.

The sum of the first $j$ outgoing log scales is the sum of the
last $j$ affine lines plus $j\psi$ and the logarithm of the
indicated absolute minor, up to $\mathcal E_{\mathfrak r^{5}}$ for free
input. In the complex ball use the branch after removing
the known real sign and the affine exponentials. For the upper
triangular entries in row $j$, replace column $j$ in the leading
minor by the desired column and divide by the leading minor.
Thus the outgoing matrix up to $\mathcal E_{\mathfrak r^{5}}$ is $T$ left
multiplied, respectively, by
\[
  \begin{pmatrix}1&2c/p\\0&1\end{pmatrix},\qquad
  T_*=\begin{pmatrix}
    1&2gp/H&4cg/H\\0&1&2gm/K\\0&0&1
  \end{pmatrix}.
\]
Conjugating the triangular velocity by these matrices
reverses its diagonal. It preserves $p$ in two dimensions.
In three dimensions it replaces $(m,p,d)$ by
\[
        (m+d(T_*)_{23},\ p-d(T_*)_{12},\ d) .
\]
Here and in the log scales the error is
$\mathcal E_{\mathfrak r^5}$ for free input and one adds
$\dot\psi I$ to the velocity. In the pair the two momenta
$\pi$ are handled by \eqref{eq:pair}.

To identify the result, a single adjacent interchange
left multiplies the coframe by $I+\delta e_{i,i+1}$ with
$\delta$ the velocity gap divided by the corresponding
lower entry. It conjugates the velocity by this matrix
and changes the two logarithms to
\[
                   (l_{i+1}-\log|\delta|,\ l_i+\log|\delta|).
\]
These rules give exactly \eqref{eq:offset} and
\eqref{eq:freechange}, with absolute values understood by
continuation from the real signs. For $YXY$ the successive
values of $\delta$ are
$2b_0/m,2gm/K,2cK/(mH)$, and for $XYX$ they are
$2c/p,2gp/H,2b_0H/(pK)$. Multiplication gives $T_*$ in
both cases. The cumulative translations in the first
one and first two logarithms are
$\log|H/(4cg)|$ and $\log|K/(4b_0g)|$, as above.
The same minor quotients and conjugation prove the polynomial
bounds throughout the input ball.
\end{proof}

\subsection{Independence of the ordering}\label{sec:ordering}

The same calculation applies to signed interchanges. For a
formal interchange use the signed velocity gap in
\eqref{eq:freechange}, and its absolute value in the logarithm
of \eqref{eq:offset}. Doing this twice gives the identity.
The calculation with $T_*$ is valid for either sign of the
gaps as long as the velocities are distinct, since $H,K$
stay close to one. Thus $XYX=YXY$ and the action of the
interchanges depends only on the permutation. Also $XZ=ZX$.
Indeed the two reflections are orthogonal, $X$ preserves
$q,f$ and $Z$ preserves $P_w$. This proves independence at
ties, including for the displacement.

It will be useful to compare two histories that agree after
some era. At each curvature collision express the free data
in the labelled order \eqref{eq:big}, inserting a formal $X$
if needed. It can be moved past $Z$. Between successive
collisions the permutation is given after \eqref{eq:big}.
Thus from just before one collision to just before the next
the changes in this order are
\begin{equation}\label{eq:labelorder}
 \begin{array}{c|c|c}
    &\text{changes in order of application}&\text{speeds}\\ \hline
 u>2   & Z,Y   & 2u/R,\ (2u-1)/R\\
 1<u<2 & Z,Y,X & 2u/R,\ (2u-1)/R,\ u(2-u)/R .
 \end{array}
\end{equation}
All these speeds are positive and sum to a finite number by
the same telescoping identity \eqref{eq:upper}. The inserted
interchanges change the frame and momenta by $O(|v|)$ on
a fixed smaller polydisc, so the limits are unchanged.
Thus the uniqueness from limiting coframe and momenta in
Lemma~\ref{lem:frameatend} applies also to this order for
fixed density and velocities. The same proof works on any
sufficiently small neighbourhood where the limiting analytic
data agree and $Q,m,P_w$ stay away from zero. Use Taylor
series centred in this neighbourhood and start sufficiently
late for the radius losses to fit.

\section{An infinite vacuum evolution}\label{sec:evolution}

Our terminal surfaces can lie in arbitrarily distant eras.
Two estimates with different accuracies are needed. In the
interior of a window we compare with a smooth solution fitted
to the \emph{actual} data at one end. This incurs only the
error from inactive terms. When passing between windows we
compare data in triangular variables. This step includes the
tails of the active pulses and must have a much smaller
amplification factor.

\subsection{Smooth comparison from finite data}\label{sec:smooth}

Use the direction convention of \eqref{eq:exponential}. In the
gaps keep only $\dot\ell=\nu v$, with every other variable
constant. A dot denotes differentiation in elapsed time.
On single windows use $\nu=1$ and retain in the Hamiltonian
just $v^tGv+k_r^2 e^{2r}/2$, with
\[
  (r,k_r)=(X,P_w),\quad (Y,P_q+wP_f),\quad (Z,Q),
\]
respectively. The function $k_r$ is constant in time in
each of these three systems. On multiple windows use the
principal equations of Lemma~\ref{lem:chart}.

For a single root put $r_0=r(\ell(0))$, $a_0=r(v(0))$,
\[
  a=(a_0^2+k_r^2 e^{2r_0})^{1/2},\qquad
  U_0=\frac{k_r^2 e^{2r_0}}{(a+a_0)^2},\qquad U=U_0 e^{2at},
\]
taking $a$ near the positive incoming speed. The exact solution is
\begin{align}
 \ell(t)&=\ell(0)+t v(0)+
 \tfrac12 r^\sharp\big(\log(1+U_0)+(a-a_0)t-\log(1+U)\big),
 \label{eq:exactpulse}\\
 r(v(t))&=a\frac{1-U}{1+U},\qquad
 I(t)=\int_0^t k_r e^{2r(\ell)}\,\dd t'
           =\frac{a_0-r(v(t))}{k_r}. \label{eq:integral}
\end{align}
Indeed $r(\dot v)=-k_r^2 e^{2r(\ell)}$.
For $X$ the only other change is $\Delta w=I$.
For $Y$ one has $(\Delta q,\Delta f,\Delta P_w)=(1,w,-P_f)I$.
For $Z$ one has
\begin{equation}\label{eq:total}
          \alpha(\Delta P_q,\Delta P_f)=((D-2f_y)I,-(U_{\rm sp}-2q_y)I),
          \qquad U_{\rm sp}=\partial_z-q\partial_y .
\end{equation}
Here $U_{\rm sp}$ is the vector $U$ of \eqref{eq:Q}, distinguished
from the scalar in \eqref{eq:exactpulse}. The $Z$ solution
applies also in a pair. Use $\ell_1$ and the sum
$\ell_2+\ell_3=b$ in \eqref{eq:exactpulse}. The two-plane
traceless velocity is fixed and \eqref{eq:total} holds without
any change.

Denote the triangular free data \eqref{eq:freechange},
\eqref{eq:clock} by $U^{\rm f}$, writing all velocities and
momenta again with their original signs. Use them also at
the first left endpoint. Divide long gaps, if necessary,
at successive doublings of the radius from their left end.
Then $\rho$ is comparable throughout any interval to its
value at entry, also denoted by $\rho$. The number of intervals
so far is $O(\rho)$ by \eqref{eq:sums}. The additional cuts
number at most $O(\log\rho)$.
We use the following bounds for logarithmic growth $g$
in the principal equations and decay $d$ in the omitted terms,
\begin{equation}\label{eq:costs}
\begin{array}{c|cc}
                     &g&d\\ \hline
 \text{gap}          &1&\mathfrak r\\
 \text{single window}&\mathfrak r&\mathfrak r^2\\
 \text{multiple window}&\theta&\rho .
\end{array}
\end{equation}
In each row $g=o(d)$, so even an amplification of order
$\exp(Cg)$ preserves the remainder estimate $\mathcal E_d$.

\begin{lemma}\label{lem:principal}
Take triangular input within $\rho^{-C_0}$ of $U^{\rm f}_{\rm in}$
on the spatial polydisc $D_{\varrho+h}$, $h=\rho^{-3}$,
with $C_0$ sufficiently large. The spatial radii range in
a fixed closed subinterval of the domain in \eqref{eq:clock}.
In either direction the comparison solutions exist throughout
the interval on $D_{\varrho+3h/4}$, with holomorphic dependence
on analytic parameters of the input.
On gaps and single windows the fields are polynomially
bounded and on multiple windows they satisfy the bounds of
Lemma~\ref{lem:chart}. Inactive terms are $\mathcal E_d$.
The triangular output is polynomially bounded and for free
input equals $U^{\rm f}_{\rm out}$ up to $\mathcal E$.
\end{lemma}

\begin{proof}
A fixed fraction of $h$ pays for any fixed number of
derivatives at polynomial cost. In particular the errors
in $Q$ and its first derivatives due to the perturbation
are smaller than any prescribed inverse power by choosing
$C_0$ sufficiently large. The same holds for the changes
in the lines over time $O(\rho^2)$. This proves the gap
assertions.

On a pulse let $a_*$ denote the prescribed incoming speed
of the active root, that of $Z$ in a pair. On free input
$a_0=a_*$, $k_r^2$ is close to one and $U_0=\mathcal E$.
Throughout the window $|\arg U|<\pi/3$. Indeed the
imaginary part of the root on the extended incoming line
is bounded by $\sqrt2\|B\|+o(1)$, as shown after
\eqref{eq:plateau}, with an additional $2|\arg k_r|$ in
reverse time. The arguments here are taken modulo $\pi$. Changing $a_0$ to $a$ makes an
$\mathcal E$ error even after multiplication by
the interval length. The input change and the perturbation
of $k_r^2$ cost an arbitrarily small inverse power. Take
the deviations in \eqref{eq:profiles} sufficiently small. Thus
$|1+U|\ge(1+|U|)/2$, and
\begin{equation}\label{eq:smallroot}
    k_r^2 e^{2r(\ell)}=\frac{4a^2U}{(1+U)^2},\qquad
                        |e^{r(\ell)}|\lesssim a_* .
\end{equation}
The remaining variables are bounded using
\eqref{eq:integral} and \eqref{eq:total}. In a single window
smoothing moves the positions from the incoming extension
by $O(\mathfrak r)$, smaller than the inactive depth
$\gtrsim\mathfrak r^{3}$. For a pair the corresponding cost is
$O(\theta)$, with inactive depth $\gtrsim\rho$.
In a reversal $L$ is affine. Lemma~\ref{lem:pivots} gives
the remaining block estimates.

At exit $1/U=\mathcal E$. For free data insert
$\log(1+U)=\log U+\mathcal E$ with the branch
fixed by real data. Equations \eqref{eq:exactpulse} and
\eqref{eq:integral} give the translation \eqref{eq:offset}
and the frame increments \eqref{eq:freechange}, with their
inverses in reverse time. In particular for $Z$ the full
integral in \eqref{eq:total} is $2a_*/Q+\mathcal E$.
Cauchy's inequality retains the error bound through
the spatial differentiation. In a pair this computation commutes
with the matrix evolution because $Q$ is independent of
the two-plane shape and $Z$ adds a common change to both
log scales. This proves the endpoint assertion.
\end{proof}

\subsection{The effect of the spatial derivatives}

For the omitted terms we can afford growth exponential
in the excursion of an active root. For the dependence on
incoming data we use the endpoint bound on a complex ball.

\begin{proposition}\label{prop:transfer}
Under the assumptions of Lemma~\ref{lem:principal} the full
equations can be solved to the other end on $D_\varrho$.
The error from the comparison with the same input is
$\mathcal E_d$ throughout in its variables, and at exit
also in triangular variables. The map $\mathcal P$ between
triangular endpoints satisfies, on half the input ball,
\begin{align}
 \|\mathcal P(U^{\rm f}_{\rm in})-U^{\rm f}_{\rm out}\|_\varrho
       &\le C\exp(-c\mathfrak r),\nonumber\\
 \|\mathcal P(U)-\mathcal P(\widetilde U)\|_\varrho
       &\le \rho^{C_1}\|U-\widetilde U\|_{\varrho+h}.
 \label{eq:transfer}
\end{align}
Here the norm is the spatial supremum.
\end{proposition}

\begin{proof}
Append the gradients of all positions as in
Section~\ref{sec:analytic}. For a matrix block first
replace the position $k$ by $k_*=k\exp(-2tM^\circ(0))$.
Both matrix exponentials with either sign are bounded by
$\exp(C\theta)$ by the diagonalization in
Lemma~\ref{lem:pivots}, also with fixed spatial derivatives
on using part of the margin. In the principal system
\[
   \dot k_*=2k_*\exp(2tM^\circ(0))(M^\circ-M^\circ(0))
                                \exp(-2tM^\circ(0)).
\]
The comparison has constant $k_*$. The initial matrix in
this substitution is a known spatial function.

Order the variables in groups so that every differentiated
variable in the principal equations occurs in a strictly
earlier group than the variable being evolved. Use
$\partial$ for spatial derivatives. The following orders
also put all undifferentiated couplings in this order except
for the scalar pulse and the displayed equation for $k_*$.
\begin{itemize}
\item In gaps take velocities and momenta, then positions,
then their gradients.
\item For $X,Y$ put the constant variables first, including
$P_w$ for $X$ and $P_q,w,P_f$ for $Y$. Next take
$(\ell,v/a_*)$ together, then all variables receiving the
increments after \eqref{eq:integral}, then the gradients
of the positions.
\item For $Z$ take $q,w,f,P_w$ and $\partial(q,w,f)$ first.
Next take $(\ell,v/a_*)$, then $\partial\ell$, then $P_q,P_f$.
\item For a pair take $\chi_0,\partial\chi_0,M^\circ$
first. Next take $(\ell_1,b,v_1/a_*,\tr M/a_*)$ together,
then $k_*$, then $\partial(\ell_1,b,k_*)$, and finally $\pi$.
For a reversal take $M$, then $L,k_*$, then $\partial(L,k_*)$.
\end{itemize}
Here the scaled velocity in each pulse uses the fixed
prescribed speed. In the appended equations one may take
literal gradients of the position right hand sides. In $Q$
the first gradients are variables in their own right.

Put $\beta=\sqrt{gd}$ from \eqref{eq:costs}. With $m$
groups write the difference from the comparison in group
$j$ as
\[
            \exp(-(m+1-j)\beta) E_j,\qquad 1\le j\le m .
\]
On $|E|<1$ the field bounds used above persist. In particular
the perturbations of a shape matrix are much smaller than
the reciprocal norm of its inverse. Use $D_{\varrho+h/2}$,
reserving another fraction of the margin for derivatives.
All inactive terms in the equation for $E$ are
$\mathcal E_d$, including their first derivatives in the
unknowns and coefficients of spatial differentiation.
This follows from \eqref{eq:ham} and \eqref{eq:windows}
on triangular intervals and from Lemma~\ref{lem:chart}
on multiple windows. The changes of variables and the
ratios of weights cost at most $\exp(C\beta)$.
This also accounts for derivatives of comparison fields
and the error from replacing $\nu$ by one in a window.

A coupling from an earlier group to a later one gains
$\exp(-\beta)$ against at most polynomial factors
on triangular intervals, or $\exp(C\theta)$ in
a multiple window. The same gain holds for the derivative
with respect to $k_*$ in its own equation, due to the
factor $M^\circ-M^\circ(0)$. In a pulse group the
velocity to position coefficient is $a_*$ and the reverse
coefficient is $O(|e^{2r(\ell)}|/a_*)=O(a_*)$ by
\eqref{eq:smallroot}. Its time integral is $O(g)$
in both cases by the window lengths and \eqref{eq:angle}.
These are all the couplings. Thus the integrated bounds
in Lemma~\ref{lem:analytic}, denoting its derivative bound
by $d_{\rm sp}$, satisfy
\[
        \int f=\mathcal E_d,\qquad
        \int d_{\rm sp}\le e^{-\beta/2},\qquad
        \int b\le Cg.
\]
The initial difference is zero. The lemma gives the error
$\mathcal E_d$, with room to spare in the spatial margin.
Cauchy's inequality and the equations give the same bound
on $D_\varrho$ for any fixed number of space and time
derivatives. Undoing the substitutions preserves the bound.

At a multiple exit the required minors of the normalized
block and their reciprocals cost at most $\exp(C\theta)$
by \eqref{eq:minors}. Thus the ratios, logarithms with the
comparison branches and velocity conjugations preserve the
$\mathcal E_\rho$ error. Real metric data give a real positive
spatial metric throughout by continuity and nondegeneracy,
using the identities in Lemma~\ref{lem:chart}.

Lemma~\ref{lem:principal} now gives the first estimate in
\eqref{eq:transfer}. For the second, use holomorphic dependence
on a scalar parameter along each complex line of incoming
data. The full output is polynomially bounded throughout
the input ball. Cauchy's inequality on the remaining half
radius, integrated along the segment between the two inputs,
gives the polynomial Lipschitz bound.
\end{proof}

\subsection{Propagation through an arbitrarily long era}

A polynomial loss at every hit in \eqref{eq:transfer} would be
too large. There are, however, only logarithmically many
multiple windows. At all the other hits we shall use two
features of the map between asymptotes. The velocity is
reflected independently of the positions. The only spatial
derivatives in the changes of the coframe and its momenta
come with a factor of the incident speed.

Use the Taylor norm $|\cdot|_r$ at the origin from
Lemma~\ref{lem:analytic}, at radii in a fixed interior range.
Set
\[
 \mathsf F=(A,v,\eta),\qquad
 Z_{\rm f}=(q,w,f,\partial(q,w,f),P_q,P_w,P_f).
\]
Here $\mathsf F$ uses the prescribed vectors on the free
piece, so both it and its inverse are polynomially bounded
by \eqref{eq:nullpair} and \eqref{eq:radial}. For differences
of data use
\begin{equation}\label{eq:taylornorm}
 \|\Delta\|_{r,\rho}
   =|\Delta Z_{\rm f}|_r+\rho^K|\mathsf F^{-1}\Delta v|_r
                      +\rho^{-K}|\mathsf F^{-1}\Delta\ell|_r
\end{equation}
with $K$ a large fixed integer. The notation $\Delta v$
here refers to the difference of actual velocities.

\begin{lemma}\label{lem:sumtransfer}
Let $\rho$ denote the smaller endpoint radius, and take
$a_*$ equal to the prescribed speed on a single window and
zero otherwise. For some fixed $C_2$ put
\[
               h_*=4\rho^{-3}+C_2 a_* .
\]
Measure input differences at $r+h_*$ and output differences
at $r$, using the same $\rho$ at both ends and the respective
bases $\mathsf F$. For inputs in a ball of sufficiently
small inverse polynomial radius about the free data in
\eqref{eq:taylornorm}, the Lipschitz bound is
\begin{equation}\label{eq:lip}
  \begin{cases}
    1+C(a_*+\rho^{-3})&\text{on gaps and single windows},\\
    \rho^C&\text{on multiple windows}.
  \end{cases}
\end{equation}
The error on free input is $\mathcal E$.
\end{lemma}

\begin{proof}
A margin $\rho^{-3}$ turns a supremum bound into a Taylor
bound at polynomial cost by summing the Cauchy estimates.
This works also with the first derivatives in $Z_{\rm f}$.
Thus the multiple window assertion and the free input bound
follow from Proposition~\ref{prop:transfer}.

On the other intervals replace the exact map by the following
map $\Psi$. On gaps take the free evolution from the given
input. On single windows use the direction convention of
\eqref{eq:exactpulse} with $r_0$ now denoting the active
linear form and $a_0=r_0(v)$ the actual incident speed.
Use the map
\[
       v\mapsto s_{r_0}v,\qquad
       \ell\mapsto s_{r_0}(\ell+T v)
              + r_0^\sharp\log(2a_0/\sqrt{k_{r_0}^2}),
\]
where $T$ is the duration and the square root is near one.
For the other variables take the increments after
\eqref{eq:integral} with $I=2a_0/k_{r_0}$. Return to the
original signs at exit. On the entire complex input ball
in Lemma~\ref{lem:principal} this map differs from $\mathcal P$
by $\mathcal E$ in supremum norm after a loss
$\rho^{-3}$. Indeed $U_0,1/U(T)$ in \eqref{eq:exactpulse}
have this bound even for perturbed data. The same expansion
as in that lemma, keeping the actual $k_{r_0},a_0$, gives
$\Psi$ up to this error, including the spatial derivative in
\eqref{eq:total}. Cauchy's inequality along input lines then
bounds the Lipschitz constant of $\mathcal P-\Psi$ by
$\mathcal E$ in the norms of the assertion, using
another part of the margin.

For $\Psi$ the velocity difference in moving components
is unchanged. So is the contribution of the incoming
position difference to the outgoing one, since $\mathsf F$
itself is reflected. All remaining contributions to
$\mathsf F^{-1}\Delta\ell$ cost at most a fixed polynomial
times $|\Delta Z_{\rm f}|_{r+h_*}+|\Delta v|_{r+h_*}$.
These polynomial bounds are independent of $K$ on shrinking
the input ball. After weighting, the latter contributions
are at most $\rho^{-3}\|\Delta\|_{r+h_*,\rho}$ by taking $K$
large enough.

For $Z_{\rm f}$ the increments are an incident velocity
times a function of $Z_{\rm f}$, and terms obtained by
applying at most one spatial derivative to such expressions.
Indeed $Q$ already belongs to the algebra generated by
$Z_{\rm f}$. This is why the first derivatives of the three
coframe entries were included. The rational coefficients
and their first two derivatives in the arguments have
bounded Taylor norms, by the algebra property and expansion
of the denominators about $\pm1$. For the free data these
bounds, also after one spatial derivative, follow on fixed
smaller discs from Lemma~\ref{lem:frameatend}. The free
velocities are spatially constant. Differences from the
free data can be made smaller than any required inverse
power even after one derivative at $r$, since $h_*\ge\rho^{-3}$.
Thus, writing $z(r)=|\Delta Z_{\rm f}|_r$, the difference
of increments is bounded by
\[
       C a_*\big(z(r)+\partial_r z(r)\big)
                   +\rho^{-3}\|\Delta\|_{r+h_*,\rho}.
\]
Terms with a velocity difference, including its first
derivatives, have been absorbed by the choice of $K$.
In particular this estimate covers the differentiated
$Z$ impulse. Since the Taylor norm has nonnegative
coefficients,
\[
          z(r)+C a_* \partial_r z(r)\le z(r+C a_*).
\]
Taking $C_2$ large gives \eqref{eq:lip}. This use of
the radius avoids a separate Cauchy loss at every
differentiated impulse.
\end{proof}

\subsection{A solution determined at the singular end}

\begin{theorem}\label{thm:exist}
For every string satisfying \eqref{eq:power}, profiles as
in \eqref{eq:profiles}, \eqref{eq:balance} and sufficiently large $R_1$
there is a real analytic vacuum metric \eqref{eq:metric}
on a spatial box times the half line beginning at the first
left endpoint. Its triangular data at the endpoints and
throughout the gaps equal the free data up to
$\mathcal E$ on a fixed complex polydisc.
Within each window Proposition~\ref{prop:transfer} holds
with its own incoming data in either direction.

In the prescribed coordinates the solution is unique among
solutions of the spatial equations holomorphic on a common
spatial polydisc and locally bounded there on finite time
intervals, if their triangular data approach the free data
on that disc on a sequence of endpoints tending to infinity
with error $O_A(\exp(-A\log^2\rho))$ for every $A>0$.
\end{theorem}

\begin{proof}
Index consecutive intervals by $i\ge1$ and let $\rho_i$
be the radius at the left endpoint. Use Taylor radii
$r_i=r_1+\sum_{l<i}h_{*,l}$. These stay within the prescribed
range for large $R_1$ by \eqref{eq:speedsum} and the count
of intervals in Lemma~\ref{lem:radial}. The product of all
Lipschitz factors through interval $k$ is bounded by
$\exp(C\log^2\rho_k)$. In fact the first line of
\eqref{eq:lip} gives a bounded product. The second occurs
$O(\log\rho_k)$ times. Changing the weight at an endpoint
costs at most $(\rho_{i+1}/\rho_i)^K$, which telescopes.

Prescribe the free data at the right endpoint of interval
$m$ and solve backwards. The error at the left endpoint
of interval $i$ in \eqref{eq:taylornorm} is bounded by
\begin{equation}\label{eq:iterate}
    C\sum_{k=i}^m \exp(C\log^2\rho_k-c\mathfrak r_k)
                                     \lesssim e^{-c'\mathfrak r_i}.
\end{equation}
For the last step sum over dyadic radii using the polynomial
count of intervals. This justifies the use of the maps by
backward induction. For two terminal indices use just the
tail of this sum beyond the earlier one. The resulting limits
exist on all endpoint discs. On each fixed interval the
holomorphic dependence used in \eqref{eq:transfer} gives
convergence throughout, with constants allowed to depend
on that interval. Analytic uniqueness joins the solutions
and identifies the limit also with the forward evolution
from each left endpoint. In gaps the comparison amplifies
the incoming error by at most a polynomial.

For uniqueness from infinity compare on smaller discs
from the stated terminal subsequence. Start sufficiently
late for the sum of radius losses to fit. On a smaller
disc the additional terminal error is
$O_A(\exp(-A\log^2\rho))$ in the Taylor norm for every
$A>0$. Thus even
after propagation by $\exp(C\log^2\rho)$ it tends to zero.
The same backward induction and analytic continuation give
equality on the common domain.

Finally at the endpoints $\mathfrak h=\mathcal E$ on
a smaller disc by nullity and \eqref{eq:gauss}. Equations
\eqref{eq:balance} and Lemma~\ref{lem:contact} give
$\mathcal M=0$ on the free pieces. The upper
entries in \eqref{eq:V} are $\mathcal E$ at the endpoints,
so $\mathfrak m=\mathcal E$ there by \eqref{eq:codazzi}.
On the whole half line
\begin{equation}\label{eq:cone}
 N^2\gamma^{-1}=
 \begin{cases}
   \mathcal E_{\mathfrak r^{20}}&\text{on gaps and single windows},\\
   \mathcal E_\rho&\text{on multiple windows}.
 \end{cases}
\end{equation}
Indeed use the pair sums after \eqref{eq:wallerror} on
triangular intervals. In a reversal use $\alpha^{-2/3}e^{4L/3}k^{-1}$,
and in a pair $e^{2b},e^{2\ell_1+b}k^{-1}$ in the split
coframe. The momentum density $\mathfrak m$ is polynomially
bounded on triangular intervals. On multiple windows use
the divergence and trace expression after \eqref{eq:codazzi}.
For a reversal $\gamma^{-1}\partial\gamma=
2\partial(L+\log\alpha)I/3+k^{-1}\partial k$. In a pair the diagonal
blocks involve $\partial\ell_1$ and $h^{-1}\partial h$.
The contribution to the half trace from differentiating
the coframe is $\pi^t\partial\chi_0/2$ by
\eqref{eq:mixedpair}. Thus $|\mathfrak m|\le
\exp(C\theta)$ there. Since $\theta=o(\rho)$,
Lemma~\ref{lem:bianchi} applies to the product in both
cases by \eqref{eq:margin}. It proves all
four constraints on the limit.
\end{proof}

All complex estimates used in this construction hold on a
common disc for small complex variations of the profiles
and the two integration constants in \eqref{eq:balance}. Indeed the finite recursions of
Lemma~\ref{lem:frameatend}, the sum for $d_\infty$ and
the finite evolutions are holomorphic in a scalar variation
parameter, with locally uniform convergence. This allows
differentiation in any fixed analytic profile direction
with the same error estimates by Cauchy's inequality.

\contentsgroup{Geometry of the singularity}
\section{What a freely falling observer sees}\label{sec:observers}

We now show that the analytic evolution realizes the prescribed
history. The main issue is to distinguish curvature transitions
from exchanges of axes, including an exchange in the course of
a transition. We use the spatial frame only in calculating the
curvature. The two cuts of $S$ are independent of this choice.

\subsection{Equations in a real orthonormal frame}

Take the positive triangular coframe $\Omega=\diag(e^{\ell_i})C$
at real points, even within a multiple window. Set
\[
     U=\Omega V\Omega^{-1},\qquad c_{\rm B}=e^{2\ell_1}Q,\qquad
                        Z_0=\diag(1,-1,-1).
\]
Thus $U$ is symmetric, with diagonal $v$ and upper entries
$\tfrac12(e^Y m,e^{X+Y}P_f,e^X P_w)$ in the order $12,13,23$.
Write $T(U)$ for the upper triangular matrix with the same
diagonal and twice the strict upper part. Then $T(U)-U$ is skew.
We shall keep the accuracy
\[
                       \mathcal F=O(e^{-c P_2})
\]
for some $c>0$ for the terms suppressed by spatial contraction.
By \eqref{eq:sums} this implies $\mathcal E_{\mathfrak r^{20}}$. Such a
bound persists under any quasipolynomial loss, and in multiple
windows even under losses $\exp(C\theta)$, since there
$P_2\asymp\rho$ and $\theta=o(\rho)$.

\begin{lemma}\label{lem:frameode}
In the original coordinates we have
\begin{align}
 \partial_s U&=\nu[T(U),U]-\tfrac12\nu c_{\rm B}^2 Z_0
                       +\mathcal F,\nonumber\\
 \partial_s c_{\rm B}&=2\nu U_{11}c_{\rm B}+\mathcal F,
              &\partial_s\Omega&=\nu T(U)\Omega,\label{eq:frameode}\\
 c_{\rm B} U_{12}&=\mathcal F,\qquad c_{\rm B} U_{13}=\mathcal F,
       &\tr(U^2)-(\tr U)^2&=-\tfrac12 c_{\rm B}^2+\mathcal F .\nonumber
\end{align}
The coframe equation is exact. The vector fields dual to
$e^{-L}\Omega$ have coordinate coefficients $\mathcal F$.
In their own frame the only bracket up to this order and
antisymmetry is the $23$ bracket with coefficient $c_{\rm B}$
in direction one.

These error estimates hold with any fixed number of time and
space derivatives on an inner real box and with a variation of
the data \eqref{eq:profiles}, \eqref{eq:balance} in any
fixed analytic direction.
\end{lemma}

\begin{proof}
In triangular intervals the variables and $e^X,e^Y,e^Z$
are polynomially bounded by Theorem~\ref{thm:exist} and
\eqref{eq:smallroot}. In a multiple window their bounds
are $\exp(C\theta)$. Indeed the real principal minors
of $k$ are bounded below by powers of $\|k^{-1}\|^{-1}$.
Take the minor quotients of $k$, use the common log scale
separately and recover velocities and momenta by conjugation
and the lower entries in \eqref{eq:V}. Differences of log
scales within the block are $O(\theta)$. In a reversal
all three scales are negative of order $\rho$, and in a
pair the last two are so with $|\ell_1|\lesssim\theta$.
These bounds on the fields apply also to their derivatives,
by the holomorphic block estimates and the equations.
For variations use Cauchy's inequality before taking
real pivots, by uniform convergence for small complex
profile variations, and then differentiate the pivot formulas.
The constant in the exponential may depend on the order.

In all intervals $\ell_1+\ell_2,\ell_1+\ell_3,\ell_2,\ell_3$
are negative with depths $\gtrsim P_2$, using
\eqref{eq:depthscale} and the single pulse bounds.
Equation \eqref{eq:frame} and the brackets in
Lemma~\ref{lem:ham} give the derivative and bracket assertions.
Extra terms from differentiating the volume in the brackets
are of order $\mathcal F$ as well. In the scaled spatial Ricci
endomorphism only $c_{\rm B}^2 Z_0/2$ survives to this accuracy,
by the Koszul formula. The scaled Hessian of the lapse divided
by $N$ is $\mathcal F$. Conjugating \eqref{eq:adm} gives
the first equation, with the coframe equation immediate from
\eqref{eq:kinematics}. In $e^{2\ell_1}\partial_s Q$ every term
contains $e^{2\ell_2}$ or $e^{2\ell_3}$ by \eqref{eq:kinematics},
including after spatial differentiation. Likewise the two
products in the last line contain $e^{\ell_1+\ell_2}$ or
$e^{\ell_1+\ell_3}$. Finally use the Gauss constraint.
\end{proof}

\subsection{Comparison with the two homogeneous metrics}

Measure curvature in the local unit $e^L$, writing
\[
 W=e^{2L}\mathcal W,\quad
 \widehat I=\tr W^2=e^{4L}\mathcal I,\quad
 \widehat J=\tr W^3=e^{6L}\mathcal J,\quad \mathcal J=\tr\mathcal W^3 .
\]
In a window containing $Z$ put $a=2u/R$ with the incident
$u$ of \eqref{eq:big}. With $v,\eta$ and the free coefficient
$Q_-$ on entry to the window let
\begin{equation}\label{eq:time}
       t=a(s-s_*)+Z(\eta)B-\log(2a/Q_-),\qquad J_*=Z(\eta)/a .
\end{equation}
These expressions are unchanged by a simultaneous $X$.
The endpoints have opposite signs of $t$ and
$|t|\gtrsim\mathfrak r$.

\begin{lemma}\label{lem:curv}
Up to $\mathcal E$ the following assertions hold.
\begin{enumerate}
\item In a window containing $Z$, the traces $\widehat I,\widehat J$
are those of \eqref{eq:weyleig} at \eqref{eq:time}, $c_{\rm B}=a\sech t$
and $e^{2L}\Scal_\gamma=-a^2\sech^2 t/2$. The first velocity
$U_{11}$ and the two eigenvalues in the lower block of $U$
are given by \eqref{eq:taubshape}. The log volume is
\begin{align}
 L={}&-(F_0+d_A^-)(b+c)-\log\alpha
             +(s-s_*-d_\eta^- J_*)\sum_i v_i\nonumber\\
    &+(d_\eta^-+B)\sum_i\eta_i+\tfrac12\log(1+e^{2t})
                              +\mathcal E ,
 \label{eq:volumephase}
\end{align}
where the superscript refers to entry.
\item In every other interval $c_{\rm B}$ and
$e^{2L}\Scal_\gamma$ vanish to this accuracy, the eigenvalues
of $U$ are the prescribed Kasner velocities up to permutation,
and the two Weyl traces have the corresponding Kasner values.
\end{enumerate}
The scalar estimates hold with the derivatives of
Lemma~\ref{lem:frameode}. For $L$ and $\tr U$ the comparison
holds also on an inner complex disc.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:frameode} the electric part of $W$ is
$(\tr U)U-U^2+c_{\rm B}^2 Z_0/2$ and the magnetic part is
the algebraic curl with the one bracket $c_{\rm B}$, up to
$\mathcal F$. Indeed derivatives of $K$ other than the
connection terms bring a scaled spatial derivative, also
when acting on the volume. The same applies to derivatives
of the spatial connection in the Ricci tensor.

On gaps and single frame changes $c_{\rm B}=\mathcal E$.
In the latter case the moving two-dimensional block of
the comparison has constant trace and squared eigenvalue
gap $r(v)^2+k_r^2 e^{2r(\ell)}$ by \eqref{eq:exactpulse}.
The third velocity is constant. In a reversal $c_{\rm B}=\mathcal F$
and the mixed matrix $M$ is constant to accuracy $\mathcal E_\rho$.
Its spectral data are evaluated at entry by \eqref{eq:V}.
Thus in all three cases the Weyl traces are obtained from
the constant electric eigenvalues $v_i(\sum v_j-v_i)$.
The errors with derivatives follow by using the trace
polynomials before taking any eigenvalues.

For $Z$ the scalar $U$ in \eqref{eq:exactpulse} is
$\exp(2t)$ up to relative error $\mathcal E$, by
\eqref{eq:centre}, \eqref{eq:plateau} and the incoming
estimate. The strip $|\operatorname{Im}t|<\pi/6$ keeps
the denominator separated from zero relative to
$1+|\exp(2t)|$. Thus \eqref{eq:smallroot} gives $c_{\rm B}$
with the positive sign, and \eqref{eq:exactpulse} gives the
first velocity and the sum of the last two. Summing the
positions gives \eqref{eq:volumephase} since
$\sum Z^\sharp_i=-1$. An exchange of the lower axes
leaves these expressions unchanged.

The entries $U_{12},U_{13}$ are $\mathcal E_{\mathfrak r^{2}}$
on a single $Z$ window and $\mathcal F$ on a pair. In a
pair the traceless lower block of $U$ is similar to
$M^\circ$ in \eqref{eq:pair}, constant up to
$\mathcal E_\rho$. In the single case its eigenvalue difference
also agrees with the incident one to accuracy $\mathcal E$,
by \eqref{eq:V} and the inactive depth. The curvature
traces with the first axis separated are symmetric polynomials
in the two lower eigenvalues, by an oriented orthogonal
change of the lower axes. Use their sum and product in the
mixed basis before inserting the incident velocity estimates.
Thus all factors costing $\exp(C\theta)$ in a pair
have cancelled before making an $\mathcal E$ error.
This proves the trace assertions with derivatives, by
\eqref{eq:weyleig}. The real eigenvalue bounds follow as well,
since taking any fixed positive root preserves the error class.
\end{proof}

In particular on the real domain
\begin{equation}\label{eq:volume}
 -L\asymp P,\qquad -\tr V\asymp |v|,\qquad
                              |\widehat I|^{-1}\le e^{(\log\rho)^C}
\end{equation}
with the local prescribed velocity on either side of a hit.
The first two bounds, using negative real parts, hold also
on the complex disc. In fact the trace on a pulse is
$a(\tanh t-u-1/u)/2$ to the indicated accuracy and
$|\operatorname{Re}\tanh t|\le1$ in the strip. Integrating
$\partial_s L=\nu\tr V$ across a window changes the volume
logarithm by $O(P\mathfrak r^{-15})$. For the last bound use
Lemma~\ref{lem:cuts}, since its $H$ and $a^{-1}$ are
quasipolynomially bounded by Lemma~\ref{lem:radial}.
In the Kasner case one may also use
$\widehat I=-2(\sum v_j)v_1v_2v_3+\mathcal E$.
It follows that $|\mathcal I|\to\infty$ throughout
the inner real box.

\subsection{Causal curves and the two cuts}

The scaled frame bound in Lemma~\ref{lem:frameode} gives $|\dd\mathbf y/\dd s|=\mathcal F$
for all causal curves, with $\mathbf y=(y,z,x)$ and Euclidean
coordinate norm. The total displacement from any given slice
to the singularity is $\mathcal F$ as well. Indeed $P_2$ is increasing with
$P_2\gtrsim\mathfrak r^{20}$, so one can integrate half the
exponential and keep the other half.
Thus cones shrink in the initial labels. By taking $R_1$ large
we can start in a fixed inner open box and retain a margin
to the outer box greater than twice this total displacement.
Every such curve has a limiting label if continued to $s=\infty$.
At any finite $s$ no geodesic from this inner box can end there.
Indeed the geodesic equation for an affine parameter $\lambda$
increasing with $s$ reads
\begin{equation}\label{eq:geo}
 \frac{\dd}{\dd s}\log\frac{\dd s}{\dd\lambda}
  =-\partial_s\log N-2\mathbf y'\cdot\partial\log N
       -\nu\gamma(V\zeta,\zeta),\qquad
 \zeta=\mathbf y'/N,\qquad |\zeta|_\gamma\le1 .
\end{equation}
The right hand side is bounded on compact time intervals.
The geodesic extends there by the ordinary differential equation.
Any causal curve back from one of its points towards the initial
surface stays inside the outer box as well, and if inextendible in
that direction must meet the surface, by the same displacement
bound and compactness on finite strips. Thus the indicated region
is in the domain of dependence of regular initial data.

By Lemma~\ref{lem:curv} and \eqref{eq:volume}, the quotient $S$
and its first derivatives are within $\mathcal E$ of
the model on every interval, on the real domain. On each Kasner
interval $S$ is separated from both cuts by at least
$\exp(-(\log\rho)^C)$, by the tail values in
Lemma~\ref{lem:cuts}. This includes
all pure frame changes. In a curvature window the same comparison
holds along a causal curve in the variable $t$ of \eqref{eq:time}
since $\dd t/\dd s=a+\mathcal F$. To see the crossing assertion
even for curves with only almost everywhere defined derivatives,
apply Lemma~\ref{lem:cuts} first at fixed labels. The event times
are analytic graphs by transversality. Their $t$ values
agree with the model up to $\mathcal E$ in spatial $C^1$,
by implicit differentiation. All losses in Lemma~\ref{lem:cuts}
are quasipolynomial and hence absorbed by \eqref{eq:margin}.
In particular the graphs in $s$ have polynomially bounded
gradients by \eqref{eq:time} and \eqref{eq:angle}. Each graph is spacelike
by \eqref{eq:cone}, and $s$ minus its graph function is strictly
increasing along every past causal curve. Each such curve
traversing the window crosses it exactly once. The two graphs,
when both present, are ordered at every label.

It follows that every observer in the indicated family records
one negative-real event per curvature hit and one event in
$(1,\infty)$ at its last hit in each era. No events are
discarded at the beginning. The counts of negative events
between successive era endings, beginning at the initial
slice, are precisely $(d_j)$. Equivalently one may use only
negative events and end an era at a reading below $-4$.
At every negative event the ratio of largest to smallest
absolute Weyl eigenvalue gives $u+\mathcal E$ by
\eqref{eq:twoevents} and the characteristic polynomial.
The absolute values here are those of the complex eigenvalues.

In fact one event predicts the number of passages still to
come in the era. By Lemma~\ref{lem:inverse}, write
$\widetilde u=\Phi^{-1}(S)$ at the event. Then
\begin{equation}\label{eq:forecast}
  \lfloor\widetilde u\rfloor
    =\lfloor u\rfloor
    =\#\{\text{passages through the end of this era,
                       including this one}\}.
\end{equation}
Indeed throughout era $j$ the fractional part of $u$ is
$1/u_{j+1}$, at distance at least $1/(u_{j+1}u_{j+2})$
from the nearest integer. This dominates the error from
the very first passage by taking $R_1$ large. In particular
if $\widetilde v_j$ is the measured value at the first passage
of era $j$, then
\[
   \lfloor\widetilde v_j\rfloor=d_j,\qquad
   \widetilde v_{j+1}
      =(\widetilde v_j-d_j)^{-1}+\mathcal E
\]
where the error is estimated at the first passage of era $j$.
The inverse fractional part costs at most a quasipolynomial.
The digits determine a unique exact continued
fraction orbit, since its nested cylinders shrink to a point.

\subsection{Remaining time}

Let $\Lambda=-L$ on the curve. Equation \eqref{eq:volume} and
the gradient bounds give $\Lambda'=-\nu\tr V+\mathcal F>0$.
If $\lambda_i$ are the three eigenvalues of $V/\tr V$, the
Gauss equation and Lemma~\ref{lem:curv} give
\[
  \sum_i\lambda_i=1,\qquad
  \sum_i\lambda_i^2=1+\frac{e^{2L}\Scal_\gamma}{(\tr V)^2}
               \le 1+\mathcal E.
\]
Hence each lies in $[-1/3-o(1),1+o(1)]$, by minimizing the sum
of squares of the other two at fixed sum. Introduce the local
contraction rate and the energy in the slice frame,
\[
 k_0=-e^{-L}\tr V,\qquad E=N\,\dd s/\dd\lambda .
\]
The product $k_0 E$ provides a ruler for the remaining
affine length. Indeed \eqref{eq:frameode} and \eqref{eq:geo} give
\begin{equation}\label{eq:affinerate}
 -\frac{\dd}{\dd\lambda}\frac1{k_0 E}
     =\sum_i\lambda_i^2+\sum_i\lambda_i\zeta_i^2+\mathcal F,
\end{equation}
where $\zeta_i$ are the components of $\zeta$ in spatial
orthonormal principal axes of $V$. To see this, along
the curve $\Lambda'=N k_0+\mathcal F$ and the logarithmic
derivatives of $k_0,E$ in $s$ are respectively
$N k_0\sum\lambda_i^2+\mathcal F$ and
$N k_0\sum\lambda_i\zeta_i^2+\mathcal F$. The spatial
derivatives of $L,\log N,\log k_0$ cost at most a polynomial.

The right hand side of \eqref{eq:affinerate} lies between
$1/3-o(1)$ and $2+o(1)$. Indeed the minimum over the
velocity ball occurs at zero or on an axis with
$\lambda_i=x$, where
\[
    \sum_j\lambda_j^2+x\ \ge\
                   x^2+\tfrac12(1-x)^2+x=\tfrac12(1+3x^2).
\]
In particular $k_0 E\to\infty$ since its log grows at
least as $\Lambda/4$ up to a constant. Integration to
the end gives finite remaining affine length $\tau$ and
\begin{equation}\label{eq:affineruler}
         \tfrac12-o(1)\le \tau k_0 E\le3+o(1).
\end{equation}
Thus
\begin{equation}\label{eq:trueclock}
        \log(1/\tau)=\Lambda+\log(-\tr V)+\log E+O(1).
\end{equation}
Since also $\log(k_0 E)\le3\Lambda+O_\gamma(1)$ we obtain
\begin{equation}\label{eq:taulaw}
            \log\log(1/\tau)=\log\Lambda+O_\gamma(1).
\end{equation}
For a timelike geodesic
use proper time. The blow-up in \eqref{eq:volume} precludes
a regular $C^2$ continuation through this end.

At the last hit of era $j$, $1<u<2$, whence
$R_j/4\le b+c\le R_j$ in \eqref{eq:big}. On each gap, including endpoints, we have
\begin{equation}\label{eq:leadingdepth}
   \ell=F_\infty p(s)+O(P\mathfrak r^{-10})
\end{equation}
by \eqref{eq:clockerror}, \eqref{eq:offsetsize} and
\eqref{eq:radial}. The bound extends through all windows
since $|\partial_s\ell|\le C|\tr V|$ by \eqref{eq:frameode},
and the changes of $p$ and $\ell$ are $O(P\mathfrak r^{-15})$.
Under \eqref{eq:digits} the error in \eqref{eq:leadingdepth}
and these changes are $O(R_j^{o(1)})$. Indeed
\eqref{eq:subpower} gives window lengths $R_j^{1+o(1)}$
or smaller. Sum $a\log(2a/k_r)$ era by era,
using \eqref{eq:speedsum}, \eqref{eq:subpower} and geometric
growth of $R_j$ every two steps. This gives
$d_A-d_\infty=O(R_j^{-1+o(1)})$.
The other two bounds are $d_v=O(R_j^{1+o(1)})$ and
$d_\eta=O(R_j^{o(1)})$. Use \eqref{eq:centre} and linear
interpolation on the neighbouring intervals.
Thus even for unbounded digits the remaining time $\tau_j$ at
that era ending satisfies
\begin{equation}\label{eq:denominator}
 \log\log(1/\tau_j)=\log R_j+O_\gamma(1)
                         =2\log q_j+O_\gamma(1).
\end{equation}

This clock also measures how closely the completed eras
determine the initial parameter. For the cylinder $I_j$ of
parameters with the first $j$ measured digits, the inverse
branch in \eqref{eq:cylinder} gives
\begin{equation}\label{eq:resolution}
 |I_j|=\frac1{q_j(q_j+q_{j-1})},\qquad
         |I_j|\log(1/\tau_j)\asymp_\gamma 1 .
\end{equation}
The same comparison holds for its Gauss probability since
the density on the first cylinder is bounded above and
below by positive constants depending only on $d_1$.
In particular, under \eqref{eq:digits} the negative logarithm
of the probability of the prefix completed by time $\tau$,
divided by $\log\log(1/\tau)$, tends to one. This follows by
squeezing, since $\log q_{j+1}/\log q_j\to1$.

\subsection{Almost every parameter}\label{sec:gauss}

For Lebesgue almost every $u_1>1$, every finite word of positive
integers occurs with its Gauss frequency in the common record.
In particular the frequency of the digit $k$ and the count
$N_{\rm era}(\tau)$ of eras completed by remaining time $\tau$
satisfy
\begin{equation}\label{eq:statistics}
  \operatorname{freq}(k)=\frac1{\log 2}
        \log\frac{(k+1)^2}{k(k+2)},\qquad
  \lim_{\tau\downarrow0}
  \frac{N_{\rm era}(\tau)}{\log\log(1/\tau)}
          =\frac{6\log 2}{\pi^2}.
\end{equation}
These are consequences of the classical ergodic theorem for
continued fractions. To recall the argument, $x_j=1/u_j$ evolves
by $x\mapsto\{1/x\}$ with invariant probability
$\dd x/((1+x)\log 2)$ on $(0,1)$. The inverse branches
$1/(k+x)$ give invariance by telescoping. Ergodicity follows
by taking cylinders shrinking to a density point of an invariant
set of positive measure. Each maps onto the full interval with
inverse derivative of distortion at most four, so the complement
has measure zero. Birkhoff's theorem simultaneously gives the
frequencies for all cylinder indicators and the mean of
$-\log x$, which is $\pi^2/(12\log 2)$ by expansion of
$1/(1+x)$. Apply \eqref{eq:R} and \eqref{eq:denominator}, then
squeeze between successive era endings. The measure is equivalent
to Lebesgue measure in the prescribed parameter. The same
full-measure set works for every allowed profile and every
observer for each of these parameters.

Much slower growth can actually occur. For any $\sigma>0$
start with $d_1=d_2=1$ and take $d_{j+1}=\lfloor q_j^\sigma\rfloor$
for $j\ge2$. The recursion gives
$\log q_{j+1}=(1+\sigma)\log q_j+O(1)$. Once $\log q_j$
is large it grows at least geometrically, so taking one
more logarithm gives summable errors. By \eqref{eq:denominator}
and interpolation,
\[
        N_{\rm era}(\tau)=
          \frac{\log\log\log(1/\tau)}{\log(1+\sigma)}+O(1).
\]

Even a fourth logarithm occurs. For any $\beta>1$, instead
choose $d_{j+1}=\lceil\exp((\log(3+q_j))^\beta)\rceil$.
These parameters satisfy \eqref{eq:power} and have infinite
irrationality exponent by \eqref{eq:irrationality}. Now
$\log\log q_{j+1}=\beta\log\log q_j+o(1)$, so the same
argument gives
\[
        N_{\rm era}(\tau)=
         \frac{\log\log\log\log(1/\tau)}{\log\beta}+O(1).
\]

There is also a sampling law at the negative events themselves.
Write $\widetilde u_n$ for the measured eigenvalue ratio at the
$n$th such event and $N_{\rm p}(\tau)$ for the number of these events
by remaining time $\tau$. For each continuous compactly supported
function $f$ on $[1,\infty)$, simultaneously,
\begin{equation}\label{eq:epochs}
 \lim_{\tau\downarrow0}
 \frac{\sum_{n\le N_{\rm p}(\tau)} f(\widetilde u_n)}
      {\log\log(1/\tau)}
       =\frac6{\pi^2}\int_1^\infty f(u)\,\frac{\dd u}{u}.
\end{equation}
Indeed in a complete era starting at $v$ the model sum is
$\sum_{l=0}^{\lfloor v\rfloor-1} f(v-l)$. Only a bounded number
of terms per era can contribute, also for the measured values,
so uniform continuity gives error tending to zero per era.
The incomplete era contributes a bounded amount. The starting
values have Gauss density $\dd v/(v(v+1)\log 2)$ in the ergodic
average. Shifting each summand and summing
$\sum_{l\ge0}1/((u+l)(u+l+1))=1/u$ yields \eqref{eq:epochs}.
Use a countable dense set of tests on each compact interval
and the same bound per era for simultaneity.

The infinite mass at large $u$ has a direct consequence
for the count. Let $M_{\rm p}$ be the largest number of
passages observed in any one era so far, including the
unfinished era. With $T=\log\log(1/\tau)$, almost surely
\begin{equation}\label{eq:passagerate}
 \frac{N_{\rm p}-M_{\rm p}}{T\log T}\longrightarrow\frac6{\pi^2},
 \qquad
 \operatorname{Acc}_{T\to\infty}\frac{N_{\rm p}}{T\log T}
                   = [6/\pi^2,+\infty] .
\end{equation}
Indeed the sum of the first $j$ digits less their maximum
is asymptotic to $j\log j/\log 2$ by Diamond and Vaaler
\cite[Lemma~2 and proof of Theorem~1]{DV}. Their truncation
discards at most one digit and differs from deleting the
largest by $o(j\log j)$. The count after deletion is
nondecreasing even within an era. Squeeze between consecutive
endings using \eqref{eq:statistics}. The maximum divided by
$j\log j$ tends to zero along $j=\lfloor e^{k^2}\rfloor$
by the $O(1/l)$ tail at $l$ and Borel--Cantelli. On the
other hand
\begin{equation}\label{eq:largedigits}
                 \limsup_j d_j/(j\log j)=\infty .
\end{equation}
For each fixed $L>0$ the conditional probability of
$d_j>L j\log j$ given the preceding digits is at least
$c_L/(j\log j)$ by \eqref{eq:cylinder}, so the probability
of avoiding these events from any index onwards is zero.
The quotient in \eqref{eq:passagerate} has no downward
jumps, giving the entire interval.

\section{The local geometries at all late times}\label{sec:limits}

We now permit the centre of a rescaling to fall anywhere,
including inside an exchange of axes. A rotation in the
evolution of an orthonormal frame can be removed after
passing to the limit. This gives the full set of limiting
geometries for almost every prescribed parameter.

\subsection{Limits in the scale of the mean curvature}

At a centre $(s_c,\mathbf y_c)$ put $\omega=-\tr V_c>0$
and multiply the metric by $\omega^2 e^{-2L_c}=(\tr K_c)^2$.
The spatial coordinates of the rescaling will be transported
along the slice normals. We give the charts in the proof.
In the limiting formulas let $\sigma$ denote rescaled time
with $\sigma=0$ at the centre.

\begin{proposition}\label{prop:limits}
Take any sequence $s_c\to\infty$ with labels in a compact
inner box. A subsequence of the normalized metrics converges
smoothly on compact boxes to a Kasner or a vacuum Bianchi II
metric. Up to spatial coordinate changes the possibilities
are the following.
\begin{enumerate}
\item The Kasner metrics are
\begin{equation}\label{eq:kasnerlimit}
 -e^{-2\sigma}\dd\sigma^2+
              \sum_i e^{-2p_i\sigma}(\dd z^i)^2,\qquad
                     \sum p_i=\sum p_i^2=1 .
\end{equation}
\item For $1\le u_*<\infty$ and $t_*\in\mathbb R$, put
\[
 D_*=u_*+1/u_*,\quad a_*=\frac{2}{D_*-\tanh t_*},\quad
 c_*=a_*\sech t_*,\quad
             C_*=\frac{\cosh(t_*+a_*\sigma)}{\cosh t_*}.
\]
The Bianchi II metrics are
\begin{align}
 &-e^{-a_*D_*\sigma} C_*\,\dd\sigma^2+
        C_*^{-1}(\dd z^1+c_*z^3\dd z^2)^2\nonumber\\
 &\hspace{12mm}+C_*\left(
             e^{-a_*u_*\sigma}(\dd z^2)^2+
             e^{-a_*\sigma/u_*}(\dd z^3)^2\right).
 \label{eq:taublimit}
\end{align}
\end{enumerate}
On the gaps the parameters $p_i$ are the limits of the
Kasner exponents up to permutation. In a curvature window
with $u\to u_*<\infty$ and \eqref{eq:time} tending to $t_*$
the second limit holds. On all other subsequences with
vanishing normalized bracket the limits are Kasner.
\end{proposition}

\begin{proof}
The normalized initial matrices $U_c/\omega$ and numbers
$c_{{\rm B},c}/\omega$ are bounded by the last equation of
\eqref{eq:frameode} and \eqref{eq:volume}. Take limits
$U_*,c_*$ on a subsequence. The bracket limit is nonnegative
by the positive pulse formula of Lemma~\ref{lem:curv}
and the small normalized bracket elsewhere.
On the centre slice use the three vector fields $E_i$
dual to $\Theta=\omega e^{-L}\Omega$. Flow successively
along $E_1,E_2,E_3$ for times $z^1,z^2,z^3$, starting
at the centre. These are charts on every fixed box for
sufficiently late centres. Indeed the first field is tangent
to the $y$ lines with positive speed, the second tangent
to $x=$ constant with positive $z$ speed and the last has
positive $x$ speed. Thus each last flow can be reversed
uniquely to its starting surface. The spatial displacement
and every positive derivative of the map into the original
labels are $\mathcal F$, by the flow equations and the
bounds in Lemma~\ref{lem:frameode}.

If $[E_j,E_i]=c_{ji}^k E_k$, components $w^k$ of a vector
transported by the $j$th flow satisfy
$\dot w^k=-c_{ji}^k w^i$ by differentiation of the pullback
of $\Theta$. Along the flows the coefficients converge in
all fixed derivatives to the constants with
$c_{23}^1=c_*$ and all others zero except by antisymmetry.
Indeed even the coordinate derivatives of $c_{\rm B}/\omega$
cost at most a polynomial, or $\exp(C\theta)$ on a multiple window,
absorbed by the displacement factors. Consequently the initial limiting coframe is
\begin{equation}\label{eq:nil}
              (\dd z^1+c_*z^3\dd z^2,\dd z^2,\dd z^3).
\end{equation}
The same convergence holds for the rescaled orthonormal
coframe $\omega e^{-L_c}\Omega$ since $L-L_c=o(1)$ on
this initial box.

Keep the chart fixed in time and take
\[
       \sigma=\omega(\vartheta(s,\mathbf y_c)-\vartheta(s_c,\mathbf y_c)).
\]
On compact $\sigma$ intervals
$|s-s_c|=O(1/\omega)=O(P(s_c))=o(s_c)$ by \eqref{eq:sums}
and \eqref{eq:radial}. Thus $\rho,P,P_2$ remain comparable
to their central values even across window boundaries. The ratio
$\nu(s,\mathbf y)/\nu(s,\mathbf y_c)$ tends smoothly to one since $\nu$ and its
fixed derivatives are bounded by the Gaussian convolution, and changing the time variable costs only powers
of $\rho$. In the pulled-back equations for $U/\omega,c_{\rm B}/\omega$
the errors tend to zero in every fixed derivative.
The initial data converge smoothly to the spatial constants
$U_*,c_*$. The limiting equations, writing $A,c$ for these
evolving limits, are
\begin{align}
 A'&=[T(A),A]-c^2 Z_0/2,\quad c'=2A_{11}c,\nonumber\\
 \Omega_0'&=T(A)\Omega_0,\qquad L_0'=\tr A ,
 \label{eq:limitode}
\end{align}
where $\Omega_0$ starts at \eqref{eq:nil}, $L_0$ at zero,
and the limiting lapse is $e^{L_0}$. Once the limiting
solution exists on every bounded time interval, continuous
dependence for these ordinary differential equations gives
the asserted convergence. Indeed use a bounded neighbourhood
of the limiting solution for the zeroth order comparison,
differentiate there for all higher orders, and use the
equation for $L-L_c$ for the lapse.

Let $O'=(T(A)-A)O$, $O(0)=I$. This is an orthogonal rotation.
For $c_*=0$ we have $c=0$ throughout, so $O^t A O$ is constant
and $O^t\Omega_0$ evolves by this constant matrix.
Its trace is $-1$ and its squared norm is one. This gives
\eqref{eq:kasnerlimit}. If $c_*>0$, the products in
\eqref{eq:frameode} show that $A$ initially preserves
the first axis, and \eqref{eq:limitode} preserves that
splitting. Thus $O$ commutes with $Z_0$. In the rotated
frame $O^t A O$ has derivative $-c^2 Z_0/2$.
A constant oriented base rotation diagonalizes it once
and for all. This rotation preserves the bracket and
\eqref{eq:nil} up to a quadratic adjustment of $z^1$,
since the difference of the old and new base one-forms
$c_* z^3\dd z^2$ is closed.

Write the three diagonal entries as
$(-p,p-A_2,p-A_3)/2$. The two constants $A_2\ge A_3$
are positive since initially $\tr A=-1$ and
$\tr(A^2)=1-c_*^2/2<1$. We have
$p'=c^2,\ c'=-pc$ and $p^2+c^2=A_2 A_3$, the last identity
by the initial constraint. Consequently
$p=a_*\tanh(t_*+a_*\sigma)$ and
$c=a_*\sech(t_*+a_*\sigma)$, with
$a_*=\sqrt{A_2 A_3}$, $u_*=\sqrt{A_2/A_3}$.
The initial trace fixes $a_*$ as in the statement. Integration
of the rotated coframe equation gives \eqref{eq:taublimit}.
Both systems therefore exist on the whole rescaled line.
The second metric has nonzero Weyl curvature, for instance
at $t_*+a_*\sigma=0$ by \eqref{eq:weyleig}.

To identify the parameters on a curvature window use
Lemma~\ref{lem:curv}, with the first velocity singled out
by \eqref{eq:exactpulse}. In particular
\[
  \frac{c_{\rm B}}{-\tr V}=
  \frac{2\sech t}{u+1/u-\tanh t}+\mathcal E.
\]
A positive limiting ratio requires bounded $u$ and $t$.
Taking convergent subsequences identifies the normalized
velocities and gives precisely the $u_*,t_*$ claimed.
The same lemma identifies the exponents in the gaps.
\end{proof}

The list covers all local vacuum models of types I and II
with contraction one. For type II choose a left invariant
orthonormal frame with $[E_2,E_3]=c_*E_1$ as sole bracket.
By Koszul's formula the momentum constraint reads
$\sum_i\langle A E_i,[E_j,E_i]\rangle=0$, so $A_{12}=A_{13}=0$.
A base rotation gives the data integrated above. In type I
one diagonalizes $A$ directly.

Every curve of Theorem~\ref{thm:main} traverses every gap.
By \eqref{eq:time} and \eqref{eq:cone} it reaches any fixed
phase in all sufficiently late curvature windows. Infinitely many
hits have $u\in[3/2,3]$. Take the penultimate hit of each
era of length at least two, or use the golden ratio on a
tail of ones. This gives nonflat limits of both types.
Even for a periodic record, $S$ has opposite limiting signs
on the passages and the preceding gaps.

\begin{corollary}\label{cor:alllimits}
For almost every prescribed parameter the normalized limits
on every curve of Theorem~\ref{thm:main} comprise the entire
Kasner family and all of \eqref{eq:taublimit}, including
every finite phase, up to spatial coordinate changes.
\end{corollary}

\begin{proof}
Every cylinder recurs. Thus the era parameters accumulate
on $[1,\infty]$. Take centres at the desired phase of the
first pulse for each finite limit and in the preceding gaps
for the Kasner limits, including flat Kasner as $u\to\infty$.
Apply Proposition~\ref{prop:limits}.
\end{proof}

\subsection{A spatial curvature maximum for each passage}

A further check on the geometric interpretation is available
in the constructed foliation. Set
\[
           H=-\tr K/3,\qquad \mathcal C=-\Scal_\gamma/(6H^2).
\]
This observable depends on the slices. Put $D_u=u+1/u$.
On a curvature window Lemma~\ref{lem:curv} gives
\begin{align}
 \mathcal C
  &=\frac{3(1-\tanh^2t)}{(D_u-\tanh t)^2}+\mathcal E
       \nonumber\\
  &=\frac{3}{D_u^2-1}
          \sech^2\big(t-\operatorname{arctanh}(1/D_u)\big)
                                 +\mathcal E.
 \label{eq:peak}
\end{align}
On all other intervals $\mathcal C=\mathcal E$.
The errors hold in two derivatives in $t$ at fixed labels,
and also along the geodesics in Section~\ref{sec:observers}.
Indeed $\mathbf y'$ and $\mathbf y''$ in the $s$ parameter
are both $\mathcal F$. For the second bound write the
tangent as $N(e_0+\zeta^i e_i)$ with $e_0=N^{-1}\partial_s$
and $e_i$ dual to $\Omega$. The orthonormal connection
times $N$ is bounded by a polynomial, by the scaled spatial
brackets, $\nu T(U)$ and the scaled spatial lapse derivatives.
The geodesic equation for the affine tangent, divided by
$N\,\dd s/\dd\lambda$, therefore bounds the derivative of
the components $\zeta^i$ by a polynomial, using
\eqref{eq:geo}. Differentiate $\mathbf y'=N e_i\zeta^i$ in
coordinates and use Lemma~\ref{lem:frameode}.

Along any such geodesic, or a line of constant labels,
there is exactly one local maximum of $\mathcal C$ exceeding
$(\log(|\mathcal I|/I_*))^{-2}$, with any fixed $I_*>0$,
in each sufficiently late curvature window and none elsewhere.
To see this, on the central interval of radius $1/4$
about the displayed maximum the second derivative is negative
with modulus bounded below by a fixed multiple of the model
height, and the first derivative has opposite signs at its
ends. Outside, the modulus of the model first derivative
is bounded below by a fixed multiple of the model itself.
Where the actual value exceeds the threshold this dominates
the error. The heights are $3/(D_u^2-1)+\mathcal E$,
so they exceed $4/7$ precisely at the last passage of an era,
since $|u-2|^{-1}$ has a quasipolynomial bound.
They also dominate the threshold since
$\log(|\mathcal I|/I_*)\asymp P$ and $u/P\le1/(\lambda\xi)\to0$
at the hit by \eqref{eq:entrybounds}. Under \eqref{eq:digits}
one can equally use $s^{-1}$. The Weyl count in
Section~\ref{sec:observers} uses no cutoff.

\subsection{The obstruction to a continuous extension}\label{sec:c0}

The curvature divergence alone would still allow the metric
to extend continuously. We use the time separations of four
events in a small diamond. The two tips of the diamond can
become null related in the Kasner limit. Varying a point
transversely by the \emph{proper time between the tips}
will allow a single argument for both types of limit.

\begin{theorem}\label{thm:c0}
Under any $C^1$ isometric embedding into a spacetime of
the same dimension with continuous Lorentzian metric, no past
inextendible causal curve of Theorem~\ref{thm:main} has an
accumulation point at its singular end.
\end{theorem}

\begin{proof}
We give the local assumptions used in the proof, for use
also in the smooth construction below. In spatial coordinates
$X$ let $Y$ be the limiting position of the curve. Suppose
the region
\[
       s\ge s_0,\qquad |X-Y|\le 2l(s),\qquad
                 l(s)=\int_s^\infty h(v)\,\dd v
\]
is available with $h>0$ continuous and $|X'|\le h(s)$
for causal curves, and the curve stays within $l(s)$ of $Y$.
Suppose also that along any timelike curve in this smaller
region running to $s=\infty$, there is a sequence of centres
with smooth convergence, in the charts and units of
Proposition~\ref{prop:limits}, to a Kasner metric with
distinct exponents. Only charts on a neighbourhood of
the centre are needed. Both properties hold here by
Lemma~\ref{lem:frameode} and the paragraph preceding
Corollary~\ref{cor:alllimits}. For instance take $h$ a
smooth integrable majorant of the speed bound in the
original labels and take $s_0$ late.

\smallskip
\noindent\emph{A vertical line.}
Suppose some sequence on the curve tending to the singularity
has images tending to $p$. This is a boundary point since
$|\mathcal I|\to\infty$ in the source. Take a chart about
$p=0$ with metric Minkowskian at zero and vertical axis
timelike, choosing the time direction to agree with the
source on a subsequence. Avoid the image of the compact
base at $s_0$. Every future causal path in this chart
starting at one of these images stays in the source, with
$|X-Y|\le l(s)$. Indeed the speed bound keeps it there
until it hits the base. Earlier exit is impossible by
compactness of the closed region between the base and
its starting slice. This argument uses only the open
image of the embedding.

Thus the short positive vertical axis lies in the source.
Each of its points can be reached from a sufficiently late
member of the subsequence by a straight timelike segment.
Its lift runs to $s=\infty$ at zero, again by compactness
on finite strips. The preceding future path argument
applies from every point of this axis.

\smallskip
\noindent\emph{Comparison of distances.}
Take centres $b_n$ on the axis with smooth Kasner limit.
Write $g_n$ for the rescaled source metrics in the converging
charts. Take $a_n$ on the same axis at rescaled time
$\sigma=\ell>0$ towards the past, with $\ell$ small and
fixed. Every connection on this strip to $b_n$ lies in
a common small normal neighbourhood in these charts.
Indeed on a fixed box the coordinate speeds in $\sigma$
are uniformly bounded. Starting at $b_n$ no connection
can leave a ball of radius $C\ell$ before $\sigma=\ell$.
Take $\ell$ small enough for this ball to lie in a convex
normal neighbourhood, uniformly by smooth convergence
and the local exponential maps.

These local diamonds have exactly the same internal time
separations as the diamonds in the extension chart, up to
the change of units. In one direction a chart connection
from $a_n$ to $b_n$ lifts by the vertical line argument
and stays in the normal neighbourhood. In the other use
causal homotopy with fixed endpoints as in
\cite[Lemma~2.12, arXiv numbering]{Hol}. In the normal
neighbourhood each causal connection deforms through
causal connections to the unique geodesic, by replacing
successively longer initial segments by their geodesics.
Thus it deforms to the lift of the vertical segment.
Staying in the extension chart is open in this homotopy
and closed since the chart cone bound confines all such
paths to a smaller compact box. This proves the assertion,
also for internal pairs by concatenation to the tips.

Denote the vertical coordinate separation by $T_n$,
tending to zero. Translate one tip to zero and divide the
extension coordinates by $T_n$. The diamonds stay bounded,
and in these units the metrics converge uniformly to
Minkowski. For converging internal points the distances
in units of $T_n$ tend to the flat distances. Bound above
by a slightly wider constant flat metric and use a straight
segment for the lower bound if the limiting separation
is timelike. In particular the tip distance in these units
tends to one.

\smallskip
\noindent\emph{A transverse second variation.}
In the source charts let $\alpha_n$ on $[0,1]$ be the
affine geodesic from $b_n$ to $a_n$, of length $D_n$ in
$g_n$. Pass to a converging subsequence of the tips.
The geodesics converge smoothly to a nonconstant Kasner
geodesic $\alpha$, possibly null. Let $F_n(x,y)$ denote
minus the squared norm of $\exp_x^{-1}y$ in $g_n$, smooth
even at null separation. For timelike pairs this is the
squared local time separation.

Fix $0<u<1$ and a unit spacelike $e$ at $\alpha(u)$
orthogonal to $\dot\alpha$. Choose converging such $e_n$
at $\alpha_n(u)$, possible also in the null limit by first
correcting orthogonality along a fixed timelike vector.
For $0<t<u$ put
\[
 B_n=\exp_{\alpha_n(u)}(\epsilon D_n e_n),\qquad
 f_n(t)=D_n^{-2}F_n(\alpha_n(t),B_n).
\]
The first variation in $\epsilon$ vanishes by orthogonality.
Taylor expansion gives
\[
 f_n(t)=(u-t)^2+\tfrac12\epsilon^2 H_n(t)
                     +O(|\epsilon|^3 D_n),\qquad
 H_n(t)=(\nabla_2^2 F_n)_{(\alpha_n(t),\alpha_n(u))}(e_n,e_n)
\]
uniformly, since the local inverse exponential maps converge
smoothly. This expansion also holds at $t=0,1$. Thus for
fixed small $r>0$ with $0<t-r<t+r<u$, and then sufficiently
small $|\epsilon|$, $B_n$ is inside the diamond and timelike
related to $\alpha_n(t-r),\alpha_n(t),\alpha_n(t+r)$.

By the distance comparison the images of these four events
satisfy in the limit
\begin{equation}\label{eq:midpoint}
       f_n(t-r)-2f_n(t)+f_n(t+r)\ \longrightarrow\ 2r^2 .
\end{equation}
Indeed distances divided by $D_n$ in the source converge
along any subsequence of converging images to their flat
distances, by the tip normalization. The three collinear
events have pairwise distances $r,r,2r$ in these units.
Equality in the flat reverse triangle inequality makes the
middle event the midpoint, giving \eqref{eq:midpoint}.
Now let $\epsilon\to0$. The limiting Hessian $H(t)$ has
zero second differences and is affine in $t$.

Writing $k=\dot\alpha(u)$, the expansion at $u$ is
\[
 H(t)=-2+\tfrac23(u-t)^2
               \langle R(e,k)k,e\rangle+O((u-t)^3).
\]
Indeed $H=-2(u-t)\langle J'(u),e\rangle$ for the Jacobi
field with $J(t)=0,\ J(u)=e$. In parallel frames the
Jacobi equation $J''+R(J,\dot\alpha)\dot\alpha=0$ gives
$J'(u)=e/(u-t)-(u-t)R(e,k)k/3+O((u-t)^2)$ by expansion
at $t$. This argument uses no division by the norm of $k$.
Thus the tidal form vanishes on $k^\perp$ all along
$\alpha$.

For timelike $k$ this would give zero electric Weyl tensor
in its frame, impossible since $\mathcal I>0$ in a nonflat
Kasner spacetime. For null $k$, write its unit spatial
direction as $n$ in a comoving Kasner frame. The electric
matrix in proper time $t_K$ is $t_K^{-2}D$ with
$D_{ii}=p_i(1-p_i)$, and the magnetic matrix vanishes.
The vacuum identity
$C_{ijkl}=-\varepsilon_{ijm}\varepsilon_{kln}E_{mn}$
shows that the null tidal form on the screen is proportional
to $2D|_{n^\perp}-\tr(D|_{n^\perp})I$. The three entries
of $D$ are distinct, since their differences are
$(p_i-p_j)p_k$ for distinct $i,j,k$. Order them as
$a<b<c$. A scalar restriction to a plane must be $bI$
by interlacing, and the plane must contain the middle axis,
since otherwise its projection to the two extreme axes
would be onto and $D-bI$ could not vanish on it. Thus
$n_b=0$ and $n_a^2/n_c^2=(b-a)/(c-b)$. This is impossible
on an interval since $n_i$ are proportional to conserved
spatial momenta times $t_K^{-p_i}$. Both limits therefore
exclude the proposed extension.
\end{proof}

\section{From the Weyl tensor to the expansion disk}\label{sec:principal}

To compare observations in two spacetimes we need a common
notion of depth independent of the prescribed lapse. The
normalization and the slices in Proposition~\ref{prop:limits}
can in fact be selected by curvature at the event.

At a point of Petrov type I let $u_{\rm W}$ be the past unit
observer for which the electric and magnetic Weyl tensors
commute. This is the unique Weyl principal observer in the
chosen time direction \cite{WCN}. Define
\begin{equation}\label{eq:Wclock}
   k_{\rm W}=-\operatorname{div}u_{\rm W},\qquad
   n_{\rm W}=\frac{-\nabla k_{\rm W}}
                 {\sqrt{-\mathbf g(\nabla k_{\rm W},\nabla k_{\rm W})}}
\end{equation}
where the gradient is timelike. The scalar $k_{\rm W}$ uses
just the first curvature jet. We use its levels as slices,
without assuming integrability of the orthogonal planes of
$u_{\rm W}$.

\begin{theorem}\label{thm:localclock}
For all the admissible strings, with $R_1$ sufficiently large,
the analytic regions are of Petrov type I. The scalar $k_{\rm W}$
is positive with timelike gradient and increases to infinity
towards the singularity. In Proposition~\ref{prop:limits} one
can use $k_{\rm W}(p)^2$ to normalize the metric at $p$.
Both $u_{\rm W}$ and $n_{\rm W}$, made unit in the rescaled
metric, converge smoothly to the limiting slice normal. The
peak count and the criterion $4/7$ hold also on the levels of
$k_{\rm W}$ with $H=-\operatorname{div}n_{\rm W}/3$.

For any fixed $k_*>0$ and along every indicated causal curve,
with limiting spatial label $Y$ and $a_\gamma=F_\infty(Y)$,
\begin{equation}\label{eq:Wdepth}
   \Theta=\log\log(k_{\rm W}/k_*)
       =\log(a_\gamma P(s))+O(\mathfrak r^{-10}).
\end{equation}
Under \eqref{eq:digits} the error is $O(R_j^{-1/2})$.
\end{theorem}

\begin{proof}
A difficulty is that the eigenvalues become arbitrarily close
in the normalization of the limiting metrics. We first
bound the degeneracy compared with the error in commutation.

Use $W=e^{2L}\mathcal W$ in the real orthonormal frame of
Lemma~\ref{lem:frameode}, with $e_0$ its time axis. All reciprocal
eigenvalue gaps of $W$ have quasipolynomial bounds. Indeed the discriminant of its characteristic polynomial
is $\widehat I^3(1-S)/2$. The factorization of $1-S_0$ in
Lemma~\ref{lem:cuts} holds for complex $\mu$ too. On the model
pulse $|\mu|=u$, so the three linear factors are separated from
zero using $u-1$, $|u-2|$ and $2u-1$. The same applies at
the Kasner ends. Now use Lemma~\ref{lem:curv},
\eqref{eq:volume} and Section~\ref{sec:powers}, and the
polynomial upper bounds for the eigenvalues. In particular
the metric has type I throughout.

In this frame, writing a star for Hermitian transpose, we have
\begin{equation}\label{eq:almostcommute}
                    [W,W^*]=\mathcal F
\end{equation}
with every fixed number of derivatives in the original
coordinates. In fact, up to this order the real part is
$(\tr U)U-U^2+c_{\rm B}^2 Z_0/2$ and the imaginary part is
$c_{\rm B}$ times a linear function of $U$, by the curl
calculation with the single bracket in Lemma~\ref{lem:frameode}.
For $U$ preserving the first axis, these two algebraic terms
commute, by diagonalizing in the base plane and using
\eqref{eq:weyleig}. In general every term of their commutator
therefore contains $c_{\rm B}U_{12}$ or $c_{\rm B}U_{13}$.
Both are $\mathcal F$, including derivatives. Here and below the
derivative bounds before absorption are quasipolynomial on
triangular intervals and at most $\exp(C_l\theta)$
on multiple ones. They include profile variations as in
Lemma~\ref{lem:frameode}.

For each eigenvalue $\lambda_i$ let
\[
       P_i=\prod_{j\ne i}\frac{W-\lambda_j I}{\lambda_i-\lambda_j}.
\]
These projectors are defined locally with any ordering. The
gap bound gives the same derivative costs for the eigenvalues
and projectors, by implicit differentiation. Expanding the
commutator of the polynomials in $W,W^*$ gives
$[P_i,P_i^*]=\mathcal F$ with derivatives. For any rank-one
idempotent $P$ the identity
\[
     [P+P^*,[P,P^*]]=2\|P\|_{\rm F}^2(P^*-P)
\]
follows from $PP^*P=\|P\|_{\rm F}^2P$, where the norm is
Frobenius. Since $\|P_i\|_{\rm F}\ge1$, it follows that
$P_i^*-P_i=\mathcal F$ and $\|P_i\|_{\rm F}^2=1+\mathcal F$.

To relate this to the velocity, diagonalize the complex
symmetric $W$ by $O\in{\rm SO}(3,\mathbb C)$, with eigenvectors
as rows. Distinct eigenvectors are orthogonal for the bilinear
form and none can be null since together they span. In the
self-dual representation this change is a Lorentz frame
change \cite{WCN}. Any two diagonalizations differ by a real
signed permutation, accounting for uniqueness of the principal
observer. If $o_i$ denotes row $i$, then $P_i=o_i^t o_i$ and
$\|P_i\|_{\rm F}=o_i o_i^*$. Hence
\begin{equation}\label{eq:boost}
         O^*O=\sum_i\frac{P_i^*P_i}{\|P_i\|_{\rm F}}
              =I+\mathcal F .
\end{equation}
The positive square root of $O^*O$ is complex orthogonal,
since transposition takes $O^*O$ to its inverse. The remaining
unitary factor in the polar decomposition is real orthogonal,
so only the square root changes the time axis. The Lorentz
action on self-dual forms is locally invertible at the identity
(rotations and boosts act infinitesimally by real and imaginary
skew matrices). Thus the frame components of $u_{\rm W}-e_0$
are $\mathcal F$ with fixed derivatives.

By the scaled connection estimates,
$e^L k_{\rm W}=-\tr U+\mathcal F$ with derivatives.
Equations~\eqref{eq:frameode} give
\[
  \partial_s\log k_{\rm W}
    =\nu\left(-\tr U+\frac{c_{\rm B}^2}{2\tr U}\right)+\mathcal F
    =\nu\frac{\tr(U^2)}{-\tr U}+\mathcal F .
\]
This has an inverse power lower bound. The scaled spatial
derivatives $N e_i(\log k_{\rm W})$ are $\mathcal F$,
so the gradient is timelike and $n_{\rm W}-e_0$ satisfies
the same component estimates as $u_{\rm W}-e_0$. These component
estimates give smooth convergence of the two rescaled fields
in the charts of Proposition~\ref{prop:limits}, since the
pulled-back frame converges and the changes in derivatives
of the components cost at most polynomial factors.
The scaled covariant derivative of $n_{\rm W}-e_0$ is
$\mathcal F$ too, by the scaled connection bounds. Thus the
two second fundamental forms, projected in this frame and
multiplied by $e^L$, differ by $\mathcal F$. The Gauss
constraint gives the same bound for the difference in spatial
curvatures after multiplication by $e^{2L}$. These estimates
include derivatives, so the proof of the peak criterion
\eqref{eq:peak} applies. Finally
$\log(k_{\rm W}/k_*)=-L+O(\log\rho)$, giving \eqref{eq:Wdepth}
by \eqref{eq:leadingdepth} and the displacement bound.
\end{proof}

\subsection{Counting with a real expansion rate}

An observer need not follow a geodesic to count the peaks.
The following rule also avoids differentiating the trajectory.
Write $h=\log(k_{\rm W}/k_*)$.

\begin{corollary}\label{cor:realrecord}
For sufficiently large $R_1$, along any past inextendible
causal curve from the inner cube the open intervals where
$\mathcal C>h^{-2}$ correspond in order to the individual
passages. If $M$ is the maximum of $\mathcal C$ on such
an interval, then
\[
    M=\frac3{(u+1/u)^2-1}+\mathcal E .
\]
Inverting this formula on $u>1$ gives the correct integer
part. The intervals with $M>4/7$ end the eras. The same rule
holds with
\begin{equation}\label{eq:decel}
       \mathcal C_{\rm W}=\frac32\left(1+
              u_{\rm W}(1/k_{\rm W})\right)
\end{equation}
in place of $\mathcal C$. Thus on an integral curve of the
principal observer its expansion as a function of proper
time suffices.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:localclock} gives
$\mathcal C_{\rm W}=\mathcal C+\mathcal F$ with derivatives
by its formula for $\partial_s\log k_{\rm W}$ and the
Gauss constraint. Along every such curve \eqref{eq:peak}
holds with one derivative almost everywhere by the cone
bound. Throughout the window
\[
        |\dd\log h/\dd t|\lesssim u/P=o(1)
\]
by \eqref{eq:time}, \eqref{eq:volume} and \eqref{eq:entrybounds}.
In particular the height of the model dominates $h^{-2}$
on the central interval of radius $1/4$ about its peak.
On either side its logarithmic derivative has fixed sign
and modulus bounded below. Thus where the reading is
between $h^{-2}/2$ and $2h^{-2}$, the derivative of its
product with $h^2$ has that same sign and modulus bounded
below, almost everywhere. The reading is exponentially
small at the ends and between windows. Absolute continuity
gives one interval, with the stated maximum by uniform
comparison. The inverse derivative at the model height
costs at most a power of $u+(u-1)^{-1}$. Use the separation
from integers in \eqref{eq:forecast}.
\end{proof}

\subsection{The disk of expansion rates}

The oscillation can now be stated entirely in terms of a
foliation selected by the spacetime. On a level of $k_{\rm W}$
write $\lambda_i$ for the eigenvalues of the second fundamental
form divided by its trace. The Gauss constraint gives
\begin{equation}\label{eq:disk}
 \sum_i\lambda_i=1,\qquad
 \mathcal C=\tfrac32\big(1-\textstyle\sum_i\lambda_i^2\big).
\end{equation}
Here $\mathcal C$ is the normalized negative scalar curvature
of the level as in \eqref{eq:peak}.

\begin{corollary}\label{cor:disk}
Along every past inextendible causal curve from the inner
cube the accumulation set of $\mathcal C$ is an interval
$[0,c]$. Its two smallest possible upper ends are $3/4$
and $6/7$, attained precisely by tails of ones and of twos,
respectively. The value $1$ occurs precisely for unbounded
digits. For almost every prescribed parameter
the accumulation set of the unordered triples $\lambda$ is
the whole disk
\[
        \big\{\lambda:\ \textstyle\sum_i\lambda_i=1,\quad
                          \sum_i\lambda_i^2\le1\big\}
\]
modulo permutations. At each interior triple any one of its
entries can correspond in the limit to the positive Ricci
direction of the slice.
\end{corollary}

\begin{proof}
In the gaps $\mathcal C$ tends to zero. Each curvature window
is traversed in increasing $t$ by \eqref{eq:cone}. By
\eqref{eq:peak} its maximum differs by $o(1)$ from
$\mathcal C_{\max}(u)=3/((u+1/u)^2-1)$, decreasing in $u>1$.
Continuity gives the interval. Put $x_j=1/u_j$ and
$g=(\sqrt5-1)/2$. Then
\begin{equation}\label{eq:height}
     c=A(\liminf_j x_j),\qquad
     A(t)=\frac{3}{(1+t+1/(1+t))^2-1}.
\end{equation}
Indeed the smallest $u$ in era $j$ is $1+x_{j+1}$.
Unbounded digits give $c=1$. Otherwise, if $m=\limsup d_j$
and $v=\limsup u_j$, taking the limit superior at the
occurrences of $m$ gives $v\ge m+1/v$. Equality requires a
constant tail, since each step from $m$ to a smaller digit
gives $u_j>m+1/m$. Thus $\liminf x_j\le g$ with equality
for a tail of ones, and for $m\ge2$ it is at most $\sqrt2-1$
with equality only for a tail of twos. Use $A(g)=3/4$ and
$A(\sqrt2-1)=6/7$.

Use Corollary~\ref{cor:alllimits}. The boundary is the Kasner
circle. A Bianchi II limit with $h=\tanh t_*$ gives
\[
      \lambda=\frac{(h,u_*-h,1/u_*-h)}{u_*+1/u_*-h}
\]
with the positive Ricci direction first. Conversely select
any entry of an interior triple as $\lambda_1$ and order
$\lambda_2\ge\lambda_3$. Put
\[
     d=\sqrt{(1-\lambda_2)(1-\lambda_3)},\qquad
     u_*=(1-\lambda_3)/d,\qquad h=\lambda_1/d .
\]
Then $u_*\ge1$ and $d^2-\lambda_1^2=(1-\sum_i\lambda_i^2)/2>0$.
This gives the required finite phase. The curvature and
second fundamental form converge on the indicated slices
by Theorem~\ref{thm:localclock}.
\end{proof}

\subsection{Spatial curvature and expansion of the Kasner map}

The boundary of the disk represents Kasner metrics. To see
the transitions in its interior, measure time by the accumulated
negative spatial curvature of the slices. With
$h=\log(k_{\rm W}/k_*)$ set
\begin{equation}\label{eq:transitionmeasure}
    \dd\Xi=\frac{(-\Scal)_+}{\tr(K^2)}\,\dd h
        =\frac{(1-|\lambda|^2)_+}{|\lambda|^2}\,\dd h ,
\end{equation}
where $K$ is the shape operator of the level and $a_+=\max(a,0)$.
This clock is defined up to an additive constant on each
causal curve. We take the last point at a reading if the
clock stops on an interval.

\begin{theorem}\label{thm:curvaturetime}
Let $F$ be the BKL map $u\mapsto u-1$ or $1/(u-1)$
of the introduction, and measure its derivative in angle
on the Kasner circle. Along every past inextendible causal
curve from the inner cube, between curvature windows
after $n$ pulses,
\begin{equation}\label{eq:angulartime}
       \Xi=\log |(F^n)'(u_1)|_{\rm angle}+c_\gamma+o(1).
\end{equation}
The two curvature clocks satisfy
\begin{equation}\label{eq:clockquotient}
  \operatorname{Acc}_{h\to\infty}\frac{\Xi}{\Theta}
             =\left[\frac1{\mu_{\rm irr}-1},1\right].
\end{equation}
The left endpoint is zero for $\mu_{\rm irr}=\infty$.
The difference $\Theta-\Xi$ is bounded precisely for bounded digits.
\end{theorem}

\begin{proof}
Put $\omega=-\tr U$. Equations~\eqref{eq:frameode} and
the proof of Theorem~\ref{thm:localclock} give
\begin{equation}\label{eq:droprate}
 \frac{\dd\Xi}{\dd s}
     =\frac{\nu c_{\rm B}^2}{2\omega}+\mathcal F
     =-\frac{\dd}{\dd s}\log\omega+\mathcal F .
\end{equation}
Indeed the scaled negative scalar curvature is
$c_{\rm B}^2/2+\mathcal F$ and the factor $\tr(U^2)$
cancels. Spatial motion adds only $\mathcal F$. Hence
$\Xi=C_\gamma-\log\omega+\mathcal F$, since the error
has an integrable tail of the same order. Between curvature windows
$\omega=-\sum v_i+\mathcal E$. At each reflection
in $Z$ the ratio of incoming to outgoing $-\sum v_i$ is
\begin{equation}\label{eq:angular}
      \exp \ell_{\rm B}(u)=\frac{D+1}{D-1}=|F'(u)|_{\rm angle},
                       \qquad D=u+1/u .
\end{equation}
The last identity follows by differentiating the exponents,
whose angular element is $\sqrt3\,\dd u/(1+u+u^2)$.
Frame changes preserve the sum. This proves
\eqref{eq:angulartime}.

Throughout the evolution $\omega\gtrsim1/P$ and
$h\asymp P$, so $\Xi\le\Theta+O(1)$. At the end of
era $j$ both readings are $\log R_j+O(1)$, since then
$u\in(1,2)$. Between consecutive endings monotonicity
gives the lower ratio bound in \eqref{eq:clockquotient}
by \eqref{eq:R} and \eqref{eq:irrationality}. For
$d_j\to\infty$ take the hit after $\lfloor d_j/2\rfloor$
subtractions. Then $u,\xi\asymp d_j$ so $P\asymp R_j$
but $\omega\asymp1/R_{j-1}$. This realizes the lower bound
along a subsequence if it is below one, and gives an
unbounded difference whenever the digits are unbounded.
Continuity gives the interval. For bounded digits the
ratio $R_j/R_{j-1}$ is bounded, giving the converse.
\end{proof}

At every era ending both curvature clocks therefore satisfy
\eqref{eq:denominator} in place of $\log\log(1/\tau_j)$.
Consequently \eqref{eq:statistics}, \eqref{eq:epochs} and
\eqref{eq:passagerate} hold in either clock along every
indicated causal curve, with the same almost sure quantifier
on the parameter. In fact their proofs use only this estimate
at the endings and monotonicity between them.

\subsection{A probability law for the transitions}\label{sec:transitionlaw}

To record the local geometry at $p$, take
\[
              (k_{\rm W}(p)^2\mathbf g,n_{\rm W}/k_{\rm W}(p))
\]
with scale factor constant in the germ. Let $\mathcal J_p^{\rm W}$
be the full covariant jets of its curvature and unit normal
in an orthonormal frame with this time axis. We use the product
topology modulo orthogonal spatial changes. Let $J_{\rm II}(u,z)$
be these jets for \eqref{eq:taublimit} with $u_*=u$,
$\tanh t_*=z$, using the limiting slice normal.

\begin{theorem}\label{thm:transitionlaw}
For almost every parameter, along every past inextendible
causal curve from the inner cube, the measures
$\dd\Xi/\log H$ on $h_0\le h\le H$ have mass tending to one.
Under $\mathcal J^{\rm W}$ they converge weakly to the image
by $J_{\rm II}$ of
\begin{equation}\label{eq:phaseprob}
      \frac{6}{\pi^2}\frac{\dd u}{u}\frac{\dd z}{u+1/u-z},
                   \qquad 1<u<\infty,\quad -1<z<1 .
\end{equation}
Under the unordered expansion rates they converge to the
image modulo permutations of the probability
\begin{equation}\label{eq:diskprob}
    \frac{\dd\lambda_1\,\dd\lambda_2}
         {\pi^2(1-\lambda_1)(1-\lambda_2)(1-\lambda_3)},
       \qquad \lambda_3=1-\lambda_1-\lambda_2,\quad |\lambda|<1 .
\end{equation}
In particular the distribution function of $\mathcal C$ is
\begin{equation}\label{eq:curvaturecdf}
                \frac6\pi\arctan\sqrt{c/3},\qquad 0\le c\le1 .
\end{equation}

The limiting law of $S$ is the image of \eqref{eq:phaseprob}
by $S_0(u,z)$ from Section~\ref{sec:cuts}, with $z=\tanh t$
and orientation chosen so that $c>0$. Reversing orientation
conjugates the signal.
It is equivalent to area on the Riemann sphere. More generally
replace $(1-|\lambda|^2)_+$ in \eqref{eq:transitionmeasure}
by $(1-|\lambda|^2)_+^p |S|^q$ for $p>0$, $q\in\mathbb R$.
The joint limit for the jets and signal is obtained by
weighting \eqref{eq:phaseprob} by
$(1-|\lambda|^2)^{p-1}|S_0|^q$ precisely in the range
\begin{equation}\label{eq:phasepowers}
                   p+q>1/2,\qquad 3q<2p+2 .
\end{equation}
Otherwise the mass divided by $\log H$ tends to infinity.
In particular the finite moments of $|S|$ in the clock
$\Xi$ have orders $-1/2<q<4/3$.
\end{theorem}

\begin{proof}
Use $z=\tanh t$, $D=u+1/u$ on a curvature window. By
Theorem~\ref{thm:localclock}, \eqref{eq:frameode} and
$\dd t/\dd s=a+\mathcal F$ we have
\[
  \frac{\dd h}{\dd t}=\frac{D-z}{2}|\lambda|^2+\mathcal E,
   \qquad 1-|\lambda|^2=\frac{2(1-z^2)}{(D-z)^2}+\mathcal E.
\]
Thus the modified model element on the window is
\begin{equation}\label{eq:pulseweight}
     \left(\frac{2(1-z^2)}{(D-z)^2}\right)^{p-1}
                            |S_0|^q\frac{\dd z}{D-z} .
\end{equation}
The errors in mass, summed over all windows and gaps, are
finite for each $p>0$. Indeed in $s$ the errors are
$\mathcal E$, also after taking a fixed positive power
of a positive part. Both $|S_0|$ and its reciprocal are
bounded by powers of $\rho$ on the entire pulse by
Section~\ref{sec:cuts} and \eqref{eq:subpower}. The omitted tails of the model integrals
are exponentially small in $\mathfrak r$ by \eqref{eq:time}.

For $p=1,q=0$ the asserted total mass follows already
from \eqref{eq:clockquotient} and \eqref{eq:digits}.
For continuous tests supported on a compact range of $u$
and $-1<z<1$, apply the count \eqref{eq:epochs} to their
integrals against \eqref{eq:pulseweight}. Use $\Theta=\log H$ for the final reading and the intended
$u$ in the count. A partially
traversed window on this range costs $O(1)$. The normalized
jets can be replaced by $J_{\rm II}(u,z)$ uniformly on compact
ranges by the subsequence criterion in
Proposition~\ref{prop:limits} and Theorem~\ref{thm:localclock}.

The model signal uses the lower half-plane in
\eqref{eq:phase}, choosing orientation accordingly.
As $u,z$ vary, the map to $\mu$ is a diffeomorphism onto
$\operatorname{Im}\mu<0$, $|\mu|>1$. The rational
function giving $S_0$ is invariant under $\mu\mapsto1/\mu$
and $\mu\mapsto-1-1/\mu$. For any nonreal value take a
preimage and use the first map if needed to enter the
lower half-plane. The three cyclic images
$\mu,-1-1/\mu,-1/(1+\mu)$ lie there and have product
one. At least one has modulus greater than one, since
equality of all three moduli would give a pole. Thus
the image includes all nonreal values. Away from finitely
many critical points the rational map is locally invertible,
giving equivalence to area.

For integrability use the measure \eqref{eq:pulseweight}
times $\dd u/u$. At infinity $|S_0|\asymp u^{-2}$, so the
first condition in \eqref{eq:phasepowers} is exact.
The other singularities occur as $u\downarrow1$. Write
$\epsilon=u-1$ and $w=-\operatorname{Re}\mu/u$. Then
\[
 z=\frac{Dw+2}{D+2w},\qquad
 \frac{\dd z}{\dd w}=\frac{D^2-4}{(D+2w)^2}.
\]
For $w\le0$ the signal stays bounded above and away from
zero, so integrate directly in $z$. For $w\ge0$ the
measure without $|S_0|^q$ is comparable to
$\epsilon^{2p}(1-w)^{p-1}\dd\epsilon\,\dd w$, since
$1-z^2=(D^2-4)(1-w^2)/(D+2w)^2$. Near $w=1/2$,
\[
          |S_0|\asymp\big(\epsilon^2+(w-1/2)^2\big)^{-3/2}
\]
by \eqref{eq:imS}. Polar integration gives the second
condition. Near $w=1$ the bound $|S_0|\gtrsim\epsilon^2$
suffices for negative $q$ by the first condition.
All other parts are integrable for $p>0$.

By the telescoping calculation of \eqref{eq:epochs}
these integrals, up to normalization, are the Gauss means
of the full model mass per era. When finite, Birkhoff's
theorem gives convergence including the tails. The
last era contributes $o(j)$ by differencing consecutive
averages. Use countably many rational pairs of powers,
dominating tails for an interior pair by two nearby
rational pairs with smaller $p$ and $q$ on either side.
Outside this range compact truncations give divergence.
This proves the joint limit.

Finally the change of variables in Corollary~\ref{cor:disk}
has absolute Jacobian $2/(u(D-z)^3)$ from $(u,z)$ to
$(\lambda_1,\lambda_2)$. Hence \eqref{eq:phaseprob} gives
$3/(\pi^2(1-\lambda_2)(1-\lambda_3))$ on the half disk
$\lambda_2>\lambda_3$. Averaging over the six permutations
and using $\sum(1-\lambda_i)=2$ gives \eqref{eq:diskprob}.

In polar coordinates $\lambda_j=(1+2r\cos(\phi+2\pi j/3))/3$
we have $\mathcal C=1-r^2$ and the measure becomes
\[
       \frac{3\sqrt3}{\pi^2}
               \frac{r\,\dd r\,\dd\phi}{4-3r^2-r^3\cos(3\phi)}.
\]
Integrating in $\phi$ uses
$(4-3r^2)^2-r^6=(4-r^2)^2(1-r^2)$ and gives the density
$3\sqrt3/(\pi(3+c)\sqrt c)$ in $c=\mathcal C$.
This proves \eqref{eq:curvaturecdf}.
\end{proof}

\section{The spatial information at a passage}\label{sec:profile}

Observers sharing the entire record can see different
tidal intensities at the same passage. The leading variation
reveals the coefficient of the null intercept. A second,
much smaller term reveals the displacement transverse to the
plane of the flight. We use these two terms and the contracting
spatial directions to recover the profiles, the integration
constants and the beginning of the record from a spacetime germ.

\subsection{Two intensities at the same passage}

Index the negative-real events by $n$, with collision data
$b_n,c_n,u$ as in \eqref{eq:big}. Set
\[
  P_n=b_n+c_n,\qquad \mathcal D_n=P_n/R_1,\qquad
  \kappa_n=-4\sum_i(\eta_n^\perp)_i .
\]
Both $\mathcal D_n$ and $\kappa_n$ can be calculated from the
digits alone. The positions scale linearly in $R_1$, and with
the initial sign in \eqref{eq:nullpair}, in era $j$,
\begin{equation}\label{eq:profilefactor}
                \kappa_n=(-1)^{j-1}2\sqrt2\,(u-1/u).
\end{equation}
For the sign in \eqref{eq:impact}, the cross product
$(Gp)\times(Gv)/\sqrt2$ gives the positive choice in the
labelled order of \eqref{eq:big}. The change from one such
order to the next consists of $s_Z$ followed by a permutation
of determinant $-1$ within an era and $+1$ at an era change.
These transformations preserve $G$, hence the relative sign
of the transported normal and the cross product changes
precisely at an era change. A simultaneous $X$ only
interchanges the lower two components.

Write $s=p_n(\mathbf y)$ for the event graph and
$\mathcal L_n(\mathbf y)=\log|\mathcal I(p_n(\mathbf y),\mathbf y)|$.
There are functions $C_n$ independent of $B$ such that
\begin{align}
   \mathcal L_n&=C_n+\kappa_n B+\mathcal E,\qquad
             C_n=4F_\infty P_n+o(P_n),\label{eq:profile}\\
   C_n&=c_n^0+2P_n x\quad\text{in the polynomial family} ,
   \label{eq:polyprofile}
\end{align}
with $c_n^0$ constant.
Indeed at the model phase in \eqref{eq:twoevents}, translated
by \eqref{eq:phase}, substitute \eqref{eq:time} into
\eqref{eq:volumephase}. The coefficient of $B$ in $L$ is
$\sum_i(\eta_n^\perp)_i$. Also $\log|\widehat I|$ is constant
there to the indicated accuracy. Use
$\mathcal I=e^{-4L}\widehat I$. Substituting the actual
phase costs only $\mathcal E$, including in spatial
$C^1$ and after one profile variation, by Lemmas~\ref{lem:cuts}
and \ref{lem:curv} and implicit differentiation. The
leading term follows from \eqref{eq:leadingdepth} and
\eqref{eq:volume}, with the same $o(P_n)$ estimate after
these derivatives. Indeed the free coefficients satisfy
their bounds on a fixed complex disc. For \eqref{eq:polynomial} only the
first term in \eqref{eq:volumephase} depends on $x$ when
$B$ is held fixed.

The intensity has no critical point on a passage. In fact,
for $T_\infty=D_\infty-w_\infty U_\infty$ in the notation
of \eqref{eq:Q}, the momentum constraint gives
\begin{equation}\label{eq:directed}
 \begin{aligned}
       2T_\infty F_\infty&=\alpha Q_\infty m_\infty,\\
       T_\infty\mathcal L_n&=2\alpha Q_\infty m_\infty P_n+o(P_n)>0 .
 \end{aligned}
\end{equation}
To see the first identity take the limit of
\eqref{eq:freemomentum}, with first derivatives by
Lemma~\ref{lem:frameatend} and \eqref{eq:offsetsize}.
Omitting the subscripts $\infty$ for a moment, $v=0$ and
\[
   2\mathcal V=(mU+P_f T)\otimes\sigma^1+P_w T\otimes\sigma^2 .
\]
Evaluate $2\mathcal M$ on $T$. Since both forms annihilate
$T$, the divergence terms combine with the derivatives of
$q,f,w$ to give
\[
      0=2T F+\dd\sigma^1(mU+P_f T,T)+\dd\sigma^2(P_w T,T)
       =2T F-m\alpha Q .
\]
Now use \eqref{eq:profile}. The error is uniform as $R_1$
increases since $|\kappa_n|/P_n\lesssim u/P_n\le
1/(\lambda\xi)$ by \eqref{eq:past}, and $\lambda\xi$ tends
uniformly to infinity by Lemma~\ref{lem:radial}.
Both $m_\infty$ and $Q_\infty$ are close to one.
The same derivative formula holds on the era ending graph
when present. Indeed changing the fixed model phase in
\eqref{eq:volumephase} changes $\mathcal L_n$ only by a
spatial constant up to $\mathcal E$ in $C^1$.

In the polynomial family let $\gamma,\gamma'$ be two observers, and denote differences
at their limiting labels in that order by $\Delta$. Put
$J_n=\log(|\mathcal I|_{\gamma,n}/|\mathcal I|_{\gamma',n})$.
The displacement tail and \eqref{eq:profile} give
\begin{equation}\label{eq:recover}
        d_*=\lim_n\frac{J_n}{\mathcal D_n}=2R_1\Delta x,\qquad
        \lim_n\frac{J_n-d_*\mathcal D_n}{\kappa_n}=\Delta B .
\end{equation}
Here $1/|\kappa_n|$ is quasipolynomially
bounded. Thus the initial depth need not be known to recover
profile differences. Moreover the limiting labels of normal
timelike geodesics from the initial cube cover an open set.
Indeed the map $G_0$ from a closed inner cube to these labels
is continuous by finite-time dependence and the uniform
displacement tail. The displacement can be made smaller than
the inradius by increasing $R_1$. Apply the fixed point theorem
to $\mathbf y\mapsto\mathbf y+\mathbf y_0-G_0(\mathbf y)$
for any $\mathbf y_0$ farther from the boundary than this
displacement.

\subsection{Following a local identification to the singularity}

Use $h=\log k_{\rm W}$ in fixed units and let $Y=(y,z,x)$
denote the limiting label along an integral curve of
$n_{\rm W}$, with $\mathbf y$ the original spatial coordinates.
The coordinates $(h,Y)$ have zero shift. On a smaller box
they extend along each such curve all the way to $h=\infty$.
In fact, parametrized by $s$, the spatial velocity of these
curves and its fixed derivatives are $\mathcal F$ by
Theorem~\ref{thm:localclock} and Lemma~\ref{lem:frameode}.
Integration from infinity gives
$\mathbf y(s,Y)=Y+\mathcal F$, including derivatives in $Y$
and a profile variation. One can solve the integral equation
by contraction since the spatial Lipschitz bound has small
integral, and differentiate it successively. The maps are
diffeomorphisms onto their images. Along each curve
$\dd h/\dd s\asymp-\tr V$ by the proof of
Theorem~\ref{thm:localclock}. With $Y$ fixed, the coordinate
map and all the indicated derivatives are real analytic
in $h$ at every finite level. This follows from the analytic
flow equation and its variational equations with data at
any finite point.

On a gap put $Q_h=C\,\partial_Y\mathbf y$ at fixed $h$,
$D_h=\diag(e^{\ell_i})$, and let $\gamma_h$ be the induced
metric in these labels. Then
\begin{equation}\label{eq:labelmetric}
 Q_h=C^{\rm f}(Y)+\mathcal E,\qquad
 \gamma_h=Q_h^tD_h(I+\mathcal F)D_h Q_h ,
\end{equation}
where $C^{\rm f}$ is the coframe of \eqref{eq:freechange}
on this gap. Thus $Q_h\to C_\infty$.
Indeed $\partial_Y s$ is polynomially bounded by the estimates
for $h$ on gaps. Hence $\partial_Y\mathbf y=I+\mathcal F$
also at fixed $h$. The negative term $-N^2\dd s^2$ contributes
only $\mathcal F$ in the indicated coframe since $N D_h^{-1}$
is of that order. The errors have the same bounds after
differentiation in $Y,h$ and a profile variation by the same
argument. Likewise \eqref{eq:profile} holds in the limiting
labels since the crossing graphs in $s$ have polynomially
bounded derivatives.

A local diffeomorphism with pullback metric $c^2\mathbf g$,
$c>0$, preserves the past direction. Otherwise the divergence
in \eqref{eq:Wclock} would change sign. In the new coordinates
it therefore takes the form
\begin{equation}\label{eq:germmap}
                   (h,Y)\longmapsto (h-\log c,\phi(Y)).
\end{equation}
It preserves the normal curves since it preserves the levels.
For each fixed $Y$ the identity of metrics continues to every
higher $h$ by real analyticity. Shrinking the initial open set
gives a common neighbourhood of labels. This argument only
requires analyticity along the curves.

\subsection{Recovering the entire history from the light cones}\label{sec:rigidity}

Even a distant first passage leaves a trace in the late
geometry. We show that a finite discrepancy in the earlier
digits can be detected from any open region. We allow a smooth local
diffeomorphism preserving the null cones, equivalently one
with pullback metric $f^{-2}\mathbf g$ for some $f>0$.
Indeed a quadratic form with the same null cone is proportional
to the original form, as one sees on a unit sphere of spatial
directions.

On the vacuum regions considered here $f$ must be constant.
We give the short argument for this case of conformal
rigidity of Einstein metrics \cite{Brinkmann}. The curvature
operator on two-forms is invertible wherever
$\mathcal I S\ne0$, since on the self-dual summand
$3\det\mathcal W=\tr\mathcal W^3$ and the other block is
its conjugate. This condition holds throughout our analytic
solutions. Indeed $|\mu|=u$ and $|1+\mu|\ge u-1$ in the
pulse formula give a quasipolynomial bound for $1/|S_0|$
including the ends. Use Lemma~\ref{lem:curv}.
The trace-free part of the conformal Ricci equation gives
$\nabla^2 f=(\Box f)\mathbf g/4$. Taking the divergence in
vacuum shows that $\Box f$ is constant, so commuting derivatives
gives $\operatorname{Rm}_{abcd}\nabla^d f=0$. Invertibility
then forces $\dd f=0$.

Fix the bounds in \eqref{eq:power}, a sufficiently large
common $R_1$ and one grouping of windows for each string.
Use the clock of Section~\ref{sec:clockchoice} throughout.

We first recover the free data without making any further
choice of the spatial functions. On a free piece put
\[
           I=F_0 A+D+B\eta,\qquad l=I+\vartheta v .
\]
The intercept $I$ is determined by the line up to a multiple
of $v$. Primes denote target data evaluated at $\phi(Y)$,
$J=\partial\phi$ and $c=1/f$.

\begin{lemma}\label{lem:flag}
A local conformal identification forces equality of the
entire strings. The map $\phi$ in \eqref{eq:germmap}
is analytic, $\alpha'\det J=c^2\alpha$, and on the very
first flight
\begin{equation}\label{eq:flag}
 \begin{gathered}
  C'J=\mathsf L C,\qquad J^{-1}\mathcal V'J=\mathcal V,\qquad
  I'+b_{\mathsf L}-I\in\mathbb R v,\\
  \mathsf L\text{ lower triangular},\qquad
                 (b_{\mathsf L})_i=\log(\mathsf L_{ii}/c).
 \end{gathered}
\end{equation}
The diagonal entries of $\mathsf L$ are positive.
\end{lemma}

\begin{proof}
Continue \eqref{eq:germmap} to large $h$.
The two cuts of $S$ agree, allowing complex conjugation.
The late eras correspond by a shift $j\mapsto j'$ common
to a neighbourhood of labels, since we can start off the
cuts and shrink the neighbourhood. Thus $u_j=u'_{j'}$ on
a tail and $\lambda=R_j/R'_{j'}$ is constant by \eqref{eq:R}.

\smallskip
\noindent\emph{Memory of the earlier digits.}
At matched hits write $\xi,\xi'$ for the two past parameters,
and $u$ for the common incident parameter. The quantity
\begin{equation}\label{eq:memory}
        H=\frac{R_j|\xi-\xi'|}{(u+\xi)(u+\xi')}
\end{equation}
is constant along the matched tail. Under a subtraction the
two denominators stay fixed. At an era change $u+\xi$ is
divided by $(u-1)(1+\xi)$, the difference of past parameters
is divided in modulus by $(1+\xi)(1+\xi')$, and $R_j$ is
divided by $(u-1)^2$. The depth formula \eqref{eq:past} gives
\begin{equation}\label{eq:enddepth}
              |P_n-\lambda P'_{n'}|=H(u-1/u).
\end{equation}
In particular $P_n/(\lambda P'_{n'})\to1$. Here we use $u/P_n\to0$
as in \eqref{eq:recover}. The log intensities differ by
$-4\log c$. Substitution of \eqref{eq:profile} gives
\begin{equation}\label{eq:flagF}
                        F'_\infty=\lambda F_\infty .
\end{equation}
Thus $\lambda$ can be confined as close to one as needed
by the choice of profiles and box.

\smallskip
\noindent\emph{At simultaneous gaps.}
For a fixed $Y$ there are arbitrarily late simultaneous
gaps. To see this, take the interval between the last
negative event of an era and the next negative event.
The corresponding flight has duration
$\Delta=R_j b/(u-1)\ge bc$ since $1<u<2$ and $c\le R_j$
in \eqref{eq:big}, where $c$ here denotes the third depth.
Thus every window meeting the flight has length $o(\Delta)$,
by comparison with the time at the end. There are at most
five such windows. Throughout this flight and the two end
windows $\dd h/\dd s\asymp 1/R_j$ along the normal curve,
by \eqref{eq:volume} and the trace formula, including at
the next hit. The windows therefore occupy a vanishing
fraction of the interval in $h$. The same holds for the
target in $h'=h-\log c$.

On such gaps $Q'_{h'}JQ_h^{-1}$ and its inverse are bounded.
By \eqref{eq:labelmetric} so are the matrix
$D'_{h'}Q'_{h'}JQ_h^{-1}D_h^{-1}$ and its inverse.
The decreasing lists of lengths on the two sides therefore
agree up to bounded factors, by the singular value inequalities.
It follows that the strict upper entries of $C'JC^{-1}$
are $\mathcal E$, by the ratios of smaller to larger lengths.
Here $C,C'$ denote the free coframes on the two gaps.
Errors from either side are smaller than every inverse
quasipolynomial in $R_j$ by Lemma~\ref{lem:radial}, as are
the ratios. The limiting matrix $C'_\infty J C_\infty^{-1}$
is lower triangular and invertible.

For \emph{every} sufficiently late target piece factor
\begin{equation}\label{eq:pullflag}
   C'J=\mathsf L\widetilde C,\qquad
   \widetilde{\mathcal V}=\lambda^{-1}J^{-1}\mathcal V'J,\qquad
   \widetilde I=I'+b_{\mathsf L} ,
\end{equation}
with $\mathsf L$ lower triangular and $\widetilde C$ upper triangular
with unit diagonal. For the moment use absolute values
in $b_{\mathsf L}$. This elimination is regular near the limiting
matrices. Thus on the simultaneous gaps $\widetilde C=C+\mathcal E$,
and on taking limits $\widetilde C_\infty=C_\infty$.

We also have on the simultaneous gaps
\begin{equation}\label{eq:matchedgaps}
        l'+b_{\mathsf L}=l+\mathcal E,\qquad v'=\lambda v,\qquad
                        \alpha'|\det J|=c^2\alpha/\lambda .
\end{equation}
Indeed the first $i$ principal minor of the metric in the
source labels has square root
$\exp(\sum_{a\le i}\ell_a)(1+\mathcal E)$.
For the pulled back metric it is
$\exp(\sum_{a\le i}\ell'_a)\prod_{a\le i}|\mathsf L_{aa}|(1+\mathcal E)$.
These follow by Cauchy--Binet in \eqref{eq:labelmetric},
since all other choices of rows lose at least one length
ratio. The estimates include one $h$ derivative of the
relative errors, since the free coframes are constant
on each gap and logarithmic derivatives cost at most
quasipolynomial factors. Comparison gives the first
assertion. Taking derivatives, $\partial_h\ell_i=
v_i/(-\sum v_a)+\mathcal E$ by Theorem~\ref{thm:localclock}.
The lists of normalized velocities agree up to permutation
on this matched flight. The gaps between them dominate the
errors by Lemma~\ref{lem:radial}, so the order agrees.
Finally $e^{\sum\ell_i} k_{\rm W}=\alpha(-\sum v_i)+\mathcal E$
and $k'_{\rm W}=k_{\rm W}/c$. Use the third minor and take
limits for the density formula.

\smallskip
\noindent\emph{Changing spatial coordinates in a reflection.}
The data in \eqref{eq:pullflag} obey exactly the same rules
\eqref{eq:freechange}, \eqref{eq:offset}, using the density
$\alpha$ and velocities $v'/\lambda$. The momenta are read
from the lower triangular matrix of $\widetilde{\mathcal V}$
in the coframe $\widetilde C$. For $Z$, the contact volumes
give
\[
    \phi^*\beta'=\pm(c/\sqrt\lambda)\widetilde\beta,\qquad
                  Q'=\lambda (\mathsf L_{11}/c)^2\widetilde Q .
\]
Indeed the first forms are proportional and their contact
volumes have constant ratio. Both bracket coefficients are
positive on late pieces by convergence in first derivatives
and equality of the limiting coframes. This also shows
$\det J>0$. The Reeb field scales inversely, proving the
rule for $\widetilde{\mathcal V}$ by \eqref{eq:reeb}.
The rule for $\widetilde I$ follows from
$\log(Q'/(\lambda\widetilde Q))=Z(b_{\mathsf L})$.

For a swap of $i,i+1$ the two endomorphisms are unchanged.
Write $T(d)=I_3+d e_{i,i+1}$ and let $\delta',\widetilde\delta$
be the signed velocity gap divided by the lower entry in
the respective moving matrices. The relevant subdiagonal
entries stay nonzero since in the limit they transform
by nonzero diagonal ratios. By lower triangular conjugation
\[
 \frac{\delta'}{\widetilde\delta}
      =\frac{\mathsf L_{ii}+\delta' \mathsf L_{i+1,i}}{\mathsf L_{i+1,i+1}} .
\]
Thus $\mathsf L_+=T(\delta')\mathsf L T(\widetilde\delta)^{-1}$ is lower
triangular and its two new diagonal entries are
$\mathsf L_{i+1,i+1}\delta'/\widetilde\delta$ and
$\mathsf L_{ii}\widetilde\delta/\delta'$. This proves the coframe
rule and, taking logarithms, the intercept rule as well.

\smallskip
\noindent\emph{Recovering the momentum.}
Apply \eqref{eq:secondmoment} to the two sequences of free
pieces, using \eqref{eq:pullflag} for the second. On
simultaneous gaps the velocities, hence $q^0,w^0$, agree.
Both have quasipolynomially bounded reciprocals since
$|q^0|\ge|w^0|$ and by Lemma~\ref{lem:radial}.
The errors in $\widetilde C=C+\mathcal E$ are smaller
than either order in \eqref{eq:secondmoment}. Comparing the
two first terms and then the quadratic term gives equality
of $m_e,p,d$, hence
\[
             J^{-1}\mathcal V'_\infty J=\lambda\mathcal V_\infty .
\]
The expansions used here require only the convergent
recursions pointwise, since the sums proving them have
nonnegative weights.

The limiting Reeb field now determines an entire frame.
In fact
\[
      E_i=\mathcal V_\infty^i\mathcal R_\infty,\qquad
      J E_i=\pm c\lambda^{-1/2-i}E'_i,\qquad 0\le i\le2 ,
\]
with a common sign. The fields $E_i$ are analytic and close
to $\partial_y,U_e/2,\partial_x/4$ respectively. Applying
$E_2$ to \eqref{eq:flagF} gives the positive sign and
confines $c$ close to one since $E_2 F_\infty$ is close
to $1/8$. Thus $J$ is close to the identity. The frame
equations also give analyticity of $\phi$ by solving along
short straight lines from any fixed label, with analytic
dependence on the direction. In particular the factorization
\eqref{eq:pullflag} and change of coordinates in the
reflection rules are valid on \emph{all} free pieces in
a neighbourhood of that label, since the coframes and momenta
are uniformly close to their initial values.

\smallskip
\noindent\emph{Transport back along the common history.}
In the labelled order of \eqref{eq:labelorder} the two
recursions now have the same velocities, density, limiting
coframe and limiting momenta. The formal swaps leave the
limits unchanged. Uniqueness from the limits on this
neighbourhood therefore gives identical free coframes
and momenta on the common tail. On the simultaneous gaps
this equality holds in the actual order as well, since
the velocity order determines the permutation.
The two intercepts consequently undergo identical translations.
Their difference is transported by the reflections alone.
Its pairings with $v$ and $\eta$ are constant. Both vanish
by \eqref{eq:matchedgaps}, since on the simultaneous gaps
the difference is a multiple of $v$ up to $\mathcal E$
and $\eta$ has polynomial bounds. Hence $\widetilde I-I$
is parallel to $v$. These identities continue backwards
through every common step by invertibility.

\smallskip
\noindent\emph{The first mismatch.}
Extend the matching of incoming parameters backwards for
as many individual collisions as possible. At the earliest
match at least one side is at an era start, since otherwise
both preceding parameters would be $u+1$. If both are at
era starts, at least one is at the beginning of the whole
string, since otherwise both would be preceded by $1+1/u$.
After interchanging the solutions we may thus suppose the
primed side starts era $j'$ and the other has made $t$
subtractions in era $j$, with $t>0$ or $j=1$. Thus
\[
       u_j=u+t,\qquad u'_{j'}=u,\qquad
       \xi=t+\xi_j,\qquad \xi'=\xi'_{j'} .
\]
All the identities above hold up to this match, since
each backward step is common in the labelled order.

Put $Q=Q_{j-1},\ Q'=Q'_{j'-1}$ as in \eqref{eq:entrybounds},
using $Q$ here for a denominator. At this collision
\begin{equation}\label{eq:prefixsep}
       H\asymp R_1 Q Q'|\xi-\xi'|,\qquad
       H\lesssim (Q+t)\log\rho+Q'\log\rho' .
\end{equation}
The first bound follows from \eqref{eq:memory} and
\eqref{eq:entrybounds} on the two sides. To see the second
pair $\widetilde I-I$ with $\eta'$. In the labelled order
before $Z$, up to sign,
\[
   \sqrt2\,\eta'=\frac{(\xi'-u,u-\xi'+2,u-\xi'-2u\xi')}{u+\xi'},
           \qquad |\langle A,\eta'\rangle|=\sqrt2 H
\]
by the cross product in \eqref{eq:nullpair} and \eqref{eq:dual}.
Here $\eta'$ is bounded since $\xi'\le2$. Also
$|\langle\eta,\eta'\rangle|=1$ since both are unit normals
to the same null vector. The pairing therefore bounds
$H$ by a constant times $1+|d_\eta|+|d'_\eta|$, since
$F_0+d_A$ is bounded below and $b_{\mathsf L}$ is bounded. The
translation estimates preceding \eqref{eq:offsetsize}
give the second bound, also after a formal swap.

We may take $1/2<\lambda<2$. If $t=0$ and $j'>1$
then $R'_{j'}<2R_1$ forces $j'=2$ and $u<\sqrt2$, so
$\xi=2/u>\sqrt2$ whereas $\xi'<1$. This contradicts
\eqref{eq:prefixsep} for large $R_1$. If $t>0$ and $j'=1$
then $j=1$, since otherwise $R_j\ge (u+t)^2 R_1$.
In this case $\xi-\xi'=t(1-2/(u(u+t)))$ is uniformly
positive by the bounds on the first digits, again impossible.

It remains to exclude $t>0,j'>1$. Here $\xi'<1$. For
$t\ge2$ the separation is at least $t/2$. For $t=1$
we have $Q\asymp Q'$ by comparability of $R_j,R'_{j'}$
and their era parameters, and
$\xi-\xi'\ge\xi_j\gtrsim Q_{j-2}/Q$.
In either case the lower bound dominates the upper one
uniformly, since for some fixed $b$ both $\log\rho$ and
$\log\rho'$ are $O((\log(R_1\min(Q,Q',Q_{j-2})))^b)$
by \eqref{eq:power} and \eqref{eq:pastscale}.
This proves equality of the strings from their first digit.
Thus $\lambda=1$, and the transport to the first flight
gives \eqref{eq:flag}.
\end{proof}

\subsection{Fixing the labels by the density}\label{sec:freedom}

\begin{theorem}\label{thm:freedom}
For any sufficiently small fixed $\varepsilon>0$ take
\begin{equation}\label{eq:gauge}
 \begin{aligned}
    \alpha&=1+\varepsilon x^3+\varepsilon x^4(y^3+z^2)+x^5B_2 ,\\
         F_0&=1+x/2+B_1,\qquad B=B_3 .
 \end{aligned}
\end{equation}
The three $B_i$ are arbitrary sufficiently small bounded
holomorphic functions on the spatial polydisc, real on
real points. The two functions $G_1,G_2$ of $y,z$ in
\eqref{eq:balance} are also free. On a common smaller box
times the half line any local conformal identification
between these solutions forces equality of all five
functions and of the whole string. The identification is
the identity.
\end{theorem}

\begin{proof}
On the first flight $C=I_3+x e_{12}$. Thus the last column
of $C'JC^{-1}$ gives $\partial_x y'=\partial_x z'=0$
and the $12$ entry gives
\begin{equation}\label{eq:projective}
        x'=\frac{x\,\partial_y y'-\partial_z y'}
                   {\partial_z z'-x\,\partial_y z'} .
\end{equation}
On each line with $y,z$ fixed let $P(x)=\int_0^x\alpha\,\dd x$
and likewise for the target, writing $P_*$ for its primitive.
The density identity of Lemma~\ref{lem:flag} shows that
$P_*(x')$ is affine in $P(x)$, since the transverse Jacobian
is independent of $x$. This relation continues to $x=0$,
as $J$ is close to the identity and the fractional linear
map in \eqref{eq:projective} stays in the larger box
when starting on a sufficiently small inner box.

The Schwarzian derivative
\[
        \mathcal S_x P=\frac{\partial_x^3 P}{\partial_x P}
            -\frac32\left(\frac{\partial_x^2 P}{\partial_x P}\right)^2
              =6\varepsilon x+O(x^2)
\]
has just one zero in this larger box. By the chain rule
$\mathcal S_x P=(\mathcal S_{x'}P_*)(x')(\partial_x x')^2$.
Evaluation and differentiation at zero give $x'(0)=0$
and $\partial_x x'(0)=1$. Then $\partial_x^2 x'(0)=0$
from the affine relation. This fixes $x'=x$.

Comparing coefficients in \eqref{eq:projective} gives
$(y',z')=d(y,z)+b$ with constant $d,b$ by equality of
mixed derivatives. Evaluating the density identity at zero
and comparing coefficients of $x^4$ gives
$d^2=c^2$ and $(y')^3+(z')^2=y^3+z^2$. Thus $d=c=1$
and $b=0$. Now \eqref{eq:flag} gives equality of the
initial momenta and of $F_0,B$ by pairing with $v,\eta$.
This gives all five functions by analyticity, including
the constants of integration in \eqref{eq:balance}.
With the same data the identity in $(h,Y)$ is the identity
in the original coordinates.
\end{proof}

\subsection{The polynomial family and the local algebra}

\begin{theorem}\label{thm:rigid}
In the polynomial family \eqref{eq:polynomial} every local
conformal identification on the inner region is an isometry.
The strings must coincide and the map is a translation in
$y,z$ identifying the profiles $B$. Conversely every such
translation identifies the metrics on their common domain.
\end{theorem}

\begin{proof}
At the first flight $\beta=\dd y+x\,\dd z$ and
$\mathcal R=\partial_y$. Since $\phi^*\beta'=c\beta$ the
first column of $\mathsf L$ is $(c,0,0)^t$. The lower triangular
matrix of $\mathcal V$ is identical on both sides with
strict subdiagonal $(1/2,1/2)$ and zero $31$ entry.
It commutes with $\mathsf L$. The first coordinate vector is cyclic
for this matrix, so $\mathsf L=cI_3$. The determinant identity
$c^3=c^2$ gives $c=1$. Now \eqref{eq:flag} gives
$F'_0=F_0$, hence $x'=x$, and $B'=B$. The coframe identity
gives translations in $y,z$.

Conversely these translations preserve every prescription
except $B$ and commute with the terminal solutions on overlaps
by uniqueness, hence also with the limit. Here translations
between inner labels stay within the outer box, and the
profile identity continues analytically on the overlap.
Uniqueness of the normal curves with prescribed limiting
labels identifies the original map with this translation.
\end{proof}

In particular, take
\begin{equation}\label{eq:rigidB}
        B(y,z,x)=\varepsilon(x^2+y^2+z^2)+y^3 B_1(y,z,x)
\end{equation}
with fixed small $\varepsilon>0$ and any sufficiently small
bounded holomorphic $B_1$ real on the real domain.
On a fixed outer cube the transverse Hessian lies between
$\varepsilon I$ and $3\varepsilon I$ by Cauchy's inequality,
and the transverse gradient vanishes at $y=z=0$. A translation
between two such profiles on an inner cube continues to the
transverse origin and must fix it by strict convexity. Thus
the entire string and $B_1$ are distinguished by any local
conformal germ. There is no nonidentity local conformal map
between open subsets of a single such solution.

\begin{theorem}\label{thm:killing}
For fixed history consider any variation of the five functions
in \eqref{eq:gauge}, \eqref{eq:balance} satisfying
\[
           \delta\mathbf g=\mathcal L_Z\mathbf g+2\psi\mathbf g
\]
on an open subset. The variation, $Z$ and $\psi$ all vanish.

In the polynomial family the same equation for a variation
of $B$ gives $\psi=0$ and
$Z=c_1\partial_y+c_2\partial_z$, $\delta B=Z B$, with constant
coefficients. In particular the algebra of local Killing
fields as germs is precisely
\begin{equation}\label{eq:killing}
     \{c_1\partial_y+c_2\partial_z:\ c_1B_y+c_2B_z=0\}.
\end{equation}
\end{theorem}

\begin{proof}
The Ricci variation of the conformal term gives
$2\nabla^2\psi+(\Box\psi)\mathbf g=0$. Take the trace and
commute derivatives as above to get $\dd\psi=0$.
We justify the first variation of \eqref{eq:flag}, since
injectivity of the nonlinear construction alone would not
imply this result.

Use a parameter $t$ and retain just the value and the first
derivative at zero. Pullback of the varied metric by the
map generated by $-Z$ gives $c^2\mathbf g$, $c=1+t\psi$,
to this order. Use $(h,Y)$ for each metric, including the
variation of the coordinates. The first component of the
map is $h-\log c$ by naturality, and the mixed components
of the metric then make the spatial part $\phi(Y)=Y+tW(Y)$
independent of $h$. The identity continues to arbitrary
$h$ at this order by analyticity along the normal curves.
All estimates below use the profile derivative bounds of
Sections~\ref{sec:evolution}--\ref{sec:profile}.

The simultaneous gaps can now be any interior gaps of the
unvaried solution and $\lambda=1$. We detail the step
of extracting the small upper entries. Write $D,Q$ for
$D_h,Q_h$ in \eqref{eq:labelmetric} and set
\[
   H=\left.\partial_t(D'Q'JQ^{-1}D^{-1})\right|_{t=0}
      = D\,\left.\partial_t(Q'JQ^{-1})\right|_{t=0}D^{-1}
                                +\diag(\dot\ell'_i).
\]
The matrix between $D$ and $D^{-1}$ is bounded, and the
diagonal is polynomially bounded. The lower entries of
$H$ are therefore $\mathcal E$. With $G_h=I_3+\mathcal F$
as in \eqref{eq:labelmetric}, the equation reads
$H^tG_h+G_hH=2\psi G_h+\mathcal F$. In the off-diagonal
equations the coefficient matrix on the upper entries
is $I_3+\mathcal F$. Thus these too are $\mathcal E$,
and the diagonal entries are $\psi+\mathcal E$.
This gives $\widetilde C=C+\mathcal E$ and the log scale
identity in \eqref{eq:matchedgaps} to first order. Taking
the volume and using $e^{\sum\ell_i} k_{\rm W}
=\alpha(-\sum v_i)+\mathcal E$ gives the density identity.

The changes of coordinates in \eqref{eq:pullflag} are
algebraic or differential identities. Formula
\eqref{eq:secondmoment} applies with first variations by
the same sums, since the limiting denominators are nonzero
and the variations converge on smaller discs before
composition with $\phi$. Thus the frame equations in the
proof of Lemma~\ref{lem:flag} hold to first order. They give
analyticity of $W$ by linearization along lines. The
linearized uniqueness in Lemma~\ref{lem:frameatend} and
the same intercept pairings give \eqref{eq:flag} to
first order all the way back to the first flight.

In \eqref{eq:gauge} the argument with the Schwarzian uses
a simple zero and a nonzero slope condition. It therefore
gives $x'=x$ to first order. The transverse affine map
has zero variation by the coefficient of $x^4$, since no
nonzero field $(d y+b_1,d z+b_2)$ annihilates $y^3+z^2$.
The density, endomorphism and intercept identities give
$\psi=0$ and zero variation of all five functions. Then the
coordinate maps are fixed and $Z=0$. For the polynomial
family the cyclic vector argument of Theorem~\ref{thm:rigid}
applies verbatim to first order, leaving just the translations.
These translations act on the original coordinates as
well by that theorem. This gives the stated $Z,\delta B$
and proves the converse.
\end{proof}

In the polynomial family profiles with no local Killing field
form an open
dense subset of the small analytic ball. Linear independence
of $B_y,B_z$ is witnessed by their values at two points.
Such a determinant is a continuous quadratic polynomial,
nonzero for suitable points for
$B=\varepsilon(y^2+z^2+x^2)$, $\varepsilon\ne0$.
Perturb any profile by a small multiple of this example.
At $B=0$ the entire differential of the profile map is
injective modulo infinitesimal coordinate changes.

\contentsgroup{Dynamics and statistics along a geodesic}
\section{Families of histories and the return map}\label{sec:coding}

Our sampling event will be the first negative crossing in an
era. We first describe how a family of solutions depends on
its prescribed parameter. This will also allow us to put the
solutions on smooth curves of regular vacuum data.

\subsection{A parameter on the regular data}

Fix $\sigma\ge2$ and for $C\ge2$ write $\mathcal A_C$ for the
strings satisfying \eqref{eq:power} with this exponent and
constant $C$. Put $\mathcal A=\bigcup_C\mathcal A_C$ for this
fixed $\sigma$. In the product topology $\mathcal A_C$ is compact,
since the conditions are closed and every finite prefix allows
only finitely many next digits. We identify it with its image
in $u_1$ by \eqref{eq:cylinder}. The union has full Lebesgue
measure by \eqref{eq:digits}. Any finite list of admissible
strings is contained in one such compact set on choosing
$\sigma,C$ sufficiently large.

\begin{lemma}\label{lem:curveextension}
Fix a compact interval $I\subset(1,\infty)$, $C\ge2$
and any data \eqref{eq:profiles}, \eqref{eq:balance}
in the indicated balls. For sufficiently large common $R_1$
the windows can be chosen on $\mathcal A_C$ so that the
following hold.
\begin{enumerate}
\item The initial triangular data extend smoothly in $u_1$
from $\mathcal A_C\cap I$ to $I$ on a common smaller complex
spatial polydisc. They differ from the free initial data by
less than every inverse power of $R_1$ in each fixed order
of parameter derivatives. The free data use $q=x,\ w=f=0$,
the momenta of \eqref{eq:balance} and
\[
       l=F_0 A+(F_0 s_*-\mathfrak r_*/a)v+B\eta,\qquad
   s_-=s_*-\mathfrak r_*/a,\qquad a=2u_1/R_1 .
\]
\item On $\mathcal A_C$ the metrics vary continuously with the string
and the five functions in the smooth topology on every compact part of the evolution,
using $s-s_-$ as time. The types of the first finitely many
windows are locally constant and their ends are continuous.
\item At any fixed spatial label the value of $S$ at the
very first passage extends to a smooth increasing function
of $u_1$ on $I$, converging to $\Phi(u_1)$ in $C^\infty$
as $R_1\to\infty$.
\end{enumerate}
All estimates are uniform in the five functions. The extensions
can be taken continuous in them, using locally uniform
holomorphic convergence on the original discs and smooth
convergence on smaller ones.
\end{lemma}

The proof is given in Appendix~\ref{sec:parameter}. The
point of solving the momentum equations on the first
flight is that finite parts of the construction vary
analytically on intervals whose inverse lengths have
quasipolynomial bounds in the terminal scale. Changing the terminal slice has an exponentially small
effect on the initial data by \eqref{eq:iterate}. One can
therefore interpolate through the unused parameters without
losing derivatives. The interpolated data need only obey the
constraints on the prescribed set at this stage.

\begin{corollary}\label{cor:coding}
For the polynomial family with fixed $B$ and linearly
independent $B_y,B_z$ there is a
continuous embedding of $\mathcal A_C$ in analytic vacuum
initial data on a fixed open cube with the topology of
smooth convergence on compact subsets. All past inextendible
causal curves from a common inner cube read the given string.
In particular this holds for the full one-sided shift
$\{1,\ldots,m\}^{\mathbb N}$ for every $m\ge2$.

The same conclusion holds jointly for $\mathcal A_C$
times the closed balls of functions in
Theorem~\ref{thm:freedom}, with the topology of locally
uniform holomorphic convergence.
In this case distinct points give developments with no
conformally equivalent open subsets in the indicated region.
\end{corollary}

\begin{proof}
Take $I$ containing $\mathcal A_C$. Continuity follows from
Lemma~\ref{lem:curveextension}. Equal data would give identical
curvature histories along the normal geodesic from the centre,
by local Cauchy uniqueness and analytic continuation up to
the shorter lifetime. The lifetimes agree by curvature
blow-up. Thus the two records coincide, giving the embedding
by compactness. Every alphabet through $m$ is included for
$C\ge m+1$.

The profile balls are compact by the normal family theorem.
For the joint assertion the same proof applies, now using
Theorem~\ref{thm:freedom} for injectivity.
\end{proof}

By alternating runs of ones and twos, each of length much
greater than the total preceding length, one obtains a
single observer with no limiting era rate. Indeed on a run
of digit $k$ and length $l$ the change of $\log q_j$ is
$l\log((k+\sqrt{k^2+4})/2)+O(1)$ by the continuant recursion.
Apply \eqref{eq:denominator} at successive run endings.

\subsection{Return of a scalar signal}

In the family of Corollary~\ref{cor:coding} take all past
causal geodesics from a closed inner cube. Use an affine
parameter $\lambda$ increasing towards the singularity,
with tangent of time component one in the initial normal
frame. At each first passage of an era take as state the
germ of the single signal $S$ on the geodesic. For our
analytic metrics this is equivalent to recording
\[
                \big((\dd/\dd\lambda)^i S\big)_{i\ge0}
\]
at that event. Give the states the product topology, identifying
simultaneous complex conjugates. Write $\mathcal X_m$ for
their collection when the digits run from one to $m$,
and $\mathcal X(\mathcal A_C)$ for the corresponding collection
using $\mathcal A_C$.

\begin{proposition}\label{prop:observerreturn}
Going to the next first passage along the geodesic gives
a well-defined continuous map $P$ of $\mathcal X_m$ into itself.
There is a continuous surjection $\Pi$ onto
$\{1,\ldots,m\}^{\mathbb N}$ with a continuous right inverse
such that
\[
             \Pi P=\operatorname{shift}\Pi,\qquad
             (\Pi X)_1=\lfloor\Phi^{-1}(S(X))\rfloor .
\]
On $\mathcal X(\mathcal A_C)$ the return has the shift on
all of $\mathcal A$ as a continuous factor, even for $C=2$.
The factor map has a continuous right inverse on every
$\mathcal A_{C'}$.
\end{proposition}

\begin{proof}
Equal states give the same signal up to conjugation on
the common interval by analyticity. The next sampling
event is the first negative crossing after the next
crossing of $(1,\infty)$. If one geodesic reaches it earlier
in elapsed affine time, both must do so there. Hence the
output states agree.

At fixed era index $j$ the states form a compact set,
varying continuously with the string, starting label and
initial spatial velocity in the closed unit ball. Use
Lemma~\ref{lem:curveextension}, the geodesic equation and
transversality. The same parametrization gives the successor
at index $j+1$. Being constant on fibres, it descends to
a continuous map on this compact set. These sets are locally
finite. In fact at the crossings $|\dd S/\dd s|$ is bounded
below by $\exp(-(\log\rho)^b)$ for some $b$ by Lemma~\ref{lem:cuts},
\eqref{eq:time} and the displacement estimate. By
\eqref{eq:affinerate} and the inequalities leading to \eqref{eq:taulaw},
$\nu\,\dd s/\dd\lambda=k_0E/(-\tr V)\gtrsim \exp(\Lambda/4)$, uniformly
on this family with its compact initial normalization.
Thus $|\dd S/\dd\lambda|\to\infty$ uniformly with $j$.
This proves continuity on the union.

The first digit is locally constant by \eqref{eq:forecast}.
Reading it on successive iterates gives the continuous map
$\Pi$. Starting at the first passage on a fixed initial
normal geodesic gives a continuous right inverse on the
starting family.

To obtain every tail in $\mathcal A$, prepend a fixed word.
If the word ends with successive denominators $Q',Q$, the
new denominator at original digit $j$ is
\[
                     Q p_j+Q'q_j ,
\]
where $p_j/q_j=[d_1;\ldots,d_j]$. This follows from the
two-term recursion starting at $Q$ and $Qd_1+Q'$.
Since $p_j/q_j\in[d_1,d_1+1]$, denominators are comparable
up to fixed factors, so every tail in question belongs to
$\mathcal A$. Conversely prepending sufficiently many ones
takes all of $\mathcal A_{C'}$ into $\mathcal A_2$, since $2(2+Q q_j)\ge C'(2+q_j)$ for $j\ge1$ if
$Q\ge2C'$, and the new preceding denominator is $Q$ at
the first original digit. Now apply $P$ once for
each prepended digit to obtain the right inverse.
\end{proof}

The same conclusions hold if we record the affine tangent
and the full curvature jet $(\nabla^i\operatorname{Rm})_{i\ge0}$
in a parallel tetrad initially adapted to the normal, modulo
constant orthogonal changes of the initial spatial triad.
Indeed inserting the tangent in each successive covariant
derivative gives the derivatives of every transported
component. The same analytic continuation proves uniqueness
of the successor, and the projection to the scalar state is
continuous. All jet spaces below use the product topology
with the indicated compact group quotient. They are
metrizable, for example by minimizing a summably weighted
sum of truncated Euclidean distances over the group.

\subsection{Finitely many real readings}\label{sec:finitedelays}

The germ in Proposition~\ref{prop:observerreturn} could
involve arbitrarily high derivatives. We now replace it
by actual values of the curvature scalar. One choice of
delays works all the way to the singularity. The values
in this result are exact. Section~\ref{sec:accuracy} will
treat a finite precision reading.

Fix the spatial functions and use the compact family
$\mathcal A_C$ or the alphabet $1,\ldots,m$. Use $\lambda=0$
at the initial surface with the affine normalization of
Proposition~\ref{prop:observerreturn}. Let $b>0$ be smaller
than the minimum affine time to the first passage. For
$0<r<b$, $0<c<1$ take a real reading
\[
             Z_{r,c}(\lambda)=|S(\lambda-r)-c|^2.
\]
The delay refers to an earlier observation on the way to
the singularity. This reading is independent of orientation.

\begin{theorem}\label{thm:finite}
For Lebesgue almost every list of $17$ pairs $(r,c)$,
simultaneously for every member of the family, every
indicated geodesic and every $\lambda\ge b$ before the
singularity, these readings determine the remaining affine
length and the whole subsequent signal $S$ up to conjugation.
The length depends continuously on the readings, as does
the signal on compact intervals of elapsed affine time
before the end.

At the first passages of eras, $15$ such real readings
suffice and give a topological embedding of the scalar
states. If we use just the normal geodesic from the
centre for each string, the corresponding numbers of
readings are $5$ and $3$. Allowing a smooth variation
of the spatial functions over a compact parameter box
of dimension $k$ adds $2k$ to each bound.
\end{theorem}

\begin{proof}
Let $a$ denote the initial parameter, position and spatial
velocity. Write $\lambda_j(a)$ for the first passage time
of era $j$ and $l(a)$ for the final affine time. The
$\lambda_j$ are continuous on the compact parameter set
by transversality. They converge uniformly to $l$ by
\eqref{eq:affineruler} and the uniform growth of $k_0 E$
in the proof of Proposition~\ref{prop:observerreturn}.
In particular $l$ is continuous. The set of states
$(a,\lambda)$ with $b\le\lambda\le l(a)$ is compact, as
is its subset given by the passage times and the final
times. All the delayed readings are continuous even at
the final states.

Associate to each state the analytic function
$r\mapsto S(\lambda-r)$ on $(0,b)$. If two such functions
agree up to conjugation, analytic continuation identifies
the signals up to the shorter remaining lifetime. The two
remaining lengths must agree. Otherwise one signal would
extend to the singular end of the other. It has no limit
there since it takes values below $-4$ and above $1$
arbitrarily late. This argument includes the case of
one final and one interior state.

We use the dimension argument for identification by
$2d+1$ experiments \cite{Sontag}. Here analyticity is
needed only in the reading parameters, and the final
time can depend just continuously on the data.
A state uses at most $d=8$ real parameters,
counting $\lambda$ independently even at the final time.
For the central normal $d=2$. Add $k$ to $d$ for varying
functions, using smooth dependence in the bounded
holomorphic norm as in Section~\ref{sec:curve}.
At a specified passage index
only $d-1$ parameters are needed. On each of these parameter
sets the readings admit local smooth extensions in the
parameters and $(r,c)$ near every $r>0$. Indeed
Lemma~\ref{lem:curveextension} extends the initial data
smoothly. For any finite part of a geodesic use smooth
dependence for the reduced Einstein equations in wave
coordinates \cite[Chs.~14--15]{Cauchy} and for the geodesic
equation. One may use wave map gauge relative to the given
smooth metric on the finite strip, with the same initial
lapse and shift, on a slightly smaller domain of dependence.
For nearby extended data solve the reduced equations
regardless of the constraints. On the prescribed set
geometric uniqueness gives the desired readings.
Differentiating the wave equations gives smooth dependence
in each fixed order with sufficiently many initial
derivatives, as detailed in Section~\ref{sec:curve}.
The passage time itself extends by transversality. For a
final state it is only necessary to extend evaluations at
strictly earlier times, treating $\lambda$ as a free variable.

For two functions distinct modulo conjugation the difference
of their readings is real analytic in $(r,c)$ and not
identically zero. Indeed equality for all $c$ gives equality
of real parts and of squared imaginary parts, and the sign
of the imaginary part is then fixed up to a common
conjugation by analyticity. At any zero of this difference
some derivative in $(r,c)$ vanishes with nonzero gradient,
by taking one derivative less than the first nonvanishing
order. For $N$ pairs giving equal readings, choose one
such equation for each pair. These $N$ equations have
independent gradients in the $2N$ reading parameters,
since they use disjoint pairs. Thus all coincidences
between distinct functions lie in a countable union of
smooth graphs of dimension at most $2d+N$. Use the
implicit function theorem for the chosen derivatives,
countably many local charts and all derivative choices.
For $N>2d$ the projections to the $2N$ reading parameters
are null.

At passages take $N=2d-1$. Two specified passage indices
use just $2d-2$ state parameters and the same argument
applies. In comparing a passage to a final state the
dimension of the graphs is now $2N$, but the independent
parameters include $(a,l(a))$ for the final state, a null
subset of $\mathbb R^d$ by Fubini. The projection is still
null by local Lipschitz continuity in the graph coordinates.
Take a countable union over indices. We need no separation
between two final states. For bounded digits the same
null set argument even allows $N=2d$ at arbitrary times,
since the initial parameter set has measure zero by
\eqref{eq:statistics}.

The remaining length is thus constant on fibres of the
continuous map to the readings on a compact space. It
descends continuously. Away from zero length the same
holds for the signal and all fixed derivatives on compact
intervals before the end, modulo simultaneous conjugation.
This gives continuity of the inverse to the germ space.
The readings themselves are well defined on germs by
analytic continuation along $(0,b)$. They are continuous
there by local finiteness of the compact sets at each
index in Proposition~\ref{prop:observerreturn}.
\end{proof}

\subsection{A circle of first-passage geometries}\label{sec:circle}

Use the normalized jets $\mathcal J_p^{\rm W}$ of
Section~\ref{sec:transitionlaw} at the first passages.
Let $\mathbb T=[0,1]/(0\sim1)$. For $0<x<1$ let $J(x)$ be
the corresponding jets of \eqref{eq:taublimit} at the first
passage for $u_*=1/x$, with unit normal in the direction of
increasing $\sigma$. At the identified endpoint put $J(0)$
equal to the flat Kasner jets with the Kasner normal.
Let $T(x)=\{1/x\}$ for $0<x<1$, viewed in $\mathbb T$.

\begin{theorem}\label{thm:circle}
$J$ embeds $\mathbb T$ as a circle of normalized geometric
states. Along any past inextendible causal curve of
Theorem~\ref{thm:main}, let $J_j$ be $\mathcal J_p^{\rm W}$ at the first passage of era $j$. Then in any
compatible metric on the jet space,
\begin{equation}\label{eq:shadow}
                    \operatorname{dist}(J_j,J(1/u_j))\to0 .
\end{equation}
For almost every initial parameter the set of accumulation
points of $(J_j,J_{j+1})$ is precisely
\begin{equation}\label{eq:graph}
 \{(J(x),J(Tx)):0<x<1\}
       \ \cup\ \{J(0)\}\times J(\mathbb T).
\end{equation}
Every nonflat state has a unique limiting successor. The flat
state admits every successor on the circle.
For each $l\ge1$ the empirical distribution of $l$ consecutive
states converges weakly to the image of
$\dd x/((1+x)\log 2)$ under
$x\mapsto (J(x),\ldots,J(T^{l-1}x))$ on the irrationals.
\end{theorem}

\begin{proof}
At the first passage the value $y=\tanh t_*$ in
\eqref{eq:taublimit} is given by
\[
  y=\frac{x(5+x^2)}{2(1+2x^2)},\qquad
  \frac{c_{\rm B}}{-\tr V}\ \longrightarrow\
  \frac{2x(1-x^2)\sqrt{4-x^2}}{2+x^2+3x^4}
\]
for a sequence with $1/u_j\to x$. These expressions follow
from \eqref{eq:phase}, \eqref{eq:twoevents} and the normalized
bracket in Proposition~\ref{prop:limits}. The normalized
velocities at this phase are
\[
          \frac{(-y,y-1/x,y-x)}{1/x+x-y}.
\]
At both ends the bracket tends to zero and the velocities
tend to a permutation of $(-1,0,0)$. Thus the limiting geometry
is flat Kasner in either case. This proves continuity of $J$,
using \eqref{eq:limitode} for the derivatives at the endpoints.
In the interior the value
$S=-27x^2/(4(1-x^2)^3)$ determines $x$ uniquely. The endpoints
are distinguished from the interior by flatness. This proves
the embedding by compactness.

For actual samples pass to any subsequence on which $1/u_j$
has a limit in $[0,1]$. The phase differs from the indicated
phase by a quantity tending to zero, even when the phase
diverges. Proposition~\ref{prop:limits} and Theorem~\ref{thm:localclock}
give exactly the corresponding jets on every convergent
subsequence, including the normal.
The endpoint argument uses the displayed velocities and
Lemma~\ref{lem:curv}. Compactness from that proposition
now proves \eqref{eq:shadow}. The argument is uniform over
all strings in one $\mathcal A_C$ and all the indicated
causal curves, by the same subsequence proof with the uniform
bounds of Section~\ref{sec:powers}.

For almost every parameter $x_j=1/u_j$ visits every cylinder
infinitely often and equidistributes for the Gauss probability,
by Section~\ref{sec:gauss}. On $\mathbb T$ the map $T$ is
continuous off the identified endpoint, including at $1/k$
for integers $k>1$. All limiting successors at zero occur
since $1/(k+y)\to0$ with $T(1/(k+y))=y$ for every $0<y<1$.
Density of the tail of the orbit therefore gives the entire
closed relation \eqref{eq:graph}. For the measure assertion
the map to $l$ successive ideal states is continuous at
every irrational, and its discontinuity set is Gauss null.
Thus weak convergence of the empirical measures of $x_j$
gives the claim for the ideal states. Equation \eqref{eq:shadow}
gives the same limits for actual samples, by uniform continuity
of each continuous test on the compact closure of the tuples.
\end{proof}

\begin{corollary}\label{cor:paths}
For almost every initial parameter, on each single causal
curve of Theorem~\ref{thm:main}, the accumulation set of
\[
                        (J_j,J_{j+1},J_{j+2},\ldots)
\]
in the product topology is the space of \emph{all} infinite
paths in \eqref{eq:graph}. Centring the record at $j$
and taking limits on every finite interval of indices
in $\mathbb Z$ gives all two-sided paths in the same
relation. In either case the shift on the compact path
space has infinite topological entropy. It contains a copy
of the corresponding full shift on the positive integers
and a compact copy on $m$ symbols for every $m\ge2$.
\end{corollary}

\begin{proof}
Each limiting path satisfies the two-point relation.
For the converse let $x_1,\ldots,x_l$ represent a proposed
finite path, using $[0,1)$ for the circle and $0$ for the
identified point. Choose irrationals $x_l^{(n)}\to x_l$
in $(0,1)$. Work backwards, putting
\[
        x_i^{(n)}=\frac1{k_i^{(n)}+x_{i+1}^{(n)}},\qquad
        k_i^{(n)}=
        \begin{cases}
          \lfloor 1/x_i\rfloor & x_i>0,\\
          n & x_i=0 .
        \end{cases}
\]
These are true Gauss orbit segments and converge coordinate
by coordinate to the proposed representatives, even at
points mapping to zero. Each segment can be approximated
arbitrarily late in the one prescribed orbit, since its
tail is dense and the finite iterates are continuous at
irrationals. Use \eqref{eq:shadow} and then a diagonal
sequence on growing intervals, one-sided or two-sided.
On the paths with all coordinates irrational the assignment
$x_i=[0;k_i,k_{i+1},\ldots]$ gives the conjugacy, since
cylinders shrink and digits are locally constant at
irrationals. Restricting the digits to $1,\ldots,m$ gives
the compact copy. Each whole path space is compact since
\eqref{eq:graph} is closed. Its entropy is at least $\log m$
for every $m$.
\end{proof}

This assertion concerns limits of successively longer
pieces of the record on one curve. The factor in
Proposition~\ref{prop:observerreturn} acts at positive
scale over the family of solutions.

\subsection{A compact return including the singular end}

For fixed $m$ the positive scale states escape every compact
set. We describe explicitly the information retained at the
singular end. Let $\mathcal X$ be the space of unscaled
curvature and tangent states of the bounded alphabet family
above. In its one-point compactification write $\infty$ for the
added point. Take the closure $\mathcal Y_m$ of
$(X,\mathcal J_p^{\rm W})$ in the product of this compactification
and the normalized jet space. Thus when regular states escape,
convergence is tested just on the normalized geometry.
Put
\[
            K_m=\{[0;d_1,d_2,\ldots]:1\le d_i\le m\}.
\]

\begin{corollary}\label{cor:entropy}
$\mathcal Y_m$ is compact. Return along the given causal
geodesic extends uniquely to a continuous map of $\mathcal Y_m$.
On the added states $\{\infty\}\times J(K_m)$ it is conjugate
to the full one-sided shift. The entropy of the entire
compact map is $\log m$. The same result holds for scalar
states if at escape we keep just the limiting value of $S$.
\end{corollary}

\begin{proof}
The unscaled space is a locally finite union of compact
sets, one for each index, hence locally compact and second
countable. Escape is equivalent to the index tending to
infinity. At positive scale the second coordinate is
continuous in the first by Theorem~\ref{thm:localclock}
and simplicity of the spectrum. At escape use the uniform
version of \eqref{eq:shadow}. Precisely the boundary
indicated in the statement is added, since any tail in
$K_m$ can be prescribed at arbitrarily late indices.
This also proves compactness by subsequences. The assignment
$(\infty,J(x))\mapsto(\infty,J(Tx))$ gives continuity by the
same uniform estimate and continuity of $T$ on $K_m$.
The continued fraction coding gives the conjugacy.
For the scalar version use $\Phi(1/x)$ in place of $J(x)$.
It too embeds $K_m$ and has uniform approximation by
\eqref{eq:forecast} and the estimates preceding it.

Give every state the sequence of digits read by
\eqref{eq:forecast} and successive returns, using the
conjugacy on the boundary. After $k$ returns every state
is uniformly close, as $k\to\infty$, to the boundary
state with the same remaining digits. Given $\delta>0$
choose $k_0$ so this distance is less than $\delta/3$
for $k\ge k_0$. Choose $L$ so boundary states with $L$
common initial digits are within $\delta/3$. The first
$k_0$ iterates admit a finite cover of orbit diameter less
than $\delta$ by compactness. Within each set of this
cover, agreement of the first $n+L$ digits prevents
separation by $\delta$ in the first $n$ iterates.
Thus the maximal number of separated orbits is at most
$C_\delta m^{n+L}$. Conversely all $m^n$ words occur on
the boundary, with positive separation between the compact
first-digit sets. This proves the entropy assertion.
\end{proof}

\smallskip
\noindent\emph{The role of the current reading.}
For fixed spatial functions we also obtain a compact
return in a finite-dimensional space. Take the vector $Z$
of $15$ real readings of Theorem~\ref{thm:finite}, or just
$3$ on the central normals. At a first passage use
\[
                             (S,Z).
\]
Return extends continuously to the ordinary closure of
these states, with entropy $\log m$. Thus $\mathbb R^4$
suffices for the central normals. If we keep only $Z$,
which already determines $S$ at every actual passage,
the extension to its ordinary closure has entropy zero.

Indeed put $Z_e(a)=Z(l(a))$ with the notation of
Theorem~\ref{thm:finite}. The delayed readings at index $j$
converge uniformly to $Z_e(a)$ as $j\to\infty$, by uniform
continuity on the compact parameter space with time included.
These final readings are disjoint from the finite states
since they give zero remaining length. In the closure using
$Z$ alone the extension therefore fixes them, and the iterates
converge uniformly to the final reading map. This gives
equicontinuity of the iterates and entropy zero.

For $(S,Z)$ the added set is
\[
         \{(\Phi(1/x),Z_e(a)): x\in K_m,\ a\ \text{arbitrary}\}.
\]
Indeed follow the first $j-1$ digits of the string in $a$
and then use the digits of $x$, keeping position and velocity
fixed. These initial states converge to $a$ and their
$j$th readings have the asserted limit. The reverse inclusion
follows by compactness and \eqref{eq:forecast}. On the added
set return acts by $T$ on $x$ and fixes $Z_e$. The uniform
convergence just used gives continuity at this set. For the
entropy upper bound repeat the preceding cover argument,
also grouping the final readings into finitely many sets
of diameter less than $\delta/4$, with the other tolerances
reduced accordingly. Each fixed final reading gives the
full shift on the boundary, proving equality.

\newpage
\noindent\emph{Shortening the delays.}
A delay short enough to resolve the transition keeps the
return dynamics visible at the singular end. Write $\lambda_j$ for
the first passage time of
era $j$ and $\omega=|S'(\lambda_j)|$ in affine time.

\begin{corollary}\label{cor:shortdelay}
Fix the spatial functions and an alphabet of $m\ge2$
positive integers. On the central normal geodesics use
the real readings
\begin{equation}\label{eq:shortdelay}
         |S(\lambda_j-rh)-c|^2,\qquad h=a/\omega^2
\end{equation}
with $a>0$ sufficiently small. For almost every choice
of two pairs $(r,c)\in(0,1)^2$ they embed the scalar
states in the plane. Return extends continuously to the
closure,
with entropy $\log m$ and the full shift on the added set.
For the alphabet $m+1,\ldots,2m$ one real reading suffices.
For all the geodesics of Proposition~\ref{prop:observerreturn}
on the given alphabet, $14$ readings suffice.

In each case one can instead use a sequence $h=h_j$
fixed in advance, keeping the era index in the state.
The readings then recover the index as well. All assertions
hold also with $r=c^2$ for almost every list of offsets $c$.
\end{corollary}

\begin{proof}
On a finite alphabet the incident parameters stay in a
compact subset of $(1,\infty)$. In a curvature window
$-\tr V$ is comparable to the incident speed, by
Lemma~\ref{lem:curv}. By \eqref{eq:time} and transversality,
$|\dd S/\dd\lambda|\lesssim k_0 E$ throughout, including on
gaps and pure frame changes where the derivative in $s$
is $\mathcal E$, and $\omega\gtrsim k_0 E$ at the passage.
Since $k_0 E$ increases by \eqref{eq:affinerate}, the
variation over the delay is $O(a/\omega)$. This tends to
zero uniformly. The positive infimum of $\omega$ allows
all delays to be taken smaller than $b$ of
Section~\ref{sec:finitedelays}.

For the indexed version take $h_j<b$ so small that the
variation is at most $2^{-j}$ and the compact ranges of
$h_j\omega$ are successively disjoint, each strictly below
the preceding one. Compactness at each fixed index and
transversality suffice for this choice.

Consider the analytic signals $r\mapsto S(\lambda_j-rh)$
and the constant signals $\Phi(1/x)$ on the added set,
where $x$ runs over the continued fractions of the alphabet
as in $K_m$. The derivative modulus at zero is $h\omega$.
It distinguishes finite from limiting signals, and recovers
$h$ in either construction. Equality up to conjugation
therefore identifies the scalar states, including $j$
when used. By the uniform variation estimate, the readings
extend continuously to the compactification of
Corollary~\ref{cor:entropy}. For indexed states the same
compactification and proof apply with the index retained
at finite stages.

Apply the graph argument of Theorem~\ref{thm:finite}.
At each finite index $h$ depends smoothly on the parameters
in the same local extensions. Each central or limiting
signal uses one parameter in a Lebesgue null set by
\eqref{eq:statistics}. A general geodesic uses at most
seven parameters, still in a null set. For $d=1$ or $7$
and $N=2d$ readings the graphs project to null sets since
their independent coordinates include these state parameters.
This proves injectivity, hence the embedding by compactness.

For digits $m+1,\ldots,2m$ use $1/u_1$ and $x$ as the
parameters for central and limiting signals. Their common
range is covered by $m^n$ intervals of length
$l_n=(m+1)^{-2n}$, by the contraction of each inverse
branch. With one reading the graphs use two state
parameters and one free reading coordinate.
On compact pieces their projections are covered by
$O(m^{2n}/l_n)$ discs of radius $O(l_n)$.
Their total area tends to zero.

Finally for $r=c^2$ the signal is even and analytic in
$-1<c<1$. The odd and even parts of the reading give
its real part and squared modulus, so the argument applies
with just one variable per reading. Each graph now has
only the state parameters as independent coordinates.
In the last covering argument the total projected length
is $O(m^{2n}l_n)$.
\end{proof}

\smallskip
\noindent\emph{Unbounded digits.}
For $\mathcal A_C$ take the closure of
$\big(X,(\mathcal J^{\rm W}(P^i X))_{i\ge0}\big)$
in the product of the one-point compactification and the
sequence space. By uniformity in \eqref{eq:shadow} and
diagonal selection the closure is compact and the boundary
consists of paths in \eqref{eq:graph}. All one-sided paths
occur by Corollary~\ref{cor:paths}, using a typical tail
with ones prepended as in Proposition~\ref{prop:observerreturn}.
Return extends continuously by the shift, with infinite
entropy. Here the flat geometry alone does not determine a
successor.

\subsection{How much curvature is needed for positive entropy?}
\label{sec:peaks}

The minimum oscillation in Corollary~\ref{cor:disk} forces
a periodic tail. We now determine the threshold at which a
single record can support positive entropy. We count
different words of eras that recur arbitrarily late,
allowing a fixed amount of time for the observation.

Write $c(u_1)=\limsup\mathcal C$ along a causal curve of
Theorem~\ref{thm:main}. Let $N_\gamma(L)$ count the distinct
nonempty words that occur infinitely often with duration
at most $L$, measured from the preceding era ending to
the last ending of the word. Use $\Theta,\Xi$, or $T$ on a geodesic.
Put
\[
        h_\gamma=\limsup_{L\to\infty}
                      L^{-1}\log(1+N_\gamma(L)).
\]

\begin{theorem}\label{thm:peakentropy}
Among the admissible parameters the set $\mathcal P$ of
values of $c(u_1)$ is compact of measure zero and Hausdorff
dimension one. For $3/4\le c\le1$,
\begin{equation}\label{eq:entropybound}
   \max_{c(u_1)\le c} h_\gamma
    =\dim_{\rm H}\{u_1:c(u_1)\le c\}
    =\dim_{\rm H}\big(\mathcal P\cap[3/4,c]\big).
\end{equation}
These quantities vanish up to and including
\[
 c_* = A(t_*),\qquad t_*=[0;2,1,1,2,2,2,1,1,\ldots],
\]
where the digit sequence is the fixed point of
$1\mapsto2,\ 2\mapsto211$. Immediately above $c_*$
they are comparable to $1/|\log(c-c_*)|$.
The least upper end attained by a record with no periodic
tail is $c_*$.
For $c(u_1)<1$ the limsup defining $h_\gamma$ is a limit,
positive precisely when the shift on the limiting one-sided
paths of this curve has positive topological entropy.
For almost every $u_1$ one has $N_\gamma(L)\asymp_\gamma e^L$.
\end{theorem}

\begin{proof}
Use the Gauss map $G(x)=\{1/x\}$ on $[0,1]$, $G(0)=0$, and
write
\[
 E=\{x:G^i x\ge x,\ i\ge0\},\qquad
 B_t=\{x:G^i x\ge t,\ i\ge0\}.
\]
We use the description of the bifurcation locus by
Carminati and Tiozzo \cite[Secs.~3 and 4.1, Theorems~1.6
and 1.8]{CT}. The set $E$ is compact, null, with periodic
points dense in it, since the complementary intervals
have purely periodic endpoints in $E$. Its largest
nonisolated point is $t_*$. For $0\le t\le g=(\sqrt5-1)/2$
the function
\[
           D(t)=\dim_{\rm H} B_t=\dim_{\rm H}(E\cap[t,1])
\]
is continuous. It is zero for $t\ge t_*$ and comparable
to $1/|\log(t_*-t)|$ just below $t_*$.

We claim $\mathcal P=A(E)$, with $A$ as in \eqref{eq:height}.
For bounded digits the accumulation set $Y$ of $x_j=1/u_j$ is a compact set of irrationals,
invariant under $G$. Its minimum lies in $E$. Unbounded
digits give the argument zero of $A$. Conversely any positive
element of $E$ is the limit of periodic minima. Starting
each period at its minimum, concatenate increasingly long
whole repetitions of these periods. The digits are uniformly
bounded since the minima stay away from zero. At a join
the new and old periodic continuations agree to lengths
tending to infinity, since their minima converge to the
same irrational. Thus every suffix starting in a block is
within a vanishing error of the corresponding periodic
value by cylinder shrinkage. The liminf is the desired
minimum. This proves the claim by \eqref{eq:height}.
Since $A'$ is nonzero off zero, the last dimension in
\eqref{eq:entropybound} for $c=A(t)$ is $D(t)$. So is the
middle one. For $t>0$ take $1/u_1$ in $B_t$ for the lower
bound. For the upper bound every such orbit eventually
lies in $B_{t-\epsilon}$ for each $0<\epsilon<t$. Use
the countably many smooth inverse branches and continuity
of $D$. At $t=0$ use full measure of the admissible set.

At a nonisolated positive minimum one may concatenate
\emph{distinct} periodic minima above, using at least $n$
repetitions in block $n$. No fixed eventual period $p$
is possible, since comparison over a full period of each
late block and $p$ more digits would force the same periodic
orbit for all those blocks. Conversely, suppose $\min Y$
is isolated in $E$. Choose $j_i$ with $x_{j_i}\to\min Y$
and $j_{i+1}-j_i\to\infty$. Repeat the word from $j_i$
to $j_{i+1}-1$ periodically. Its suffixes through this
block approximate the actual suffixes uniformly because
the two ends agree to increasing prefix lengths. Thus
its periodic minimum tends to $\min Y$. It must eventually
equal $\min Y$, and the first digit position must be the
minimizing phase, since the orbit of this periodic minimum
is finite. The blocks therefore join to give a periodic
tail.

\smallskip
\noindent\emph{Duration of a word.}
Let $I_w$ be the continued fraction cylinder for the word
$w$ in the $x$ coordinate and $q(w)$ the denominator of
$[0;w]$. In all three clocks a block of eras $j+1,\ldots,j+n$
with word $w$ lasts
\begin{equation}\label{eq:wordlength}
  2\log(q_{j+n}/q_j)+O_\gamma(1)
        =2\log q(w)+O_\gamma(1)=-\log |I_w|+O_\gamma(1).
\end{equation}
Use \eqref{eq:denominator}, \eqref{eq:Wdepth} and the proof of
Theorem~\ref{thm:curvaturetime} at era endings. The recurrence
gives $q(w)\le q_{j+n}/q_j\le 2q(w)$. There are $\asymp Q^2$
words with $q(w)\le Q$, since a reduced fraction has at
most two finite expansions and the pairs in $[1,Q]^2$
with a common divisor greater than one number at most
$Q^2\sum_{k\ge2}k^{-2}$. This proves the almost sure
assertion, since every word recurs, and the universal upper
bound $h_\gamma\le1$.

For bounded digits the recurrent words are precisely the
prefixes in $Y$. On any compact forward invariant set $Z$
of irrationals with bounded digits we have
\begin{equation}\label{eq:series}
       \sum_{w\text{ prefix in } Z}|I_w|^d<\infty
                        \qquad(d>\dim_{\rm H}Z).
\end{equation}
Indeed $|I_{wv}|\le4|I_w||I_v|$ by bounded distortion.
Each child in this alphabet has length at least a fixed
fraction of its parent's. Consequently an interval of
length $r$ meets a bounded number of the cylinders in
the alphabet stopped when their lengths first drop below
$r$, by disjointness of interiors. Thus $Z$ has a finite
cylinder cover with $\sum (4|I_w|)^d<1$. Parse any prefix
using this cover repeatedly, leaving a final piece of
bounded length. Summing the geometric series proves
\eqref{eq:series}. Conversely, cylinders stopped at length
$e^{-L}$ cover $Z$ and have lengths comparable to $e^{-L}$.
Their number is at least $e^{dL}$ for large $L$ if
$d<\dim_{\rm H}Z$. With $Z=Y$, shifting $L$ by constants in
\eqref{eq:wordlength} proves that the limit is $\dim_{\rm H}Y$.
This rate is positive precisely for positive entropy of the
shift on $Y$, since $-\log|I_w|$ is comparable to word
length up to bounded errors. By \eqref{eq:shadow} and the
embedding $J$, the limiting path shift is conjugate to this
shift. For $c(u_1)\le A(t)<1$ we have $Y\subset B_t$.

\smallskip
\noindent\emph{Attaining the maximum.}
For completeness we show that one orbit in $B_t$, $t>0$,
has an accumulation set of dimension $D=D(t)$. Write
$r(x)=-2\log x$. Its sum through a prefix of length $n$
differs from $-\log|I_w|$ by at most $\log4$ by distortion.
Give one point per length $n$ cylinder meeting $B_t$
probability proportional to $|I_w|^D$, obtaining $\nu_n$
with normalizing sum $Z_n$. Then
$\liminf n^{-1}\log Z_n\ge0$. Indeed for any $0<d<D$
the corresponding sum at $d$ is eventually at least one
by the dimension bound, and $|I_w|\ge e^{-Cn}$.
For $D=0$ the assertion is immediate.

Let $\mu$ be a limit of $\mu_n=n^{-1}\sum_{i<n}G^i_*\nu_n$,
an invariant probability on $B_t$. Write $H_k$ for entropy
of the first $k$ digits. Subadditivity on blocks of length
$k$ in the $k$ possible offsets, then concavity, give
\[
  H_k(\mu_n)/k\ge H_n(\nu_n)/n-O(k/n)
       =D\int r\,\dd\mu_n+n^{-1}\log Z_n-O(k/n).
\]
Only the two incomplete blocks at the ends of each partition
are lost. Pass first to the subsequence limit, then let
$k\to\infty$. Thus $h_\mu(G)\ge D\int r\,\dd\mu$.
For any invariant probability $\lambda$ with support
$Z\subset B_t$, comparison of its cylinder weights with
the normalized $|I_w|^d$ on $Z$ by the entropy inequality
and \eqref{eq:series} gives
$H_n(\lambda)\le nd\int r\,\dd\lambda+O_d(1)$ for
every $d>\dim_{\rm H}Z$.
Hence equality holds for $\mu$ and its support has dimension
$D$. One may take an ergodic such measure, since the
maximizers of $h_\mu(G)-D\int r\,\dd\mu$ form a compact
face of the invariant probabilities. Indeed the entropy
rate is the infimum of the continuous $H_k/k$ and is
affine, since mixing two distributions costs at most
$\log 2$ in each $H_k$. Take an extreme point. Almost
every orbit for this ergodic measure visits every cylinder
in its support infinitely often, as required.
\end{proof}

\newpage
\section{How far one tidal reading predicts}\label{sec:accuracy}

A single negative crossing predicts the rest of its era by
\eqref{eq:forecast}. Its fractional information can be used
to read many subsequent eras as well. We first remove from
the accuracy estimate the tails at the ends of the analytic
intervals. A frame change can have a large tail while preserving
all three principal rates.

\begin{proposition}\label{prop:accuracy}
Let $m_n=\min(b_n,c_n)$ be $P_2$ at the curvature
collision itself. At its passage, uniformly in the spatial
labels, the intended parameter $u$ satisfies
\begin{equation}\label{eq:fine}
   \left|\Phi^{-1}(S)-u\right|+|S-\Phi(u)|
                     \le C_1\exp(-c_1 m_n).
\end{equation}
Throughout era $j\ge3$ we have
$m_n\gtrsim\sqrt{R_{j-2}R_{j-1}}$.
It is $R_j^{1+o(1)}$ under \eqref{eq:digits}, and
$\gtrsim R_j$ uniformly on a fixed finite alphabet.
\end{proposition}

\begin{proof}
At the first collision of the era,
$b\asymp R_{j-1}$ and $c\asymp R_{j-1}u_j/u_{j-1}$
by \eqref{eq:past}. Use monotonicity of $P_2$,
\eqref{eq:R} and \eqref{eq:subpower}.

We work at fixed spatial labels. The following correction
of the velocity removes the curvature force even when a
change of frame takes place. Put
\[
  p=-2U_{11},\quad c=c_{\rm B},\quad a_0=\sqrt{p^2+c^2},
       \qquad B_0=\nu(T(U)-U).
\]
In the core $|t|\le1$ of a curvature pulse and up to the
negative crossing, $1/|c|$ grows at most quasipolynomially by
\eqref{eq:time}, \eqref{eq:twoevents} and Lemma~\ref{lem:curv}.
Thus $U_{12},U_{13}=\mathcal F$ by \eqref{eq:frameode},
giving $p'=\nu c^2+\mathcal F$ and $a_0'=\mathcal F$.
Both matrices
\[
                 V^\pm=U+(p\mp a_0)Z_0/2
\]
satisfy
\begin{equation}\label{eq:rotation}
                 V'=[B_0,V]+\mathcal F ,
\end{equation}
since $[B_0,Z_0]=\mathcal F$ there.

Outside the cores let $r=2|U e_1|$, using the first coordinate
vector, and put
\[
           V=U-\frac{p c^2 Z_0}{2r(r+\sqrt{r^2+c^2})}.
\]
The reciprocal of $r$ grows at most quasipolynomially. In a
curvature window use $|p|$ and $|\tanh t|\ge\tanh 1$.
Elsewhere use the least eigenvalue modulus of $U$ from
Lemma~\ref{lem:curv}. This matrix also satisfies
\eqref{eq:rotation}. Indeed if $|c|\le e^{-\epsilon P_2}$
the correction and its derivative are $\mathcal F$, using
$c'=-\nu pc+\mathcal F$. Otherwise, taking $\epsilon>0$
small, the products in \eqref{eq:frameode} give
$U_{12},U_{13}=\mathcal F$ including one derivative.
Hence $r=|p|+\mathcal F$, and the corrected matrix agrees
to this accuracy with $V^+$ for $p>0$, $V^-$ for $p<0$,
also in first derivative. In particular it joins $V^-$ at
$t=-1$ and $V^+$ at $t=1$ up to $\mathcal F$.

At $t=0$ let $v_n^{\rm in}$ consist of the first diagonal
entry of $V^-$ and its two lower block eigenvalues in
decreasing order. This gives \eqref{eq:big} up to
$\mathcal E$ by the coarse comparison. The corresponding
triple for $V^+$ is exactly $s_Z v_n^{\rm in}$, since its
first entry changes from $a_0/2$ to $-a_0/2$ and the
other two increase by $a_0$. The off-block entries are
$\mathcal F$. Orthogonal transport removes the commutator
in \eqref{eq:rotation}, so the ordered eigenvalues vary
by at most the integral of the error. Thus for the
permutation $P_n^*$ in the rule following \eqref{eq:big},
\begin{equation}\label{eq:improvedmap}
                v_{n+1}^{\rm in}=P_n^*s_Z v_n^{\rm in}+e_n,
                         \qquad |e_n|\le C e^{-c_1m_n}.
\end{equation}
Here $P_2\asymp m_n$ throughout the $n$th curvature
window, and the tail of $\mathcal F$ integrates to the
same order. The matching is unambiguous by the coarse
comparison and separation of the prescribed velocities.

The intended triples solve \eqref{eq:improvedmap} exactly.
Any product of successive inverse maps takes the last
basis \eqref{eq:nullpair} to the first in the respective
labelled orders. Its norm is polynomial in the last radius.
The terminal discrepancy $\mathcal E$ therefore vanishes
after transport from infinity. The sum of transported
errors $e_l$, $l\ge n$, is still $O(e^{-c_2m_n})$.
Keep half of each exponential using $m_l\ge m_n$ and
sum the rest over dyadic radii as in \eqref{eq:iterate}.
This improves the estimate on $v_n^{\rm in}$ itself.

At the negative crossing apply \eqref{eq:rotation} to
$V^-$ from the centre. Thus $p^2+c^2=a^2$ and the
eigenvalues of the lower block of $U-pI/2$ are
$-au/2,-a/(2u)$ up to the improved errors, where $a=2u/R$.
In an oriented base diagonalizing this block the Weyl eigenvalues
are therefore \eqref{eq:weyleig} to the same accuracy,
allowing quasipolynomial factors. Indeed one can first project
$(p,c)$ radially to the circle of radius $a$, at polynomial
cost. Then use the single bracket formula and the
separation of the model eigenvalues in the proof of
Theorem~\ref{thm:localclock} to perturb the characteristic
roots. At this phase $W_2$ has strictly smallest modulus
by the earlier comparison at \eqref{eq:twoevents}, with
a margin of at least $\exp(-(\log\rho)^b)$ for some $b$. The two larger moduli of the
actual eigenvalues agree by Lemma~\ref{lem:inverse}.
On the model circle $|W_3/W_2|=u$ at \emph{every} phase,
and $1/|W_2|$ is quasipolynomially bounded.
This proves \eqref{eq:fine}, using also the derivative of
$\Phi$ and the bound for $1/(u-1)$.
\end{proof}

The size in this error bound is itself observable. At the
passage after $k$ subtractions in era $j\ge3$ put
\[
        r_n=\Phi^{-1}(S)\left(k+q_{j-2}/q_{j-1}\right).
\]
Then for every fixed $I_*>0$,
\begin{equation}\label{eq:precision}
    \frac{\min(1,r_n)}{1+r_n}\log(|\mathcal I|/I_*)
                   =(4a_\gamma+o(1))m_n .
\end{equation}
Indeed $\xi_j=(1+o(1))q_{j-2}/q_{j-1}$ by
\eqref{eq:dualdenom}. Thus
$r_n=(1+o(1))u\xi=(1+o(1))c_n/b_n$, and the logarithm
is $(4a_\gamma+o(1))(b_n+c_n)$ by \eqref{eq:leadingdepth}.

\subsection{The number of predictable eras}

Suppose one measures $S$ at the first passage of era $j$.
An absolute error bound applies to the real reading there.
The next result counts the digits common to an entire
interval of possible parameters. It uses no later readings
to make the prediction.

\begin{theorem}\label{thm:prediction}
Assume \eqref{eq:digits}. Let $B_j$ be precision in natural
logarithmic units, with
\[
                 c_0\log R_j\le B_j\le R_j^{1-\epsilon}
\]
for fixed $c_0>0$ and $0<\epsilon<1$. Write $s_j^*$ for a real
measurement differing from the first negative reading by
at most $e^{-B_j}$. Take all irrational $v>1$ satisfying
\begin{equation}\label{eq:measurement}
                   |\Phi(v)-s_j^*|\le 2e^{-B_j}.
\end{equation}
For large $j$ these include $u_j$. Let $l_j$ be the length
of their longest common continued fraction prefix.
These are the actual next $l_j$ era lengths starting at
$j$. In the clock $T=\log\log(1/\tau)$ the interval from
the measurement to the end of the last predicted era
has length $B_j+o(B_j)$. For almost every parameter
\begin{equation}\label{eq:horizon}
                          l_j\sim\frac{6\log 2}{\pi^2}B_j .
\end{equation}
For example one can use
$B_j=(\log(|\mathcal I|/I_*))^\eta$ at the same passage,
for fixed $I_*>0$ and $0<\eta<1$. Even with the larger
absolute error $(\log(|\mathcal I|/I_*))^{-b}$, $b>0$,
one has $l_j/j\to b$ for almost every parameter.
For bounded digits the clock assertion and the prefix
rule hold up to $B_j=cR_j$ for a sufficiently small fixed
$c>0$, with $l_j$ comparable to $B_j$.
\end{theorem}

\begin{proof}
By \eqref{eq:fine} the error of the model reading is
$o(e^{-B_j})$. This also holds in the bounded case after
choosing $c$. Since $u_j,(u_j-1)^{-1}\le R_j^{o(1)}$,
both $|\Phi'(v)|$ and its reciprocal are bounded by
$R_j^{o(1)}$ for $|v-u_j|\le(u_j-1)/2$.
Thus \eqref{eq:measurement} cuts out an interval about
$u_j$ with both one-sided lengths $\exp(-B_j+o(B_j))$.

Let $Q_r$ be the denominator of $[d_j;\ldots,d_{j+r-1}]$.
This cylinder has length at most $Q_r^{-2}$ and the distance
from $u_j$ to either endpoint is at least
\[
                \frac{1}{4Q_r^2 u_{j+r}u_{j+r+1}} .
\]
Indeed the variable $1/u_{j+r}$ is at least
$1/(u_{j+r}u_{j+r+1})$ from either endpoint of $(0,1)$,
and the inverse branch has derivative of modulus at least
$1/(4Q_r^2)$. These estimates first give $l_j\ge1$.
Writing $l=l_j$, containment in the cylinder of length
$l$ and failure of containment for $l+1$ give
\[
   2\log Q_l\le B_j+o(B_j),\qquad
   B_j\le 2\log Q_{l+1}+\log(4u_{j+l+1}u_{j+l+2})+o(B_j).
\]
By \eqref{eq:R}, applied also from era $j$,
\[
         \log R_{j+l-1}=\log R_j+2\log Q_l+O(1)=O(B_j).
\]
Consequently all the extra logarithms on the right, including
$\log(Q_{l+1}/Q_l)$, are $o(B_j)$ by \eqref{eq:digits}.
Thus $2\log Q_l=B_j+o(B_j)$. The clock at the first
passage is $\log R_j+O_\gamma(1+\log u_j)$, by
\eqref{eq:taulaw}, \eqref{eq:leadingdepth}, $R_j/u_j^2\le b+c\le R_j$ and
the window bounds. The clock at the final predicted
ending is $\log R_{j+l-1}+O_\gamma(1)$ by
\eqref{eq:denominator}. This proves the clock assertion.
The same depth bounds give the stated example of precision.

For almost every parameter $\log R_n\sim
n\pi^2/(6\log 2)$ by Section~\ref{sec:gauss}. Both $j$
and $j+l-1$ are then $O(B_j)$, so subtraction proves
\eqref{eq:horizon}. For the larger error use
$B_j=b\log\log(|\mathcal I|/I_*)\sim b\log R_j$.
For bounded digits use the Fibonacci
lower bound and the exponential upper bound for $Q_l$.
\end{proof}

\section{The longest remaining proper time}\label{sec:longest}

The lapse used to construct the solution depends on the
prescription. Cosmological time \cite{AGH} supplies a
geometrically specified clock. Here its level sets are analytic
and select a unique freely falling observer at each point.
In this and the next section we work inside a fixed
smaller box. We may increase $R_1$ so the entire past of each
event under consideration stays in the domain of the estimates,
starting with the marked initial slice.

\begin{theorem}\label{thm:cosmic}
Let $T_{\rm c}(p)$ be the supremum of the lengths of past
causal curves from $p$ in the development. It is finite and
analytic on the inner region, with past unit timelike gradient
$n_{\rm c}=\nabla T_{\rm c}$. The geodesic tangent to $n_{\rm c}$ uniquely
realizes the supremum, up to parametrization. In the charts of
Proposition~\ref{prop:limits} the rescaled $n_{\rm c}$ converges
smoothly to the unit normal of the limiting slices. The same
limits hold with $(-\operatorname{div}n_{\rm c})^2$ as the metric
multiplier at the centre.
\end{theorem}

\subsection{The limiting spatial momentum}

Write $\pi_i=\gamma_{ij}\dd\mathbf y^j/\dd\lambda$ along a
geodesic, taking $\lambda$ to be proper time for timelike curves.
Let $m=1$ for timelike and $m=0$ for null geodesics. Define
\[
 E=N\frac{\dd s}{\dd\lambda}
       =\sqrt{m^2+\gamma^{-1}(\pi,\pi)},\qquad
 A=e^{2L}\gamma^{-1},\qquad e_0=N^{-1}\partial_s .
\]
In this section $A$ denotes the rescaled inverse spatial
metric. The geodesic Hamiltonian with independent variable $s$
is
\[
   \mathcal H=NE
      =\left(m^2N^2+\sum_{i=1}^3\big(\pi(N e_i)\big)^2\right)^{1/2},
\]
where $e_i$ are the real orthonormal frame fields dual to
$\Omega$. Indeed the spacetime momentum conjugate to $s$ is
$-NE$ by the mass shell equation. Thus
$\mathbf y'=\partial_\pi\mathcal H,\ \pi'=-\partial_{\mathbf y}\mathcal H$.
Differentiating the Euclidean norm displayed above gives
\begin{equation}\label{eq:freeze}
    |\pi'|\le C m (1+s)^p e^{-\Lambda}
                         +C e^{-c P_2}|\pi|,\qquad \Lambda=-L ,
\end{equation}
for a fixed $p>0$. Here $\partial\log N$ is polynomially bounded,
and the coordinate coefficients of $N e_i$ and their derivatives
are exponentially small by Lemma~\ref{lem:frameode}.
This estimate does not divide by the smallest principal scale.

It follows by integration that $\pi$ has a finite limit
$\pi_\infty$, with error $\mathcal F$ on each geodesic.
It is nonzero on every null geodesic by the relative estimate
in \eqref{eq:freeze}. If $\pi_\infty=0$, then
\begin{equation}\label{eq:normaldecay}
                  |\pi|\le C'(1+s)^{p+1}e^{-\Lambda}.
\end{equation}
Indeed $s\Lambda'\to\infty$ by \eqref{eq:sums},
\eqref{eq:radial}, \eqref{eq:volume} and \eqref{eq:cone}.
Integrate \eqref{eq:freeze} from infinity and absorb the
term multiplying $\sup_{t\ge s}|\pi(t)|$. For any fixed
$a\ge0$, once $v\Lambda'(v)\ge a+2$ for $v\ge s$,
\begin{equation}\label{eq:kernel}
 \int_s^\infty e^{\Lambda(s)-\Lambda(t)}t^a\,\dd t
         \le\int_s^\infty (s/t)^{a+2}t^a\,\dd t=s^{a+1}.
\end{equation}

\subsection{The congruence with zero limiting momentum}

\begin{proof}[Proof of Theorem~\ref{thm:cosmic}]
We first construct exactly the geodesics with $\pi_\infty=0$.
On timelike geodesics put $\varpi=e^{-L}\pi$, so $E=(1+A(\varpi,\varpi))^{1/2}$.
Rewrite Hamilton's equations as
\begin{align}
 \mathbf y'&=F_1=\nu A \varpi/E, \nonumber\\
 \varpi'&=b_{\rm v} \varpi+f_0+F_2,\qquad
       b_{\rm v}=-\partial_s L,\qquad f_0=-\nu\partial\log N ,
       \label{eq:comoving}\\
 F_2&=-(\partial L\cdot F_1)\varpi
   -\nu\left[(E^{-1}-1)\partial L+(E-1)\partial\log\nu
                          +\frac{(\partial A)(\varpi,\varpi)}{2E}\right].\nonumber
\end{align}
Here $\partial$ is spatial differentiation and $F_1,F_2$ denote
the displayed right hand sides. In differentiating $\mathcal H$
at fixed $\pi$ one uses
$\partial \varpi=-\varpi\,\partial L$.

On a fixed inner complex disc $s\operatorname{Re} b_{\rm v}
\gtrsim\mathfrak r^{20}$. In fact
use \eqref{eq:sums}, \eqref{eq:radial}, \eqref{eq:volume}
and $|\nu-1|<1/4$ on free lines and frame windows.
On curvature windows use the same trace formula in the
strip with $\nu=1+O(e^{-\rho^2})$.
Enlarge $p$ in \eqref{eq:freeze} so that $f_0,b_{\rm v}$ and
their first spatial derivatives are bounded by $C s^p$.
For any fixed $D$ and $|\varpi|\le 2s^D$, $F_1,F_2$ and their first
derivatives in $\mathbf y,\varpi$ have bounds
$C_D e^{-c\mathfrak r^{20}}$, by \eqref{eq:cone} and a spatial margin.
The square root uses the branch near one.

For an endpoint label $Y$ on a smaller disc solve
\begin{align*}
 \mathbf y(s)&=Y-\int_s^\infty F_1(t,\mathbf y(t),\varpi(t))\,\dd t,\\
 \varpi(s)&=-\int_s^\infty \exp\left(-\int_s^t
                     b_{\rm v}(v,\mathbf y(v))\,\dd v\right)
                    (f_0+F_2)(t,\mathbf y(t),\varpi(t))\,\dd t .
\end{align*}
These equations are a contraction on the closed set of
continuous pairs with $\sup|\mathbf y-Y|$ less than or equal
to a fixed small margin and $\sup s^{-D}|\varpi|\le1$, with the
sum of the two supremum norms on differences, for $D>2p+3$.
In fact the first integral and its Lipschitz constant are
exponentially small, allowing a factor $t^D$. For the second,
\eqref{eq:kernel} gives a bound $C s^{p+1}$. Varying the
exponential along the line between two paths costs at most
$Ct^{p+1}\sup|\Delta\mathbf y|$ times the same kernel. Thus
after division by $s^D$ this term has Lipschitz bound
$C s^{2p+2-D}$. Variation of $f_0$ gives
$C s^{p+1-D}$, and that of $F_2$ costs an exponentially small
amount. All these estimates hold from the initial slice
by increasing $R_1$.

Iteration gives holomorphic dependence on $Y$. The maps
$Y\mapsto\mathbf y(s,Y)$ and their first derivatives differ
from the identity and its derivative by
$\mathcal E$ on a smaller disc. They have holomorphic
inverses on a common inner disc by contraction. The solutions
are locally analytic in $s,Y$ by the analytic differential
equations with analytic data at each finite time. Conversely
\eqref{eq:normaldecay} makes any geodesic with zero limiting
momentum satisfy the two integral equations for its limiting
label on a late half line. Uniqueness there and then ordinary
geodesic uniqueness identify it with the constructed curve.
The fixed margins and the uniform displacement bound ensure
that these inverses and comparisons include all the curves
from the smaller initial cube.

Along this congruence define a function by
\[
  T_{\rm c}(s,\mathbf y(s,Y))=
        \int_s^\infty \frac{N(t,\mathbf y(t,Y))}
                            {E(t,Y)}\,\dd t .
\]
It is analytic by the holomorphic integral in $Y$, local time
analyticity of the integrand and the inverse just constructed.
It tends to zero uniformly. The first variation of proper time
on a finite segment has endpoint terms $-\pi\cdot\delta\mathbf y$
at its upper end and $\pi\cdot\delta\mathbf y$ at its lower end
for fixed endpoint times. The upper term tends to zero by
\eqref{eq:normaldecay} and the uniform label derivative bound.
Consequently
\[
        \partial T_{\rm c}=\pi,\qquad
        \partial_s T_{\rm c}=-N/E-\pi\cdot F_1=-NE .
\]
In particular $\nabla T_{\rm c}$ is the past unit tangent
field of the congruence. By the reverse Cauchy--Schwarz
inequality the decrease of $T_{\rm c}$ along any past causal
curve bounds its length from above. Equality up to the end
requires following this tangent field almost everywhere.
This proves the maximizing assertion and characterizes its
observers by $\pi_\infty=0$.

Finally in the orthonormal frame $(e_0,e_i)$ the components
of $n_{\rm c}-e_0$ are $E-1$ and $\varpi(e^L e_i)$. They and every fixed
derivative in the original coordinates are
$\mathcal F$. Indeed $\varpi$ and its spatial derivatives
are polynomially bounded by construction. Time derivatives
follow by \eqref{eq:comoving} and the inverse label map,
using Lemma~\ref{lem:frameode}. In the rescaled charts the
orthonormal frame for the rescaled metric converges smoothly
on the chosen subsequence as in \eqref{eq:limitode}. Changing
derivatives to these coordinates costs at most polynomial
factors on the components. This proves the asserted agreement
of unit fields in the limit, in particular
$\operatorname{div} n_{\rm c}/\tr K\to1$ since
$\operatorname{div}e_0=\tr K$. The change in metric multiplier
therefore gives the same limits.
\end{proof}

\subsection{Geometry in the proper time foliation}

Let $k=-\operatorname{div}n_{\rm c}$, which is positive
throughout the inner region for large $R_1$. Then
\begin{equation}\label{eq:properheight}
                   1-o(1)\le k T_{\rm c}\le 3 .
\end{equation}
In fact the vacuum Raychaudhuri equation gives
$n_{\rm c} k=\tr(K_{\rm c}^2)$, where $K_{\rm c}$ is the
shape operator of the levels of $T_{\rm c}$ in our sign
convention. One can also obtain this by commuting derivatives
in $n_{\rm c}\operatorname{div}n_{\rm c}$ and using the
geodesic equation. Here $\tr(K_{\rm c}^2)$ is at least $k^2/3$ and
at most $(1+o(1))k^2$, by Theorem~\ref{thm:cosmic} and
the normalized Gauss constraint in \eqref{eq:frameode}.
Integrate the bounds on $n_{\rm c}(1/k)$ to the singularity,
where $1/k$ tends to zero.

In any converging charts of Proposition~\ref{prop:limits},
with $p$ denoting the centre, we consequently have smooth
convergence on compact sets
\[
         k(p) T_{\rm c}\ \longrightarrow\
                   \int_\sigma^\infty e^{L_0(v)}\,\dd v ,
\]
where $e^{L_0}$ is the limiting lapse. Indeed the values
at the centre are bounded by \eqref{eq:properheight}, and
the gradients converge by Theorem~\ref{thm:cosmic}.
Any limiting function has derivative $-e^{L_0}$ in $\sigma$
and zero spatial derivatives. Its value is at most three
times the reciprocal of the negative divergence of the
limiting unit normal. This reciprocal tends to zero as
$\sigma\to\infty$ in both \eqref{eq:kasnerlimit} and
\eqref{eq:taublimit}, fixing the additive constant.

The peak criterion \eqref{eq:peak} also holds on the levels
of $T_{\rm c}$ with $H=k/3$, by the scaled covariant
derivative argument at the end of the proof of
Theorem~\ref{thm:localclock}. In particular the entire record is determined
on each maximizing geodesic by $k$ as a function of remaining
proper time alone. Indeed the Gauss and Raychaudhuri equations
give $\mathcal C=\tfrac32(1+n_{\rm c}(1/k))$ on these slices,
so Corollary~\ref{cor:realrecord} applies with $h=\log(k/k_*)$.
The same comparison allows the replacement of $\mathcal J^{\rm W}_p$ by
$\mathcal J^{\rm nor}_p$, defined from the curvature and
unit normal of $(k(p)^2\mathbf g,n_{\rm c}/k(p))$, in
Theorem~\ref{thm:circle} and Corollary~\ref{cor:paths}.
Indeed their distance tends to zero on every converging
subsequence of the normal charts.

For the maximizing congruence the pairs
$(1/k(p),\mathcal J^{\rm nor}_p)$ alone give a compact
return on taking the closure for a fixed finite alphabet.
At positive scale undo the rescaling. The normal jet
specifies the geodesic and the curvature and normal jets
give all transported derivatives along it, including those
of the divergence. Analyticity determines the next state.
The compactness argument at fixed index in
Proposition~\ref{prop:observerreturn} applies since
$n_{\rm c}$ depends continuously on the string in every
fixed derivative on compact sets. This follows by dominated
convergence in the uniformly contractive integral iteration
above on a common late half line, Cauchy's inequality,
\eqref{eq:comoving} and finite-time dependence. At zero
scale the proof of Corollary~\ref{cor:entropy} gives the
same conjugacy and entropy $\log m$.

Along any geodesic write
$E_{\rm c}=-\mathbf g(n_{\rm c},\dd\gamma/\dd\lambda)$.
Since $E_{\rm c}/E\to1$ uniformly by the component bounds
above, \eqref{eq:properheight} and \eqref{eq:affineruler}
give
\begin{equation}\label{eq:redshift}
           c_1 T_{\rm c}\le E_{\rm c}\tau\le C_1 T_{\rm c}
\end{equation}
with uniform positive constants, including for null geodesics.

\subsection{Which direction controls the energy?}

Use the depths $P,M$ from Lemma~\ref{lem:radial} and the
constant $a_\gamma$ in \eqref{eq:Wdepth}. Let $\delta_\gamma=0$
for the geodesics of longest remaining time and
$\delta_\gamma=1$ for every other causal geodesic, including
the null ones.

\begin{proposition}\label{prop:tilt}
Throughout the approach to the singularity,
\begin{equation}\label{eq:clockdepth}
 \begin{pmatrix}\Lambda\\ \log E_{\rm c}\\ \log(1/\tau)\end{pmatrix}
   =a_\gamma
     \begin{pmatrix}P\\ \delta_\gamma M\\ P+\delta_\gamma M\end{pmatrix}
                           +O_\gamma(P\mathfrak r^{-10}).
\end{equation}
Under \eqref{eq:digits} the error is $O_\gamma(R_j^{o(1)})$.
In particular every timelike geodesic other than the unique
maximizer from its starting point satisfies $E_{\rm c}\to\infty$.
\end{proposition}

\begin{proof}
The first estimate follows from \eqref{eq:leadingdepth} and
the displacement tail. For a maximizing geodesic $E_{\rm c}=1$.
Otherwise express the nonzero covector $\pi_\infty$ in
the limiting coframe at the limiting label,
\[
              (\pi^*_1,\pi^*_2,\pi^*_3)^t=C_\infty^{-t}\pi_\infty .
\]
On gaps the last component of $C^{-t}\pi$ equals
\begin{equation}\label{eq:lastprojection}
           \pi^*_3-\bar w \pi^*_2+(\bar w\bar q-\bar f)\pi^*_1+\mathcal E ,
\end{equation}
with bars evaluated at the limiting label.
By \eqref{eq:signs} the three multipliers are positive
and comparable to $1,|w^0|,(w^0)^2$, respectively.
Since $w^0\to0$ with $1/|w^0|$ quasipolynomially bounded,
the first nonzero term fixes the sign and bounds the
modulus below by $\exp(-(\log\rho)^b)$ for some $b$, even
when the limiting component vanishes. Thus
\[
                 E^2=m^2+\sum_i e^{-2\ell_i}(C^{-t}\pi)_i^2
\]
gives $\log E=-\ell_3+O_\gamma((\log\rho)^b)$ in gaps.
On a window $\log E$ varies by $O(P\mathfrak r^{-15})$
by \eqref{eq:geo}, since $E=N\,\dd s/\dd\lambda$.
The same applies to $M$ by \eqref{eq:radial}. Their changes
are $O(R_j^{o(1)})$ in the regime of
\eqref{eq:subpower}. Use \eqref{eq:leadingdepth} again and
$E_{\rm c}/E\to1$ for the second assertion, then
\eqref{eq:trueclock} for the third. Finally $M\ge P/3$.
\end{proof}

\subsection{Spatial endpoints as canonical coordinates}

A position at the singular end and a limiting covector
play the role of Cauchy data for a geodesic. A difficulty
is that the norm in the Hamiltonian may have a very large
second derivative near a vanishing component of momentum.

\begin{proposition}\label{prop:endpoint}
For either mass the map
\begin{equation}\label{eq:scattering}
       (\mathbf y,\pi)\text{ on a regular slice}
                \ \longmapsto\ (\mathbf y_\infty,\pi_\infty)
\end{equation}
is continuous and injective in the interior region. Over
each point of a smaller box every covector occurs, excluding
zero for null geodesics. At every nonzero limiting covector
the map is differentiable with symplectic differential.

On the open set $\pi^*_3\ne0$ it is a smooth
symplectic embedding and the finite time maps converge
to it in every smooth norm on compact subsets. This
convergence is locally uniform also in the families of
Lemma~\ref{lem:curveextension}. The omitted set has zero
canonical volume.
\end{proposition}

\begin{proof}
Use the same spatial margins as in Theorem~\ref{thm:cosmic}.
Continuity follows from \eqref{eq:cone}, \eqref{eq:freeze}
and finite-time dependence. To prescribe a final pair,
use it as terminal data on slices tending to infinity and
propagate back. The same integrable bounds keep the
positions in the domain and the momenta in a compact
set, away from zero in the null case. A subsequential
limit on the regular slice has the prescribed terminal
data by the uniform tail bounds. For zero final momentum
uniqueness was proved in Theorem~\ref{thm:cosmic}.

We use the following estimate for a norm $H=|Q|>0$ in
phase variables $Z$. Write $B=\partial_Z Q$ and let $l$
bound $|\partial_Z^2 Q|$ on the segment from $Z$ to $Z'$.
Then, using Euclidean norms,
\begin{equation}\label{eq:normderivative}
 |\nabla H(Z')-\nabla H(Z)|
 \le 4|Z'-Z|\left(l+\frac{|B(Z)|^2}{H(Z)}\right).
\end{equation}
Indeed $\nabla H=B^t Q/H$. For $d=|Z'-Z|$ the variation
of $B$ costs at most $ld$. If $|B(Z)|\le ld$ bound the
change of unit vector by two. Otherwise
$|Q(Z')-Q(Z)|\le 3|B(Z)|d/2$ and the change of unit
vector is at most twice this divided by $H(Z)$.

Apply this to $\mathcal H$ with
$Q=(mN,(\pi(N e_i))_i)$ and put $D=e^{L-\ell_3}$.
Along each geodesic with $\pi_\infty\ne0$ we claim
\begin{equation}\label{eq:normlower}
               \mathcal H\ge D\exp(-o(P_2)).
\end{equation}
On gaps the last component of $C^{-t}\pi$ has a fixed
sign and quasipolynomially bounded reciprocal by
\eqref{eq:lastprojection}, since $\bar w<0$. On single windows,
up to $\mathcal E$, keep position and covector at
their limiting values in this component. A $Z$ pulse
preserves it, as does a $Y$ pulse since $\Delta f=w\Delta q$.
On an $X$ pulse it interpolates linearly in $w$ between
the endpoint values, with $w$ monotone by \eqref{eq:integral}.
Thus the same bound holds. On a multiple window keep the
label and covector at their current values and use the
bound at entry. This is allowed since both are within
$\mathcal E$ of their limits. The coframe equation changes
$|\Omega^{-t}\pi|$ for a fixed covector by factors at most
$\exp(C\int\|U\|\dd s)$ in either direction, and likewise
for $e^{\ell_3}$. The integral is $O(\rho\,\mathfrak r^{-15})$
by the window length and \eqref{eq:volume}, and $P_2\asymp\rho$
there. This proves \eqref{eq:normlower}.

On a compact phase box about the limiting pair, $Q$ and
all its fixed derivatives are bounded at each point by
$D\exp(o(P_2))$, by \eqref{eq:frame} and the proof of
Lemma~\ref{lem:frameode}. Since $D\lesssim e^{-cP_2}$, the
coefficient on the right of \eqref{eq:normderivative} is
integrable with $Z$ on our geodesic and $Z'$ arbitrary
in the box. Backward Gronwall gives uniqueness from the
limiting pair. Forward Gronwall bounds the separation
of nearby solutions by a constant times their initial
separation, uniformly in time. The differential of the
finite time map therefore converges and is the differential
of the limit. Indeed after time $s$ the change of every
difference quotient is bounded by a constant times the
tail integral of the same coefficient. The differential
is symplectic by passage to the limit.

For $|(C_\infty^{-t}\pi)_3|\ge c_0>0$ and bounded momenta the lower
bound \eqref{eq:normlower} holds uniformly on the box
at late times, since $C-C_\infty=o(1)$ on gaps and single windows. Now all fixed derivatives of the Hamiltonian
are bounded by $D\exp(o(P_2))$ by homogeneity. The
variational equations give smooth convergence by
induction on derivative order, locally uniformly as
asserted. Here $C_\infty$ varies continuously by
Lemma~\ref{lem:frameatend} and the uniform tail bound
\eqref{eq:speedsum}, using Section~\ref{sec:ordering} at
changes of order. Finally on any compact set the symplectic maps
to late slices send the omitted set into slabs
$|(C_\infty^{-t}\pi)_3|\le C\exp(-c P_2)$ of vanishing
volume by \eqref{eq:freeze} and the displacement estimate. Exhaust by compact sets.
\end{proof}

\subsection{Collapse of Jacobi volumes}\label{sec:strength}

How much does a freely falling body contract? The answer
is governed by $P_2$, the sum of the two least depths.
This quantity also controls the remaining optical distance.
It can be much smaller than the total depth $P$.

\begin{theorem}\label{thm:strong}
Along every timelike geodesic of Theorem~\ref{thm:main}
let $V_J$ be the volume of any three Jacobi fields
orthogonal to the tangent. On a null geodesic take the area of any
two Jacobi fields on the screen. With no restriction on
twist we have, for some $c,C>0$ and all sufficiently late times,
\begin{equation}\label{eq:collapse}
        V_J\le e^{-cP_2},\qquad
        V_J\ge e^{-C P_2}\quad\text{for an open dense set of Jacobi data}.
\end{equation}
In particular the singularity is strong in the sense of
Tipler \cite{Tipler}.

If $\pi_\infty\ne0$ then $V_J/(e^L E)$ has a finite
limit, positive on an open dense set. For these data
\begin{equation}\label{eq:jacobilaw}
    \frac{\log V_J}{\log\tau}
      =\frac{\log|\mathcal I|}{2\log(1/\tau)}-1+o(1).
\end{equation}
\end{theorem}

\begin{proof}
We first record a two-sided frame estimate, in the
coordinate norm of the spatial labels,
\begin{equation}\label{eq:areaframe}
          e^{-C P_2}\le e^{L-\ell_3}
                   \le \max_i |e^L e_i|\le e^{-c P_2}.
\end{equation}
The last two inequalities follow from the $x$ component
of $e_3$ and Lemma~\ref{lem:frameode}. For the first,
$-(\ell_1+\ell_2)\asymp P_2$ on gaps by the comparison of
$Y,Z$ depths preceding \eqref{eq:depthscale}. On a single
$Y$ or $Z$ window both sums of the first two logarithms,
ideal and actual, are affine in $s$ up to $\mathcal E$ at
fixed spatial label, by \eqref{eq:exactpulse} since the
first two entries of the raised root sum to zero. Compare
at the ends. In all remaining windows $P_2\asymp P$ since
the two deepest axes meet. Use \eqref{eq:leadingdepth}.

\smallskip
\noindent\emph{Nonzero limiting momentum.}
Let $\pi_\infty\ne0$. Realize the fields by varying
initial position and momentum on a regular slice at fixed
mass, allowing a change of affine origin. Indeed their
covariant derivatives along the geodesic are orthogonal
to the tangent, precisely the infinitesimal mass constraint.
At fixed $s$ let $Y_i$ be the resulting spatial variations.
They differ from the original Jacobi fields by multiples
of the tangent. They converge in coordinates by the proof
of Proposition~\ref{prop:endpoint}.

In the timelike case projecting the $Y_i$ perpendicular
to the tangent gives the original fields. Their Gram
matrix is that of the $Y_i$ in $\gamma+\pi\otimes\pi$,
so
\[
               V_J=\alpha e^L E\,|\det(Y_1,Y_2,Y_3)|.
\]
In the null case $\pi(Y_i)=0$ and we can use the spatial
representatives $Y_i$ in the screen $\dot\gamma^\perp/
\mathbb R\dot\gamma$. Write
$Y_1\times Y_2=c\pi$ in coordinates. Then $V_J=\alpha e^L E|c|$
by the minor formula for $\gamma^{-1}$, and $c$ converges
since $\pi_\infty\ne0$. The density $\alpha$ tends to its
positive value at the limiting label. In either case the limiting
spatial variations can span the required space. Indeed
the limiting phase differential is onto, and for null
variations the condition $\pi(Y_i)=0$ can be imposed at
infinity since this pairing is constant by the mass
constraint. For timelike variations choose the affine
origins to give orthogonality. Nonvanishing of the limiting
determinant or area is thus open and dense, by multilinearity.

Finally $e^L E$ has the upper bound in \eqref{eq:collapse}
by \eqref{eq:freeze}, \eqref{eq:areaframe} and
$-L\asymp P$, and the lower bound by \eqref{eq:normlower}.
For a positive limiting ratio use \eqref{eq:trueclock}
and $\log|\mathcal I|=4\Lambda+o(\Lambda)$ to obtain
\eqref{eq:jacobilaw}.

\smallskip
\noindent\emph{Zero limiting momentum.}
Here spatial variations need not be bounded. In a parallel
orthonormal frame perpendicular to the tangent, take the
Jacobi matrix $J_0$ of Theorem~\ref{thm:cosmic} obtained
by varying the limiting label at fixed $T_{\rm c}$.
Then $\dot J_0 J_0^{-1}=K_{\rm c}$ is symmetric, with
a dot denoting the derivative in proper time $\lambda$
towards the past. Write $F=J_0^{-1}$. By reduction of order
every Jacobi matrix is
\[
    J=J_0(A+S_J B),\qquad
        S_J=\int_{\lambda_0}^\lambda F F^t\,\dd\lambda'
\]
with arbitrary constant matrices $A,B$, as is seen by
substitution. The matrices $Q=(I+S_J)^{-1}$ decrease to
a limit in the order of quadratic forms. Thus
\[
       \frac{|\det J|}{|\det J_0|\det(I+S_J)}
                        =|\det(Q A+(I-Q) B)|
\]
has a finite limit, generically positive since $A=B=I$
gives one. It remains to bound $\det(I+S_J)$.

Use $t=\log|\det F(\lambda)/\det F(\lambda_0)|$, so
$\dd t=k\,\dd\lambda$, and put $D=t-\log\|F(t)\|$ in
operator norm. We claim that
\begin{equation}\label{eq:jacobitime}
 t=\Lambda+O(1),\qquad D\asymp P_2,\qquad
            e^{-t}\lesssim 1/k\lesssim (1+t)e^{-t}.
\end{equation}
Indeed the Gram matrix of $J_0$ is the pullback of
$\gamma+\pi\otimes\pi$ by $\partial_Y\mathbf y$ at fixed
$s$ as in the first case. The latter map tends to the
identity and $E\to1$, so $|\det J_0|\asymp e^L$ and
$\|F\|\asymp\max_i|e_i|$. Use \eqref{eq:areaframe}.
For $k$ use $k\asymp e^\Lambda |v|$ and
$1/P\lesssim |v|\lesssim1$.

\smallskip
\noindent\emph{Area growth between two readings.}
We have $\dd F/\dd t=F(-K_{\rm c}/k)$. The eigenvalues
of $-K_{\rm c}/k$ sum to one and lie between $-1/3$
and $1$ up to $\mathcal F$, by the derivative estimates
for $n_{\rm c}-e_0$ and \eqref{eq:frameode}. These errors
are integrable in $t$ since $\dd t/\dd s=kN/E$ is bounded.
Thus for $0\le a\le b$ the matrix $F(a)^{-1}F(b)$
expands lengths, areas and volumes by at most
\begin{equation}\label{eq:areagrowth}
       C e^{b-a},\qquad C e^{4(b-a)/3},\qquad e^{b-a}
\end{equation}
respectively. Its inverse expands lengths by at most
$C e^{(b-a)/3}$. Indeed the logarithmic derivative of the
volume spanned by any independent rows is the trace of
$-K_{\rm c}/k$ on their current span.

Expand $\det(I+S_J)$ by Cauchy--Binet, first for Riemann
sums. Besides one we integrate squared norms of wedges
of $j=1,2,3$ columns $F(t_i)e_{a_i}$, with the $e_{a_i}$
now coordinate unit vectors and
$0=t_0\le t_1\le\cdots\le t_j\le t$.
The measures are $\dd t_i/k(t_i)$. Denote the squared
wedge times $\exp(-\sum_{i=1}^j t_i)$ by $W_j$, and
put $W_0=1$. We have
\[
                      W_j\lesssim\exp(t_j-t_{j-1}/3).
\]
For $j=1$ this follows from the length bound.
For $j=2$ factor $F(t_1)$ out of both columns and use
the area and length bounds successively. For $j=3$ the
three successive factors before squaring cost at most
\[
                C e^{t_1}e^{4(t_2-t_1)/3}e^{t_3-t_2}.
\]
This gives the stated estimate with an extra factor
$e^{-5t_1/3}$.

On the other hand the last column has norm at most
$C e^{t-D+(t-t_j)/3}$ by the inverse bound. Hence
\[
     W_j\lesssim W_{j-1}\exp(2t-2D+2(t-t_j)/3-t_j)
          \le C\exp(t_{j-1}+2t-2D+2(t-t_j)/3-t_j).
\]
Taking the geometric mean with weights $3/4,1/4$
cancels $t_{j-1}$ and gives $W_j\lesssim e^{t-D/2}$.
By \eqref{eq:jacobitime}
\[
  e^{t-2D}\lesssim \tr S_J\le\det(I+S_J)
                       \lesssim (1+t)^6 e^{t-D/2}
\]
at late times. For the first inequality integrate over
$[t-1,t]$ where $\|F\|\gtrsim e^{t-D}$ by
\eqref{eq:areagrowth}. Multiplying by $|\det J_0|$ proves
\eqref{eq:collapse}, since $\log(1+t)=o(P_2)$.
\end{proof}

\begin{corollary}\label{cor:jacobiarithmetic}
On every causal geodesic of Theorem~\ref{thm:main}, for
an open dense set of Jacobi data,
\begin{equation}\label{eq:collapseclock}
   \operatorname{Acc}_{\tau\downarrow0}
        \frac{\log\log(1/V_J)}{\log\log(1/\tau)}
              =\left[\frac{1}{\mu_{\rm irr}-1},1\right].
\end{equation}
Moreover bounded digits are equivalent to a bound
$V_J=O(\tau^\epsilon)$ for some $\epsilon>0$.
For bounded digits this upper bound holds for all Jacobi data.
\end{corollary}

\begin{proof}
By \eqref{eq:collapse} and \eqref{eq:clockdepth} the
quotient equals $\log P_2/\log P+o(1)$. The key comparison
at each era scale is
\begin{equation}\label{eq:areascale}
                 P_2\gtrsim R_j\quad\text{when }P=4R_j.
\end{equation}
Indeed at the last hit of era $j$ we have
$R_j/4\le P\le R_j$. If $P$ reaches $4R_j$ on the
following flight, the first depth in \eqref{eq:dual}
has grown at a rate comparable to $P'$ since $1<u<2$.
The other two depths still sum to at least $R_j/4$.

At the first hit of era $j+1$ we have
$R_j/2\le b\le R_j$ by \eqref{eq:past}. If $c\ge b$
we can use monotonicity of $P_2$. Otherwise $P<2R_j$
at that hit. On the next flight the sums involving the
second depth are at least $b$, and the other sum is
at least the increase of $P$, since the second depth
decreases. This proves the bound if $4R_j$ is reached
there. At the next hit $\xi\ge1/2$, whether the preceding
step was a subtraction or an era change. Thus both
$b,c\gtrsim R_j$ by \eqref{eq:past}, giving the bound
thereafter.

It follows that $\log P_2/\log P$ has upper limit one
and on $4R_j\le P\le4R_{j+1}$ it is at least
$(\log R_j-O(1))/\log(4R_{j+1})$. Apply \eqref{eq:R} and
\eqref{eq:irrationality}. For bounded digits $P_2\asymp P$.
For unbounded digits take the middle hit of long eras
as in the proof of Theorem~\ref{thm:curvaturetime}.
There $P\asymp R_j$ and $P_2=b\asymp R_{j-1}$. This
rules out any fixed power bound and realizes the lower
endpoint along a subsequence when it is less than one.
Continuity gives the full interval.
\end{proof}

The same test is possible with light signals. Let $d(p)$
be the diameter in the spatial labels of the set of
limiting positions reachable by past causal curves from
$p$. Then
\[
                       e^{-C P_2}\le d(p)\le e^{-c P_2}.
\]
Indeed for the upper bound use the displacement estimate
in Section~\ref{sec:observers}. For the lower bound move
with spatial velocity $\pm N e_3$ for one unit of $s$ and
then stay at rest in the labels. By \eqref{eq:areaframe}
the $x$ displacements have opposite signs and the required
size, since $P_2$ changes by $O(1)$ on this interval.
Thus \eqref{eq:collapseclock} holds with $d$ replacing
$V_J$ and $\Theta$ in the denominator, even on arbitrary
causal curves. One may measure the diameter on the initial
surface by following the maximizing geodesics back from
the limiting labels, since this map is bi-Lipschitz.

\section{Observer dependence of the curvature growth}\label{sec:growth}

The leading era count is the same for all observers. At the
next order their proper times have two different laws. The
distinction can be made entirely in terms of the scalar
$\mathcal I$ and remaining time, with no reference to any
choice of spatial coordinates. Fix units for all logarithms.

\begin{theorem}\label{thm:growth}
For Lebesgue almost every prescribed parameter the following
hold along every indicated causal geodesic. On a geodesic of
longest remaining proper time,
\[
             \frac{\log|\mathcal I|}{\log(1/\tau)}\to4 .
\]
On every other geodesic the accumulation set of this quotient
is the entire interval $[2,3]$. If one samples only at era
endings, the latter interval is $[2,8/3]$.

More precisely let $\mathcal I_j,\tau_j$ be the values at the
end of era $j$. There is a positive constant $A_\gamma$ such
that the accumulation sets of the indicated readings are
\begin{equation}\label{eq:intervals}
\begin{array}{c|cc}
 &\text{maximizing}&\text{all others}\\ \hline
 \log|\mathcal I_j|/(4 A_\gamma q_j^2)&[1,9/8]&[1,9/8]\\[2pt]
 \log(1/\tau_j)/(A_\gamma q_j^2)&[1,9/8]&[3/2,49/24].
\end{array}
\end{equation}
In particular $A_\gamma$ is determined by the lower limit
of $\log|\mathcal I_j|/(4q_j^2)$. The joint distribution is
given below.
\end{theorem}

Thus for every nonmaximizing geodesic, including the null
ones, an open dense set of Jacobi data has
\[
             \operatorname{Acc}\frac{\log V_J}{\log\tau}
                                      =[0,1/2]
\]
by \eqref{eq:jacobilaw}. The volume or area goes to zero,
but no fixed positive power of remaining time bounds it
from above.

\subsection{The past and future digits at an era ending}

For any of the allowed strings put
\[
 X_j=1/u_{j+1},\qquad Y_j=q_{j-1}/q_j,\qquad
 A_\gamma=R_1 a_\gamma .
\]
Here $X_j$ describes the future of the string and
$Y_j=[0;d_j,\ldots,d_2]$ for $j\ge2$ its past in reverse
order. Define on the unit square
\begin{align}
 b_0(x,y)&=\frac{y(1+xy)}{1+x},&
 c_0(x,y)&=(1-y)(1+xy),\nonumber\\
 F(x,y)&=b_0+c_0=1+\frac{x^2y(1-y)}{1+x},&
 G(x,y)&=\max(b_0,c_0). \label{eq:depths}
\end{align}
Then the two readings, in the order of the rows of
\eqref{eq:intervals}, are
\begin{equation}\label{eq:readpair}
   (F,F+\delta_\gamma G)(X_j,Y_j)+O_\gamma(q_j^{-1+o(1)}).
\end{equation}
Under \eqref{eq:digits} the error is $O_\gamma(q_j^{-2+o(1)})$. The same estimate holds at the last negative
event of the era.

Use $|\xi_{j+1}-Y_j|\le q_j^{-2}$ as in
\eqref{eq:dualdenom}. At the final hit $u=1+X_j,\ \xi=1/\xi_{j+1}-1$.
Dividing $b,c$ by $R_1 q_j^2$ gives exactly
\[
  \frac{(1+X_jY_j)^2}{1+X_j\xi_{j+1}}
          \left(\frac{\xi_{j+1}}{1+X_j},1-\xi_{j+1}\right).
\]
Replacing $\xi_{j+1}$ by $Y_j$ thus gives \eqref{eq:depths}
with error $O(q_j^{-2})$. Under \eqref{eq:digits} the
claim follows from \eqref{eq:clockdepth} and the changes
within windows after \eqref{eq:leadingdepth}.

Here is a uniform estimate even after a very long era.
At either reading $|s-s_*|\lesssim R_j(\log R_j)^A$ for
some $A$ by \eqref{eq:twoevents}. We have $n=O(q_j)$,
$\rho\asymp\sqrt{bc}$ and $R_j\asymp q_j^2$ for fixed $R_1$.
At entry $d_A-d_\infty=O(1/q_j)$ by Cauchy--Schwarz,
since the remaining speeds sum to $O(1/R_j)$ by
\eqref{eq:speedsum} and $\sum a_i\log^2(2a_i)<\infty$
by the same summation as for \eqref{eq:offsetsize}.
Also $d_\eta=O(q_j\log q_j)$ and $\eta^\perp$ is bounded
by \eqref{eq:impact}. Thus \eqref{eq:volumephase} gives
$\Lambda=a_\gamma(b+c)+O(q_j^{1+o(1)})$, also for
$\tfrac14\log|\mathcal I|$ by \eqref{eq:volume}.

For $\pi_\infty\ne0$ we need $\log E$ to this accuracy.
On a single window the last two log scales are
$-a_\gamma b,-a_\gamma c$ in the appropriate order
to this accuracy, by \eqref{eq:wallerror} and
\eqref{eq:exactpulse}. Use \eqref{eq:lastprojection} as
in the proof of \eqref{eq:normlower}. On a pair
$|b-c|\lesssim n\mathfrak r^3$ by \eqref{eq:group},
since $|X(v)|/Z(v)$ is bounded for $1<u<2$.
The determinant-one block $k$ and its inverse have norm
at most $\exp(O(n\mathfrak r^5))$. Indeed the velocity
difference times the duration is $O(n\mathfrak r^5)$,
as is the spread at entry by the estimates after
\eqref{eq:wallerror}. Use \eqref{eq:minors} and
Proposition~\ref{prop:transfer}. The first log scale
is $O((\log R_j)^A)$ after increasing $A$,
by \eqref{eq:time} and \eqref{eq:smallroot}. The base
covector $(\pi_z-q\pi_y,\pi_x-f\pi_y)$ in \eqref{eq:split}
has modulus at least a constant times $R_j^{-2}$ on the
geodesic. Indeed $q,f$ stay at their entry values up to
$\mathcal E$. At the limiting label the vector is,
to this accuracy,
\[
             (\pi^*_2-\bar q \pi^*_1,\,
              \pi^*_3-\bar f \pi^*_1+w_\infty(\pi^*_2-\bar q \pi^*_1))
\]
by \eqref{eq:freeze}. It suffices to use the first entry
if $\pi^*_2\ne0$ or $\pi^*_1\ne0$, since $|\bar q|\asymp 1/R_j$
at entry by \eqref{eq:signs} and $1<u<2$. Otherwise $\pi^*_3\ne0$.
Hence in both cases
$\log E=a_\gamma\max(b,c)+O_\gamma(q_j^{1+o(1)})$.
Use \eqref{eq:trueclock}, with $\log E=o(1)$ for a
maximizer. This proves \eqref{eq:readpair}.

\subsection{The joint law and its support}

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
For almost every starting parameter the pairs $(X_j,Y_j)$
equidistribute on the unit square with the classical two-sided
era density \cite{Sinai,DL}
\begin{equation}\label{eq:natural}
                   \frac{\dd x\,\dd y}{(1+xy)^2\log2}.
\end{equation}
To see this, the map from one pair to the next is
\[
        (x,y)\longmapsto (1/x-d,1/(d+y)),\qquad d=\lfloor1/x\rfloor .
\]
The strips of fixed $d$ map onto disjoint horizontal strips
covering the square up to the boundaries, and the Jacobian
$x^{-2}(d+y)^{-2}$ gives invariance of \eqref{eq:natural}.
The first marginal is the Gauss probability. For a continuous
test, replace the second coordinate $l$ steps earlier by zero.
This changes its current value by at most the inverse square
of the $(l+1)$st Fibonacci number. For fixed $l$ the resulting
test depends only on the earlier first coordinate. Its averages
converge by the Gauss theorem in Section~\ref{sec:gauss}.
Its integral differs from the integral of the original test
against \eqref{eq:natural} by at most the same modulus of
continuity, using invariance. Let $l$ increase and use a
countable dense set of tests. This proves the assertion for a
single full-measure set.

By \eqref{eq:readpair} the joint empirical distribution is
therefore the image of \eqref{eq:natural} by
$(F,F+\delta_\gamma G)$. The density has full support.
The range of $F$ is $[1,9/8]$. For the other row,
$F+G\ge 3F/2$ with equality at $(0,1/2)$, and
$F+b_0\le1+(1-y)/2+y\le2$. The other branch $F+c_0$
increases weakly in $x$, and at $x=1$ it is
$2+y/2-3y^2/2$ with maximum $49/24$. Connectedness gives
the two intervals. The ratio $G/F$ has range $[1/2,1]$,
giving the stated quotients at era endings.

At arbitrary times the quotient for a nonmaximizing geodesic
is $4P/(P+M)+o(1)$ by \eqref{eq:clockdepth}. All three
straight depths are nonnegative, so $1/3\le M/P\le1$.
The endpoint $M/P\to1$ is already attained along a
subsequence of era endings. For the other endpoint take
eras with $(X_{j-1},Y_{j-1})\to(2/3,1/4)$, which exist
by full support. The first flight then has
$u\to3/2,\ \xi_j\to1/4$. At elapsed time $Rb/(2u-1)$ the
first two lines meet. The third meets them exactly when
$\xi_j=(2-u)/(2u-1)$ by the flight formula. Thus here the
three depths divided by $R$ tend to the same positive number.
This gives $M/P\to1/3$ along the selected events on each
geodesic. Continuity gives all intermediate limits. When
$\delta_\gamma=0$, \eqref{eq:clockdepth} gives the limit
four directly, in fact for every allowed string.
\end{proof}

\subsection{An affine length measured in local units}\label{sec:affine}

The energy with respect to the Weyl principal observer
$E_{\rm W}=-\mathbf g(u_{\rm W},\dot\gamma)$ converts
an affine interval at an event to time in this frame.
Consider the dimensionless quantity
\[
                         D_\gamma=\tau E_{\rm W} k_{\rm W}.
\]
It is independent of the choice of affine units, including
on a light ray. The bounds \eqref{eq:affineruler} apply
since $E_{\rm W}/E,k_{\rm W}/k_0\to1$. The local geometries
give sharp bounds and a distribution.

\begin{theorem}\label{thm:affine}
For every admissible history the accumulation values of
$D_\gamma$ lie in the respective intervals
\begin{equation}\label{eq:affineinterval}
 \begin{array}{c|c}
   \delta_\gamma=0 &[1,D_*^{\rm c}]\\
   \delta_\gamma=1 &[1/2,13/8]
 \end{array}
 \qquad
 D_*^{\rm c}=\max_{-1\le z\le1}
      (2-z)\int_0^1\sqrt{\frac{1+z+(1-z)x^4}{2}}\,\dd x
                  <13/8 .
\end{equation}
For almost every parameter both intervals are attained
in full, on every geodesic of the respective class.

For almost every parameter the limiting law in $\Xi$ is as follows.
Take $(u,z)$ with law \eqref{eq:phaseprob} and set $D=u+1/u$.
For $\delta_\gamma=0$ use
\[
   (D-z)\int_0^1 x^{D-2}
            \sqrt{\frac{1+z+(1-z)x^4}{2}}\,\dd x .
\]
For $\delta_\gamma=1$ use
\begin{equation}\label{eq:affinetransition}
     \frac{(D-z)(D+w+2z)}{(D+w)^2-4},\qquad
 w=\begin{cases}
   u &\text{with probability }u^2/(1+u^2),\\
   1/u &\text{with probability }1/(1+u^2).
 \end{cases}
\end{equation}
These laws hold jointly with the geometric readings of
Theorem~\ref{thm:transitionlaw}.
\end{theorem}

\begin{proof}
In the charts of Proposition~\ref{prop:limits} rescale
the affine parameter by $k_0 E$ at the centre. Initial
tangents have energy one and converge on a subsequence.
They limit to the normal if $\delta_\gamma=0$ and to a
null vector otherwise by Proposition~\ref{prop:tilt}.
The remaining affine lengths in these units converge to
that of the limiting geodesic. Indeed on any fixed positive
interval in $\sigma$ towards the singularity use smooth
dependence. The limiting geodesic stays in a compact
spatial box on such an interval by the speed bounds in
\eqref{eq:kasnerlimit} and \eqref{eq:taublimit}, first
for $z^2,z^3$ and then for $z^1$. Beyond the interval
the remaining rescaled length is bounded by
$4\exp(-\Delta\Lambda/4)$ by \eqref{eq:affinerate} and
\eqref{eq:affineruler}. Here $\Delta\Lambda$ is the
increase from the centre, tending to $-L_0(\sigma)$,
which grows without bound.

For a normal in the Kasner limit this length is one.
In a Bianchi II limit integrate the lapse from zero
using $x=\exp(-a_*\sigma/2)$. This gives the first
integral law of the statement. With $t=a_*\sigma$ and
$C(t)=\cosh t+z\sinh t$, integration by parts writes it as
\[
  1+\tfrac12\int_0^\infty
       e^{-Dt/2}\sqrt{C(t)}\big(C'(t)/C(t)-z\big)\,\dd t .
\]
The bracket is nonnegative. Thus the maximum is at
$D=2$. There Cauchy--Schwarz gives the upper bound
$(2-z)\sqrt{(3+2z)/5}\le\sqrt{343/135}<13/8$.

For a null vector on Kasner with initial unit direction
$n$ the energy at time $\sigma$ is
$(\sum n_i^2 e^{2p_i\sigma})^{1/2}$ by conservation of
spatial momenta. Integrating the lapse divided by this
energy gives a length in $[1/2,3/2]$ since
$-1/3\le p_i\le1$.

In a Bianchi II limit the null direction has zero first
component. Indeed at the centres $u$ and the phase in \eqref{eq:time}
stay bounded
and $e^{2\ell_1}\asymp a$ by the pulse formula and $Q\asymp1$.
Thus $e^{-\ell_1}\pi_y/E\to0$ by \eqref{eq:clockdepth}.
The rotation of the base axes in the proof of
Proposition~\ref{prop:limits} leaves this component
unchanged. In the limiting metric the first momentum stays
zero and the two base momenta are then constant by
\eqref{eq:taublimit}. The squared energy is a convex
combination with constant weights of
$e^{wt}/C(t)$, $w=u,1/u$. Here $t=a_*\sigma$ as above.
The two pure lengths are
\[
     \frac{D-z}{2}\int_0^\infty
                     e^{-(D+w)t/2} C(t)\,\dd t ,
\]
giving \eqref{eq:affinetransition}. Every mixture gives
a length between these. For the larger length $w=1/u$
completion of the square gives
\[
    \frac{(D-z)(D+w+2z)}{(D+w)^2-4}
        \le\frac{(3u^2+4)^2}{8(u^4+4)}
         =\frac{13}8-\frac{(u^2-3)^2}{2(u^4+4)} .
\]
Equality at $13/8$ holds for $u=\sqrt3,\ z=u/4$.
The lower bound follows from \eqref{eq:affineruler}.

Finally keep the past coordinate $\xi$ in the count
\eqref{eq:epochs}. The natural density \eqref{eq:natural}
gives $\dd u\,\dd\xi/((u+\xi)^2\log2)$ at era starts,
$0<\xi<1$. Each subtraction translates by $(-1,1)$,
partitioning $\xi>0$ into successive unit strips.
Thus the law \eqref{eq:phaseprob} acquires the conditional
factor $u\,\dd\xi/(u+\xi)^2$. This follows first on
compact subsets by the same bounded counts per era as
in \eqref{eq:epochs}, and then everywhere since the total
mass is one.

Off $u\xi=1$ the two depths $b,c$ at the pulse have
distinct limiting proportions, in ratio $1:u\xi$.
On compact ranges away from this equality and from
$u=1,\ z=\pm1$ the pulse is single. The observer with
$\delta_\gamma=1$ approaches the axis of greater depth
up to sign. Indeed its last momentum component has the
lower bound from \eqref{eq:lastprojection} through
the pulse, while the log scales differ by order $P$.
In \eqref{eq:big} the $c$ axis has $w=u$ and the $b$
axis has $w=1/u$, by the incident exponents. Integrating
the conditional density on $\xi>1/u$ gives $u^2/(1+u^2)$.
This proves the two laws since discarded boundaries have
measure zero. Their supports contain the extrema in
\eqref{eq:affineinterval}, using $u\to\infty$ with $w=u$
for $1/2$ and $u\downarrow1$ for $D_*^{\rm c}$.
Continuity of $D_\gamma$ gives the entire intervals.
\end{proof}

\section{Time spent near the Kasner circle}\label{sec:occupation}

The speciality index draws a curve in the complex plane at
each transition \cite{Bini}. The set visited in the limit
and the distribution seen by sampling at equal increments
of a clock are very different. Use
\[
                   T=\log\log(1/\tau)
\]
on a late part of the geodesic. Changing the unit of affine
length changes this clock by a quantity tending to zero.
Write $J_{\rm K}(v)$ for the normalized curvature and normal
jets of the Kasner solution of parameter $v$, in the convention
of Section~\ref{sec:circle}. Put
\[
 S_{\rm K}(v)=\frac{27v^2(1+v)^2}{4(1+v+v^2)^3},\qquad
             1\le v\le\infty,\quad S_{\rm K}(\infty)=0 .
\]
At the flat limit the last value is assigned by continuity
along Kasner metrics.

\begin{theorem}\label{thm:occupation}
For almost every prescribed parameter the following hold
on every indicated geodesic.
\begin{enumerate}
\item The set of accumulation values of $S$ is the whole
Riemann sphere. The total $T$ time spent outside any fixed
open neighbourhood of the real interval $[0,1]$ is finite.
\item Let $Z(T)=(\mathcal J_p^{\rm nor},S(p))$ at the event
with this clock reading. For every bounded continuous test $f$
on the product of the jet space and the sphere,
\begin{equation}\label{eq:occupation}
 \lim_{a\to\infty}\frac1{a-T_0}\int_{T_0}^a f(Z(T))\,\dd T
  =\frac6{\pi^2}\int_1^\infty
     f(J_{\rm K}(v),S_{\rm K}(v))\, W_{\delta_\gamma}(v)\,\dd v .
\end{equation}
The two probability laws are distinct. Both have full
support on the Kasner family, with $\delta_\gamma=0$ for
the maximizing congruence and $\delta_\gamma=1$ for all
other geodesics.
\item Both assertions hold with $\mathcal J^{\rm W}$ in
place of $\mathcal J^{\rm nor}$. In the local clock $\Theta$
of \eqref{eq:Wdepth} they hold with $\delta=0$ along
every indicated causal curve, including the moment
assertion below.
\item There is a joint limit with the curvature growth
$\mathcal G=\log|\mathcal I|/\log(1/\tau)$. For a
nonmaximizing observer the marginal of $\mathcal G$ is the \emph{same}
in both clocks. It is the law of $4/(1+m)$ with
\begin{equation}\label{eq:maxdepth}
 \frac{12}{\pi}\frac{a\,\dd m}{A\sqrt{A-a^2}},\qquad
  A=(1-m)(1+3m),\qquad a=\min(1-m,3m-1),
               \quad \tfrac13<m<1 .
\end{equation}
For a maximizing observer it is unit mass at four.
The joint law also includes the affine reading $D_\gamma$
of Section~\ref{sec:affine}. Its support is $[1/2,3/2]$
in the nonmaximizing case and $\{1\}$ otherwise.
\item The convergence of the averages also holds for
$|S|^p$ for every real $p>-1/2$. For $p\le-1/2$
the averages diverge to $+\infty$.
\end{enumerate}
\end{theorem}

The agreement of the growth marginals has a direct
explanation valid for \emph{every} admissible string.
Between a fixed late point and any later point, for every
Lipschitz function $f$ on the range of $\mathcal G$,
\begin{equation}\label{eq:twoclocks}
           \int f(\mathcal G)\,\dd T-
           \int f(\mathcal G)\,\dd\Theta=O_{\gamma,f}(1).
\end{equation}
Indeed $T-\Theta$ stays bounded and
$\mathcal G=4e^{\Theta-T}+O(\Theta^C e^{-\Theta})$ by
$\log|\mathcal I|=4\log(k_{\rm W}/k_*)+O((\log\rho)^C)$
and \eqref{eq:clockdepth}. The error is integrable in
either clock. Extend $f$ to the real line, substitute
$4e^{\Theta-T}$, and use a primitive of $x\mapsto f(4e^{-x})$
at $x=T-\Theta$. Thus the two clocks give even the same
subsequential growth distributions.

The weights can be written using only two depths at each end
of a Kasner flight. For $\delta=0,1$, $v>1$, $y>0$ put
\begin{align}
  m_\delta(b,c)&=b+c+\delta\max(b,c),\qquad h=\min(1,y),\nonumber\\
  r_\delta(v,y)&=\log\frac{m_\delta(1,vy)}
            {m_\delta(vh/(v+1),\,1-h+v(y-h))},\nonumber\\
  W_\delta(v)&=\int_0^\infty\frac{r_\delta(v,y)}{(v+y)^2}\,\dd y .
  \label{eq:roof}
\end{align}
The density $(v+y)^{-2}$ comes from the two-sided epoch
dynamics \cite{DL}. The weight $r_\delta$ is the duration
of the incoming flight in the observer's clock, to summable
error. Integrating the density alone in $y$ would give
$1/v$ as in the passage count \eqref{eq:epochs}.

\begin{proof}
By Theorem~\ref{thm:transitionlaw} every open subset of
the sphere is visited arbitrarily late, since its limiting
probability in $\Xi$ is positive. We now compute the time
spent on these visits in $T$ and $\Theta$.

\smallskip
\noindent\emph{A clock for each flight.}
By \eqref{eq:clockdepth}, throughout an era of scale $R$,
\begin{equation}\label{eq:logdepth}
       T=\log\big(a_\gamma(P(s)+\delta_\gamma M(s))\big)
                                          +O_\gamma(R^{-1/2}).
\end{equation}
We used \eqref{eq:subpower}.
Errors of this order summed once per hit are finite.
On each curvature window the variations of $P,M$ are
$O(R^{o(1)})$, so its entire
$T$ length is $O_\gamma(R^{-1/2})$. Off these windows
Lemma~\ref{lem:curv} gives $S=S_{\rm K}(v)+o(1)$ with $v$
the incoming parameter at the next curvature hit, also
through the frame changes. This proves the finite time
assertion. In fact this part holds for every admissible
string. For any fixed neighbourhood only bounded $u$ can
contribute at late times since the whole pulse has
$|S|\lesssim u^{-2}$ for $u\ge3$. Thus only a bounded
number of windows per era matter. Their lengths are
$O_\gamma(\mathfrak r^{-10})$ by \eqref{eq:clockdepth} and
\eqref{eq:Wdepth}, summable by \eqref{eq:margin} and
$\rho\gtrsim q_{j-1}$, which grows at least geometrically.

Off the curvature windows we also have
\[
      \operatorname{dist}\big(Z(T),(J_{\rm K}(v),S_{\rm K}(v))\big)
                                  \longrightarrow 0
\]
in any compatible metric. Indeed on any subsequence
on which $v$ has a limit in $[1,\infty]$, the bracket tends
to zero after normalization, the eigenvalue ratios of the
shape operator to its trace give the prescribed Kasner
exponents up to vanishing errors, and
Proposition~\ref{prop:limits} and Theorem~\ref{thm:cosmic}
give the corresponding normal jets. The assertion for
$S$ uses the separate scalar comparison also near flatness.

At the next hit let $v=u$ and $y=c/(ub)$ in \eqref{eq:big}.
The current nonzero depths in units of $b$ are $1,vy$.
Extend the incoming straight flight backwards without sorting.
The time to the preceding curvature hit is $Rb h/(v+1)$,
since the second and third coordinates reach zero at times
$Rb/(v+1)$ and $Rby/(v+1)$ respectively. The three depths
then in the same units are
\[
                     vh/(v+1),\qquad 1-h,\qquad v(y-h).
\]
One of the last two is zero. This proves \eqref{eq:roof}
for the clock increment between successive ideal hit times,
up to endpoint errors in \eqref{eq:logdepth}. The weight
is strictly positive. Indeed $P'>0$ and each depth has
derivative at least $-P'/3$ by the Kasner relations, so
$P+\delta M$ is strictly increasing along the flight.

\smallskip
\noindent\emph{Averaging.}
For $j\ge2$ the pairs $(u_j,\xi_j)$ from Section~\ref{sec:growth}
are distributed in $(1,\infty)\times(0,1)$ with limiting density
\[
                    \frac1{\log 2}\frac{\dd u\,\dd \xi}{(u+\xi)^2}.
\]
Indeed $u_j=1/X_{j-1}$ and $\xi_j-Y_{j-1}\to0$.
During this era the successive incoming pairs are
$(v,y)=(u_j-i,\xi_j+i)$, $0\le i<d_j$. The sum of the
$r_\delta$ over the era is at most $\log 8+2\log u_j$.
To see this telescope the depth ratios from the previous
final hit to this final hit. At either final hit
$R/4\le P+\delta M\le 2R$ with its own scale, and
$R_j/R_{j-1}=u_j^2$. This bound also holds for arbitrary
$u_j>1$ irrational and $0<\xi_j<1$, by reversing the
era change once.

For a fixed cutoff $d_j\le D$ the era sums of the weighted tests are
bounded and continuous except on a set of limiting measure
zero. The tails are uniformly negligible in the limiting
averages, by the ergodic theorem in Section~\ref{sec:gauss}
applied to $(\log 8+2\log u_j)\mathbf1_{d_j>D}$ for each
integer $D$, then letting $D$ increase. Thus the mean per
era is the integral with the displayed density and the sum
over $i$. Translation by $(-i,i)$ preserves the density
and partitions the full range $v>1,y>0$ into strips
$i<y<i+1$. The integral per era is therefore
\[
       \frac1{\log 2}\int_1^\infty
           f(J_{\rm K}(v),S_{\rm K}(v)) W_{\delta_\gamma}(v)\,\dd v .
\]
The replacement of the actual integrals by weighted tests
has vanishing error per era in the average, by the summable
window lengths and endpoint errors, convergence off the
windows to the compact Kasner family, and \eqref{eq:statistics}.
An incomplete era contributes $o(j)$ since $\log u_j=o(j)$
almost surely. Multiplication by the era rate in
\eqref{eq:statistics} proves \eqref{eq:occupation}. Taking
$f=1$ gives normalization. Positivity gives full support.

The same proof applies to the jets $\mathcal J^{\rm W}$
by Theorem~\ref{thm:localclock}. When using $\Theta$,
\eqref{eq:Wdepth} supplies exactly the time estimate
\eqref{eq:logdepth} with $\delta=0$, including on the
curvature windows. Thus the same proof gives the first law
for every observer in this clock.

\smallskip
\noindent\emph{The position inside a flight.}
We derive the joint law. Write $\delta=0$ when sampling
in $\Theta$ and $\delta=\delta_\gamma$ when sampling in $T$.
In the incoming order \eqref{eq:big} put
\[
      D=1+v+v^2,\qquad k=\frac1D(-v,1+v,v(1+v)) .
\]
Divide the three straight depths by their sum $P$ to
obtain $x$ in the simplex $\Delta=\{x_i\ge0,\ \sum x_i=1\}$.
Write $m=\max_h x_h$ and choose $i$ with $x_i=m$.
Then the joint law of jets, signal and growth is the image of
\begin{equation}\label{eq:simplexlaw}
  \frac6{\pi^2}
  \frac{D}{((1+v)^2 x_1+v^2 x_2+x_3)^2}
  \frac{1+\delta k_i}{1+\delta m}\,
                     \dd v\,\dd x_1\,\dd x_2
        \quad (v>1,\ x\in\Delta)
\end{equation}
by $(v,x)\mapsto(J_{\rm K}(v),S_{\rm K}(v),
4/(1+\delta_\gamma m))$.

Indeed, in units of the final depth sum $P_e$, the
end of the flight is $x^e=(0,1,vy)/(1+vy)$. With
$r=P_e/P$ the straight line is $x=k+r(x^e-k)$.
For fixed $v$ this parametrizes the simplex interior once
by $y>0$ and $1<r$ up to the preceding hit. Conversely
$x_1$ fixes $r$, and the line forward from any interior
point reaches $x_1=0$ with both other coordinates positive.
The absolute Jacobian from $(r,y)$ to $(x_1,x_2)$ is
$v^2r/(D(1+vy)^2)$. The ideal time element is
\[
   \dd\log(P+\delta M)=
        \frac{1+\delta k_i}{1+\delta m}\,\dd\log P ,
\]
since $\dd x/\dd\log P=k-x$ in the interior of the flight.
Consequently the strip integral with measure
$\dd v\,\dd y/(v+y)^2$ and this time element becomes
\eqref{eq:simplexlaw} after normalization. The preceding
averaging proof applies with a test of $m$ as well.
Indeed $m$ is uniformly Lipschitz in ideal time by the
last formula and $k_i\ge-1/3$. Outside the windows and
the summable endpoint errors the actual time selects
$m$ up to $o(1)$ by \eqref{eq:logdepth} or \eqref{eq:Wdepth}.
Use \eqref{eq:clockdepth} for $\mathcal G$.

For $D_\gamma$ append to this image the value
$(1+\delta_\gamma k_i)^{-1}$. Indeed on compact subsets
of the open simplex away from ties, with $v$ in a
compact interval, the point is in a gap since every
wall has depth comparable to $P$. By \eqref{eq:lastprojection}
and the gap between log scales, a nonmaximizing observer
approaches the axis of largest depth up to sign in the
normal charts. Its limiting null energy is $e^{k_i\sigma}$
in the Kasner calculation of Theorem~\ref{thm:affine}.
This gives the stated reading. The neglected boundaries
have measure zero, and the three possible exponents
together fill $[-1/3,1]$ in the closure.

To compute the marginal, permute the axes uniformly,
acting on both $x$ and $k$. This leaves $m$ unchanged.
The six arcs sweep out the Kasner circle, with angle
element $\sqrt3\,\dd v/D$ on each, and the linear
denominator before squaring in \eqref{eq:simplexlaw} is
$D(1-k\cdot x)$. On the circle with weight
$(1-k\cdot x)^{-2}$ the mean of $k$ is exactly $x$.
Indeed write $k=\mathbf1/3+\sqrt{2/3}\,e(\theta)$ with
$e$ a unit circle in the plane of zero sum. Apply
\[
 \int_0^{2\pi}\frac{\dd\theta}{a-b\cos\theta}
           =\frac{2\pi}{\sqrt{a^2-b^2}},\qquad a>|b|,
\]
differentiating in $a,b$ at
$a=2/3,\ b=\sqrt{2/3}\,|x-\mathbf1/3|$.
Thus the last factor in the density has conditional
mean one under the $\delta=0$ law. In either clock the
symmetrized position has density
\[
           \frac{\sqrt2}{\pi}\,
           \frac{\dd x_1\,\dd x_2}{(1-\sum x_i^2)^{3/2}} .
\]
Set $x_1=m$, $2x_2=1-m+t$ and integrate over
$|t|<\min(1-m,3m-1)$, multiplying by three for the
choice of largest coordinate. This gives \eqref{eq:maxdepth}.

\smallskip
\noindent\emph{The two Kasner marginals.}
Their tails have the same leading term and different
constant terms. More precisely,
\begin{equation}\label{eq:weaktail}
 v^2 W_0(v)=2\log v-1+o(1),\qquad
 v^2 W_1(v)=2\log v-3\log(4/3)+o(1).
\end{equation}
For the first, integration in $x_2$ and then $x_1$ in
\eqref{eq:simplexlaw} gives the explicit density factor
\begin{equation}\label{eq:closedweight}
 W_0(v)=\frac{1+v+v^2}{v^2-1}
 \left(\frac{2\log(v+1)}{v(v+2)}
            -\frac{2\log(1+1/v)}{2v+1}\right) .
\end{equation}
This gives \eqref{eq:weaktail} for $W_0$ with remainder
$O(\log v/v)$. To subtract the two weights use
\eqref{eq:roof} with multiplier $v^2$.
The difference of the two logarithms before
multiplying by $(1+y/v)^{-2}$ is bounded by $\log 2$.
It tends to zero on $y>1$ and is $O(1/(v(y-1)))$ on $y>2$,
whose weighted integral tends to zero.
On $0<y<1$ its limiting integral is
\[
           \int_0^1\log\frac{2}{1+\max(y,1-y)}\,\dd y
                          =1-3\log(4/3)>0 .
\]
This gives \eqref{eq:weaktail} and separates even the
marginal laws of $S$, since $S_{\rm K}$ decreases strictly.
At the opposite end direct integration at $v=1$, using
$y\mapsto1/y$ and splitting at $y=2/3$ on $(0,1)$, gives
$W_0(1)=1-\tfrac23\log2$ and
$W_1(1)=2\log(4/3)+\tfrac67\log(10/3)-\log3$.

To pass to moments, on every curvature window both
$|S|$ and $|S|^{-1}$ are at most $R^{o(1)}$ by
\eqref{eq:imS}, $|\mu|=u$, $|1+\mu|\ge u-1$ and
\eqref{eq:subpower}, with the same bounds off the windows.
Hence all fixed powers have summable integrals over the
windows, and off them the substitution of $S_{\rm K}$
still costs an exponentially small error. Positive powers
are bounded on Kasner. For the inverse power $p>0$
use $S_{\rm K}(v)\asymp v^{-2}$. If $p<1/2$,
$C u_j^{2p}(\log 8+2\log u_j)$ is an integrable majorant
per era in the Gauss measure. Use it in the same truncation
argument, including for the incomplete era since the last
term of a convergent ergodic average is $o(j)$ before
division by $j$. One may take rational larger exponents
below $1/2$ for simultaneous domination. For $p\ge1/2$
the truncated inverse moments tend to infinity by
\eqref{eq:weaktail}, proving divergence of the time averages.
\end{proof}

\section{Reading the history at fixed time intervals}\label{sec:sampling}

The passage counts use a sampling rule adapted to the
curvature pulses. Consider instead a clock that makes
one reading every $\Delta$ units, where $\Delta$ can be
arbitrarily large. Denote the clock $T$, $\Theta$ or
$\Xi$ by $t$ and observe
\[
       Z(t)=(\mathcal J^{\rm W},S,\mathcal G)(t).
\]
Extend the readings constantly to the left of a fixed late
starting time. Write $\omega$ for the limiting law of $S$
in continuous time. It is the Kasner law in
\eqref{eq:occupation} in the first two clocks and the
transition law of Theorem~\ref{thm:transitionlaw} in the
third. Set $p_+=\infty$ in the first two clocks and
$p_+=4/3$ in $\Xi$.

\begin{theorem}\label{thm:sampling}
For almost every prescribed parameter, on every indicated
geodesic and in all three clocks, the following hold.
In $\Theta$ and $\Xi$ the assertions for
$(\mathcal J^{\rm W},S)$ hold along every past inextendible
causal curve from the inner cube.
\begin{enumerate}
\item For every spacing $\Delta>0$ and origin $b$ the
observations $Z(b+n\Delta)$ have a limiting
stationary law, in the sense of empirical distributions of
all finite blocks. Its marginal is \eqref{eq:simplexlaw}
or \eqref{eq:transitionjoint} below. At a given spacing
the two-sided limiting processes of $S$ alone are
measurably isomorphic. They are mixing with entropy
$\Delta$ per sample, in natural units. In the limit process
in $\Xi$ two consecutive exact readings determine the
entire future signal almost surely. In this clock one can
   also observe just $|S|$, $\mathcal C$ or $\mathcal C_{\rm W}$.
   Each of these processes is isomorphic to the one above.
   Almost surely a finite block of consecutive exact readings,
   of length depending on the state, determines the pulse
   parameter, phase and entire future.
\item For all such $\Delta,b$ and $-1/2<p<1/3$ we have
\[
   \lim_{N\to\infty}\frac1N\sum_{n=1}^N |S(b+n\Delta)|^p
                       =\omega(|S|^p).
\]
For $p\le-1/2$ or $p\ge p_+$ the means diverge to $+\infty$.
For almost every pair $(b,\Delta)$ the limit formula holds
throughout $-1/2<p<p_+$. In $T$ and $\Theta$ it holds
at each fixed origin outside a set of spacings of Hausdorff
dimension zero, which can depend on the curve and origin.
\item Fix the curve, clock and origin. On a dense
$G_\delta$ set of spacings, for every $1/3\le p<p_+$ the
accumulation set of the means in the extended reals is
$[\omega(|S|^p),+\infty]$.
\end{enumerate}
\end{theorem}

We prove the convergence in a form useful for several
observers. For Lebesgue almost every finite tuple of
parameters, the limiting block laws for a common spacing
are products, with separate choices of geodesics, clocks
and origins. One may take finitely many fixed real lags
in each factor. The same product assertion holds under
continuous time averaging. For products of one power per
factor we obtain convergence for $-1/2<p_i<1/3$ at
arbitrary spacing and, in continuous time, for
\begin{equation}\label{eq:productpowers}
       p_i>-1/2,\qquad \sum_{i\ {\rm using}\ \Xi}(p_i-1/3)_+<1 .
\end{equation}
Any power can be replaced by a bounded continuous test.

\subsection{The flow of the ideal signal}

An ideal era starts just after the last hit of the
preceding one.
At that hit of scale $R_j$ take the state $(x,y)=(X_j,\xi_{j+1})$.
The next state is
\[
      U(x,y)=(1/x-d,1/(d+y)),\qquad d=\lfloor1/x\rfloor .
\]
Use a label $\iota=0,1$ for the two Kasner laws and
$\iota=\mathrm B$ for $\Xi$. With the corresponding
origins $\log(a_\gamma R_j)$ and $C_\gamma+\log R_j$
the ideal readings just after the hit are
\[
    b_\delta(x,y)=\log\frac{m_\delta(y/(1+x),1-y)}{1+xy},
       \quad \delta=0,1,\qquad
    b_{\mathrm B}(x,y)=-\log(1+x+x^2).
\]
Use the depth formula of Section~\ref{sec:growth} and
\eqref{eq:droprate} with the outgoing velocity.
Write $v=1/x-i,\ Y=y+i$, for $0\le i<d$. Concatenate
the following observations in order of $i$.
\begin{enumerate}
\item For $\iota=\delta$ take the flights of lengths
$r_\delta(v,Y)$ in \eqref{eq:roof}, with observations
$J_{\rm K}(v),S_{\rm K}(v)$ and the growth variable of
\eqref{eq:simplexlaw}.
\item For $\iota=\mathrm B$ take the pulses of lengths
$r_{\mathrm B}(v,Y)=\ell_{\rm B}(v)$ in \eqref{eq:angular}.
With $D=v+1/v$, let $z$ run from $-1$ to $1$ in elapsed
time $\log((D+1)/(D-z))$. Take $J_{\rm II}(v,z)$ and
$S_0(v,z)$, with growth $4/(1+\delta_\gamma m)$ at
$m=\max(1,vY)/(1+vY)$, the depth ratio at the hit.
\end{enumerate}
The total lengths telescope to
\begin{align}
   \rho_\iota
    &=-2\log x+b_\iota\circ U-b_\iota\nonumber\\
    &=2\log(d+y)+H_\iota\circ U-H_\iota,\qquad
      H_\iota=b_\iota+2\log(1+xy).\label{eq:suspension}
\end{align}
Indeed $1+(1/x-d)/(d+y)=(1+xy)/(x(d+y))$.
Both $H_\iota$ and $b_\iota$ are bounded Lipschitz
functions on the square.

Form the suspension over $U$ with base probability
\eqref{eq:natural} and height $\rho_\iota$, using irrational
coordinates. In other words the clock moves upwards at
unit speed and passes from the top of a fibre to the bottom
of the next. Its probability is base measure times height
coordinate measure divided by the mean height. The law
of one ideal observation is \eqref{eq:simplexlaw} for
the flights and, for the pulses, the image by the above
formulas of
\begin{equation}\label{eq:transitionjoint}
   \frac6{\pi^2}\frac{\dd v\,\dd Y}{(v+Y)^2}
             \frac{\dd z}{v+1/v-z},\qquad
   v>1,\quad Y>0,\quad -1<z<1 .
\end{equation}
This follows by the same strip integration as in
Section~\ref{sec:occupation}. For nonmaximizing observers
the growth during transitions has support $[2,8/3]$.
It is distributed as $4/(1+m)$ with
\begin{equation}\label{eq:hitgrowth}
    \frac{3\,\dd m}
         {\pi\sqrt{m(1-m)}(1+\sqrt{3m(1-m)})},\qquad
                            \tfrac12<m<1 .
\end{equation}
Indeed put $w=vY$ and fold $w<1$ into $w>1$ by
$(v,w)\mapsto(1/v,1/w)$. After integrating in $z$,
the density at $w>1$ is $6/\pi^2$ times
\[
  \int_0^\infty \frac{v\ell_{\rm B}(v)}{(v^2+w)^2}\,\dd v
    =\int_0^\infty\frac{1-v^2}{(v^4+v^2+1)(v^2+w)}\,\dd v
    =\frac{\pi}{2w(\sqrt w+1/\sqrt w+\sqrt3)} .
\]
Integrate by parts, then use partial fractions and
$\int_0^\infty(1+v^2)\,\dd v/(v^4+v^2+1)=\pi/\sqrt3$,
by $v-1/v$. The two terms in the numerator give equal
integrals by inversion. Now $m=w/(1+w)$.

The ideal ranges have compact closure. On the flights
the third coordinate is uniformly Lipschitz in time.
On the pulses there is a uniform modulus of continuity
at any fixed positive distance from the switches. Indeed
there $v$ is bounded and $z$ stays in an interior compact
interval. The formulas extend continuously to $v=1$ on
this interval. The switches are locally finite on each
orbit, since the sum of $-2\log x$ over any $n$ consecutive
iterates grows at least as twice the logarithm of the
$(n+1)$st Fibonacci number and the other terms telescope.

The flow is mixing. By \eqref{eq:suspension} translation of
the vertical coordinate by $H_\iota(x,y)$, with the top and
bottom identifications, conjugates it to the suspension of
height $2\log(d+y)$. The inverse subtracts $H_\iota$ in
the corresponding quotient. This preserves the probabilities
by vertical translation, invariance of the base measure and
equality of the mean heights. For height $\log(d+y)$ mixing
is Proposition~3.1 of Sinai and Ulcigrai \cite{SU}, and a
constant time rescaling preserves mixing. Any finite product
of these flows with the same running time is therefore mixing,
as one sees first on rectangles.

\subsection{Entropy seen by one scalar}

Fix $\Delta>0$. Under the suspension probability the
two-sided samples of the flight parameter $v$ in the
Kasner clocks, or of $(v,z)$ in $\Xi$, determine the
suspension point almost surely. Indeed successive BKL
parameters almost surely never repeat, since repetition
would make the future digits eventually periodic. Thus
from any sample to the next one can count the intervening
changes by iterating the BKL rule up to the first match,
counting zero for equality. The sample times are unbounded
in both directions, so this recovers every intervening
parameter, even if many transitions occur between samples.

The resulting two-sided string determines $x$ and the
entire past coordinate $y$ at each era by contraction of
the continued fraction branches. Hence all durations are
known. On a pulse $z$ fixes the elapsed time. On flights,
with zero at the beginning of the flight of sample zero,
let $a_n$ be the end time of the flight of sample $n$.
The height of sample zero within its flight is
\[
                          \inf_{n\ge0}(a_n-n\Delta).
\]
Indeed the time-$\Delta$ map is ergodic so almost every
orbit comes arbitrarily close to a switch from the left.
This also gives measurability of the reconstruction.

In the first two clocks $S_{\rm K}$ determines $v$ by
strict monotonicity. In $\Xi$ a pair of successive $S_0$
values determines the first $(v,z)$ almost surely. To
see this, set
\begin{equation}\label{eq:phaseheight}
 L=v^2+1-vz,\qquad
 Y_0=|1+\mu|^2=2(1+v^2)-\frac{(v^2-1)^2}{2L-1-v^2}.
\end{equation}
The last identity follows from \eqref{eq:phase}.
For almost every reading the six preimages under the rational
function of $\mu$ are the three cyclic images of
Section~\ref{sec:transitionlaw} and their reciprocals.
Only the cyclic images lie in the lower half-plane. They
give possible squared parameters
\[
                  v^2,\qquad Y_0/v^2,\qquad 1/Y_0 .
\]
For each, the phase is fixed by the corresponding preimage.

After time $\Delta$, if the intervening steps compose to
$v'=(av+b)/(cv+d)$ with the usual integer matrix of
determinant $\pm1$, then
\[
                   L'=e^{-\Delta}L/(cv+d)^2 .
\]
Indeed $L$ decays exponentially during a pulse, stays
continuous on subtraction and is divided by $(v-1)^2$
at an era change.
Fix this branch and a competing initial parameter $w$
from either of the last two choices. For fixed $v$, $L$
is fractional linear in $w^2$. The three possibilities
at the second reading are therefore rational in $w^2$.
If the competing orbit takes at least one step, its
squared parameter is the square of a fractional linear
function of $w$ and is not even. Indeed an invertible
fractional linear function with even square is proportional
to $w$ or $1/w$, whereas the inverse branch has both
entries in its top row positive.

If it takes no steps, $w^2$ is nonconstant fractional
linear in $L$. The smaller of its zero and pole is
$(1+v^2)/2$ by \eqref{eq:phaseheight}. Equality identically
in $L$ with a choice at the next reading requires matching
these smaller values, hence
\[
             1+v^2=e^\Delta\big((av+b)^2+(cv+d)^2\big).
\]
The leading coefficient on the right exceeds one.
Thus for each pair of branches equality is confined
to a null set in $(v,L)$ by the polynomial identities,
and there are only countably many pairs. This proves recovery of
$(v,z)$, measurably by the finite list. It determines
the whole future since pulse durations are independent
of the past.

\subsection{A finite block of real readings}\label{sec:realblock}

Even after discarding the phase of $S$, or keeping just
$\mathcal C$ in $\Xi$, a finite block almost surely suffices
to recover the pulse and its phase. The key is that the
height of a peak identifies its incident parameter. We will
use this fact even if \emph{none} of the samples is at a peak.

Work in the pulse suspension at a fixed spacing $\Delta$.
Write $f(v,L)$ for either $\mathcal C$ or $|S_0|^2$. Both
are rational, by \eqref{eq:phaseheight}, \eqref{eq:imS} and
\[
       1+\mathcal C/3=2(v^2+1)/L-(v^4+v^2+1)/L^2 .
\]
For both there is an open interval of $v$ with a smooth
interior maximum at $L_*(v)$ whose value has nonzero
derivative and uniquely identifies $(v,L_*(v))$ among
\emph{all} critical points in $L$ with $v>1,L>0$, even on
extending the rational formulas outside a pulse.
For $\mathcal C$ this follows from its quadratic in $1/L$.
For $|S_0|^2$ the nonzero critical values come from
\begin{equation}\label{eq:criticalreading}
       2(X_0^2-X_0+1)+(X_0+1)Y_0-4Y_0^2=0 ,
\end{equation}
by differentiation in $Y_0$, a fractional linear function
of $L$ with zero reading at its pole. Arbitrarily high
values require $(X_0,Y_0)$ close to $(1,1)$ by
\eqref{eq:imS}. The positive root is analytic there and
lies in the pulse for $v$ near one. Its critical value
diverges and has strictly negative derivative. Indeed
at this root $Y_0<X_0$ by substitution and
\[
 X_0 D_0\,\partial_{X_0}\log |S_0|^2
         =3(Y_0-X_0)(2X_0+2Y_0-1)
\]
by \eqref{eq:criticalreading}.

\smallskip
\noindent\emph{Finding the direction of the clock.}
At sample $n\ge0$ write $f_n=f(v_n,L_n)$. On each of
the countably many branches from sample zero we have
\[
   v_n=\frac{av+b}{cv+d},\qquad L_n=e^{-n\Delta}L/(cv+d)^2 .
\]
Here $|ad-bc|=1$ and the inverse matrix has nonnegative
entries, so $|c(cv+d)|\le1/v_n$.
On visits to a sufficiently small rectangle about one
of the peaks above we therefore have
\[
        |\partial_v f_n|\gtrsim e^{n\Delta},\qquad
        |\partial_{\log L} f_n|\lesssim1 .
\]
Indeed the numerator of $\partial_v f_n$ over $(cv+d)^2$
is $\pm f_v-2c(cv+d)L_n f_L$ at the sample. At the peak
$f_L=0$ and $f_v\ne0$. By ergodicity the rectangle is
visited with positive frequency, and $f_L\ne0$ almost
everywhere initially. Thus almost every state has local
analytic coordinates $(f_0,f_n)$ for some $n$.

Almost surely only finitely many states give this pair
of readings at these times. Both readings are positive
and bound $v,v_n$ from above, so also $L,L_n$ are bounded
and bounded away from zero. The inverse matrix takes
$(v_n,1)^t$ to $e^{n\Delta/2}\sqrt{L_n/L}\,(v,1)^t$,
so there are only finitely many such matrices. For each,
the pair of rational equations has only finitely many
regular solutions. Indeed after clearing denominators
any common polynomial factor can be removed away from
singular solutions, and coprime plane curves have finite
intersection. Critical values and images of any prescribed
null set on all branches are null by Sard's theorem and
local smoothness. They can be avoided simultaneously for
all $n$ at which the source pair is regular. Here we use
the positive smooth density in $(v,L)$ from
\eqref{eq:phaseprob}, discarding the null switch sets.

\smallskip
\noindent\emph{Uniqueness from the future.}
Suppose a second state $(w,K)$ gives the same infinite
list of readings. Locally it is an analytic function of
$(v,L)$ by inverting a regular pair. For almost every
source we may use the identities of \emph{all} the
readings as analytic identities of the corresponding
branch formulas. Indeed there are only countably many
local inverse charts to consider, and for each sample
only countably many branches on both sides. Discard the
zero sets of all differences not identically zero on a
connected chart. Apply the same convention to $\partial_L w$.

We have $\partial_L w=0$. Otherwise differentiate the
identities in $L$ on visits of the second state to the
peak rectangle. Its $w$ derivative grows exponentially
there while its $K$ derivative stays bounded. On a
positive fraction of these visits the source derivative
is also bounded. Indeed by ergodicity one can make the
frequency of $|L_n f_L(v_n,L_n)|>M$ smaller than half
the frequency of visits by taking an integer $M$ large. Both states
can be assumed typical, by the null image argument above.
This contradiction proves that $w$ is locally independent
of $L$.

Now vary $L$ alone near its actual value, with $K=K(L)$
and $K'\ne0$. At sample $n$ the identity is
\[
                f(v_n,a_n L)=f(w_n,b_n K(L))
\]
for positive constants $a_n,b_n$ on the chosen branches.
It continues throughout a common short interval in $L$,
since for each fixed $v>1$ both rational readings extend
analytically to all $L>0$, including the pole of $Y_0$
where $|S_0|^2$ vanishes. The points $l_n=L_*(v_n)/a_n$
from visits near the peak are dense in a neighbourhood
of the actual $L$, since $l_n/L=L_*(v_n)/L_n$ and the
sampled orbit is dense in the rectangle. At each such
$l_n$ in the interval, critical value uniqueness gives
\[
            w_n=v_n,\qquad b_n K(l_n)=a_n l_n .
\]
Between any two of these matches the branch of the BKL
map is the same on both sides, since the parameter never
repeats. Thus $a_n/b_n$ is constant on these indices.
By density $K(L)$ is a constant multiple of $L$.

At sample zero the two rational functions must therefore
have the same ratio of the larger to the smaller positive
zero. For
$\mathcal C$ this ratio is $(v+1/v+1)/(v+1/v-1)$ and
for $|S_0|^2$ it is $1+(v^2-1)^2/(2(v^2+1)^2)$.
Both are strictly monotone. Hence $w=v$ and $K=L$.
Since the initial pair left only finitely many candidates,
a finite block suffices. The reconstruction is measurable by
enumeration in the countable inverse charts.

\smallskip
\noindent\emph{Entropy and isomorphism.}
Thus all the two-sided scalar processes recover their
suspension points, by applying recovery at each sample.
For $\mathcal C_{\rm W}$ use its agreement with $\mathcal C$
in the limit by Corollary~\ref{cor:realrecord}. The
conjugacies above identify the processes at equal spacings.

The digit partition of $U$ is generating and has finite
entropy by \eqref{eq:statistics}. Conditional on the past
$y$, the probability of digit $d$ is
$(1+y)/((d+y)(d+1+y))$, by integrating \eqref{eq:natural}.
Its negative logarithm is
\[
         2\log(d+y)+\log(1+y')-\log(1+y),\qquad y'=1/(d+y).
\]
By the conditional entropy formula for a generator, the
entropy of $U$ is therefore the mean of $2\log(d+y)$,
exactly the mean height in \eqref{eq:suspension}.
Abramov's entropy formula \cite{Abr} gives entropy
$\Delta$ for the time-$\Delta$ map and hence for each
scalar process.

\subsection{All spacings on a common set of parameters}

Take a product of finitely many ideal flows. The following
argument includes one factor. We give it for all choices
of clock and observer type, a finite list for each number
of factors. First impose the continuous time ergodic theorem
for products of continuous tests of the ideal observations,
at any finite number of rational lags within each factor.
Use a countable dense family of tests on the compact closure
of their range. In each factor also use a continuous
piecewise linear function of time distance to the nearest
switch, equal to one within $\epsilon$ and zero beyond
$2\epsilon$, for all positive rational $\epsilon$.
These functions are Lipschitz in time and their integrals
tend to zero. Indeed the switches are locally finite and
have measure zero. Approximating lags by rationals therefore
gives convergence to the stationary averages for all real
lags, using the uniform modulus off switch neighbourhoods. Uniform approximation
gives arbitrary continuous tests at once.

We explain why this same set works at \emph{every} spacing.
Let $F(t)$ be any of these products minus its mean and
write
\[
               F_L(t)=\frac1L\sum_{i=0}^{L-1}F(t+i\Delta).
\]
The long time mean of $|F_L|^2$ exists by the preceding
assertion and tends to zero as $L\to\infty$ by mixing.
For fixed $0<e<\Delta$, average $F$ over the intervals
$[n\Delta,n\Delta+e]$, $1\le n\le N$. Replacing $F$ by
$F_L$ costs $O(L/N)$ and the resulting absolute average
is bounded by
\[
       \left(\frac1{Ne}\int_0^{(N+1)\Delta}
                                 |F_L(t)|^2\,\dd t\right)^{1/2}.
\]
Let $N$ and then $L$ tend to infinity. This proves convergence
for these interval averages. For the Lipschitz functions
of distance to a switch let $e\downarrow0$ to obtain
convergence at the sample points themselves. In particular
the upper density of sample points within $\epsilon$ of
a switch tends to zero with $\epsilon$, also at each
prescribed lag. Outside these neighbourhoods let $e$ decrease
using the uniform modulus, then let $\epsilon$ decrease.
This gives convergence at the sample points for the original
products. The argument permits arbitrary origins by
including them in the lags.

\smallskip
\noindent\emph{Transferring the averages.}
By Fubini, for almost every tuple of future coordinates
$x_i$ there exist pasts and initial heights with the
preceding properties. We can impose further full measure
conditions on these lifts as below. We may then replace
each past by any number in $(0,1)$, aligning the ideal
origins in the two versions of a factor. After $n$ eras
the two past coordinates differ by at most the inverse
square $e_n$ of the $(n+1)$st Fibonacci number.

For $\Xi$ the switches and the Weyl signal are unchanged.
The growth changes by $O((1+d)e_n)$, where $d$ is the
current digit. In the other clocks the era boundaries
change by $O(e_n)$ by the formula for $b_\delta$, and
the interior switches by $O((1+d)^2e_n)$ since
$r_\delta(v,Y)$ is Lipschitz in $Y$ with constant
$C(1+v)$ in \eqref{eq:roof}. On a matched flight the
position in the simplex changes by at most a polynomial
in $1+d$ times $e_n$. Indeed $x^e$ in the proof of
\eqref{eq:simplexlaw} changes by $O(v e_n)$ and
$r\le 8(1+d)^2$. The relation between $\log r$ and
time to the end has slope bounded above and below by
positive constants. Changing $x^e$ at fixed $r$ costs
$O(rv e_n)$ in this relation since $\log(1+\delta m)$
is Lipschitz. This gives the estimate also with the
indicated endpoint time errors.

For the actual curve in $T$ or $\Theta$, \eqref{eq:logdepth}
or \eqref{eq:Wdepth} places each change of flight, including
its whole curvature window, within $O_\gamma(R_j^{-1/2})$
of the ideal switch. Off these intervals the normalized
jets and growth agree with the ideal readings up to $o(1)$
and $S/S_{\rm K}\to1$ by Theorem~\ref{thm:occupation}
and its proof. Almost surely $d_j\le j^2$ eventually
and the elapsed time through $j$ eras grows linearly
in $j$ by \eqref{eq:statistics} and \eqref{eq:suspension}.
All the error intervals above therefore have finite
total length even with any fixed polynomial weight in
time. They have zero sampling density for each spacing
by the switch estimate for the original lift.

In $\Xi$, the signal comparison holds even at a switch.
On a pulse of scale $R_j$ and incoming parameter $v$,
write $z$ for the hyperbolic tangent of the phase in
\eqref{eq:time}. Equation~\eqref{eq:droprate} and
Lemma~\ref{lem:curv} give
\begin{equation}\label{eq:phaseclock}
 \Xi=C_\gamma+\log\frac{R_j}{1+v+v^2}
           +\log\frac{D+1}{D-z}+\mathcal E ,
           \qquad D=v+1/v .
\end{equation}
Between windows the reading agrees with the corresponding
switch time to this accuracy. Thus at equal clock reading
the error in $z$ is $\mathcal E$ within a pulse
since $|\dd z/\dd\Xi|\le D+1$ in the model. The function
$S_0(v,z)$ is H\"older of exponent $1/2$ in $z$ with a
polynomial constant by \eqref{eq:weyleig} and
Lemma~\ref{lem:cuts}, using $z-i\sqrt{1-z^2}$ there.
At either end it agrees with the adjoining Kasner value,
and pulse lengths are bounded below by inverse powers
of $\rho$. Consequently at all late readings the signal
error is $\mathcal E$, even for any fixed power
of $|S|$ by the inverse power bounds. At fixed positive
distance from switches the jets and growth converge
to their prescribed values by Proposition~\ref{prop:limits}
and \eqref{eq:clockdepth}, using the depths at the hit.

This proves the transfer for all bounded continuous
tests by compactness of the ideal range closure. Indeed
the actual past at the first era ending is in $(0,1)$
and the future $X_1$ is the fractional part of $u_1$.
The full measure conditions on future coordinates thus
have full Lebesgue measure in the original parameters.
Changes of clock origin, including the observer constants,
are allowed throughout. For the pair $(\mathcal J^{\rm W},S)$
in $\Theta,\Xi$ the comparison uses only \eqref{eq:Wdepth},
\eqref{eq:droprate} and phase traversal, all valid for
arbitrary causal curves.

\subsection{Which moments can be sampled?}

On a curvature pulse with incoming and outgoing parameters
$v,v'$ respectively, we have
\begin{equation}\label{eq:pulsebounds}
       |S|\le C(1+v')^3,\qquad
       |S|^{-1}\le C(1+v+v')^2 .
\end{equation}
Indeed for $v\ge 3$ the pulse has $|S|\asymp v^{-2}$.
For $1<v<3$ use $|1+\mu|\ge v-1$ and
$2D_0\ge(v^2-1)^2$ in Section~\ref{sec:cuts}, with
$v'=1/(v-1)$ when $v<2$. The errors are smaller than
every inverse power of the neighbouring digits. Off the
windows the Kasner bounds apply.

For one ideal factor let $M_{a,l}$ be the supremum of
$(1+v)^a$ within time $l$ of the observation, for rational
$0<a<1$ and positive integer $l$. Its integral is bounded
by a constant times the base integral of
\[
                       (2+d)^a(\rho_\iota+2l).
\]
Indeed bound the supremum by the sum over eras meeting
this interval. Each era contributes on its height
interval extended by $l$ at both ends. Translate each
contribution to its own fibre by invariance of the base
measure. The translated integration intervals partition
the vertical line. This bound is finite by the logarithmic
estimate on era duration and the Gauss digit law.
For $\Xi$ also use the integral of $1+|S_0|^q$ within
time $l$ of the ideal observation, for rational $0<q<4/3$.
This is integrable by invariance and Theorem~\ref{thm:transitionlaw}.
Impose the continuous ergodic theorem for products of these
majorants, one per factor, and their tails at integer
cutoffs. The products are integrable by independence.

By \eqref{eq:pulsebounds} a power $|S|^p$ for
$-1/2<p<1/3$ is bounded at all sufficiently late readings
by $C M_{a,l}$ on the original ideal lift with
$a>\max(-2p,3p)$ and $l$ large enough to absorb the time
shifts. Indeed on a pulse the two adjacent parameters occur
within bounded time, since it has vanishing length in
the first two clocks and ideal length at most $\log3$
in the third.
The same domination holds for each sample at $n\Delta$
by the majorant evaluated \emph{anywhere} on
$[n\Delta,n\Delta+e]$, $e=\min(1,\Delta/2)$, after
increasing $l$ by one. Thus even the sample tails of a
product have vanishing upper mean as the cutoff increases,
by integration over these intervals and the continuous
tail bounds. Truncation proves the asserted convergence.

For continuous time, factors in $T$ and $\Theta$ allow
arbitrary positive powers. We may discard their switch
errors and pulse windows since these have finite length
with any polynomial weight and \eqref{eq:pulsebounds}
costs at most a polynomial in time in all factors.
Elsewhere their positive powers are bounded. In one
$\Xi$ factor we may also increase a positive exponent
up to any $q<4/3$. Indeed the integral of the product on
a unit interval is bounded by a constant times the product
of majorants evaluated anywhere on it, taking the integral
majorant in that factor with a larger rational power.
This uses the uniform power comparison in \eqref{eq:phaseclock}.

Thus the means are bounded, and this extends throughout
\eqref{eq:productpowers} by convexity in the exponents.
Explicitly, on the $\Xi$ factors start with
$\min(p_i,1/3-\eta)$ and allocate the sum of the increments,
less than one for small $\eta>0$, to one factor at a time.
Average with weights proportional to the increments if
the sum is positive. Since the range is open this also
bounds the mean of a power strictly larger than one of
the product. Truncation now gives convergence.

For $p\le-1/2$ or $p\ge p_+$ bounded truncations give
divergence, also in a product of powers with any such
exponent, since the other limiting factors are positive
almost surely.

In $\Xi$, for each fixed spacing the ergodic theorem for
the time-$\Delta$ map applies to $|S_0|^p$ for all rational
$-1/2<p<4/3$, also after every rational time translation.
The roof and the future signal depend only on $x$ and
height. Thus by Fubini, for almost every $x$, convergence
holds for almost every spacing and almost every initial
height in its fibre, including every rational translate
in time. These translates cover the real line up to a
null set since the fibre has positive length. Only the
tail of the samples matters for a negative translation.
Absorb the observer constant by translating the origin,
use \eqref{eq:phaseclock} and dominate by nearby rational
powers to obtain the asserted simultaneous convergence.

\smallskip
\noindent\emph{Exceptional spacings.}
In $T$ and $\Theta$, for a fixed origin the discarded intervals in era $j$
number at most $O(j^2)$ and have lengths $O(e^{-cj})$
for some $c>0$. On any compact interval of positive
spacings a sample in such an interval has $n\asymp j$.
The spacings meeting the discarded intervals infinitely
often therefore have Hausdorff dimension zero, by summing
$O(j^3)$ interval lengths to any positive power. At every
other spacing the late sampled values of $|S|$ are bounded.
This proves convergence for all positive powers there.

To see the effect of a pulse on the sampling, consider
the last pulse of era $j$. Equation~\eqref{eq:twoevents}
gives an open time interval on which $|S|\gtrsim d_{j+1}^3$,
since $u=1+1/u_{j+1}$. This includes $\Xi$, whose
derivative is strictly positive near this crossing by
\eqref{eq:droprate} and the inverse power lower bound
for $1-z^2$ there. We have \eqref{eq:largedigits}.

For any fixed $L$ and any lower bound on $j$, the spacings
sampling one of these open intervals with $d_{j+1}\ge Lj$
form an open dense set. For density, given a target spacing
$\Delta_0>0$, take $t_j$ in such an interval and $n$ the
nearest integer to $(t_j-b)/\Delta_0$. Then $(t_j-b)/n$
tends to $\Delta_0$ as $j$ increases along this subsequence.
A countable intersection gives a dense $G_\delta$ on which
the means have infinite upper limit for every $p\ge1/3$,
since even one summand divided by $n$ can be arbitrarily
large.

For a fixed positive power $p<p_+$ write $A_N$ for the
sample mean as a function of $\Delta$. Its lower limit
is at least the asserted moment by truncation. Moreover
$A_N$ converges in $L^1$ on every compact spacing interval
$[a,c]\subset(0,\infty)$ to that moment. Indeed
\[
 \int_a^c |S(b+n\Delta)|^p\,\dd\Delta
   =\frac1n\int_{b+na}^{b+nc}|S(t)|^p\,\dd t
           \longrightarrow (c-a)\,\omega(|S|^p)
\]
by the continuous time law. Average over $n$ and use
dominated convergence for the negative part of the
difference from the moment.

There is therefore a common subsequence giving convergence
almost everywhere for all such rational powers. The
finite means are continuous outside a countable set of
spacings, since the inverse of $\Xi$ can jump only at
the countably many values of its constant intervals.
On the complement the conditions that the first $l$
rational powers in an enumeration approximate their
limits within $1/l$ at some common $N\ge l$ are relatively
open and dense. Taking their intersection gives a dense
$G_\delta$. Along the resulting subsequence, bounded
truncations and larger rational moments give convergence
for every $0<p<p_+$. Intersect with the dense $G_\delta$
for the infinite upper limits. Since successive means
satisfy $A_{N+1}\ge N A_N/(N+1)$, downward crossings
realize all intermediate accumulation values. This completes
the proof of Theorem~\ref{thm:sampling}.

\subsection{A single bit per reading}\label{sec:binary}

How much information does a detector with only two
states retain as the sampling frequency increases?

\begin{theorem}\label{thm:bit}
Take $V=|S|$ in any of the three clocks, or $V=\mathcal C$
or $\mathcal C_{\rm W}$ in $\Xi$.
For any $0<c<1$, let
$h_c(\Delta)$ be the entropy per sample of
$\mathbf1_{\{V>c\}}$. Then
\[
       0<h_c(\Delta)\le\min(\Delta,\log2)\quad(\Delta>0),
       \qquad
       \lim_{\Delta\downarrow0}\frac{h_c(\Delta)}{\Delta}=1 .
\]
For $|S|$ in $\Xi$ this holds for every $c>0$.
The block frequencies hold with the same quantifiers
as in Theorem~\ref{thm:sampling}.
\end{theorem}

\begin{proof}
The limiting $\mathcal C$ is continuous in the normalized
jets by \eqref{eq:disk}, and $\mathcal C_{\rm W}$ has the
same limit. All the thresholds have probability zero.
This gives the block assertion by weak convergence.
Use the ideal suspension in each case.

\smallskip
\noindent\emph{Recovering the future from intervals.}
We use the threshold bit at rational times and the index
of one past interval of constant readings. Changes of the bit
are locally finite, with probability zero of a change
at any fixed time. Thus the endpoints of all constant
intervals are known. Count them backwards from the present. In
each argument we restrict to an open set of the ideal
parameters visited arbitrarily far in the past by ergodicity.

First consider $|S|$ in the Kasner clocks.
Write $S_{\rm K}(v_c)=c$ and $k=\lceil v_c\rceil$. Choose
eras with initial parameter $v=d+x$ for a large fixed
digit $d$, with $x>0$ small enough that
\[
                 1+x<v_c,\quad k-1+x<v_c<k+x,\quad 1/x>v_c .
\]
Let the initial past coordinate $y$ lie in $(1/8,1/4)$.
The previous flight has parameter $1+1/v<v_c$ for large $d$. Thus the
era starts with zeros up to the hit with parameter $k+x$,
then ones until the next era starts. With $a=1+\delta$ put
\[
      Q_-=\frac{1-y}{v}+\frac{y}{a(v+1)},\qquad
      Q_i=d+y-i+\frac1{a(i+x)}\quad(i=k,1).
\]
These are the clock depths $P+\delta M$ in common units
$aR/(v+y)$ at the start and at the two indicated hits,
by \eqref{eq:roof}. At the start the largest term is
proportional to $1-y$, and at either hit to $d+y-i$.
The durations of zeros and ones are
\[
               r=\log(Q_k/Q_-),\qquad s=\log(Q_1/Q_k).
\]
They are local coordinates for $(x,y)$ for large $d$.
Indeed $r_x=O(d^{-1})$, while $r_y\sim2/d$ if $\delta=0$
and $r_y\sim1/(2-y)$ if $\delta=1$. In $C^1$ we have
\[
     s=\frac1d\left(k-1+\frac1{a(1+x)}-\frac1{a(k+x)}\right)
                                              +O(d^{-2}) .
\]
The coefficient has strictly negative $x$ derivative and
zero $y$ derivative, so the Jacobian is nonzero. Restrict
to an open set of invertibility. Almost every orbit visits
it arbitrarily far in the past by ergodicity. Selecting
one such zero interval determines both parameters and
the starting time, hence the future.

\smallskip
\noindent\emph{Thresholds during transitions.}
In $\Xi$ we need only the parameter and a time in its
pulse. On each pulse $|S_0|$ has at most one interior
extremum, a maximum. Indeed $Y_0$ decreases, and with
$X_0$ fixed the sign of the derivative of $|S_0|$ in $Y_0$
is that of the left hand side of \eqref{eq:criticalreading}.
For $0<c<1$ a long era is
preceded by the pulse with parameter $1+1/v$. This pulse
crosses the threshold downwards exactly once.
At the downward crossing the height $L$ of
\eqref{eq:phaseheight} is an analytic function $L_-(1/v)$
near zero with $L_-(0)=1$. Indeed at $X_0=1$ the root of
$|S_0|=c$ on $0<Y_0<1$ is simple, and solving for $L$
has denominator $2(1+X_0)-Y_0$ up to a constant factor.

For $x$ in some small interval the next upward crossing
occurs at a fixed index $i+x$ in the decreasing list of
parameters, with height $L_+(x)$ smooth and independent
of large $d$. Indeed the signal is uniformly small for
large parameters and $S_{\rm K}(1+x)>c$. In the remaining
finite list avoid equality at an end or a maximum. The
interior critical value is analytic in $X_0>1$ at the
positive root of \eqref{eq:criticalreading} and tends to
zero at infinity, so these exceptions leave an open
interval. The duration of zeros is
\[
              \log\frac{v^2 L_-(1/v)}{L_+(x)}
\]
by the height rule at the era change. Its derivative at
any fixed interior $x$ is
$2/(d+x)-(\log L_+)'(x)+O(d^{-2})$, nonzero for large $d$.
Again use a small interval of invertibility visited in
the past. Its duration determines $v$ and the crossing
time fixes the phase.

For $c\ge1$ the pulses with $|S_0|>c$ somewhere have
parameters in a nonempty bounded open set. At a right
endpoint of a component the maximum equals $c$. We can
choose the endpoint with both end readings strictly below
$c$. This is automatic for $c>1$, and for $c=1$ use the
component containing $v=2$ by \eqref{eq:twoevents}.
The duration above threshold tends to zero there by
uniqueness of the maximum. It is positive and smooth
just inside the component by simplicity of the crossings,
so on some open interval it determines $v$ uniquely.

For $\mathcal C$ each pulse exceeding $0<c<1$ has duration
above threshold
\[
       \log\frac{D+\sqrt{1-c(D^2-1)/3}}
                     {D-\sqrt{1-c(D^2-1)/3}},\qquad D=v+1/v ,
\]
by solving the quadratic in $1/L$. This is strictly
decreasing in $v$. In both cases we recover $v$ and a
crossing time, hence the entire future.

\smallskip
\noindent\emph{From durations to sampled entropy.}
Write $\mathcal B$ for the rational-time bits and
$J$ for the index of the most recent eligible interval.
Together they determine the future samples of $S$.
For $\eta>0$ take a finite partition of $S$ at integer
times with entropy rate above $1-\eta$. Let $P^m$ be
its first $m$ names on $r_0$ symbols. Disclosing $J$
up to cutoff $M$ gives
\[
 H(P^m\mid\mathcal B)\le\log(M+1)+m\log(r_0)\Pr(J>M).
\]
Choose $M$ and then $m$ large to make this less than
$\eta m$. Bits at finitely many rational times already
give a bound $2\eta m$ by convergence of conditional
probabilities.

Use these times translated by $jm$ for block $j$ and
round them to the nearest multiples of $\Delta$. For
small $\Delta$ the bound becomes at most $3\eta m$,
uniformly in $j$ by stationarity, almost sure continuity
of the bit at a fixed time and continuity of finite
alphabet entropy. Thus $n$ successive blocks have entropy
at most that of $nm/\Delta+O_\Delta(1)$ consecutive bits
plus $3\eta nm$, by the chain rule. Dividing by $nm$ and
letting $n$ tend to infinity gives
$1-\eta\le h_c(\Delta)/\Delta+3\eta$. The two upper
bounds follow by taking a factor and by the alphabet size. Finally splitting
a bit string into $l$ residue classes gives
$h_c(\Delta/l)\le h_c(\Delta)$ by subadditivity, proving
strict positivity at every spacing.
\end{proof}

\contentsgroup{Regular initial data and spatial variation}
\section{Independent histories in a compact universe}\label{sec:torus}

We turn to regular Cauchy data on a closed universe. A local
solution can occupy almost all of the initial volume. One can
also choose different histories independently on disjoint
parts of a connected surface.

\begin{theorem}\label{thm:compact}
For any finite list of admissible strings there are smooth
vacuum data on a three-torus and disjoint connected nonempty
open subsets of that initial surface, one for each string. In the maximal
globally hyperbolic development every past inextendible
causal curve from each subset reads its assigned string
from the first digit, with the crossings, curvature limits
and singular behaviour of Theorem~\ref{thm:main}, including
collapse of Jacobi volumes along geodesics. The oscillatory regions
can be taken analytic, with only the identity preserving
the light cones even locally on their union. The spacetime
has no nonzero global Killing field.

For a list of length $l$ varying in $(\mathcal A_C)^l$,
the starting sets and torus can be fixed. The map into
smooth vacuum data is a continuous embedding, jointly
with an independent choice of the five functions of
Theorem~\ref{thm:freedom} in small closed balls for each
patch. For $l=1$ and any $\epsilon>0$ the fixed starting set can
have relative volume greater than $1-\epsilon$ for every
string in this family, for all initial causal directions
on the same set.
\end{theorem}

\subsection{Inserting the initial data}

On a rectangular flat three-torus with arbitrary periods consider the
vacuum data
\begin{equation}\label{eq:flatdata}
       \gamma_0=I,\qquad K_0=-\diag(p_1,p_2,p_3),\qquad
          \sum_i p_i=\sum_i p_i^2=1,\quad \max_i p_i<1 .
\end{equation}
Here $K$ is the mixed second fundamental form, taken in the
direction towards the singularity. We say that a set has
\emph{zero winding} if every loop in it represents zero
in $H_1(\mathbb T^3;\mathbb Z)$. On an open set this is equivalent to the
existence of smooth real lifts of the three circle coordinates,
by the lifting criterion for the covering by $\mathbb R^3$.

\begin{proposition}\label{prop:extension}
Let $\Omega$ be a connected smooth open domain in the torus
such that $P=\mathbb T^3\setminus\Omega$ has a neighbourhood
of zero winding. Suppose that smooth vacuum data are given
on a fixed neighbourhood of $P$. If sufficiently close to
\eqref{eq:flatdata} in $H^5\times H^4$, they have a smooth
vacuum extension to the entire torus agreeing with the
given data on $P$. The extension can be chosen continuously
in the smooth topology and tends to the background in that
topology when the given data do so. The choices are continuous
also in the periods and exponents on compact ranges, with the
domains fixed in angular coordinates.

There is a smooth parameter version. Allow the periods and
exponents to vary smoothly over a compact parameter box.
Suppose the prescribed pairs differ from the background
by $O(\delta^2)$ in every fixed joint smooth norm as
$\delta\downarrow0$, allowing constraint errors.
One can extend to smooth vacuum data, preserving the pairs
on $P$ at \emph{every} parameter where they satisfy the
constraints on the neighbourhood. With an additional
parameter $|a|\le1$, the resulting data differ from the
background by $O(\delta)$, the metric by $O(\delta^2)$,
and the coordinate averages satisfy
\begin{equation}\label{eq:ratioextension}
 \begin{aligned}
 \langle K^2{}_2\rangle&=-p_2+\tfrac12\delta a(p_2+p_3)+O(\delta^2),\\
 \langle K^3{}_3\rangle&=-p_3-\tfrac12\delta a(p_2+p_3)+O(\delta^2)
 \end{aligned}
\end{equation}
in every fixed smooth order, including derivatives in $a$.
\end{proposition}

In particular this applies to any finite family of disjoint
closed coordinate boxes with data given on disjoint enlargements.
Take $P$ to be a union of slightly larger boxes with smoothed
corners, inside the enlargements. Its exterior is connected.
In our applications a box on the torus uses a proper interval
in each circle.

The proof in Appendix~\ref{sec:slabs} uses zero winding
to solve the divergence equation with prescribed mean.
This leaves three integral obstructions from the translations
of the background. Three pairs of variations supported in
small exterior balls remove them at second order.

\subsection{Size of the required initial patch}

A spatially small domain in the original labels can still
be very large in units of inverse mean curvature. To use
local data in a compact universe we need a uniform bound on
the size required in these latter units, even as the reference
depth tends to infinity.

\begin{lemma}\label{lem:horizon}
Fix a compact range of initial parameters in $(1,\infty)$.
Let $s_-$ be the first left endpoint and use the initial
centre $(s_-,0)$. Set $\omega_-=-\tr V(s_-,0)$,
$L_-=L(s_-,0)$ and multiply the metric by
$\mu^2=(\omega_-e^{-L_-})^2$. On any fixed spatial box in
the centre chart of Proposition~\ref{prop:limits}, the
induced data at $s_-$ tend smoothly to \eqref{eq:flatdata}
with the prescribed initial exponents, as $R_1\to\infty$.
Keep the chart coordinates $z$ fixed along the original
slice normals. There is a smooth positive function $h(s)$
such that every causal curve while in this box satisfies
\[
       |\dd z/\dd s|\le h(s),\qquad
                  \int_{s_-}^\infty h(s)\,\dd s\le C_0 .
\]
Here $C_0$ can be chosen for the compact parameter range,
independently of the box size. The required lower bound for
$R_1$ can depend on the box and on the string.
\end{lemma}

\begin{proof}
The construction on the centre slice in Proposition~\ref{prop:limits}
uses only its spatial estimates. It therefore applies at
the first left endpoint. The negative of the curvature
root is comparable to $\mathfrak r(R_1)$ and both
other roots have depths comparable to $R_1$. The normalized
bracket tends to zero and the second fundamental form in
the frame tends to the diagonal matrix of the initial
Kasner coefficients with reversed sign, since the incident
velocity is \eqref{eq:big}. The flow coordinates give the
Euclidean limit with this frame at the origin and the
constant diagonal limit throughout the box, including
derivatives. These estimates hold with the uniform margins
of Section~\ref{sec:powers}, taking $R_1$ large enough
for the given string. In particular, for the label map
$\mathbf y=\mathbf y(z)$, the singular values of
$\mu\Omega(s_-,\mathbf y)\partial_z\mathbf y$ are between
$1/2$ and $2$, and $|L(s_-,\mathbf y)-L_-|=o(1)$.

At fixed labels consider the matrix
\[
       D(s)=\mu\Omega(s_-,\mathbf y)
                    e^{L(s,\mathbf y)}\Omega(s,\mathbf y)^{-1}.
\]
Causality gives $|\dd z/\dd s|\le 2\nu\|D(s)\|$. The
coframe equation gives
\[
       D'=\nu D\big((\tr U)I-T(U)\big).
\]
Since the symmetric part of $T(U)$ is $U$, every row vector
$w$ evolved by this equation satisfies
\[
        (|w|^2)'\le
          2\nu(-\tr U)(\lambda_{\max}-1)|w|^2,
 \qquad
       \lambda_{\max}=\max\operatorname{spec}(U/\tr U).
\]
This applies to every fixed linear combination of the rows.
At $s_-$ we have $\|D\|\le C/R_1$. On the first half of
the incoming part of the first window, of length
comparable to $R_1\mathfrak r(R_1)$, the pulse is still exponentially small
by \eqref{eq:time}. Here $-\tr U\ge c/R_1$ and
$\lambda_{\max}\le1-c$ with $c>0$ depending on the compact
parameter range. Thus $\|D\|\le C R_1^{-1}
\exp(-c'(s-s_-)/R_1)$ on this interval.

At all subsequent times the positive part of
$\lambda_{\max}-1$ decays faster than every inverse power
of $s$, uniformly by the squared trace estimate in
Lemma~\ref{lem:frameode}.
The row estimate therefore bounds $\|D\|$ by
$C\exp(-c''\mathfrak r(R_1))$ up to
$s-s_-=C_1^2R_1^2$ for fixed large $C_1$. Beyond this use
\[
  \|\mu\Omega(s_-,\mathbf y)\|\le\exp(C R_1),\qquad
  \|e^L\Omega^{-1}\|\le C\exp(-c P_2)
\]
by Lemma~\ref{lem:frameode}. Here $P_2/R_1$ tends uniformly
to infinity as $s/R_1^2$ increases for fixed bounds
\eqref{eq:power}. Indeed in era $j$ the former is
$\gtrsim Q_{j-1}$ and the latter at most $16q_{j+1}^4$
by the proof of Lemma~\ref{lem:radial}. Thus after choosing
$C_1$ the product is bounded by $C\exp(-cP_2/2)$, integrable
with uniformly vanishing tail by \eqref{eq:sums} and
\eqref{eq:margin}. The last two integrals tend
to zero and the first stays bounded. All estimates are
uniform at every label in the fixed box. Smooth positive
majorants with the same integral bounds up to a constant
follow by overlapping the bounds at the two cuts, or by
majorizing on unit intervals with smooth bumps.
\end{proof}

\subsection{Domains which retain their entire past}

Here are the details of passing from local patches to a
development of the torus data. We use smooth local existence
and geometric uniqueness for the vacuum Cauchy problem and
the maximal development theorem \cite{Cauchy,CBG,Sbierski}.
Suppose we have applied Proposition~\ref{prop:extension} to
the normalized local data of Lemma~\ref{lem:horizon}.
A constant rescaling of a whole patch changes neither
the two cuts nor the ordered record.

Take a slightly smaller open box in each prescribed box
and write $d(z)$ for distance to its complement. Use
$t=s-s_-$ there and $H(t)=\int_0^t h(s_-+v)\,\dd v$.
Retain the local spacetime in
\begin{equation}\label{eq:tube}
                    t>0,\qquad d(z)>2H(t).
\end{equation}
A causal curve in this tube directed towards $t=0$ cannot
leave it through the side, by the speed bound and the
Lipschitz constant one of $d$. From $d(z)>3C_0$ at $t=0$
every past causal curve stays in the tube to the singularity
if inextendible. The same is true starting at any later time
in the central region $d(z)>3C_0$.

To see this construction inside a single globally hyperbolic
spacetime, begin with a short collar of the torus from the
smooth Cauchy theorem. In it use the local coordinates on
neighbourhoods of the smaller closed boxes by geometric
uniqueness. A common time coordinate $t$ agreeing with these
choices exists on a shorter collar. Indeed in Gaussian
coordinates with past time $v$ each time choice is $v$
times a smooth positive function. Interpolate these functions
with one by spatial cutoffs. The gradient is timelike on
the initial torus, hence throughout a short collar by
compactness. Transport the initial spatial coordinates along
the resulting normals. The metric then agrees with the patch
metric on the overlaps, since both shifts vanish there.

Adjoin the tubes to this collar in the resulting product
coordinates. The union is an open spacetime with Cauchy
surface $t=0$. Indeed on the past side every future
inextendible causal curve must enter the collar by the
side estimate and compactness on finite time strips.
In the collar the usual compact-slice argument applies
in either direction towards zero. Thus this development
embeds in the maximal one. A curve in the protected past
cannot acquire a new endpoint at $t=\infty$ in the latter
since $|\mathcal I|$ diverges uniformly there. Nor can it
leave at finite time by the same side and compactness
argument. In particular the full past of each protected
event lies in the corresponding local solution, so its
cosmological time is unchanged apart from the constant
rescaling of units. The obstruction in Theorem~\ref{thm:c0}
applies to every such curve in this development and the
maximal one. Indeed each limiting position has a fixed
spatial margin in \eqref{eq:tube}, and the proof uses
only the metric there at late times.

\subsection{Choosing the records}

\begin{proof}[Proof of Theorem~\ref{thm:compact}]
Choose $\sigma,C$ large enough to include all the proposed
strings in $\mathcal A_C$. For a single string the initial parameters
range over a compact subset of $(1,\infty)$. Use its own
initial Kasner exponents for the background. Take a large rectangular
torus with one box taking nearly the full period on each
circle. Take the gaps and
the margins for the enlargements fixed while increasing
the periods. By Lemma~\ref{lem:horizon} the connected
central region $d>3C_0$ can have Euclidean volume
fraction greater than $1-\epsilon/2$. Fix these periods
and boxes. Use Theorem~\ref{thm:freedom} and take $R_1$
sufficiently large. The smooth extension in
Proposition~\ref{prop:extension} is then arbitrarily close
to the background, so the actual volume fraction exceeds
$1-\epsilon$. The tube argument gives the conclusion for
all directions on this same set.

Here the choices work uniformly on $\mathcal A_C$ and
the profile balls.
The convergence of Lemma~\ref{lem:horizon} is uniform
by Section~\ref{sec:powers}. For fixed $R_1$ the charts
and normalized local data vary continuously in the smooth
topology by the proof of Corollary~\ref{cor:coding} and
the flow equations on the centre slice. Apply
Proposition~\ref{prop:extension} on this compact range of
backgrounds.

For a list, prepend a common finite word of ones to all
strings. The first parameters then approach the golden
ratio uniformly in the tails, by shrinking of the cylinders.
The new strings belong to a common compact family as
in Corollary~\ref{cor:coding}, by the denominator formula
in the proof of Proposition~\ref{prop:observerreturn}.
Fix a compact interval
around the golden ratio and the corresponding bound $C_0$.
Choose a torus with one box per string, each
large enough to contain a ball of radius $20(C_0+1)$
also in the smaller box. Use the golden ratio exponents
in \eqref{eq:flatdata}. First take the prefix long enough,
then a common $R_1$ large enough that all patches
lie in the neighbourhood in Proposition~\ref{prop:extension}.
For $B_3$ use disjoint small closed balls about distinct
constants on different patches, leaving the other profiles
arbitrary in their common balls. This realizes all the prescribed tails simultaneously
and continuously on the original torus.

It remains to mark a single Cauchy surface starting at
the requested digits. In each tube take a time $t_i>0$
in the gap after the last curvature window of the prefix
and before the next curvature window. There is such a gap
by Section~\ref{sec:windows}. In the smaller box choose a
smooth function $b_i$ between zero and $H(t_i)$ equal to
$H(t_i)$ on a central ball, supported in $d>3C_0$, and
with $|\partial_z b_i|\le1/2$. The size choice permits
this since $H(t_i)\le C_0$. Use the graph $t=H^{-1}(b_i(z))$
there and $t=0$ elsewhere. It is smooth and spacelike,
as along every past causal direction at the graph
\[
            \frac{\dd}{\dd t}\big(H(t)-b_i(z)\big)
                               \ge h(s_-+t)/2>0 .
\]
This closed graph is Cauchy in the constructed development.
A causal curve crosses only in the direction of increasing
$t$ relative to the graph, and the entire slab between
$t=0$ and the graph is compact and contained in the
development. Thus an inextendible curve meeting $t=0$
must reach the graph. Use the induced data there and
their maximal development. The central balls now start
after the prefix, so their counts begin with the required
first digit. The denominator estimate persists by the
same bounded-factor comparison.

For continuity of the marked data use the midpoint of
the first gap directly following the last curvature
window of the prefix. These times vary continuously by
the choices in Corollary~\ref{cor:coding}. The functions
$h(s_-+t)$ may be taken common to the whole family.
In the proof of Lemma~\ref{lem:horizon} the first incoming
half interval has a common lower bound
$cR_1\mathfrak r(R_1)$ on its length. Use this lower bound as
the first cut. The second estimate works up to
$t=C_1^2R_1^2$ by the same row estimate, and in the last one
use $P_2\gtrsim\mathfrak r(\sqrt t)^{20}$ since $s\ge t$. Take $b_i$ equal to $H(t_i)$ times a fixed
smooth cutoff. The graph data then depend continuously
on the strings, since wherever the graph moves it lies
inside the known tubes. This includes points at the initial
slice by the same smooth local metric there.

All boxes lie in the smaller label domain of
Theorem~\ref{thm:freedom} for large $R_1$, by the centre
chart displacement estimate. Equal Cauchy data give
isometric developments fixing the marked slice. On the
interior of each starting set this identifies two germs of
analytic patches, up to the constant rescalings. Hence the
strings and profiles agree. Compactness as in
Corollary~\ref{cor:coding} gives the embedding.
The same rigidity and the disjoint choices of $B_3$ imply
that the only local conformal identifications on the union
are restrictions of the identity. A global Killing field would
vanish here and hence everywhere on the connected
development by transport of the field and its derivative.
\end{proof}

\subsection{A restriction from compactness}

There is a reason to leave room between the prescribed
regions, even when there is just one string. At a regular
crossing the cut defines a smooth hypersurface in spacetime.
If a whole closed universe passes through it, the tidal
intensity must have critical points on that hypersurface.

\begin{proposition}\label{prop:compactcut}
Let $\Sigma$ be a smooth connected compact spacelike Cauchy
surface in a smooth spacetime. Suppose one can select continuously on
each past normal geodesic a crossing of a fixed cut of $S$
at which $\mathcal I\ne0$ and $\dd\operatorname{Im} S\ne0$.
The selected events fill a compact component of the
regular cut. In particular they cannot all be crossings
in regions locally isometric, up to scale, to the analytic
solutions of Theorem~\ref{thm:exist} for sufficiently large
$R_1$.
\end{proposition}

\begin{proof}
Write $G$ for the selection, with values in a connected
component $H$ of the regular cut. Projection $\pi$ to
$\Sigma$ along a complete timelike flow makes $\pi G$
homotopic to the identity. Use the segments of the normal
geodesics up to the selected events, parametrized by a
Cauchy time function \cite{BS}. Thus $G$ induces a nonzero
map on third homology with coefficients in $\mathbb Z/2$.
A connected noncompact three-manifold has zero top homology,
so $H$ is compact. Removing any one point from $H$ gives
zero top homology as well, so $G$ is onto. In particular the
maximum of $\log|\mathcal I|$ on $H$ is attained at a selected
event. This contradicts \eqref{eq:directed} if every event is
of the stated form, since a constant rescaling adds only
a constant to the log intensity.
\end{proof}

This applies, for instance, to a fixed passage number
when the initial values avoid the cuts and the crossings up
to that passage are transverse with $S$ defined and avoiding
$0,1$. It places a restriction on covering the whole surface
by this family of oscillations, even if focusing of the
normal geodesics is allowed.

\section{Oscillatory data arbitrarily close to Kasner}\label{sec:near}

For a fixed compact Kasner universe, the initial particle
horizon need not fit inside a small part of the torus.
We insert the oscillatory data later in the contraction
and evolve back to the fixed regular slice. This gives a
different quantifier on the initial velocities.

Consider the Kasner solution on a fixed rectangular torus,
\[
        -\dd t^2+\sum_i t^{2p_i}(\dd x^i)^2,\qquad 0<t\le 1 ,
\]
with the exponents given by a parameter $u>1$ as in the
introduction, allowing permutations and limiting triples. On the
initial slice take the spatial frame obtained by applying
Gram--Schmidt to the coordinate fields in their given order.
For $v$ in the closed Euclidean unit ball use the past causal
direction $n+\sum v_i E_i$ with past unit normal $n$ and
this spatial frame $E_i$. Volume fractions refer to the
induced spatial metric.

\begin{theorem}\label{thm:near}
Let $u$ be any admissible irrational parameter. For any
$\epsilon>0$ and any $C^\infty$ neighbourhood of the Kasner
data at $t=1$, there are smooth vacuum data in that
neighbourhood, with no nonzero global spacetime Killing
field, such that for \emph{each} $|v|\le1$ the geodesics
from a connected open set of volume fraction greater than
$1-\epsilon$ read exactly the digits of $u$. They have
the singular behaviour of Theorem~\ref{thm:compact}.
The data are the same for all $v$. The open set may
depend on $v$.

More generally take any $C^\infty$ neighbourhood of any
of the displayed Kasner data, including the limiting triples.
Fix $C\ge2$ and positive numbers $\alpha_1,\ldots,\alpha_l$
summing to less than one. There is a continuous embedding of
$(\mathcal A_C)^l$ into smooth vacuum data in this neighbourhood
and one fixed finite word $w$ with the following property.
For each $|v|\le1$ there are disjoint connected open sets
$U_i(v)$ of relative volumes greater than $\alpha_i$,
independent of the chosen strings. For the data assigned to
$(d^{(1)},\ldots,d^{(l)})$ each geodesic from $U_i(v)$
with this initial velocity reads the concatenation
$w\,d^{(i)}$, with the same singular behaviour as above.

In both assertions the regular initial data can be taken
with $\tr K=-1$ everywhere and the periodic spatial coordinates
harmonic for the induced metric. The oscillatory regions
can be chosen with the conformal rigidity of
Theorem~\ref{thm:compact}.
\end{theorem}

\begin{proof}
Use profiles \eqref{eq:rigidB} with distinct constants in
different patches throughout. Use first the exponents of
the desired string. Fix a small
$t_0>0$. In the metric scaled by $t_0^{-2}$ the data of the
Kasner slice $t=t_0$ are exactly \eqref{eq:flatdata} on a
rectangular torus whose periods are the original periods
multiplied by $t_0^{p_i-1}$. Every period tends to infinity
as $t_0\downarrow0$. Thus we can first choose $t_0$ so that
the protected box in the one-string construction of
Theorem~\ref{thm:compact} occupies Euclidean fraction greater
than $1-\epsilon/3$. Keep $t_0$ fixed from now on. Let
$R_1$ increase, using the extension on this fixed torus.
Undo the constant rescaling and coordinate dilation. We
have data tending smoothly to the Kasner data at $t_0$
and a fixed open set in the original periodic coordinates
of the stated coordinate volume fraction on which all
directions give the prescribed record.

By finite-time Cauchy stability these data have developments
in the expanding direction up to and a little beyond $t=1$
converging smoothly to the Kasner solution on this compact
strip \cite[Chs.~14--15]{Cauchy}. For instance the background
coordinates $\log t,x^i$ are wave coordinates, with the
$x^i$ understood on the periodic cover. For the perturbed
data take the same initial lapse and zero shift, choosing
the remaining first time derivatives by the wave gauge.
The reduced wave equations give convergence on the fixed
strip, with the constraints propagating from the $t_0$
slice. No estimate uniform as $t_0\downarrow0$ is invoked.
The strip joins the development towards the singularity
by geometric uniqueness at $t_0$. In this strip the background has
nonzero $\mathcal I$ and $0<S<1$ since the Kasner exponents
are distinct. Sufficiently close metrics therefore give
no crossing before $t_0$.

We impose the two initial gauge conditions on a graph
close to $t=1$ in this strip. For the role of these conditions
in the evolution problem see \cite{AM}. At the background the
linearization of the past mean curvature of $t=1+f(x)$ is
\[
                         f\longmapsto f-\Delta f .
\]
Indeed the past unit normal, extended by using the levels
of $t-f$, is $-\partial_t-\sum t^{-2p_i}f_i\partial_i$
to first order, with $f_i=\partial_i f$. Its divergence
at the graph is $-1/(1+f)-\Delta f$ to first order.
The linear operator is an isomorphism from $C^{2,\alpha}$
to $C^{0,\alpha}$ for $0<\alpha<1$. The graph equation is
quasilinear elliptic near zero, depending smoothly to first
order on the graph and the strip metric in $C^{2,\alpha}$
and $C^{4,\alpha}$ respectively. The implicit function
theorem and elliptic regularity give a nearby smooth graph
with $\tr K=-1$, depending continuously in smooth norms.
It is Cauchy since it lies between two nearby compact
Cauchy slices and $t-f$ has timelike gradient there.

For its induced metric $g_1$ solve
$\Delta_{g_1} b^i=-\Delta_{g_1} x^i$ with zero mean, taking
$x^i$ on the cover. The source is periodic of zero integral
by the divergence formula. Thus $x^i+b^i$ give harmonic
periodic coordinates, with $b^i$ smoothly small and
continuous in the data by elliptic estimates. They give
a diffeomorphism by closeness to the identity. Use these
coordinates for the initial velocity convention. This
fixes the data on one slice only.

For each $v$ the map from starting points on the graph to
their geodesic positions at $t_0$ is a translation for
the background. For the perturbed solutions these maps
converge to the translations in $C^1$ uniformly in $v$.
Indeed using $t$ as parameter, the geodesic equations
are smooth on a compact region of positions and coordinate
velocities including the null directions, since the slices
are uniformly spacelike on the fixed strip. The maps are
then diffeomorphisms, being local diffeomorphisms of degree
one by the homotopy along the curves. Their Jacobians
converge uniformly to one, and the volume forms on the graphs
converge to the flat volume form. The inverse images of the
protected set thus have volume fraction greater than
$1-\epsilon$ for all $v$ when $R_1$ is large enough.
This proves the first assertion.

For the family assertion first choose a distinct nonflat
Kasner triple in the given neighbourhood as a reference,
with irrational parameter $u_*$. Such triples approximate
the limiting ones too. Work on the corresponding normalized
torus at $t_0$. Take a compact interval about $u_*$
in $(1,\infty)$ and its bound $C_0$ in
Lemma~\ref{lem:horizon}. In the first circle apportion
fractions strictly larger than $\alpha_i$ to the $l$
boxes and use nearly full periods in the other two.
Taking $t_0$ sufficiently small leaves room for the
enlargements, the margin $3C_0$ and smaller closed boxes
inside the protected regions whose volume fractions still
strictly exceed $\alpha_i$. Retain a positive margin in
each of these inequalities. Fix this $t_0$, these choices
and the corresponding spatial dilations of the reference
torus.

Prepend to all strings the same sufficiently long initial
word $w$ of $u_*$. All initial parameters now lie arbitrarily
close to $u_*$, uniformly in the tails. For fixed $w$ the
resulting family lies in some $\mathcal A_{C'}$ by the
denominator recursion. Use Corollary~\ref{cor:coding} and
Lemma~\ref{lem:horizon} with a common sufficiently large
$R_1$. The prescribed data on the enlarged boxes then lie
as close as desired to the reference data, by first choosing
$w$ and then $R_1$, with continuous dependence on the list.
Use Proposition~\ref{prop:extension} at the reference
background. Here we keep the original slice at $t_0$ so
the prefix remains visible.

The finite strip and graph arguments apply in a fixed neighbourhood
of the reference data at $t_0$. They give the required
closeness and continuity on the marked graphs, with no extra crossing,
and the maps of positions remain uniformly close to the
reference translations. For every $v$ use as $U_i(v)$
the inverse image under the \emph{reference} translation
of the interior of the smaller closed box, in the original
periodic coordinates. The positive margins ensure that
all actual geodesics enter the corresponding protected
regions, and that the volume inequalities persist.
The normal geodesics from fixed points in $U_i(0)$
distinguish all lists by uniqueness of the development.
This proves the embedding.
\end{proof}

In particular the exceptional sets for velocities and
positions together can also have arbitrarily small product
measure, for any fixed probability on the closed velocity
ball. This follows by integration in $v$. The construction
selects the perturbations. Stability on an open ball of
data remains a separate problem.

\subsection{Smooth families along a Kasner arc}\label{sec:curve}

We now insert an entire compact set of prescribed parameters
in a smooth curve of vacuum data. The coordinate on this
curve will be the volume average of an eigenvalue ratio
on the regular initial surface. We shall fix its total
volume as well. This will allow us to recognize the surface
from the spacetime even if only the light cones are given.

Let $I\subset(1,\infty)$ be a compact interval of positive
length. Write $\mathcal K(u)$ for the Kasner data at $t=1$
on a given rectangular torus, with the order of exponents
in the introduction. Identify $\mathcal A_C$ with its set
of parameters as in Section~\ref{sec:coding}.

\begin{theorem}\label{thm:curve}
Fix $C\ge2$ and $\epsilon>0$. For each choice of the five
functions in Theorem~\ref{thm:freedom} there are smooth embeddings
$\mathfrak D_n$ of $I$ in the smooth vacuum data on the
torus, converging to $\mathcal K$ in $C^\infty$ jointly
in parameter and position. The data have $\tr K=-1$,
spatial harmonic coordinates and the same volume $V_*$ as
the fixed flat torus. For each
$u\in I\cap\mathcal A_C$ and each initial velocity
$|v|\le1$ as in Theorem~\ref{thm:near}, a connected open
set of starting points of relative volume greater than
$1-\epsilon$ gives the complete record of $u$ from the
first digit, with the singular behaviour of
Theorem~\ref{thm:main}. The oscillatory region has
the conformal rigidity of Theorem~\ref{thm:compact}.
For normal geodesics one large starting set works for
all admitted $u$, all $n$ and all the functions.

The embeddings vary continuously in the five functions
in the topology of Corollary~\ref{cor:coding}, with values
in smooth curves. Convergence to $\mathcal K$ is uniform
on the function balls. Smooth finite-dimensional variations
of the functions give joint smoothness.

For the two negative eigenvalues of the initial $K$
write $\kappa_3<\kappa_2<0$. The parameter is given
exactly by the geometry of the initial surface,
\begin{equation}\label{eq:initialratio}
     \frac{1}{\operatorname{Vol}(\gamma)}
             \int_{\mathbb T^3}\frac{\kappa_3}{\kappa_2}
                                      \,\dd V_\gamma=u
                         \qquad(u\in I).
\end{equation}
\end{theorem}

In particular for any $\eta>0$ one can obtain oscillations
with Gauss frequencies on a fraction greater than $1-\eta$
of a smooth curve, in the parameter \eqref{eq:initialratio}. Indeed the sets
$\mathcal A_C$ exhaust a full measure set as $C$ increases.
There is also a single sequence of calibrated smooth curves
for which \emph{each} admissible $u\in I$ gives its complete
record on every sufficiently late curve, on relative volumes
tending to one for each velocity. Indeed take $\sigma=C=n$,
$\epsilon=1/n$ for $n\ge2$ and choose one curve each time
with error below $1/n$ through joint derivative order $n$.
The complements of the prescribed sets decrease to a set
of Hausdorff dimension zero.

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
Normalize the data of Lemma~\ref{lem:curveextension}
in the chart of Lemma~\ref{lem:horizon}, including at the
missing parameters, using only the first spatial slice.
On every fixed box these data differ from the respective
Kasner backgrounds by less than every inverse power of
$R_1$ in each joint smooth norm. We explain why the
anisotropic spatial rescalings do not affect the parameter
estimates.

At the first left endpoint the free $Z$ value is
$-\mathfrak r_*+Z(\eta)B$, while $X,Y$ and all pair
sums are negative of order $R_1$. The free fields and
their derivatives in labels and parameter are polynomially
bounded. Hence the same holds for the extended fields.
In the orthonormal frame $U$ agrees with $\diag(v)$
to all inverse powers, including derivatives, directly
by \eqref{eq:V}. Thus $\omega_-=-\tr V(s_-,0)$ is
$(1+u+u^2)/R_1$ to this accuracy. The coordinate
coefficients of the frame dual to $\omega_- e^{-L}\Omega$
and all the coefficients of its brackets in that frame
are smaller than every inverse power, including joint
derivatives, by \eqref{eq:frame} and the bracket formulas.
These spatial identities do not require the constraints.
The flows constructing the chart therefore have displacement
from the centre smaller than every inverse power, with
joint derivatives on fixed boxes. The pulled back coframe
is the identity to the same accuracy by the transport
equation in Proposition~\ref{prop:limits}, as is the
factor $e^{L-L_-}$. This proves the assertion for the
normalized data. On the admitted parameters the horizon
estimate still holds uniformly. In particular the first
window has $D^-=0$ and the first half of its incoming
part has the decay used in Lemma~\ref{lem:horizon}.

Temporarily multiply the first period of the torus by
$e^\zeta$ for $|\zeta|\le1$. Identify the tori by angular
coordinates, which preserves harmonicity of the coordinates.
Choose $t_0$ as in Theorem~\ref{thm:near}, uniformly for
$u\in I$ and $|\zeta|\le1$. Indeed $\max_{u,i}p_i(u)<1$, so the normalized
periods tend uniformly to infinity. Fix boxes in angular
coordinates occupying sufficiently large volume fractions
with the fixed optical margin, and keep $t_0$ fixed.
Their sizes in normalized units are uniformly bounded.
Apply the parameter part of Proposition~\ref{prop:extension}
to the normalized pairs with $\delta=R_1^{-1}$. At each admitted parameter the exact comparison
region is retained. Undo the dilation and rescaling.
The resulting vacuum pairs differ from the Kasner
family at $t_0$ by $O(\delta)$ in every fixed joint
smooth norm, uniformly for $|a|\le1$.

Use the fixed strip to $t=1$ and the graph and coordinate
choices of Theorem~\ref{thm:near}. These preserve the
$O(\delta)$ bounds jointly in $u,a,\zeta$. In wave gauge each
parameter differentiation gives the linearized hyperbolic
operator on the highest parameter derivative, with source
depending on lower parameter derivatives. Subtract the
corresponding background equations. On the fixed
strip the energy estimates for the difference give
the assertion by induction, using
higher spatial orders for lower parameter derivatives.
Equivalently the differentiated equations follow by
difference quotients and the same energy estimates.
For the graph and harmonic coordinate equations differentiate
the elliptic equations successively, using the uniform
inverse estimates near the compact background family,
fixing the mean for the coordinate corrections. This
also gives smooth dependence in all orders with the same rate.

We show how to impose \eqref{eq:initialratio}. The two
negative eigenvalues of $K$ on the normalized insertion
slice are uniformly simple on $I$. Their first variations
at the Kasner data are just the variations of the
corresponding diagonal entries. By \eqref{eq:ratioextension},
writing $r=\kappa_3/\kappa_2$ and $\langle\cdot\rangle$
for the coordinate average, we have
\begin{equation}\label{eq:ratioexpansion}
       \langle r\rangle=u+\delta a\,\frac{(p_2+p_3)^2}{2p_2^2}
                          +O(\delta^2)
\end{equation}
in all fixed smooth parameter norms. The ratio is unchanged
by the constant dilation of the spacetime.

This expansion persists up to the marked graph. To see this
take $t$ increasing towards the future, leaving the $t_0$
slice fixed and making the graph the level $t=1$ by a
coordinate change of size $O(\delta)$ cut off near $t_0$.
Write $N,\beta$ for lapse and shift. With our past sign
for $K$, the mixed spatial evolution is
\[
  (\partial_t-\mathcal L_\beta)K
       = N(\tr K)K+N\Ric_\gamma^\sharp-\nabla^\sharp\nabla N .
\]
In the ratio the term proportional to $K$ cancels exactly.
The shift acts by $\beta(r)=O(\delta^2)$ as the background
ratio is spatially constant. The other terms vanish at
the Kasner metric. Their linear terms have zero coordinate
average, since they are spatial derivatives of the variations
with spatially constant coefficients. In differentiating
the ratio against these terms one can evaluate its differential
at the background to accuracy $O(\delta^2)$ in the result.
Hence $\partial_t\langle r\rangle=O(\delta^2)$ on the
fixed strip, including parameter derivatives. Changing to
normalized induced volume on the graph also costs only
$O(\delta^2)$ since $r-u=O(\delta)$ and the normalized
density relative to the coordinate average is $1+O(\delta)$.
The final change to harmonic coordinates preserves this
geometric average.

The left side of \eqref{eq:initialratio} minus $u$, divided
by $\delta$, is therefore $a(p_2+p_3)^2/(2p_2^2)+O(\delta)$
in all fixed smooth norms. The slope is uniformly positive.
There is a unique zero $a=a(u,\zeta)$ in $[-1,1]$ for large
$R_1$, smooth and $O(\delta)$ in every fixed order by
implicit differentiation. With this choice the volume divided
by $V_*$ is $e^\zeta+O(\delta)$ in the same norms. Set it
equal to one to obtain $\zeta=\zeta(u)=O(\delta)$, again
smooth with all fixed derivatives of this order. This
returns the family to the original Kasner limit.
The identity \eqref{eq:initialratio} gives a smooth left
inverse on the data, proving the embedding assertion.

For admitted $u$ the argument with the geodesic maps
at $t_0$ now applies uniformly, with positive margins
in the volume inequalities. For $v=0$ the reference
translation is the identity for every $u$, so a fixed
slightly smaller box works on every marked torus.
The finite strip adds no crossings, since the reference
parameters stay in a compact interval in $(1,\infty)$.
The tubes give the asserted histories and singularities
for a sequence $R_1\to\infty$ starting sufficiently far out.

The estimates hold uniformly in the five functions.
To include smooth variations over a compact parameter
box, take them smooth in the norm of bounded holomorphic
functions. Lemma~\ref{lem:curveextension} applies with all
fixed derivatives on this box. Indeed the proof in
Appendix~\ref{sec:parameter} uses the same cutoffs for
every profile, and its bounds before taking real parts
hold also on small complex lines in the profiles. Cauchy's
inequality along these lines and polarization give the
required estimates after differentiation. All subsequent
steps use the same contractions and differentiated equations
with these extra parameters. For continuity in the weaker
topology of locally uniform holomorphic convergence use the
same uniform bounds, convergence on smaller discs and
continuous dependence on the fixed strip, followed by
interpolation.
\end{proof}

\begin{corollary}\label{cor:calibrated}
At each $n$ the restriction of the family to
$(I\cap\mathcal A_C)$ times the five function balls
is a continuous embedding in smooth vacuum data. Two
different points give nonisometric Cauchy data even
allowing arbitrary changes of spatial coordinates. Each
pair of data so obtained has trivial isometry group.
Their maximal globally hyperbolic developments are pairwise
conformally inequivalent even without specifying a Cauchy
surface or time orientation, and have trivial conformal
group. The parameter and function variations are independent
modulo infinitesimal spacetime coordinate and conformal changes.
\end{corollary}

\begin{proof}
Take the normal starting sets of volume fraction greater
than $1/2$. An isometry of two pairs of data preserves
\eqref{eq:initialratio}, then identifies some normal
geodesics from their respective starting sets, by volume
and Cauchy uniqueness. At their first passage the
developments contain two identified analytic patches.
Theorem~\ref{thm:freedom} gives equality of all parameters
and the identity near the passage, hence everywhere on
the connected development by geodesic continuation.
Compactness gives the embedding.

\smallskip
\noindent\emph{Recognizing the initial surface.}
By the argument of Section~\ref{sec:rigidity}, every global
conformal identification is a homothety. Indeed the conformal
factor is constant on an open set, and the Hessian equation
with constant trace propagates constancy to the connected
spacetime. Thus the image of a calibrated surface and the
target surface are compact Cauchy surfaces with nonzero
constant future expansion $k_\Sigma=-\tr K$ and the same value
\[
                      |k_\Sigma|^3\operatorname{Vol}=V_* .
\]
Both are nowhere umbilic since our data are uniformly close
to Kasner. We prove that the surfaces coincide.

For any two such surfaces with a positive maximum time
separation from the first to the second, take a maximizing
unit speed geodesic of length $l>0$ between them. It meets
both orthogonally. Write $k_i$ for the future expansions.
For a parallel orthonormal triple $E_i$
perpendicular to it take variations $fE_i$ with ends on
the surfaces. Summing the second variations of length gives
\begin{equation}\label{eq:separationvolume}
   0\ge -3\int_0^l (f')^2\,\dd t+k_2 f(l)^2-k_1 f(0)^2 .
\end{equation}
The curvature integral vanishes by the vacuum equation,
and the boundary terms come from the normal accelerations of
the endpoints. Thus $k_1>k_2$ by taking $f=1$ and, in case
of equality, $f=1+t\eta$ with $\eta$ small of the appropriate
sign. The surfaces are strictly ordered. Indeed the reverse
time separation is impossible, and at a contact the future
graph would have expansion at least that of the past one,
by the Laplacian of their difference. Different Cauchy surfaces
have positive separation in at least one direction, as one
sees on the lines of a complete timelike flow.

Opposite signs would give a maximal Cauchy surface between
them by the barrier theorem
\cite[proof of Theorem~6.1]{Gerhardt}. On that torus the
constraint gives $\Scal=\tr(K^2)\ge0$. By the rigidity
theorem of Schoen and Yau \cite[Corollary~2]{SY} the metric
is flat, so $K=0$. Its flat product development contradicts the
curvature in our analytic region. This excludes reversal
of time orientation.

Suppose now that $k_1>k_2>0$. Taking $f$ linear from
$1$ to $k_1/k_2$ in \eqref{eq:separationvolume} gives
$l\le3(1/k_2-1/k_1)$. Follow the future unit normals from
the first surface to the second. The smooth intersection map
covers the second surface even when restricted to the closed
set of normals maximizing up to intersection. Indeed every
point has a maximizing segment from the compact first surface.
Until intersection on these normals, the volume Jacobian
$J$ of the normal exponential at fixed time satisfies
\[
          J(t)^{1/3}<1+k_1t/3\le k_1/k_2,\qquad t>0 .
\]
There is no focal point before intersection
\cite[Theorem~2.5, arXiv numbering]{TG}, and Raychaudhuri's equation makes $J^{1/3}$ concave with initial value one,
slope $k_1/3$ and strictly negative second derivative at zero
by nonumbilicity. Use continuity at a focal endpoint. The
intersection Jacobian is at most $J$ since the pullback
metric subtracts the square of the differential of the
intersection time by the Gauss lemma. The area formula gives
$k_2^3\operatorname{Vol}_2<k_1^3\operatorname{Vol}_1$,
a contradiction. This proves coincidence. As both original
expansions equal one, the homothety is an isometry.

\smallskip
\noindent\emph{Infinitesimal variations.}
If a variation has the form
$\mathcal L_Z\mathbf g+2\psi\mathbf g$, then $\psi$ is constant
as in Theorem~\ref{thm:killing}. Write $b$ for the coefficient
of the future normal in $Z$ at the initial surface. By the
normal variations of $k_\Sigma$ and volume, the fixed
normalizations give
\[
   (-\Delta_\gamma+\tr(K^2))b=-\psi,\qquad
                  \int(b+3\psi)\,\dd V_\gamma=0 .
\]
Since $\min\tr(K^2)>1/3$, the maximum principle gives
$\|b\|_\infty\le|\psi|/\min\tr(K^2)$ and hence $b=\psi=0$.
This leaves only a spatial coordinate variation.
For such a variation \eqref{eq:initialratio}
first gives zero variation in $u$. Work then at this
fixed admitted $u$. A variation of the functions that is
an infinitesimal spatial coordinate change on the Cauchy
data gives an infinitesimal coordinate change on a germ just
inside the insertion patch. Indeed undo the spatial change
and evolve in wave coordinates with fixed initial lapse and
shift. On the fixed strip, extended slightly past $t_0$,
the linearized wave equations have zero data and hence zero
solution. The identification with the analytic patch varies
smoothly in its interior by the same finite-time dependence
and the normal coordinate construction at insertion. The constant rescaling
of that patch adds only a constant conformal variation.
Theorem~\ref{thm:killing} therefore gives zero variation
of the functions.
\end{proof}

By passage to a subsequence we can also separate different
curves, including in the diagonal sequence realizing every
admissible parameter eventually. Indeed on each compact
family of admitted data the invariant
\[
      \int_{\mathbb T^3}
        \left(|\operatorname{Rm}_\gamma|^2+|\nabla K|^2\right)
                                                  \,\dd V_\gamma
\]
has positive minimum if the family is nonempty. At zero
the flat torus would have parallel $K$, hence translations
preserving the data. The invariant tends uniformly to zero
along the sequence. Choose successive curves with disjoint
ranges on their admitted sets. A conformal identification
would preserve this invariant by the preceding proof.

\subsection{The Kasner horizon and a common set of observers}
\label{sec:horizons}

The large starting sets in Theorem~\ref{thm:curve} can
depend on velocity. We ask for one set on which even
accelerated observers see the prescribed history.
This leads to a criterion involving only the Kasner
light cones and the topology of the torus.

Use coordinates of periods $L_i$, and let $\pi$ be
projection from $\mathbb R^3$ to the torus. The open
set of Kasner displacements from $t=1$ on the cover is
\[
 D=\left\{\left(\int_b^1 t^{-p_i}v_i(t)\,\dd t\right)_{i=1}^3
        : 0<b<1,\quad \sup|v|<1\right\}
\]
with piecewise continuous controls. Put $\mathcal H=\pi D$.
The set $D$ is bounded, convex and open, by extending
controls by zero and varying them by small constant
vectors. Its three axial radii are
\begin{equation}\label{eq:horizonradii}
        H_i=\int_0^1 t^{-p_i}\,\dd t=\frac1{1-p_i}.
\end{equation}

Call the first passage regular if $\mathcal I$ and $S$
are defined and nonzero up to and including the first
meeting with $(-\infty,0)$, the initial value is off
the cut and $\dd\operatorname{Im} S$ is timelike at
the meeting. We work in the maximal globally hyperbolic
development. Zero winding there refers to the same
homology condition as on the torus.

\begin{theorem}\label{thm:horizons}
Fix Kasner data at $t=1$ of admissible parameter $u$ on
a rectangular torus. Let $A$ be a nonempty compact set
of starting positions. The following are equivalent.
\begin{enumerate}
\item $A+\mathcal H$ has zero winding.
\item There are smooth vacuum data converging smoothly
to the Kasner data such that, for each member of this
sequence, every past inextendible causal curve from
a neighbourhood of $A$ has a regular first passage.
For each member the set of these first passage events
has zero winding.
\end{enumerate}
In (2) we can prescribe the entire history of $u$ on
all these curves, with the five functions free. From
the first passage onwards the curves lie in a copy of
the analytic solution up to scale. The initial coordinates
can be harmonic with $\tr K=-1$ and the average
\eqref{eq:initialratio} equal to $u$. If $A+\overline{\mathcal H}$
has a neighbourhood of zero winding, the volume can
also be kept equal to $V_*=\prod_i L_i$. In both cases
the maximal development can have trivial conformal group.

More generally take varying open starting sets $A_n$ of
volume fractions $a_n$ satisfying the passage condition in (2).
Put $b_i=(1-2H_i/L_i)_+$. Then
\begin{equation}\label{eq:horizonbound}
   \limsup a_n\le\min_i b_i,\qquad
   \limsup a_n\le\prod_i b_i\quad\text{for boxes}.
\end{equation}
If $2H_i>L_i$ for any $i$, the sets are eventually empty.
When positive, the box bound is attained in the limit
on the sequence of curves following Theorem~\ref{thm:curve}.
For unrestricted shapes the largest possible limiting
fraction is the maximum of $|A|/V_*$ over compact sets
satisfying (1), allowing the empty set.

Even without zero winding, if $|\mathcal I|$ has no critical
point on the cut at any of the regular first passages, then
$\limsup a_n\le 1-|\mathcal H|/V_*$, where $|\cdot|$ denotes
flat volume.
\end{theorem}

\begin{proof}
\emph{Necessity.} Allow varying nonempty sets and pass
to a subsequence for which $\overline{A_n}$ converge in
Hausdorff distance to a compact set $E$. In (2) we have
$A\subset E$. In general $\limsup a_n\le |E|/V_*$ on this
subsequence, by using shrinking neighbourhoods and convergence
of the volume forms.

Every compact subset of $E+\mathcal H$ is reachable
from $A_n$ on a fixed earlier slice $t=t_0>0$ for all
large $n$, with no intervening passage. Indeed a control
as above still works for a neighbourhood of the desired
displacement with a strict timelike margin. Use a finite
cover, approximate the starting points by points of $A_n$,
and extend the paths vertically down to a common $t_0$.
The same coordinate paths are timelike in the perturbed
metrics by Cauchy stability on the fixed strip. There
$\mathcal I$ stays nonzero and $S$ stays off the cut
and away from zero by the distinct Kasner exponents.

From each reached point continue along the past unit
normal geodesic of the earlier slice. Concatenation gives
a causal curve covered by the hypothesis. Its first passage
depends continuously on the reached point, by transversality
and avoidance of the closed negative ray on compact segments
before the meeting. For any loop in $E+\mathcal H$ this
gives a homotopy in spacetime to a loop of first passages.
Hence $E+\mathcal H$ has zero winding under (2), proving
necessity. Here the inclusion of a Cauchy surface is a
homotopy equivalence by projection along a timelike flow.

On each line parallel to axis $i$ the points of $E$
must therefore miss an open interval of radius $H_i$
about some point of the circle. Otherwise $E+\mathcal H$
would contain the entire coordinate circle. Integrating
gives the first bound in \eqref{eq:horizonbound}.
For $2H_i>L_i$ even one point suffices to give the circle.
A Hausdorff limit of nonempty boxes is a product of
closed arcs, possibly degenerate, so their length bounds
multiply. Under the alternative hypothesis of no critical
points, $E+\mathcal H$ cannot be the entire torus by
Proposition~\ref{prop:compactcut} applied on the earlier
slice. For a missing point $z$, $E$ misses $z-\mathcal H$,
giving the last bound.

\smallskip
\noindent\emph{Finding a region for the constraints.}
Any compact subset $K$ of an open set of zero winding lies
in the interior of a set $P$ as in Proposition~\ref{prop:extension}.
We prove this since the complement of $K$ need not be
connected. Take real lifts of the coordinates near $K$
and extend them smoothly to functions $X_i$ by a cutoff.
The closed forms $\omega_i=\dd x^i-\dd X_i$ are supported
away from $K$. Split each over the components of the
complement, extending by zero. Only finitely many components
meet the supports, by compactness. Classes from different
components have zero pairwise wedge product. On the torus
this means their vectors of periods are linearly dependent,
as one sees by representing each class by a constant form.
Since the total classes span three dimensions, all nonzero
classes must come from one component. Enclose the supports
in this component in a smooth connected domain $\Omega$
compactly contained there, by joining finitely many balls
and taking a smooth enlargement. Outside these supports
$\dd x^i$ are exact, since the other pieces of $\omega_i$
are exact. This gives the desired lifts near
$P=\mathbb T^3\setminus\Omega$.

\smallskip
\noindent\emph{Sufficiency.}
Under (1), temporarily multiply all periods by $\lambda>1$,
identifying the tori by angles. In the original coordinates
the closed displacement set is now $\pi(\lambda^{-1}\overline D)$,
contained in $\mathcal H$ by convexity. Use the preceding
construction with
\[
                   K=A+\pi(\lambda^{-1}\overline D).
\]
Under the neighbourhood hypothesis we can take $\lambda=1$.
We may enlarge $K$ to have flat volume fraction arbitrarily
close to one, while keeping a neighbourhood of zero winding.
Indeed take first a compact neighbourhood within the open
set of zero winding, then adjoin finitely many disjoint
closed boxes in its complement, keeping small gaps.

Choose $t_0$ small and work at $t_0$ with the normalized
periods of Theorem~\ref{thm:near}. Lift a neighbourhood
of $P$ to $\mathbb R^3$ by its three real coordinates.
This map is injective since it projects to the identity.
The distance from the lifted $K$ to the exterior of the
lifted interior of $P$ tends to infinity in normalized
units, since every dilation factor $t_0^{p_i-1}$ tends
to infinity. Make this margin greater than $4C_0$ in
Lemma~\ref{lem:horizon}. Now fix $t_0$. One finite box
on the cover contains the whole lifted neighbourhood
after shrinking it slightly. Prescribe the normalized
analytic data of that lemma on the box and use their
restriction on the torus near $P$.

Apply Proposition~\ref{prop:extension} and the fixed strip
argument of Theorem~\ref{thm:curve}. The calibration of
both the ratio and the volume $\lambda^3 V_*$ applies
unchanged. It uses only \eqref{eq:ratioextension} and
smooth dependence on $a$ and the small period variation
$\zeta$, for which the margin persists. The tube
\eqref{eq:tube} uses distance to the complement of the
lifted interior, with a slight inward shrinkage. The proof
there needs only the Lipschitz bound for the distance,
and each loop in the tube deforms to a loop in the lifted
region of the insertion slice. Hence it has zero winding.

All past curves from $A$ reach $t_0$ arbitrarily close
to $K$ as $R_1\to\infty$, uniformly in the five functions.
Indeed their velocities on the fixed strip in the original
periods satisfy
$\sum_i(\lambda t^{p_i}\dot x^i)^2\le1+o(1)$ with $t$
as parameter. The graph and coordinate corrections are
$o(1)$. Integration gives the assertion by the definition
of $D$, approximating bounded measurable controls in $L^1$
on the fixed strip. Thus for large $R_1$ a neighbourhood
of $A$ enters the protected region. The strip adds no
crossing. By the enlargement of $K$ a fraction greater
than half of the normals also enters this region, since
their arrival map tends to the identity. Thus the argument
of Corollary~\ref{cor:calibrated} gives triviality of
the conformal group. Take $\lambda\downarrow1$ or
$\lambda=1$ as applicable, choosing the errors to tend to
zero in every fixed order.

This also gives the assertion on unrestricted shapes.
If the supremum of limiting fractions is positive, take
a diagonal sequence approaching it with data approaching
Kasner. A Hausdorff limit satisfies (1) by necessity, and
its volume fraction is at least the supremum. Conversely
every nonempty compact set satisfying (1) is covered
by the construction, proving equality and attainment.

Finally on the curves of Theorem~\ref{thm:curve} take the
protected box at $t_0$ to omit at most a strip of width
$\eta$ at each face of a fundamental rectangle in the original
periods. This is possible uniformly on $I$ for small $t_0$.
Since the coordinate displacements are at most $H_i+o(1)$,
remove strips of width $H_i+2\eta$ on both sides of each
axis on the initial surface. All curves from the remaining
box enter the same contractible tube. Taking $\eta\downarrow0$
in the diagonal choice proves attainment.
\end{proof}

\smallskip
\noindent\emph{A larger set with oblique sides.}
Condition (1) means precisely that $A$ has a compact lift
$\widetilde A$ such that $\pi$ is injective on $\widetilde A+D$.
Indeed lift $A+\mathcal H$ and follow segments with displacements
in $D$. Conversely the inverse of this injective projection
gives the required lift. This allows more room than the
box bound, even at fixed volume.

For example take $L_1=L_2=L$ large and $L_3>2H_3$.
The support function of $D$ is
\[
              h(n)=\int_0^1\left(\sum_i n_i^2 t^{-2p_i}\right)^{1/2}
                              \dd t
\]
by pointwise maximization. Put $0<c<H_1+H_2-h(e_1-e_2)$,
possible by strict inequality in the integrand.
Use $r=c/L$, $n_1=e_1+r e_2$, $n_2=e_2+r e_1$, $n_3=e_3$.
Take the parallelepiped
\[
           \widetilde A=\{x: 2|n_i\cdot x|\le L_i-2h(n_i)
                                  \text{ for }1\le i\le3\}.
\]
If two points of $\widetilde A+D$ differ by a period vector,
its third component vanishes and the first two, $Lk_1,Lk_2$,
satisfy $|k_1+r k_2|,|k_2+r k_1|<1$. Thus the only nonzero
possibility is $k_1=-k_2=\pm1$. But the width in the
direction $e_1-e_2$ is
\[
       \frac{2L-2h(n_1)-2h(n_2)}{1-r}+2h(e_1-e_2)<2L
\]
for large $L$. Indeed $h(n_i)=H_i+o(r)$ by dominated
convergence of the difference quotients. Using this again,
\[
 \frac{|\widetilde A|}{L_3-2H_3}
   =\frac{(L-2h(n_1))(L-2h(n_2))}{1-r^2}
   =(L-2H_1)(L-2H_2)+c^2+o(1).
\]
A slight shrinkage gives strict separation also for
$\overline D$, preserving the gain. The fixed volume
construction therefore applies.

\section{A continuum of histories in one spacetime}\label{sec:continuum}

A finite collection of regions with different histories
leaves a spatial question. Can observers falling towards
the same singularity see different sequences at arbitrarily
small spatial separations? At the initial surface there is
a lower bound on the size of each protected box. Near the
singularity the remaining optical distance tends to zero.
We shall change the prescribed parameter on successively
smaller boxes there.

Use the marked torus coordinates and directions of
Theorem~\ref{thm:near}. Denote by $m_t,m_n,m_0$ the
products of normalized coordinate volume with, respectively,
normalized Lebesgue measure on the open velocity ball,
normalized area on its boundary and unit mass at zero.
Thus $m_0$ samples just the past normals to the marked
surface. Use proper time for timelike observers and initial
normal energy one for null observers. Say two past endless
curves have the same endpoint if their chronological futures
\[
                   I^+(\gamma)=\bigcup_{p\in\gamma} I^+(p)
\]
coincide in the maximal development. Only their tails
matter for this definition.

\begin{theorem}\label{thm:continuum}
Let $D\subset(1,\infty)$ be measurable of positive Lebesgue
measure and let $u_*>1$ be in its measure support. On any
fixed rectangular torus, in every smooth neighbourhood of
the Kasner data of $u_*$, there are smooth vacuum data with
$\tr K=-1$ in harmonic spatial coordinates with the following
properties, for any $\epsilon>0$. Their maximal globally
hyperbolic development has trivial conformal group.

\begin{enumerate}
\item A common compact set $K$ of initial states has measure
greater than $1-\epsilon$ for \emph{each} of $m_t,m_n,m_0$,
also with induced volume for position. The record of every
$z\in K$ is the full continued fraction of $u(z)\in D$.
Two states in $K$ have the same record if and only if they
have the same endpoint. Each of these endpoints is reached
by exactly one normal from the entire marked surface.
This normal belongs to $K$. Each of its segments from
the mark uniquely maximizes proper time from the surface
to its other end.
\item The endpoints on $K$ admit three real coordinates
$Y(z)$. They are restrictions of smooth submersions, on
each of the three spaces of initial states. The distributions
of $Y$ on the retained sets have bounded densities in
three dimensions. The parameter $u$ is a one-to-one function
of $Y$ on $Y(K)$, extending smoothly with all positive
order derivatives zero there. Its image has Hausdorff
dimension zero. The distribution of $u$ has no atoms for
any of the three populations. In particular the starting
position of the unique normal gives such coordinates.
\item The geodesics have finite affine length,
$|\mathcal I|\to\infty$, transverse crossings with timelike
conormal, and the forecasts \eqref{eq:forecast},
\eqref{eq:fine} and Theorem~\ref{thm:prediction} with
the scales of their own parameters. On an open set
containing them from the first passage onwards, the only
local conformal identifications are restrictions of the
identity. There the curvature is of type I and $k_{\rm W}>0$
has timelike gradient.
\item At arbitrary late events $p$ on each such geodesic
the pointed geometries
\begin{equation}\label{eq:chartpair}
      \left(k_{\rm W}(p)^2\mathbf g,\,
       \frac{u_{\rm W}}{k_{\rm W}(p)},\,
       \frac{n_{\rm W}}{k_{\rm W}(p)},\,
       \frac{k_{\rm W}}{k_{\rm W}(p)}\right)
\end{equation}
have smooth subsequential limits in charts on increasing
boxes. The complete list in these charts consists of
\eqref{eq:kasnerlimit} and \eqref{eq:taublimit} up to
spatial coordinate changes. Every such limit occurs, with
both fields the slice normal and the scalar its negative
divergence. The curvature maxima on the $k_{\rm W}$ slices
obey the criterion \eqref{eq:peak}. The expansion rates
fill the disk of Corollary~\ref{cor:disk} in the limit,
with the laws of Theorem~\ref{thm:transitionlaw}.
\item The Gauss frequencies and the counting laws
\eqref{eq:denominator}, \eqref{eq:statistics} and
\eqref{eq:passagerate} hold. The first-passage jets satisfy
Theorem~\ref{thm:circle} and Corollary~\ref{cor:paths}.
Theorems~\ref{thm:growth} and \ref{thm:affine}
hold with $\delta_\gamma=1$, in particular the accumulation
set of $\log|\mathcal I|/\log(1/\tau)$ is $[2,3]$.
Theorem~\ref{thm:occupation} holds for
$(\mathcal J^{\rm W},S)$, with $\delta=1$ in $T$ and
$\delta=0$ in $\Theta$, including the sharp moment threshold.
All three clocks have the sampling laws and exceptional
spacings of Theorem~\ref{thm:sampling}.
\end{enumerate}

Every past inextendible causal curve from the mark to one
of these endpoints has its complete record and has no
accumulation point at the singular end in any continuous
Lorentzian extension. The limits in \eqref{eq:chartpair},
the laws of Theorem~\ref{thm:transitionlaw} and the
sampling of $(\mathcal J^{\rm W},S)$ in $\Theta,\Xi$
hold on every such causal curve. At each endpoint
the past geodesics from the mark are parametrized by the
limiting spatial covector in the coordinates of the proof,
arbitrary for timelike geodesics and taken up to positive
scale for nonzero null momenta. They satisfy parts 3--5
with one change.
At each endpoint there is exactly one timelike geodesic,
up to parametrization, with bounded energy relative to
$u_{\rm W}$ at late times. On it the growth, affine and $T$ laws
use $\delta_\gamma=0$, and the logarithmic curvature
growth quotient tends to four.
All these geodesics have vanishing Jacobi volumes or
areas as in Theorem~\ref{thm:strong}.
\end{theorem}

The two distinguished geodesics at an endpoint are
different. The normal that maximizes proper time from the
initial surface has diverging energy relative to the
principal observer. The one with bounded energy arrives
at the initial surface obliquely.

Thus even on a \emph{single} constant mean curvature surface
the history can vary among the normal geodesics. The three
coordinates of an endpoint are auxiliary. Equality of
endpoints and equality of records each have an intrinsic
meaning. The distinction between their distributions is
essential. A set of parameters of dimension zero will
suffice to realize the full time laws on almost all of the
initial volume.

\subsection{The first family of observers}\label{sec:refine}

Choose a compact perfect set $P\subset D$, close enough
to $u_*$ for the corresponding Kasner data to be in the
given neighbourhood. Require all the almost sure conclusions
above, with $d_j\le C_0 j^2$ for every $j$ and some common
$C_0$, so in particular \eqref{eq:digits} holds uniformly.
Such a set exists by
Section~\ref{sec:arithmetic} and inner regularity, taking
the support of Lebesgue measure restricted to a suitable
compact set of positive measure. We can later pass to a
smaller perfect set. Take one $\mathcal A_C$ containing $P$
and use the family of Lemma~\ref{lem:curveextension} with a
fixed profile \eqref{eq:rigidB} and common large $R_1$.

Begin with one parameter $u_0\in P$. Insert its solution
at $t_0$ as in Theorem~\ref{thm:near}. We use the two
systems of units from that construction. On the strip
ending at the marked CMC surface the periods have their
original values. At the insertion surface use the metric
divided by $t_0^2$ and spatial coordinates
$X^i=t_0^{p_i-1}x^i$, writing $X=z'$ for the coordinates
of Lemma~\ref{lem:horizon}. The coordinate covector for
unit timelike geodesics changes by the factors $t_0^{-p_i}$,
with the same convention for scaling null momenta.

Use $\pi^*_3$ as in \eqref{eq:lastprojection} for the third
component of the limiting covector in the limiting coframe.
For timelike phase volume the spatial endpoint map has
rank three and $\pi^*_3\ne0$ almost everywhere
on protected entries by Proposition~\ref{prop:endpoint}.
Indeed geodesic propagation between spacelike slices is
symplectic, by restricting the canonical two-form to the
mass shell where its kernel is the geodesic direction.
The momentum in an orthonormal frame at the mark is
$v/\sqrt{1-|v|^2}$. For null states first multiply the
tangent by an independent scalar in $(1,2)$, obtaining an
absolutely continuous measure on a momentum annulus.
Scaling affects neither the endpoint nor the nonvanishing
condition, so the assertions descend to the sphere.

For normals to the marked surface we will need an estimate
down to the singularity. Write $\delta=R_1^{-1}$ and use
phase variables $\zeta=(X,p)$ on the insertion side, where
the covector in normalized units is $\widehat\pi=\delta p$.
Write the Hamiltonian for these variables as
\begin{equation}\label{eq:smallmomentum}
       H-\beta\cdot p,\qquad H=|Q|,\qquad
       Q=\big(m\widehat N/\delta, (p(\widehat N\widehat e_i))_i\big).
\end{equation}
Here $\widehat N,\beta,\widehat e_i$ are lapse, shift and
orthonormal spatial frame in the normalized metric, using
the triangular frame in the original labels, transformed
to $X$. Indeed both momentum and Hamiltonian have been
divided by $\delta$. For the exact solution $\beta=0$.
Put
\[
  e(s)=\sup|\partial_X Q|,\qquad
  l(s)=\sup|\partial_\zeta^2 Q|,\qquad
  A(\gamma)=\int_{s_-}^\infty
    \frac{|\partial_\zeta Q|^2}{H}(s,\zeta_\gamma(s))\,\dd s
      \quad (m=1).
\]
The suprema are over the spatial box and a fixed large
momentum box. We allow any sufficiently large fixed box
after $t_0$ is fixed.

\begin{lemma}\label{lem:normalcontrol}
Use one box with fixed angular gaps. Take $t_0$ sufficiently
small, then let $R_1$ increase. One can choose extensions
converging smoothly to the reference data with the following
properties.
\begin{enumerate}
\item At entry the marked normals are a graph $p=p(X)$
with uniformly bounded $C^1$ norm. We have
$\int(e+l)\,\dd s=o(1)$, and the total displacement in
$X$ of normals in the protected part is $o(1)$.
\item In any fixed closed box of protected entry positions
there is a compact subset missing volume $o(1)$ on which
$\pi^*_3\ne0$ and $A(\gamma)=o(1)$ uniformly for
the marked normals.
\end{enumerate}
\end{lemma}

The point of the integral in part 2 is that it need only
be small on \emph{one} of two neighbouring geodesics.
By \eqref{eq:normderivative} and Gronwall, the separation
$\Delta\zeta$ from any second normal remaining in the
box satisfies, for every $s$,
\begin{equation}\label{eq:nofocus}
 |\Delta\zeta(s)-\Delta\zeta(s_-)|\le
             (e^{4a}-1)|\Delta\zeta(s_-)|,\qquad
 a=A(\gamma)+\int l\,\dd s .
\end{equation}
A shift adds at most $\int\sup|\partial_\zeta^2(\beta\cdot p)|\,\dd s$
to $a$. The bound works also on shorter intervals, using
just the integrals there. Thus up to an arbitrarily small
relative error the spatial separation always equals the
entry separation. Appendix~\ref{sec:normals} proves the
lemma by averaging over perturbations supported entirely
outside the prescribed region.

\subsection{Changing the prescribed history}
\begin{lemma}\label{lem:replace}
Suppose a compact Cauchy surface contains a box on which
the data are those on a regular slice of a solution of
Theorem~\ref{thm:freedom} or of the polynomial family
with independent $B_y,B_z$.
In finitely many disjoint closed subboxes in its interior
one may substitute any sufficiently close smooth vacuum data
given in fixed neighbourhoods of the subboxes. The result is
smooth vacuum data, unchanged outside those neighbourhoods.
For any required finite order the change on the whole surface
can be made arbitrarily small in that order by requiring
sufficient closeness of the replacements in finitely many norms.
\end{lemma}

\begin{proof}
Use disjoint smooth collars strictly inside the given
neighbourhoods surrounding the subboxes, rounding the
corners outside the subboxes. On each collar interpolate
the metric and covariant second fundamental form by a
fixed cutoff constant near each boundary. The constraint
error is supported on a fixed compact subset of the interior
and tends to zero in every prescribed finite norm.

We use the localized deformation theorem of Chru\'sciel
and Delay \cite[Theorem~5.9 and Corollary~5.11, arXiv
numbering]{CD}, as in their proof of Theorem~8.15.
Here the reference data on the closed collar are smooth
up to its boundary, so the decay conditions (5.10) there
hold for a smooth boundary defining function $x$. The
kernel of the adjoint of the linearized constraints on
the open collar is zero. Indeed a vacuum Killing initial
datum gives a spacetime Killing field near an interior
point where it is nonzero \cite{KID,CIP}, excluded by
Theorem~\ref{thm:killing}. Consequently the projection
in the deformation equation is the identity. The source
is the negative of the cutoff error. Its compact interior
support makes it small also in the required exponentially
weighted spaces. The correction extends smoothly by zero
across both boundaries. For smallness in a prescribed
$C^r$ norm take Sobolev order $k>r+3$ in that theorem.
The small solution from the local inverse there tends to
zero in the weighted Sobolev norms as the source tends to
zero. These control the ordinary norms of order at most
$k$, since the exponential in $1/x$ dominates the inverse
powers from removing the derivative weights. Sobolev
embedding gives the assertion. The constants in this
application can depend on every collar and on the slice.
\end{proof}

We detail the finite-time identifications used with this
lemma. Take a compact slab from a short collar beyond the
marked surface up to the spacelike Cauchy surface where
the data will be changed. After a sufficiently small change
there, the development on the slab can be made as close as
desired in any given finite number of derivatives, with
spatial labels at that Cauchy surface fixed. Use a Cauchy
temporal function with this surface as one level \cite{BS},
extend the slab a little and use wave map gauge relative to
the reference metric with the same initial lapse and shift.
This is finite-time Cauchy stability \cite{Cauchy}, applied
successively on a finite cover of the time interval. We
restore the marked CMC graph and harmonic coordinates as
in Theorem~\ref{thm:near}. A small change of identification
supported near that graph puts it back at the fixed mark.

On a smaller box where the new data come from a nearby
comparison metric, use its coordinates also on a short
collar on the side already constructed. Indeed geometric
uniqueness identifies the two metrics near that part of
the slice. The change of coordinates there is close to
the identity in the required norms, as is seen by using
Gaussian normals from the common slice in both descriptions.
It fixes the slice pointwise. Interpolate the difference
from the identity by a cutoff in a slightly larger collar.
Smallness in $C^1$ suffices for a diffeomorphism. Thus the
new analytic tubes attach smoothly in the same coordinates
over the smaller boxes. These choices require only finite
orders at any one step.

\subsection{Separating finite regions from one another and from the limits}
\label{sec:discrete}

A local conformal map in our smooth region must be a homothety
by the argument of Section~\ref{sec:rigidity}. We need a test
which excludes such maps stably on compact sets, including
maps with very large factors.

Use orthonormal frames with time axis $u_{\rm W}$, with
either spatial orientation, and put
\[
             J_l=k_{\rm W}^{-l-2}\nabla^l\operatorname{Rm}
\]
in frame components, with all indices down. These are
the curvature derivatives in the frames of the normalized
metric at the centre, the scale held constant in taking
derivatives. On a compact set of type I points with
$k_{\rm W}>0$ and $\mathcal I S\ne0$ impose two conditions
for some finite $r$.
\begin{enumerate}
\item The list $(J_l)_{0\le l\le r}$ is injective on the
indicated frames over this set.
\item At every such frame
\begin{equation}\label{eq:ranktest}
       \iota_Z J_{l+1}+B\cdot J_l-(l+2)c J_l=0
                              \qquad (0\le l\le r)
\end{equation}
implies $(Z,B,c)=0$. Here $Z\in\mathbb R^{1,3}$ contracts
the first derivative slot, $B\in\mathfrak{so}(1,3)$ acts
by varying the frame in every slot, and $c\in\mathbb R$.
\end{enumerate}
The second test allows independent variations of centre,
frame and log scale, measuring centre displacement in the
normalized metric. In particular the list is an immersion
on the bundle with prescribed time axis. These tests exclude
nonidentity local homotheties between points of the set.
Indeed the sign of $k_{\rm W}$ fixes the time direction,
and after normalization the corresponding lists agree.

Both tests persist on a small neighbourhood and under small
changes in sufficiently many derivatives. The frame bundle
over the compact set is compact, and for nearby metrics it
can be identified locally by projection and orthonormalization.
At each frame a square submatrix of the list differential
is invertible, so the corresponding components give an
injective map on a small coordinate ball, stably by $C^1$
closeness to an invertible linear map after centring.
A finite cover handles the diagonal of the space of pairs.
The remaining compact set of pairs is separated by a positive
distance of images. Compactness gives the same tests on a
slight thickening.

The tests hold on every compact subset of the exact analytic
tubes with distinct parameters. To see this first take all
orders. Equality of two lists identifies the two normalized
metrics in exponential coordinates. Indeed along each
radial geodesic the lists give the Taylor series of curvature
in parallel frames. The Jacobi equations give the Taylor
series of the pulled back metrics and analyticity gives
equality. By Theorem~\ref{thm:rigid} the frames coincide.
Likewise, given a solution of \eqref{eq:ranktest} at all
orders, vary centre, frame and scale with this tangent.
In the same exponential charts the first variation of
the metric has zero Taylor series, hence vanishes by
analyticity. This gives an infinitesimal homothety, since
the pulled back metrics differ by changes of charts and
constant factors. Its local flow is trivial by
Theorem~\ref{thm:rigid}. Thus $c=0$ and the centre and
frame variations vanish by evaluating the charts and their
differentials at zero. Finite dimensionality now gives
\eqref{eq:ranktest} at finite order at each point. Take a
finite cover, then separate the compact complement of
the diagonal neighbourhoods as above, increasing $r$ if
necessary.

There is a compact set $\mathcal H$ of lists against which
the second test is particularly useful. Take the homogeneous
limits of Proposition~\ref{prop:limits} in frames with their
normal time axis. Their lists are compact in the product
topology, by the compact set of possible initial matrices
and brackets in \eqref{eq:limitode}, including the limits
with zero bracket, and compactness of the spatial rotations.
The lists use the limiting scale even at a flat metric.
Each fails \eqref{eq:ranktest} at every order, by spatial
translations of the homogeneous group. Thus the lists over
any compact set satisfying that test are separated from
$\mathcal H$ already in finitely many components. On the
other hand the lists of the whole comparison family approach
$\mathcal H$ uniformly at late times. Indeed every sequence
has a subsequence converging to such a list by
Proposition~\ref{prop:limits} and Theorem~\ref{thm:localclock},
whose bounds are uniform on $P$.

\subsection{Subdividing the region of contraction}\label{sec:charts}

Fix the coordinates $z'$ of Lemma~\ref{lem:horizon} for
$u_0$. Use the same map $z'\mapsto\mathbf y$ for every
comparison metric, the same constant multiplier $t_0^2\mu^2$
and a translation of $s$ placing all first slices at
$s=s_0$, the original value for $u_0$. Write $\bar g(u)$
for the resulting family. Keep $u$ in a small relative
cylinder about $u_0$ in $P$. The translated times are
comparable to the original ones. The spatial box is fixed,
with image well inside the smaller label box of
Theorem~\ref{thm:rigid}.

Use a common smooth strict bound $h(s)$ on the coordinate
speed of causal curves in $z'$ and write
\[
                      L_*(s)=\int_s^\infty h(t)\,\dd t .
\]
We can take $L_*(s_0)$ bounded independently of the box size.
Indeed take the bound of Lemma~\ref{lem:horizon} with slack
for $u_0$. On the tail one can use $h(s)=e^{-s^{1/8}}$,
since $P_2=s^{1/2+o(1)}$ uniformly on $P$ by
\eqref{eq:subpower} at fixed $R_1$ and fixed chart. On
the remaining compact interval use continuity, restricting
the parameter cylinder. At late times this $h$ also bounds
the spatial Lipschitz constants of the velocities with
a fixed control in the closed unit ball. In lapse and
shift notation these velocities are
\begin{equation}\label{eq:controls}
          -\beta+N e_i v^i,\qquad |v|\le1
\end{equation}
with the spatial frame from the triangular coframe in
the original labels, transformed to $z'$. This follows
from the derivative bounds in Lemma~\ref{lem:frameode}.
All speed bounds will have strict margins on compact
intervals.

We explain how to obtain a whole region on which the smooth
metric approximates a different analytic metric at each
endpoint. Proximity can be required with any prescribed
accuracy at late times. We take a small enough error even
for a crude comparison of geodesic equations backwards.

\smallskip
\noindent\emph{The initial box and the induction hypotheses.}
Fix a bound $L>L_*(s_0)$ independent of box size and
$R_1$. Write $d$ for distance to the exterior of the first
box in $X=z'$. As in Theorem~\ref{thm:near} choose the
angular gaps and then $t_0$ small enough that entries
at $d>40L$ have measure close to one in each population
for all large $R_1$. Use Lemma~\ref{lem:normalcontrol}
with the closed box
\[
                         E=\{d\ge35L\}.
\]
Keep its compact set of normal entries, missing an
arbitrarily small volume of $E$ as $R_1$ increases.
By \eqref{eq:nofocus} their endpoint map as a function
of entry position differs from the identity by $o(1)$
in value and derivative. For the derivative use
Proposition~\ref{prop:endpoint} and compare with arbitrary
nearby normals.

Trim the timelike velocity ball near its boundary and
near zero, keeping the normal states and null sphere
separately. On the timelike and null sets keep compact
subsets entering at $d>40L$ with $\pi^*_3\ne0$
and endpoint rank three. The loss within these sets
can be made arbitrarily small by Section~\ref{sec:refine}.
Write $m_*=(m_t+m_n+m_0)/3$. We will first make the total
loss in $m_*$ small and then match the endpoints of all
three populations.

At stage $n\ge0$ we have a compact Cauchy surface $\Sigma_n$,
beginning with the insertion surface. On it are finitely
many disjoint boxes. A box with index $b$ carries exact
comparison data of parameter $u_b$ at a time $s_b$, and
hence the tube \eqref{eq:tube} into its past. Set
$L_b=L_*(s_b)$ and let $d_b$ be distance to the complement
of the box in $z'$. Each box has a disjoint compact set
$K_b$ of initial states whose geodesics enter at $d_b>30L_b$.
They now have a smooth map to their final positions $Y_n$
in $z'$ and momenta $\pi_{\infty,n}$ in $\mathbf y$ in
the exact tubes. We retain rank three on each population
and $\pi^*_{3,n}\ne0$ in the limiting coframe of each patch. Each box has a relative
parameter cylinder about $u_b$ in $P$, disjoint from those
of the other boxes. All compact subsets of the preceding
retained regions and of the current tubes at $d_b\ge10L_b$
taken together satisfy the two tests of
Section~\ref{sec:discrete}. These conditions hold initially.

\smallskip
\noindent\emph{Choice of the next slice.}
In each box the endpoints satisfy $d_b>29L_b$.
Choose a finite grid of small cubes in $d_b>20L_b$
covering them, with mesh less than $2^{-n}$. Trim thin
strips at the faces, leaving closed inner cubes with
room for slightly larger disjoint boxes and surrounding
collars inside the grid cubes. Assign to each inner cube
the compact subset of $K_b$ whose current endpoint lies
in it. The loss of $m_*$ can be made arbitrarily small.
Indeed the distribution of $Y_n$ is absolutely continuous
on each population by submersion and change of variables
in finitely many coordinate neighbourhoods. Drop cubes
with no assigned states.

Now choose in each parent a time $s_a>4s_b$ in a gap
after an era ending, as late as necessary. Require
$40L_*(s_a)$ smaller than the margins from inner cubes
to the boundaries of their enlargements. The positions at
$s_a$ are within $L_*(s_a)$ of the chosen endpoints.
Make the slices over the grid cubes part of a single
smooth compact Cauchy surface $\Sigma_{n+1}$. Use the graph
of Section~\ref{sec:torus} with height
$\int_{s_b}^{s_a}h$ in optical time on $d_b\ge10L_b$,
supported in $d_b>3L_b$ and gradient of norm below $1/2$.
Such cutoffs follow by smoothing a ramp in the distance.
Off the central regions push the graph slightly farther
into the past so that the two Cauchy surfaces are strictly
disjoint. This is possible by a small timelike flow with
cutoff, preserving spacelikeness. The part of the region
retained between the two surfaces in this parent is
\begin{equation}\label{eq:prism}
                 s_b\le s\le s_a,\qquad d_b(z')\ge10L_b .
\end{equation}

\smallskip
\noindent\emph{Changing the data.}
In each enlarged cube insert the corresponding comparison
data on this same slice for a distinct new parameter,
using Lemma~\ref{lem:replace}. All parameters can be taken
arbitrarily close to the respective $u_b$ within their
cylinders, by perfectness. Use new disjoint subcylinders
fixing at least the digits through the next era after the
cut. Shrink them further whenever necessary. The slices
remain in the indicated gaps. Enlarge the insertion regions
slightly within the collars if needed for the coordinate
identifications of Section~\ref{sec:refine}.

Here are the smallness choices. Each concerns compact
regions and finitely many derivatives at this step.

\begin{enumerate}
\item In every new region \eqref{eq:prism} require
\begin{equation}\label{eq:matching}
  |\partial^l(\mathbf g-\bar g(u))|(s,z')<
                  \exp(-\exp(s^2)),\qquad 0\le l\le n+10 ,
\end{equation}
for every descendant parameter, in the common coordinates.
This is possible since the old metric there was exactly
$\bar g(u_b)$, and $s_a$ is now fixed. Include the speed
and Lipschitz bounds above, the strict curvature and clock
conditions, and the exact crossing decisions from the
parent, including timelike conormals and forecasts. These
hold stably by compactness, taking the full event graphs
between cuts. Indeed away from small neighbourhoods of
the transverse graphs the signal stays a positive distance
from the closed cuts. The same argument applies to the
first region and the strip preceding it, where there are
no crossings before insertion.
\item On the new assigned sets the geodesics still enter
with the required margins, by finite-time dependence.
Their new endpoint maps are as close as desired in any
fixed smooth norms on neighbourhoods of these compact
sets. In fact propagate to the new slice on the old slab,
then use Proposition~\ref{prop:endpoint} in the new patch.
Before any change this composition gave the old endpoint
map. This retains rank, nonvanishing and the indicated
entry margins. The same reasoning applies to derivatives
in the three normal position variables. On the assigned
normals retain also the small upper bound for $A(\gamma)$
in Lemma~\ref{lem:normalcontrol}, allowing a summable
increase as small as desired. Indeed its integral on the
exact tails is continuous uniformly near these compact
sets. In the fixed coordinates and units the proof of
\eqref{eq:normlower} for $\pi^*_3\ne0$ gives
the same integrable bounds for $|\partial_\zeta Q|^2/H$,
with constants now allowed to depend on $R_1$.
\item The two frame tests persist on the enlarged family
of regions. Indeed before the change take the compact
retained part up to and including the new cuts. Its lists
are separated in finite order from $\mathcal H$.
Thus for some finite $s'>\max s_a$ its points are separated
from \emph{all} points with $s>s'$ in the new exact tubes,
even after small changes. Through $s'$ keep the two tests
by openness on the old compact regions, including the
prospective tubes up to $s'$. For pairs of points both
beyond their cuts the new tubes themselves have the tests
on compact sets by analyticity and distinct parameters.
Increasing the finite order on a given compact set proves
the induction hypothesis. This argument also retains the
sign conditions on the curvature invariants.
\end{enumerate}

\subsection{Taking the smooth limit}

Choose the initial and successive losses of $m_*$ with
sum below $\eta$, as small as desired. At each change keep
all earlier strict conditions. We spell out the convergence
choices, since both the spacetime metric and the observer
maps must survive infinitely many changes.

Identify each old compact slab from the future collar of
the mark to the new cut as in Section~\ref{sec:refine}.
Together with the new tubes this gives an increasing
sequence of domains with the same coordinates on earlier
regions. The first and last slices of each slab stay
spacelike. Keep a
temporal function on each compact strip between cuts,
initially the restriction of a Cauchy temporal function
of the finite development \cite{BS}. There is no requirement
on its boundary values.
Require the changes on the first $n$ slabs in $C^n$ to
be less than $2^{-n}$, using fixed finite atlases. For a
strict condition first imposed at stage $i$, take a
tolerance $\epsilon_i>0$ on the relevant compact sets,
in sufficiently high finite order, preserving that condition.
At step $n>i$ bound the additional changes also by
$2^{i-n-1}\epsilon_i$ there. These choices apply to
\eqref{eq:matching}, the frame tests, the compact family
of retained geodesic segments through the cut, and
the temporal and signature conditions. They are possible
after all cuts and collars at this step have been fixed.

On each strip the chosen function remains temporal.
A causal curve confined to that
strip has bounded length in any fixed auxiliary Riemannian
metric, by the increase of this function and compactness.
Thus it reaches the appropriate spacelike boundary if
continued. This is the only property needed.

The resulting smooth vacuum metric on the union has the
marked torus as a Cauchy surface. From each point on its
past side a future inextendible causal curve reaches the
mark through finitely many compact strips by the preceding
argument. The short future collar has the corresponding
property towards the past. The mark has the required
gauge by smooth convergence. Use the maximal development
of these data. Each cut is still Cauchy there. Indeed,
project along a complete timelike flow to the mark. Each
compact spacelike cut projects by a covering of degree
one by the intervening product, hence is a graph.
It is Cauchy since it lies between two compact Cauchy time
levels and crossings are possible in only one direction.

Let $K$ be the intersection of the decreasing finite unions
of assigned compact sets. It has $m_*$ measure at least
$1-\eta$. The endpoint maps on
$K$ are restrictions of smooth maps. To see this, at each
change extend the differences of the maps
$(Y_n,\pi_{\infty,n})$ by fixed smooth cutoffs in disjoint
neighbourhoods of the new assigned sets before adding them
to the previous extensions. The neighbourhoods can be
chosen before changing the parameters, using the strict
entry margins. Require the extensions of the differences
to be summably small in $C^{n+1}$ and the total $C^1$
change small enough to keep the initial ranks and momentum
nonvanishing on $K$. This works in the timelike and null
spaces separately. The construction in the velocity ball
includes the normals. Denote the resulting limits by
$Y,\pi_\infty$.

At each descent the endpoint stays inside the assigned
enlarged cube, and all subsequent boxes are nested there.
Thus $Y$ is the unique point of the nested boxes. The
geodesic in the limiting metric really has that endpoint
position. It enters every assigned box at $d_b>30L_b$
and traverses \eqref{eq:prism} by the speed estimate.
The entry positions tend to $Y$, and
$|z'(s)-Y|\le L_*(s)$. The limit momentum is also the
one just constructed. In fact on the exact tails the
difference from the momentum at any late cut tends
uniformly to zero by \eqref{eq:freeze}, using the bounded
terminal momenta and integrating backwards. At the creation
of cut $n$ require the subsequent total change of momentum
there on the retained states to be less than $2^{-n}$,
by the same finite-time tolerances. Thus the momenta at
the cuts tend to $\pi_\infty$. Between cuts use
\eqref{eq:freeze} again, since \eqref{eq:matching} changes
its coefficients by smaller errors. In \eqref{eq:controls}
the shift adds just $-\beta\cdot\pi$ to the Hamiltonian.

Finally assign the constant $u_b$ on each box at its level.
These functions on the retained boxes have a common smooth
limit on $Y(K)$ in the following sense. Starting from $u_0$,
add each constant change times a smooth cutoff equal to one
near the corresponding closed box and supported inside its
grid cube. As before require the increments to be summably
small in $C^{n+1}$. The resulting smooth function $\psi$
has all positive order derivatives zero on $Y(K)$ and
$\psi(Y)$ belongs to every ancestral cylinder. Distinct
points eventually lie in different boxes, giving distinct
parameters. Taylor's theorem gives a bound
$C_m|Y-Y'|^m$ for their parameter difference for every $m$.
Covering the compact three-dimensional label set by small
cubes proves that its image has Hausdorff dimension zero.
A finite cover by submersion charts on each compact
population gives bounded densities by change of variables
and integration in the remaining coordinates. This excludes
atoms for the parameters as well.

\subsection{One marked normal for each endpoint}\label{sec:matching}

We give the volume choices for matching the populations.
The following bounds hold throughout the construction.
On the retained regions the integral of
\[
      e+l+\sup\big(|\partial_X\beta|+|\partial_\zeta^2(\beta\cdot p)|\big)
\]
can be kept as small as desired, taking suprema on the
regions at each time, over the same large momentum box.
Indeed for the first exact solution this follows from
Lemma~\ref{lem:normalcontrol}. After $R_1$ is fixed the
exact family has common integrable tail bounds by
Lemma~\ref{lem:frameode}, so shrink the first parameter
cylinder and use continuity on the remaining compact
interval. In \eqref{eq:matching} one may also require
the indicated derivatives of $Q$ and $\beta$ to be
within $\eta' (1+s)^{-2}$ of their comparison values,
for arbitrarily small $\eta'>0$. These are open conditions
on each compact region. The bounds for $A(\gamma)$ on
the retained normals persist by taking limits on each
finite interval and then using positivity.

The finite strip can be kept as close to its first
version as necessary. In particular entry of the normals
is still diffeomorphic in position with a bounded $C^1$
norm of $p(X)$, uniformly in large $R_1$. The small
integral of $e+\sup|\partial_X\beta|$ keeps their momenta
inside the chosen box whenever they remain in the
retained regions. By \eqref{eq:nofocus} the spatial
separation of a retained normal from \emph{any} other
marked normal in the same successive regions satisfies
\begin{equation}\label{eq:separation}
      |\Delta X(s)-\Delta X(s_0)|\le
                           \eta''|\Delta X(s_0)|
\end{equation}
with $\eta''$ as small as desired. Indeed the boxes at
each time in \eqref{eq:prism} are convex, so the estimate
on the segment between phases applies. This proves
injectivity on retained normals, since two of them
with the same $Y$ use the same boxes at every stage.

We need a density bound independent of $R_1$ on the
other two populations. The unscaled momenta
$\widehat\pi$ are bounded at entry uniformly after
$t_0$ and the trim are fixed, including the independent
multiplier in $(1,2)$ for null states. They stay so,
since \eqref{eq:smallmomentum} gives for either mass
\[
 |\widehat\pi'|\le C(e+\sup|\partial_X\beta|)
                                      (\delta+|\widehat\pi|).
\]
Here $e$ on a box containing the unit ball suffices by
linearity in momentum of the spatial part of $Q$.
At a fixed $s$ the map of these initial phases to
$(X(s),\widehat\pi(s))$ is injective and preserves phase
volume up to the fixed change of units. Indeed at a
given time the spatial boxes on different branches after
their split are disjoint. In each chart use propagation
to a spacelike slice and geodesic uniqueness back to
the mark. The input densities in canonical variables
are uniformly bounded by the trim and the strip estimates.
Integration over bounded momenta therefore gives a uniform
density bound in $X$, which passes to $Y$ by weak convergence.

On the normals use as parameter the entry position in
$E$ \emph{before} the successive changes. The retained
parameter set can miss arbitrarily little volume of $E$.
First take $R_1$ sufficiently large and then take all
subdivision losses sufficiently small, using the bounded
Jacobians on the fixed strip. On this set the smooth
extension of $Y$ is as close as desired to the identity
in value and derivative by the initial estimates and the
$C^1$ tolerances. Its image thus misses arbitrarily little
volume of $E$, by injectivity, change of variables and
the small volume of an exterior collar of $E$.
The other two populations have endpoints in $E$ by
their entry margins. Keep only states whose endpoint
lies in this compact normal image. By the uniform density
bound this last loss can be made arbitrarily small after
$t_0$ and the trim are fixed. This yields a common compact
$K$ with all the claimed measures, also for induced volume
by uniform comparability at the mark.

Finally the map from retained normal starting positions
to $Y$ is the restriction of a smooth diffeomorphism of
neighbourhoods. This follows from compactness, injectivity
and the inverse function theorem. Thus one may use the
starting position of the corresponding normal as the
three endpoint coordinates, lifting from the torus in
the interior box. This preserves the regularity and
density assertions.

\subsection{Chronological futures and the readings near an endpoint}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:continuum}]
Fix $Y\in Y(K)$ and follow its nested boxes. At every level
$Y$ has distance at least $20L_b$ from the boundary of
the parent box. The whole region
\[
                s\ge s_0,\qquad |z'-Y|<5 L_*(s)
\]
is thus available in the coordinates of the successive
regions \eqref{eq:prism}. On these regions we have
\eqref{eq:matching} with the single parameter $u=\psi(Y)$.

Two causal curves satisfying $|z'(s)-Y|\le L_*(s)$ for
all late $s$ have the same chronological future. Indeed
start at time $s'$ on the second and run towards smaller
$s$ using the controls \eqref{eq:controls} of the first
curve. The speed bound keeps the path within $L_*(s)$
of $Y$. At a fixed late time $s$ the separation from
the first curve tends to zero as $s'\to\infty$, since
it is at most $2L_*(s')\exp(\int_s^{s'} h)$ by the
Lipschitz bound. For any point chronologically to the
future of the first curve we may take $s$ late enough
that the first curve there is in its chronological past.
Openness and concatenation prove inclusion. Interchange
the two curves.

Conversely, for a retained geodesic $\gamma$ we have
\begin{equation}\label{eq:cause}
        \overline{I^+(\gamma)}\cap\Sigma_n
                       \ \subset\ \{|z'-Y|\le L_b\}
\end{equation}
in its box at that level. To reach the cut from any
later point of $\gamma$ towards the future, a causal
curve must stay within $L_*(s)$ by the same speed bound
through the finitely many intervening regions. It cannot
leave through the side or cross the Cauchy surface twice.
The inclusion persists on taking the closure, since the
intersection with the spacelike cut from points just to
its future is local, by a short spacelike collar.
Every point of a curve belongs to the closure of its own
chronological future. Thus distinct branches have different
futures, and any past inextendible causal curve from
the mark with this same future enters all the indicated
boxes. The speed estimate keeps it in \eqref{eq:prism}
between successive cuts, and integration from its limiting
position $Y$ gives $|z'-Y|\le L_*(s)$.

The crossing conditions of the construction now give the
entire record of $u$ on all these curves. In fact each
cut between regions is in the prescribed gap and each
crossing graph is traversed once, with its integer and
threshold decisions stable. The preceding strip gives no
additional event. This also proves the equivalence between
equality of records and equality of endpoints.

In particular any other normal from the mark to $Y$
would satisfy \eqref{eq:separation} against the retained
one at every $s$. Letting $s$ tend to infinity forces
equal entry positions, hence identical normals. The same
argument applies to any normal through a point of the
retained normal after entry, using \eqref{eq:separation}
up to the meeting time. Indeed the second normal followed
by the tail of the first has the same endpoint and so
stays in the same regions. On the fixed strip itself
the normal maps to intermediate slices are diffeomorphisms
by closeness to Kasner, using time coordinates placing
the mark at $t=1$. Thus there is just one marked normal
through any such point. In a globally hyperbolic spacetime
the maximum proper time from a compact spacelike Cauchy
surface to a point in its past is attained and every
maximizer is normal \cite[Theorem~2.5, arXiv numbering]{TG}. This proves
the maximizing assertion.

\smallskip
\noindent\emph{Comparison of geodesics.}
We give a useful consequence of the freedom in
\eqref{eq:matching}. Near the specified endpoint the
geodesics of $\mathbf g$ and $\bar g(u)$ correspond
bijectively as tails, with errors in $(\mathbf y,\pi)$
smaller than $\exp(-e^s)$ at equal $s$, keeping the
affine normalization. The use of a very small error in
\eqref{eq:matching} avoids conditioning this statement on
the direction of the limiting momentum.

Here are details. For either metric and either mass the
momenta stay bounded, and bounded away from zero for
null geodesics, by \eqref{eq:freeze} and the shift bound.
On a slightly larger compact range of momenta, still
excluding zero in the null case, the Hamiltonian vector
fields and their first derivatives are bounded by $e^s$
at late times. Their difference is at most $\exp(-e^{s^2}/2)$.
Indeed by \eqref{eq:subpower}, \eqref{eq:leadingdepth}
and the proof of Lemma~\ref{lem:frameode}, the metric,
its inverse and all fixed derivatives of both have
bounds $\exp(s^{1/2+o(1)})$ on the comparison region.
The square root in $E$ has the reciprocal bound of the
same form. Equation \eqref{eq:matching} preserves these
estimates, including after the fixed change from $z'$ to
$\mathbf y$. The same estimates apply to the change in
$\dd\lambda/\dd s=N/E$.

From a terminal time $b$ start the other geodesic with
the same position and momentum. Integration backwards
bounds the difference at $s$ by
\[
        \int_s^b \exp\left(\int_s^t e^v\,\dd v
                                  -\tfrac12 e^{t^2}\right)\dd t
                                    \le \exp(-e^{2s})
\]
for $s$ sufficiently large. This justifies continuation
on the indicated range by a first-exit argument, since
$L_*(s)\ge e^{-2s^{1/8}}$ at late times. The same estimate
with only the forcing beyond the earlier terminal time
gives convergence. Uniqueness with error $\exp(-e^s)$
follows using the sharper Lipschitz bound $e^{s/2}$,
also valid above. This proves the correspondence, in
either direction. The analytic geodesic extends to the
first analytic slice inside the original inner domain by
the displacement estimate. In the smooth spacetime extend
towards the mark by the Cauchy property. On the successive
regions the speed bound keeps this extension within
$L_*(s)$ of $Y$ back to the first cut.

The comparison changes the remaining affine time only
by a relative error $O(\exp(-e^s))$, by integrating $N/E$.
This proves finite length. Curvature divergence excludes
continuation at the limiting affine endpoint. By
Proposition~\ref{prop:endpoint} the limiting covector
in the common labels $\mathbf y$ parametrizes all
geodesics at $Y$, with the stated scaling for null curves.
In particular exactly one timelike geodesic has
$\pi_\infty=0$.
On it the energy relative to $u_{\rm W}$ tends to one,
and on all others it tends to infinity by
Proposition~\ref{prop:tilt} and Theorem~\ref{thm:localclock}.
The same holds in the smooth metric. The retained states
have $\pi^*_3\ne0$.

The Jacobi estimates \eqref{eq:collapse} and
\eqref{eq:jacobilaw} and their consequence
\eqref{eq:collapseclock} likewise transfer, including
the indicated open dense classes. To see this write
the Jacobi equations for the coordinate components of
$(J,\nabla_{\dot\gamma}J)$ using $s$ as independent
variable and affine tangent $\dot\gamma$. The coefficient
matrices for matched geodesics are bounded by $e^s$ at
late times and differ by at most $\exp(-e^{2s}/2)$ by
the estimates above. Their fundamental matrices from a
fixed late time and their inverses have bounds $\exp(Ce^s)$.
Thus the product of one inverse with the other fundamental
matrix has an invertible limit, with error $O(\exp(-e^{2s}/3))$
by differentiation, also for the reverse product. This
identifies the Jacobi fields to accuracy $O(\exp(-e^{2s}/4))$.
The pairings with the tangent, affine in affine time,
then agree exactly after aligning the two affine ends,
by \eqref{eq:taulaw} and the remaining time comparison.
The errors in the Gram determinants decay faster than
any power of $\tau$, as required.

\smallskip
\noindent\emph{Rescaling and statistics.}
Every fixed curvature derivative in the common coordinates,
the two fields of \eqref{eq:chartpair}, $S$ and their
fixed derivatives agree at matched events up to
$O(\exp(-e^s))$. This follows from \eqref{eq:matching},
the geodesic comparison and the spectral gap estimates
in Theorem~\ref{thm:localclock}. All gaps used there
in the scaled frame have inverse power lower bounds on
$P$, by \eqref{eq:subpower}. The
time axis of the principal frame, for example, depends on
the spectral projectors used there. The estimates also
hold at corresponding crossings by transversality with
inverse power margins, with the same bound after reducing
$2s$ in the preceding geodesic estimate. Thus \eqref{eq:fine},
the clock and growth estimates, the conclusions on
$D_\gamma$ and the prediction theorem
carry over. On the levels of $k_{\rm W}$ the peak proof of
\eqref{eq:peak} applies unchanged. One can equally count
maxima above $1/\log(k_{\rm W}/k_*)$ here. This is
$R^{-1+o(1)}$, much smaller than the heights, and still
dominates the errors. Each peak precedes its passage,
since $\operatorname{arctanh}(1/D_u)<
2\operatorname{arctanh}(1/u)$, with an inverse power gap.

Use the comparison charts of Proposition~\ref{prop:limits}
centred at the same coordinates as the actual events. Every
fixed chart box fits at all sufficiently late events.
Indeed its time extent is $O(1/\omega)=o(s)$ and its
spatial displacement is $O(\exp(-c s^{1/3}))$ in the
fixed coordinates. These bounds leave the whole chart within
the available regions around $Y$, even across a cut, by
the lower bound for $L_*$. The chart derivatives cost at
most $\exp(O(s))$ at each fixed order by the flow bounds
there. One may also shift the centre from the analytic
geodesic by the indicated doubly exponentially small error,
using translation of the common coordinates. Thus
\eqref{eq:matching} preserves the smooth limits of
\eqref{eq:chartpair}, including at the first passages.
The rescaled derivatives of the metric in these charts
therefore give the claimed jet limits, successor relations
and distributions.

These same charts prove the continuous inextendibility
assertion by Theorem~\ref{thm:c0}. Indeed take $X=z'$,
$l=L_*$ in its local hypotheses. Every timelike curve in
the smaller region traverses the gaps before the selected
hits with $u\in[3/2,3]$. At its centres the same chart
estimates give a Kasner subsequential limit with distinct
exponents. The argument only uses the position bound
$|z'-Y|\le L_*(s)$ at the centres. In particular over
an interval of length $O(1/\omega)=O(s^{1/2+o(1)})$ the
ratios of $L_*$ to its central value tend to one by its
explicit tail formula.

The differential estimates for $h$ and the
normalized spatial curvature in Theorem~\ref{thm:transitionlaw}
still hold. Taking a positive part to any fixed positive
power preserves a doubly exponentially small absolute
error here, and fixed powers of $|S|$ cost at most
polynomial factors. Thus the mass comparisons apply.
Moreover the difference of the $\Xi$ rates at equal $s$
is $O(\exp(-e^s))$. Integration gives just an additive
constant and a tail of this order. Absorb the constant
in $C_\gamma$ in \eqref{eq:phaseclock}. This preserves
the comparison at equal $\Xi$, even at the switches.

For $T$ and $\Theta$ the estimates \eqref{eq:logdepth}
and \eqref{eq:Wdepth} still hold with their stated errors,
by the relative comparisons for remaining time and
$k_{\rm W}$. Thus the flight lengths, switch errors and
finite excursion times of Section~\ref{sec:occupation}
persist. The bounds \eqref{eq:pulsebounds} and the lower
bounds at the last passages persist by relative comparison.
This proves the sampling conclusions in all three clocks
with the same ideal signals.

For an arbitrary causal curve to $Y$ use the pointwise
comparisons on the prisms. In the limiting analytic metric
its spatial velocity is still $\mathcal F$ almost everywhere
by \eqref{eq:matching} and the cone bound, allowing a factor
two in that bound. The proofs of \eqref{eq:Wdepth} and
\eqref{eq:droprate} use only this velocity bound and the
convergence to $Y$ with its integrated error. Thus both
clock comparisons persist, including \eqref{eq:phaseclock},
with the additive constant of this curve. The chart
comparison at arbitrary centres and the same phase
traversal give the stated limits and sampling laws.

\smallskip
\noindent\emph{An open region with no local identifications.}
Let $F_n$ be the union of the compact regions
\eqref{eq:prism} at stage $n$. All finite unions satisfy
the frame tests, and their normalized lists approach
$\mathcal H$ uniformly as $n\to\infty$ by \eqref{eq:matching}
and the uniform comparison bounds. For each $n$ choose a
neighbourhood $V_n$ of $\mathcal H$ in finitely many
components whose closure misses the lists of $F_n$.
For some $N_n>n$ all lists of $F_m$ with $m>N_n$ lie in
$V_n$. Choose an open neighbourhood $O_n$ of the union
through $N_n$ on which a single finite list separates
frames.

Enlarge each $F_m$ to an open neighbourhood preserving
the strict curvature and clock conditions, with all
lists outside $V_m$. Require the neighbourhood to lie
in $O_n$ for $n\le m\le N_n$, and all its lists to lie in
$V_n$ for $m>N_n$. Only finitely many open requirements
occur for each $m$, since the frame fibres are compact
and we can avoid the closure of $V_m$. In the union any
two frames from indices $n\le m$ are separated, unless
identical, either by the test on $O_n$ or by $V_n$.
This proves local conformal rigidity on the required open set.

Finally take the retained normal volume fraction greater
than $1/2$ and the marked data close enough to Kasner to be
nowhere umbilic. Every global conformal symmetry preserves
the marked surface isometrically by the comparison in
Corollary~\ref{cor:calibrated}. Indeed the scale invariant
volume of the surface and its image agree automatically.
By volume some retained normal maps to a retained normal.
At their first passages the symmetry is therefore the
identity on a neighbourhood, hence on the entire development.
\end{proof}

\section{Joint observations and spatial distributions}\label{sec:joint}

The frequencies on individual geodesics leave open how
much the observers see in common. We compare them at
a common era number or in any of the three clocks.
The local clock $\Theta$ allows comparison on the
same spacelike curvature level.

Denote the Gauss probability of a word $w$ by $\mu(w)$.
For an initial state $z$ let $D_w(z,j)$ indicate that
$w$ starts at digit $j$. Use proper time for timelike
geodesics and the normalization of Section~\ref{sec:continuum}
for null geodesics. In each factor choose a clock and write
$Z_z(t)$ for the joint observation in Section~\ref{sec:sampling}
and $\omega$ for its law, using \eqref{eq:simplexlaw} or
\eqref{eq:transitionjoint} as appropriate. Set $\Xi=0$ at
the first passage. Use the constant extension from a late
start as before.

\begin{theorem}\label{thm:joint}
The data in Theorem~\ref{thm:continuum} can be chosen with
the following additional properties. For \emph{every} finite
list of geodesics $z_1,\ldots,z_k$ from the mark to distinct
retained endpoints, all finite words $w_i$,
bounded continuous tests $f_i$ and real $\theta_i$,
\begin{align}
 \lim_{n\to\infty}\frac1n\sum_{j=1}^n
       \prod_{i=1}^k D_{w_i}(z_i,j)
     &=\prod_{i=1}^k\mu(w_i),\label{eq:jointdigits}\\
 \lim_{a\to\infty}\frac1a\int_0^a
       \prod_{i=1}^k f_i(Z_{z_i}(t+\theta_i))\,\dd t
     &=\prod_{i=1}^k \omega_i(f_i).\label{eq:jointtime}
\end{align}
In particular these hold for almost every list sampled
independently on $K$, and for every list of distinct
retained normal observers.

For every spacing $\Delta>0$ the limiting block laws of
Theorem~\ref{thm:sampling} at these endpoints are independent.
Thus \eqref{eq:jointtime} holds also for sample averages
at $t=n\Delta$. One may take powers $|S|^{p_i}$ as tests
under \eqref{eq:productpowers} in continuous time, and for
$-1/2<p_i<1/3$ in sampled time. A product of powers with
any infinite marginal moment has divergent mean in either
case.

For any one of the three populations and a common clock, let $\nu$ be its
probability restricted to the retained set and normalized.
There is a set of integers of natural density one and a set
of times of asymptotic density one on which, respectively,
\begin{align}
 \int g(z)D_w(z,j)\,\dd\nu(z)&\longrightarrow
                \mu(w)\int g\,\dd\nu,\label{eq:spatialdigits}\\
 \int g(z)f(Z_z(t))\,\dd\nu(z)&\longrightarrow
                \omega(f)\int g\,\dd\nu .\label{eq:spatialtime}
\end{align}
The sets work simultaneously for all $g\in L^1(\nu)$,
words $w$ and bounded continuous $f$. For bounded $g$
the spatial limit \eqref{eq:spatialtime} also holds for
$|S|^p$, $-1/2<p<p_+$, on the same set of times.
\end{theorem}

For example, the limiting distribution at a common late
clock reading is the same in every fixed region of starting
points of positive retained volume, with the density-one
qualification in \eqref{eq:spatialtime}. Equal remaining
time need not place events on a common spacelike hypersurface.
The levels of $k_{\rm W}$ are spacelike where we use them,
and volume in this assertion is measured on the initial
surface throughout.

\subsection{Choosing all the parameters together}

For Lebesgue almost every tuple of parameters the continuous
time and fixed spacing assertions follow from the product
version of Theorem~\ref{thm:sampling}. We used there only
the comparisons which carry over to the smooth geodesics
by the proof of Theorem~\ref{thm:continuum}.

For \eqref{eq:jointdigits} apply Birkhoff's theorem to all
word products for the product Gauss map. To see ergodicity,
the partitions into products of depth $n$ cylinders have
diameters tending uniformly to zero. Conditional averages
of indicators on these partitions converge in $L^1$ by
continuous approximation. An invariant set of positive
measure therefore occupies a fraction arbitrarily close
to one of some such rectangle. Its image under the $n$th
iterate occupies a fraction arbitrarily close to one of
the whole cube by distortion at most $4^k$ on inverse
branches. Hence the invariant set has full measure.

We give the perfect set argument \cite{Mycielski}.
For each $k\ge2$ let $E_k$ be a full measure
subset of $(1,\infty)^k$ on which the preceding conditions
hold. In the choice of $P$ in Section~\ref{sec:continuum}
we can require every ordered $k$-tuple of distinct members
to be in $E_k$, simultaneously for all $k$.

Start with a compact set of positive measure satisfying the
individual requirements there and above, including the
one-factor assertions of Theorem~\ref{thm:sampling}. For
each $E_k$ take countably many compact
subsets with union of full measure. Build a binary tree of
nested closed intervals with disjoint children and diameters
tending to zero. At each level the centres are density points
of the starting compact set. Each ordered tuple of distinct
centres must be a density point of one of the chosen compact
subsets for its size. A tuple with distinct parents inherits
the particular compact subset of its parent tuple.

To carry out one step, draw two new centres independently
for each parent, uniformly in intervals of the same small
radius about the old centres. All inherited requirements
including the individual ones hold with probability tending
to one by the density theorem, since the density points of
each compact set have full measure in it. There are only
finitely many such requirements at this level. Every new
tuple with repeated parents but distinct children is almost
surely a density point of some compact subset for its size,
by absolute continuity. Choose distinct centres as above and
surround them by sufficiently small disjoint closed intervals
inside the parent intervals. We may take their lengths at
level $n$ less than $4^{-n}$, so the limiting parameter
set has Lebesgue measure zero. Start with one density point in
the original compact set. The limit is a compact perfect
set $P$ with the required property by closedness, since any
tuple of distinct limits has distinct ancestors from some
level onwards.

Use this $P$ throughout the construction. This proves
the product formulas. All observers in $K$ have
$\delta_\gamma=1$, so for each clock they share one law.

Leave slack in the volume estimates. For each clock and
rational $-1/2<p<p_+$ the time averages of $|S|^p$
are bounded along every retained trajectory. By a further
arbitrarily small loss in $m_*$ choose $K$ compact with
these bounds uniform on $K$, separately for each exponent.
It suffices to bound the suprema for integer averaging
lengths by successive large constants, using summable
losses, and apply inner regularity. As in
Section~\ref{sec:matching}, keep only endpoints still
represented by a retained normal. The extra loss tends
to zero with the loss on the normals, by the bounded
endpoint densities and the diffeomorphism on normals.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:joint}]
Subtract the asserted limit from either spatial integral and
average its squared modulus over indices or time. By Fubini
and bounded convergence this tends to zero. Indeed almost
every pair has distinct parameters, so the average of the
product of the two centred readings is zero in the limit
by \eqref{eq:jointdigits} or \eqref{eq:jointtime}. The weight
$|g(z)g(z')|$ is integrable. All readings are measurable,
using the transverse crossings, the sum of the remaining
segment lengths for $\tau$ and the last point convention
for the continuous nondecreasing clock $\Xi$. For the
constant extensions one can start $\Xi$ at the first
passage and $T,\Theta$ at the first passage with both
defined and positive.

For a rational $-1/2<p<p_+$ and weight one, the absolute
error in \eqref{eq:spatialtime} likewise has vanishing
time average. First truncate and use the squared estimate,
then remove the truncation using the uniform bound on
averages for a rational power farther from zero on the
same side. The limiting law has the same integrability.

Take these powers and countable dense sets of weights and tests. For the
first $n$ choices the set where any error exceeds $1/n$
has density zero. These bad sets are increasing in $n$.
Choose increasing cutoffs tending to infinity such that
past cutoff $n$ the fraction of the $n$th bad set from
the origin is at most $1/n$. Between consecutive cutoffs
discard just the corresponding bad set. The discarded union
has density zero by nesting. On the remainder all the
desired limits hold by approximation in $L^1$ for the
weights and uniformly for the continuous tests.
For the jet assertion one can use a countable family of
bounded continuous tests uniformly dense on the compact
ideal joint signal set, extended to the ambient metric
space. Include also distance to this set truncated at one.
Its weighted spatial mean with $|g|$ tends to zero on
the same set of times. By compactness, uniform approximation
of a fixed test on the set gives approximation within twice
the tolerance in a neighbourhood of it. The contribution
of the complement tends to zero by the distance test.
Finally the rational moments with weight one are bounded
on this same set at late times. Thus for any real
$-1/2<p<p_+$ and bounded weight, truncation using a larger absolute
exponent on the same side proves the remaining assertion.
\end{proof}

For each fixed spacing $\Delta$ the same spatial conclusion
for bounded continuous tests holds on a set of sample
indices of natural density one, by the identical second
moment argument. Finally for a single observer the limit
of the continuous time correlation at lag $h$ exists and
equals the correlation on the ideal suspension, by the
finite-lag assertion in Section~\ref{sec:sampling}. Thus
for bounded continuous tests in any of the three clocks,
\[
 \lim_{h\to\infty}\lim_{a\to\infty}\frac1a
 \int_0^a f(Z_z(t))g(Z_z(t+h))\,\dd t
          =\omega(f)\omega(g)
\]
by mixing. This holds also for almost every parameter
in the analytic construction.

\subsection{Recognizing an endpoint with one bit per observation}

One need not resolve the crossings, or even observe the
beginning of the history, to tell whether two observers
reach the same endpoint. Let $c_{\rm med}\in(0,1)$ be the median
of $S_{\rm K}$ for the law with weight $W_0$ in
\eqref{eq:occupation}. It is unique since the law has
no atoms and has full support on $[0,1]$.

\begin{corollary}\label{cor:binary}
In the spacetime of Theorem~\ref{thm:joint} take any past
inextendible causal curves from the mark to retained
endpoints. For arbitrary $b\in\mathbb R$, $\Delta>0$
use the late intersections with the indicated levels to record
\[
       B_\gamma(n)=\mathbf1_{\{|S|>c_{\rm med}\}}
              \quad\text{at}\quad k_{\rm W}=k_*\exp(\exp(b+n\Delta)).
\]
For any $l$ curves with distinct endpoints each of the
$2^l$ possible simultaneous readings has frequency $2^{-l}$.
For any pair of curves,
\[
 \lim_{N\to\infty}\frac1N\sum_{n=1}^N
                 |B_\gamma(n)-B_{\gamma'}(n)|
     =\begin{cases}
          0 & I^+(\gamma)=I^+(\gamma'),\\
          1/2 & I^+(\gamma)\ne I^+(\gamma').
       \end{cases}
\]
\end{corollary}

\begin{proof}
For the unique marked normals to distinct endpoints the
first claim follows by the sampled product law in $\Theta$,
since the threshold has probability zero. At the same
endpoint even the complex readings on any two curves
differ by $o(1)$ at equal $k_{\rm W}$. In fact at equal $s$
the positions differ by at most $2L_*(s)$, smaller than
any inverse power. On the intervening segment the first
derivatives of $S$ and $\log k_{\rm W}$ are polynomially
bounded by Lemma~\ref{lem:curv}, the proof of
Theorem~\ref{thm:localclock} and \eqref{eq:matching}.
Along either curve $\dd\log k_{\rm W}/\dd s$ has an
inverse power lower bound almost everywhere. Matching
the levels thus changes $s$ by less than any inverse
power, proving the comparison. The upper density of bit
disagreements with the normal is bounded by the mass of
any closed neighbourhood of the threshold under its
limiting law, hence is zero. This proves both assertions.
\end{proof}

\subsection{Where the histories separate}\label{sec:separation}

Along each of the retained geodesics every finite word
recurs. Across observers the number of distinct records
up to a given era can grow arbitrarily slowly, even with
the product laws of Theorem~\ref{thm:joint}.

\begin{corollary}\label{cor:slow}
Let $b_n\to\infty$ and $r_n\to0$ be arbitrary positive
sequences. In Theorem~\ref{thm:joint} one can arrange
that both assertions below hold for all sufficiently large $n$.
\begin{enumerate}
\item the number of distinct prefixes of length $n$ at
all retained endpoints is at most $b_n$,
\item any two retained normals starting within distance
$r_n$ on the marked surface have the same first $n$ digits.
\end{enumerate}
\end{corollary}

\begin{proof}
In Section~\ref{sec:continuum} we assign the observers
to boxes before changing parameters. At step $j$ there
are $M_j<\infty$ children. Their disjoint compact sets of
normal starting positions have a positive separation
$\delta_j$ even in the final metric, by uniform comparison
with the fixed metric. Choose increasing integers $N_j$
with $b_n\ge M_j$ and $r_n<\delta_j$ for $n\ge N_j$.
By perfectness all child cylinders can share the first
$N_j$ digits of their respective parents. For
$N_j\le n<N_{j+1}$ the descendants of each child therefore
agree through $N_{j+1}$. Every retained endpoint has a
normal representative.
\end{proof}

Smooth injectivity alone forces the parameter distribution
of Theorem~\ref{thm:continuum} to have support of Hausdorff
dimension zero. Indeed take a smooth real function on a
three-manifold, injective on a compact set of positive volume. Its differential vanishes on the support of the
restricted volume. Otherwise in submersion coordinates the
set meets each level in at most one point and has zero
volume locally. Every derivative of positive order then
vanishes on that support. To iterate, a smooth function
vanishing there has zero differential at its density points
and hence on the support by continuity. Taylor's theorem
and a covering by cubes give Hausdorff dimension at most
$3/k$ for the image of the support for every $k$.

A second restriction holds without a smooth parameter.
On a smooth spacelike surface $\Sigma$ use the past normals. Let $O_n\subset\Sigma$ consist of points from
which the first $n$ era endings can be observed under
the following conditions. Up to and including the $n$th
ending, $\mathcal I\ne0$, $S$ avoids $0,1$, and all
intersections with the two cuts are transverse, with the
initial value off the cuts. Write $O_0=\Sigma$. Each
$O_n$ is open and the first $n$ counts are locally constant
there. Indeed on the compact segment the crossings are
isolated and hence finite. Use smooth dependence on initial
position through a short extension beyond the last crossing.
Thus the entire record is constant on each connected subset
of $\bigcap_n O_n$. A quantitative form of this observation
uses area on $\Sigma$.

\begin{proposition}\label{prop:separation}
Let $K_0\subset\bigcap_n O_n$ be compact of positive volume
with pairwise distinct records, as for the retained normals
of Theorem~\ref{thm:continuum}. Let $l_n$ be the largest
distance between points of $K_0$ with the same first $n$
counts. Then $l_n\to0$. For every open $U$ meeting $K_0$
in positive volume and each fixed $m$,
\[
       \liminf_{n\to\infty} l_n\,
         \mathcal H^2(\partial O_n\cap U\cap O_m)>0 .
\]
In particular the two-dimensional measure tends to infinity
even where any given finite prefix is read regularly.
\end{proposition}

\begin{proof}
The pairs agreeing through $n$ form decreasing compact sets
in $K_0^2$ with intersection the diagonal. Thus $l_n\to0$.
It is positive at each finite stage since only finitely many
prefixes of length $n$ occur on $K_0$.
Take a closed coordinate box $B=A\times [0,b]$ inside
$U\cap O_m$ meeting $K_0$ in positive volume. We may use
Euclidean distances and volumes there up to fixed factors.
For $y\in A$ let $N(y)$ count intersections of the vertical
segment over $y$ with $E=B\cap\partial O_n$. On each
component of the segment in $O_n$ the prefix is constant,
so the points of $K_0$ there lie in an interval of length
at most $C l_n$. Thus
\[
  0<\operatorname{Vol}(K_0\cap B)
      \le C l_n\left(|A|+\int_A N(y)\,\dd y\right)
      \le C' l_n\big(|A|+\mathcal H^2(E)\big).
\]
For the last estimate first count points of $E$ separated
on the segment by at least $\delta$. This maximum count
is measurable by compactness. It is bounded by the number
of projections covering $y$ in any ball cover of $E$ with
diameters less than $\delta$. Integrate, take the infimum
and let $\delta$ decrease to zero.
\end{proof}

In Theorem~\ref{thm:continuum} the volume outside
$\bigcap_n O_n$ can be arbitrarily small. At a boundary
point a crossing may degenerate or a finite count may never
be completed. Determining the dynamics there, and the
prevalence of infinite oscillations under perturbations of
the Cauchy data, remain open.

\clearpage
\addtocontents{toc}{\protect\medskip}
\appendix
\section{Dependence on the prescribed parameter}\label{sec:parameter}

\begin{proof}[Proof of Lemma~\ref{lem:curveextension}]
Enlarge $I$ to a compact interval inside $(1,\infty)$ containing
both the original $I$ and $\mathcal A_C$ in its interior.
Write $u=u_1$ and $M_k=R_1 q_k^2$, so $M_k\le R_k\le4M_k$.
At stage $k$ write $H_a=\exp((\log M_k)^a)$. Any fixed
number of sums, products and compositions of such bounds
can be absorbed by increasing $a$.
We need parameter neighbourhoods on which finite constructions
depend holomorphically on $u$, including at simultaneous hits.

\smallskip
\noindent\emph{A finite partition.}
With the first $k+2$ digits fixed, the labelled flight quantities
through era $k+1$ extend holomorphically about each admitted $u$
to a disc of radius $1/H_{a_0}$, with sizes and first
derivatives bounded by $H_{a_0}$ for some fixed $a_0$.
Here we include the intersection times of extended lines,
before sorting. Indeed complete quotients are fractional
linear in $u$ with integer coefficients bounded by a constant
times $q_{k+2}$, a quasipolynomial bound in $M_k$ by \eqref{eq:power}.
The denominators have quasipolynomially bounded reciprocals by the unit
determinant and the bounds on the quotients. The $\xi_i$ are
fractional linear in $2/u$ with nonnegative continuant
coefficients of the same size. During an era these two
quantities change by integer shifts. Equations
\eqref{eq:R}, \eqref{eq:past} and \eqref{eq:dual} require
only a fixed number of rational operations. Intersection
times divide by velocity differences with the same
reciprocal bounds. Use the cross product formula for $\eta$,
with sign given by the parity of previous reflections.
These observations give the assertion on reducing the disc
by a further quasipolynomial factor.

Partition $\mathcal A_C$ at stage $k$ by stopping the
prefix at the first $l\ge k+2$ for which $q_l\ge H_a$,
with $a$ a sufficiently large fixed integer. These are
finite nested partitions because the denominators grow
uniformly, $M_{k+1}\ge M_k$, and there are only finitely
many choices of any next digit. The diameters of the
cylinders are at most $H_a^{-2}$. Moreover $q_l$ and
$q_{l+2}$ have quasipolynomial bounds in $M_k$ by minimality
and \eqref{eq:power}. Thus each admitted point has distance
at least $1/H_{a_1}$ from both endpoints, for some fixed
$a_1$, by \eqref{eq:cylinder} and
$\min(1/u_{l+1},1-1/u_{l+1})\ge 1/(u_{l+1}u_{l+2})$.

At stage $k$ group the possible $X$ at each $Z$ hit of
era $k$ using \eqref{eq:group} with $\chi=3/2$ at one
representative of each cell. Use the extended lower lines
as in Lemma~\ref{lem:groups}. Choose $a$ so large that the
times move by less than one throughout the cell, and the
thresholds change by a relative $o(1)$, by the quasipolynomial
bounds above. Thus the same decision is allowed for every
member, with $\chi\in[1,2]$. A swap passing from one side
of a curvature hit to the other stays in its group.

Decide the remaining swaps on a flight at the stage of
its ending curvature collision, so both endpoint choices
are fixed. The list of labelled intersections remaining
on this flight cannot change, since any intersection
moving past an endpoint would have been grouped with it.
Test pairs by the same middle threshold at a representative.
Include all three swaps whenever two are close. An exchange
of order can only occur inside such a group. Centre it at
a fixed labelled intersection, for example the first at the
representative. Both the outgoing data and \eqref{eq:centre}
are independent of the internal order, by
Section~\ref{sec:ordering} and transport of the forms. Hence no minimum
of changing analytic functions is needed. This proves
local constancy of the types and continuity of the ends.

The times, window lengths and all free data through the
last curvature window of era $k$ now have holomorphic
extensions on discs of inverse quasipolynomial radius,
with the same kind of bounds, for the formulas of each
cell. For window lengths, including $\mathfrak r$, use the
branches positive on real data. For the spatial recursion
\eqref{eq:freechange} shrink the discs by another inverse
quasipolynomial so that all speeds change by less than half
their size. Their absolute values still have small sum
by \eqref{eq:speedsum}, so Lemma~\ref{lem:frameatend}
gives uniform holomorphic bounds from the same spatial
radii. This uses initial values \eqref{eq:balance} and
requires no differentiation of limits at infinity.
In particular $Q,m,P_w$ stay close to one. The
coefficients of $D$ in the moving basis are finite sums with
quasipolynomial bounds by \eqref{eq:offset}, using the branches
of the logarithms real on the real domain. For this and the
following analytic quantities one may use Cauchy's inequality
on half discs for the derivative bounds. The same estimates
apply to the piecewise affine clock, meaning its breakpoints
and coefficients. The auxiliary cuts at doublings of the
radius are used only in estimates.

\smallskip
\noindent\emph{Moving the terminal slice.}
Let $V_k$ denote the initial data obtained by solving back
from the right end of the last curvature window of era $k$
with free terminal data. Use the clock through the doubled
final window, extended with slope one on the right before
convolution. Include in $V_k$ the two scaled traces
$\widehat I,\widehat J$ on the first window, in the fixed
variable $z_0=a_*(s-s_*)/\mathfrak r_*\in[-1,1]$,
$a_*=2u/R_1$. For the finite evolutions define these traces
by the spatial Gauss and curl expressions used in
Lemma~\ref{lem:curv}, which agree with the Weyl expressions
on the vacuum limit. Take $V_0$ to be the explicit first data
in the lemma and the model traces in \eqref{eq:weyleig}.

There are fixed $b_0,\epsilon_0>0$ such that $V_k,V_{k-1}$
are holomorphic on discs of radius $1/H_{b_0}$ about
admitted points of each cell, using the formulas of that
cell and its parent. On a common spatial polydisc,
\begin{equation}\label{eq:tailparam}
              \|V_k-V_{k-1}\|\le C_m\exp(-\mathfrak r(M_k)^{\epsilon_0})
\end{equation}
in supremum norm including any fixed number $m$ of
$z_0$ derivatives. We give the details of uniformity.

First increase $b_0$ so that all the variations of the
algebraic and logarithmic quantities above are bounded by
$1/H_{B_0}$ for any one required fixed $B_0$. Use affine
parametrizations of the intervals between moving endpoints,
with real parameter in $[0,1]$. On subdividing a gap for
estimates use fixed fractions determined at the real centre.
For the convolution integrate along the piecewise linear
contour through the moving breakpoints, horizontal on
both tails. The Gaussian has bounded imaginary shifts.
Time derivatives can be computed by convolving the slopes
with derivatives of the Gaussian. In a window the distance
in real part to either end of its doubled interval is at
least the original half length up to $o(1)$. Thus the
plateau estimates persist, and the variations of the
clocks and their first derivatives can also be made at
most $1/H_{B_0}$. Indeed varying each breakpoint or
coefficient in these integrals costs at most a
quasipolynomial, as does summing over the finite pieces. Use integrability of the Gaussian times any fixed
polynomial on the tails.

Proposition~\ref{prop:transfer} applies on the resulting
discs. In the scalar pulse the argument of $U$ in
\eqref{eq:exactpulse} varies by a small amount even after
multiplication of the velocity change by the duration.
The gap estimates and the separations of real parts and
factored minors in Lemma~\ref{lem:pivots} persist. Affine
reparametrization multiplies the differential bounds by
the absolute length of the complex interval, so the
integrated estimates in Lemma~\ref{lem:analytic} still
hold. For Lemma~\ref{lem:sumtransfer} use the Taylor radii
and weights at the real centre with a fixed increase of
$C_2$. The complex prescribed speeds are within a factor
two in modulus, and the moving bases still transform
exactly by the reflections. These arguments require only
finitely many quasipolynomial bounds, so one $b_0$ suffices.

Consequently \eqref{eq:iterate} bounds the effect on the
initial data of adding the intervals of era $k$ with the
longer clock, for $k\ge2$, by $O(e^{-c\mathfrak r_e})$,
where $\rho_e$ is the final radius for era $k-1$.
To switch to the shorter clock, the two piecewise affine
functions agree through the doubled final window of that
earlier era. Thus their convolutions on the entire earlier
evolution differ by $O(\exp(-c\rho_e^2\mathfrak r_e^2))$ with
first derivatives, even on the complex discs. Multiply
this difference by a complex number of modulus at most
$\exp(\rho_e^2)$ and add it to the shorter clock, using
also the corresponding free terminal data. The same
estimates give holomorphic dependence and a polynomial
bound on the output on this scalar disc. Cauchy's inequality
therefore gives a negligible change between scalar zero
and one. Since $M_k$ has a quasipolynomial bound
in $\rho_e$, we have $\log\log\rho_e\gtrsim\log\log M_k$.
Thus $\mathfrak r_e\ge\mathfrak r(M_k)^{2\epsilon_0}$
for some $\epsilon_0>0$, proving \eqref{eq:tailparam}.
For $k=1$ use the error at the first endpoint and the
first plateau estimate directly.

The same bounds hold for the additional traces. Indeed
on the single first window the solution from its left
end is polynomially bounded on the entire input ball of
Lemma~\ref{lem:principal} by \eqref{eq:exactpulse} and the
proof of Proposition~\ref{prop:transfer}. This includes
the scaled curvature expressions with any fixed number
of derivatives on an inner disc by the equations and
\eqref{eq:frame}. Hence changes in the endpoint data
cost at most a polynomial throughout, by Cauchy's inequality.
For $k=1$ compare with the free incoming pulse as in
Lemma~\ref{lem:curv}. The polynomial costs for any fixed
$m$ are absorbed after reducing $\epsilon_0$ once.
On admitted parameters the limit agrees with the infinite
solution by the same terminal estimate and clock comparison.
More generally on each fixed finite portion the same argument
gives convergence and continuity of the metric with all
fixed derivatives. On that portion continuous variations
of internal cuts can equally be handled by analytic
uniqueness on overlaps.

\smallskip
\noindent\emph{Extension through the missing parameters.}
In each cell take $r=1/H_{b_1}$ with $b_1>b_0+a_1+2$.
Multiply $V_k-V_{k-1}$ on the real line by a cutoff
equal to one on the admitted part of the cell, supported
within distance $r$ of that compact part and bounded in
order $p$ by $C_p r^{-p}$. Convolve the indicator of its
$r/2$ neighbourhood with a unit mass bump of radius $r/4$.
The supports at each stage are disjoint by the endpoint
margins. The extensions used on overlapping discs of
one cell agree by the common formulas and uniqueness.
Cauchy's inequality and \eqref{eq:tailparam} give bounds
$C_{m,p} H_{b_1}^p\exp(-\mathfrak r(M_k)^{\epsilon_0})$ on every
fixed joint derivative. Sum over the cells and stages
and add $V_0$. The supremum over cells suffices at each
stage, and $M_k\ge R_1\,{\rm Fib}_k^2$ together with
\eqref{eq:margin} gives convergence
in all orders and the asserted decay. On the admitted
set the sum telescopes. The partitions, cutoffs and discs
are independent of the five prescribed functions. Each finite
term on a smaller spatial disc varies continuously with them
by the elementary recursions and the holomorphic evolution
of Lemma~\ref{lem:analytic}, including all fixed derivatives
by Cauchy's inequality. The uniform tails preserve continuity.

Finally the model passage in \eqref{eq:twoevents} is
uniformly transverse on $I$, including at $u=2$ for
this negative crossing, by \eqref{eq:imS}. On a fixed
neighbourhood in phase the model $\widehat I/a_*^4$
is bounded away from zero. Passing from $z_0$ to $t$
costs at most a polynomial in $R_1$ in every fixed order.
The implicit function theorem applied to the extended
traces therefore gives the last assertion, since $\Phi'$
is strictly positive on $I$.
\end{proof}

\section{Solving the constraints outside a prescribed region}\label{sec:slabs}

We prove Proposition~\ref{prop:extension}. A right inverse
for ordinary divergence will suffice to solve both linearized
constraints with the required support and regularity. We
then construct variations in three disjoint balls to prescribe
the integrated momentum constraint. For other approaches
to localized gluing and to solution operators with prescribed
support see \cite{CIP,MOT}.

\subsection{The linearized equations}

Use the symmetric contravariant momentum density
$\Pi=\sqrt{\det\gamma}(K-I\tr K)\gamma^{-1}$. The constraint
operator in the variables $\gamma,\Pi$ is
\begin{align}
 \mathcal C_0&=\Scal_\gamma-
 \frac{\tr((\Pi\gamma)^2)-\tfrac12(\tr(\Pi\gamma))^2}{\det\gamma},
       \nonumber\\
 \mathcal C_i&=\partial_j(\Pi\gamma)^j{}_i
                       -\tfrac12\Pi^{jk}\partial_i\gamma_{jk}.
 \label{eq:torusconstraints}
\end{align}
The background momentum is $\Pi_0=I+K_0$. For variations
$h,\sigma$ of $\gamma,\Pi$ set
\[
          Z=\sigma+\Pi_0 h-\tfrac12\tr(\Pi_0 h)I .
\]
For diagonal $h$ we can specify $Z$ as any symmetric tensor.
Write $p:Z=\sum_i p_i Z_{ii}$. The linearization on these
variations is
\begin{equation}\label{eq:toruslinear}
 L(h,\sigma)=\left(\sum_i P_i h_{ii}+2p:Z,\,
                         \partial_j Z_{ji}\right),\qquad
 P_i=-\Delta+\partial_i^2+1-p_i .
\end{equation}
Indeed the numerator of the algebraic term in $\mathcal C_0$
vanishes at the background. Its variation is
$2\tr(K_0(\sigma+\Pi_0 h))=2\tr(K_0 Z)-\tr(\Pi_0 h)$.
The scalar curvature variation is
$\partial_i\partial_j h_{ij}-\Delta\tr h$.

Write $Y_m=H^m\times H^m$ for sources $(f,g)$ and
$X_m=H^{m+2}\times H^{m+1}$ for corrections, with Sobolev
norms on the whole torus. We allow either all fields or
only fields supported in $\overline\Omega$. In each case
we construct a bounded operator $R:Y_m\to X_m$ for all
integers $m\ge0$, respecting support in the latter case, with
\begin{align}
 L R(f,g)&=(f,g-\rho\textstyle\int g),\label{eq:rightinverse}\\
 \|[\partial^\beta,R]F\|_{X_m}
    &\le C_{\beta,m}\|F\|_{Y_{m+|\beta|-1}}
                                    \qquad(|\beta|\ge1).
 \label{eq:comm}
\end{align}
Here $\rho$ is a fixed smooth bump of integral one in
$\Omega$. The choice of $\rho$ is the same in both cases.

\subsection{Divergence with zero mean output}

On scalar functions use a vector operator $B$ gaining
one derivative with
\[
             \operatorname{div}B f=f-\rho\int f,\qquad
                           \int Bf=0 .
\]
The second condition allows us to iterate the first.
To achieve it, let $X_i$ be lifts of the coordinates
near $P$, extended smoothly to the torus after cutting
off. In the flat coordinates the three cyclic vector fields
\[
              (e_j-\nabla X_j)\times(e_k-\nabla X_k)
                    \qquad (i,j,k)\ \text{cyclic}
\]
are supported inside $\Omega$. They are divergence free
with averages $e_i$, by integration by parts. Thus the
average of any solution can be subtracted within the
same support. In the unrestricted case one may use constant
vectors.

For clarity we give the support and norm argument for
the divergence inverse \cite{CM}. Cover $\overline\Omega$
by finitely many coordinate patches meeting $\Omega$
in sets star-shaped with respect to balls. Near the
boundary use a graph of small slope in a cylinder and
a ball near the top of its interior. Partition the source
smoothly and transfer integrals along a spanning tree of
overlaps. From a leaf subtract a smooth bump in the overlap
of mass equal to its integral, adding it to its parent.
At the root subtract $\rho\int f$. The same construction
works on the whole torus. These changes other than the
partition are of finite rank with smooth kernels.

For a resulting piece $f$ and smooth unit mass bump $b$
in its ball use the operator $B_b$ defined by
\[
 \int B_b f\cdot w
   =\int f(y)b(z)\int_0^1
        (z-y)\cdot w(ty+(1-t)z)\,\dd t\,\dd y\,\dd z .
\]
It has the required support by the segment condition,
and testing gradients gives divergence $f-b\int f$.
The Fourier transform is a difference of two integrals
of the form
\[
       \int_0^1\widehat F(t\xi)\widehat G((1-t)\xi)\,\dd t
\]
where $F=f$ or $y_i f$ and $G=z_i b$ or $b$.
For $t\le1/2$ use rapid decay and $\|F\|_1\lesssim\|f\|_2$.
On $[1/2,1]$ the weight
$(1+|\xi|)(1+(1-t)|\xi|)^{-2}$ has bounded integral in
$t$, also with $\xi$ replaced by $\eta/t$. Thus multiplying
by $(1+|\xi|)^{m+1}$, using Cauchy--Schwarz in this weight
and changing variables to $\eta=t\xi$ gives the $H^{m+1}$
bound by $\|f\|_{H^m}$. Commuting a derivative replaces
$b$ by its derivative by simultaneous translation. The
finite rank corrections, including subtraction of the
output mean, have smooth kernels on the prescribed inputs
(the local mean is given by the segment formula with
constant $w$). This proves the analogue of \eqref{eq:comm}
for $B$ by the product rule.

Use fixed angular coordinates for this construction.
For periods $L_i$, converting the angular divergence
inverse to unit length coordinates multiplies component
$i$ by $L_i$ when angles have period one. Use bumps of
unit mass in the respective volume forms. All operators
here and below are therefore smooth in the periods and
exponents in operator norm, with the same commutator
bounds after differentiation. Indeed the remaining
operations use only fixed derivatives in angles, smooth
scalar coefficients and finite rank corrections.

\subsection{Symmetric tensors and the scalar equation}

For the vector source form $T_{ikj}$ by symmetrizing
$B_i B_k g_j$ in $i,k$. Then
\[
          Z_{ij}=\partial_k(T_{ikj}+T_{jki}-T_{ijk})
\]
is symmetric, gains one derivative and has divergence
$g-\rho\int g$. Indeed the last two terms cancel on
taking $\partial_i$ and the first uses the zero mean
of $B_k g_j$.

For any scalar $b$ of mean zero we have a supported
decomposition
\[
                   b=\sum_i\partial_i^2 f_i ,
           \qquad \int f_i=0,\qquad
           \|f_i\|_{H^{m+2}}\lesssim\|b\|_{H^m}.
\]
Iterate $b=\sum_i\partial_i B_i b$ four times on the
successive outputs of $B$. Each fourth derivative in
three dimensions contains a repeated index. Leave these
two derivatives outside and absorb the other two into
$f_i$. This gives the gain and the zero integral.

Consequently we can realize $b$ as $p:W$ for a symmetric
divergence-free tensor $W$ with zero average and no loss
of derivatives. Indeed let
\[
  W^{ij}=(e_i\partial_j-e_j\partial_i)
                   (e_i\partial_j-e_j\partial_i)^t,\qquad
     D_{ij}=p:W^{ij}=p_i\partial_j^2+p_j\partial_i^2 .
\]
The three cyclic $D_{ij}$ span the pure squares since
the determinant has modulus $2|p_1p_2p_3|>0$. Apply the
corresponding combinations of $W^{ij}$ to the $f_i$.

Now subtract $2p:Z$ from the scalar source in
\eqref{eq:toruslinear}. For a residual of integral $c$
use $h=c\rho I/2$ with $Z$ unchanged to remove its integral.
Decompose the new residual of mean zero as above. Add
to $h$ the diagonal matrix with entries
$f_i-\tfrac12\sum_j f_j$. Since
$P_i-\tfrac12\sum_jP_j=\partial_i^2-p_i$, the remaining
source is $\sum_i p_i f_i$, of mean zero and in $H^{m+2}$.
Remove it by adding to $Z$ a divergence-free tensor as
just constructed, accounting for the factor two.
Recovering $\sigma$ proves \eqref{eq:rightinverse} and
\eqref{eq:comm}, the latter by commuting through the
finite compositions.

\subsection{Variations supported in the exterior}

We first construct a momentum variation $B_0$ supported
inside $\Omega$ with
\[
   \operatorname{div}B_0=0,\quad p:B_0=0,\qquad
                  \langle B_0\rangle=\diag(0,p_3,-p_2).
\]
Start with the constant matrix on the right and subtract
$(p_3 W^{12}-p_2 W^{13})(X_1^2/2)$. The result vanishes
near $P$, is divergence free and has the required mean.
Its contraction with $p$ has mean zero. Subtract a
divergence-free tensor of zero average with this contraction
as constructed above. Use for this step a slightly smaller
connected domain inside $\Omega$ still containing the
support and with the lifts defined near its complement.
This is possible by moving the smooth boundary in a collar.
In the box case one may simply multiply the constant matrix
by a smooth function of $x^1$ of mean one supported in a
gap in that circle when such a gap is available.

We may use $a B_0$, or more generally a finite sum
$B_a=\sum_\ell a_\ell B_\ell$, $|a_\ell|\le1$, of smooth
symmetric divergence-free momenta with $p:B_\ell=0$
supported in a fixed compact subset of $\Omega$.
They can depend smoothly on the background. We construct
in addition a fixed momentum $S$ and three pairs
$(h_i,\sigma_i)$ in disjoint balls within $\Omega$ away
from these supports, such that
\begin{equation}\label{eq:localobstruction}
   L(0,S)=L(h_i,\sigma_i)=0,\quad
   \int S=0,\qquad
   \tfrac12\int\langle S,\partial_r h_i\rangle
                           = c_i\delta_{ri},\qquad c_i>0 .
\end{equation}
The inner product of matrices is Frobenius.

In ball $i$ choose a smooth nonzero compactly supported
$\phi_i$ even in each coordinate about the centre. Use
cyclic $i,j,k$ and set
\[
     (h_{ii},h_{jj},h_{kk})
              =(0,P_k\phi_i,-P_j\phi_i)
\]
for the diagonal of $h=h_i$. Set $Z=0$ to determine
$\sigma_i$. Then \eqref{eq:toruslinear} vanishes by commutation.
Write
\[
    Q=D_{ik}W^{ij}-D_{ij}W^{ik},\qquad
                   F=Q_{jj}P_k-Q_{kk}P_j .
\]
Use $Q\partial_i F\phi_i$ as $S$ in the ball. It has
divergence, contraction with $p$ and integral zero.
Integration by parts gives
\[
   \int\langle S,\partial_r h_i\rangle
       =\int (\partial_i F\phi_i)(\partial_r F\phi_i).
\]
For $r\ne i$ this vanishes by parity. For $r=i$ it is
positive since the coefficient of $\partial_i^6$ in $F$
is $-(p_j+p_k)\ne0$, and no nonzero constant coefficient
differential operator annihilates a nonzero test function,
by Fourier transformation. This proves \eqref{eq:localobstruction}.
Take the balls and functions fixed in angular coordinates.

\subsection{The nonlinear equations}

Write $\mathcal C$ for \eqref{eq:torusconstraints} on
variations about the background. Cut off the prescribed
variations in the given neighbourhood, keeping them
unchanged near $P$, to obtain a pair $A$. In the first
assertion take $\delta=\|A\|_{X_3}^{1/2}$, using the
background if $\delta=0$, and $B_a=0$. For the smooth
parameter problem use the given $\delta$ and $B_a$.
For $|z|\le1$ put
\[
      V=A+\delta\left((0,S+B_a)+\sum_i z_i(h_i,\sigma_i)\right).
\]
Split $\mathcal C(V)$ as $F_0+F_1$ with
$F_0=\chi\mathcal C(V)$, $\chi$ one near $P$, supported
where $A$ is unchanged and all added variations vanish.
Thus $F_1$ is supported in $\overline\Omega$.
Use the direct sum of the unrestricted and supported
operators $R$ on pairs of sources and denote summation
of the components by $\Sigma$. Then $F=O(\delta^2)$
in $Y_3$ with all fixed parameter derivatives since the
added variations are in the kernel.

For $U=(U_0,U_1)$ in the corresponding product of $X_3$
spaces with diagonal metric corrections define
\[
       N_\ell(U)=\int_0^1
            (D\mathcal C(V+t\Sigma U)-L)U_\ell\,\dd t .
\]
These terms respect the support conditions and map a
small ball smoothly to the product of $Y_3$ spaces
by Sobolev multiplication, as $\mathcal C$ uses at most
two derivatives of the metric and one of the momentum.
The Lipschitz constant tends to zero with the radius and
the size of $V$. Hence
\[
                           U=-R(F+N(U))
\]
is a contraction there with constant below $1/2$ for
sufficiently small data, uniformly in the parameters. Its
fixed point and all fixed parameter derivatives are
$O(\delta^2)$ in $X_3$, by differentiation. The metric
parts of the corrections are diagonal. By
\eqref{eq:rightinverse} the constraints of the data with
variation $V+\Sigma U$ reduce to $(0,\rho\,\mathbf m(z))$,
where $\mathbf m$ is their integrated momentum constraint.

On the torus \eqref{eq:torusconstraints} gives
\[
 m_i=-\tfrac12\int\langle\Pi-\Pi_0,\partial_i(\gamma-I)\rangle
             =-\delta^2 c_i z_i+E_i(z).
\]
Indeed the products involving $B_a$ at this order vanish by
support. The quadratic terms in $z$ vanish by disjointness
and parity. Apply \eqref{eq:localobstruction} to the mixed
terms. The remainder is $O(\delta^3)$ in each fixed
parameter norm, including derivatives in $z$. Thus the map
with components $E_i(z)/(\delta^2 c_i)$ contracts the unit
ball into itself. Its fixed point gives $\mathbf m=0$ with
$z=O(\delta)$, also after parameter differentiation.
Whenever the prescribed data are vacuum, $F_0=0$ and
iteration from zero keeps $U_0=0$. Hence all corrections
then vanish on $P$.

\subsection{Regularity and calibration}

We justify the estimates in all higher norms without any
extra smallness requirement. Apply spatial and parameter
derivatives to the iterates from zero. Induct first on
the number of parameter derivatives, then on the number
$l$ of spatial derivatives. For any such differentiation
$\mathcal D$ of positive total order the only top term
at the next iterate is
\[
                       -R(DN(U)\mathcal D U).
\]
Indeed \eqref{eq:comm} holds also for the differentiated
operators. All other product terms involve fewer parameter
derivatives of the iterate or fewer spatial derivatives
at that parameter order. They are bounded in $X_3$ after
application of the operators by Sobolev multiplication.
In the smooth parameter problem they are $O(\delta^2)$,
since each contains either the source or an iterate.
The top term has norm at most $\|\mathcal D U\|_{X_3}/2$.
This proves the uniform bounds. Compactness in lower norms
gives joint smoothness and the asserted bounds on the limit.
The same proof for smoothly converging input gives uniform
higher bounds in the first assertion. The fixed points are
continuous at $\delta>0$ by contraction, and at zero the
resulting data converge to the background in $H^5\times H^4$.
Interpolation proves smooth continuity.

We have proved
\begin{equation}\label{eq:manyshears}
     (\gamma,\Pi)=(I,\Pi_0)+\delta(0,S+B_a)+O(\delta^2).
\end{equation}
This includes the freedom needed in Appendix~\ref{sec:normals},
where one takes momenta with diagonal
$(0,-p_k,p_j)b(x^i)$ in the order $i,j,k$ for smooth
functions $b$ supported in the gaps. The fixed term $S$
does not affect the response to the parameters $a$.

For $B_a=a B_0$, the formula
$K=(\Pi\gamma-\tfrac12\tr(\Pi\gamma)I)/\sqrt{\det\gamma}$
and $\langle S\rangle=0$ give
\eqref{eq:ratioextension}, completing the proof.

\section{Deflecting the normals to a CMC surface}\label{sec:normals}

We prove Lemma~\ref{lem:normalcontrol}. Vary the data in
the three gaps on the insertion surface, keeping the entire
oscillatory patch fixed. The intervening strip changes the
momenta with which the normals to the regular constant mean
curvature surface enter the patch. We first compute the
response at Kasner. All coordinates in this appendix are in
the original periods at $t=1$ unless a normalization is specified.

\subsection{One gap}

Use direction $i$, with $x=x^i$, $p=p_i$, and the other indices
$j,k$ in either order. Put
\[
  A=(1-p)^{-1},\quad r=A t^{1-p},\quad
 w(r)=(r/A)^{A-1}=t^p,\quad d=\tfrac12 A(p_j-p_k)\ne0 .
\]
Put $r_0=A t_0^{1-p}$ and take a smooth periodic function
$b(x)$ supported in the gap. Solve
\begin{equation}\label{eq:radwave}
 V_{rr}+r^{-1}V_r-V_{xx}=0,\qquad
   V(r_0)=0,\quad V_r(r_0)=\frac{b}{r_0\log(A/r_0)} .
\end{equation}
A linearized vacuum metric on the strip is given by the
first variation in $\lambda$ at zero of
\[
 w^2 e^{2\lambda d V}(-\dd r^2+\dd x^2)
        + t^{2p_j} e^{\lambda V}(\dd x^j)^2
        + t^{2p_k} e^{-\lambda V}(\dd x^k)^2 .
\]
Indeed for base metric $e^{2a}\eta$ and fibre logarithms
$l_j,l_k$ with sum $G=\log(r/A)$, the base Ricci components
are $-\eta_{\alpha\beta}\Box_\eta a-\nabla^2_{\alpha\beta}G
-\sum_{h=j,k}\partial_\alpha l_h\partial_\beta l_h$
with the base Hessian. The mixed-index fibre diagonal is
$-e^{-2a}(\Box_\eta l_h+\eta^{-1}(\dd G,\dd l_h))$.
These follow directly from the Christoffel formula.
The variations are respectively $d\eta_{\alpha\beta}$ and
$\pm w^{-2}/2$ times the left side of \eqref{eq:radwave}.
On the normalized slice at $t_0$ the metric variation vanishes
and the momentum variation in \eqref{eq:manyshears} is
\[
                 (0,-p_k,p_j)\,b/\log(A/r_0)
\]
on the diagonal in order $i,j,k$. In fact the variation
of $K$ before rescaling has diagonal entries $-d V_t$,
$-V_t/2$ and $V_t/2$ there.

Write the marked surface to first order as $t=1+\lambda f$.
The fixed-slice mean curvature variation at one is $d(V-V_r)$,
so the graph equation of Section~\ref{sec:near} gives
$(1-\partial_x^2) f=d(V_r-V)|_{r=A}$. The covector of a past
normal geodesic has spatial variation $-\partial_x f$ in
direction $i$ at the graph. The equation
$\dot\pi_i=\tfrac12\partial_i\mathbf g_{\alpha\beta}
\dot x^\alpha\dot x^\beta$ adds $-d\int_{t_0}^1\partial_x V\,\dd t$.
Thus on the insertion slice only this momentum component varies,
by $-d\partial_x L_{t_0} b$, where
\begin{equation}\label{eq:normalresponse}
  L_{t_0} b=(1-\partial_x^2)^{-1}(V_r-V)|_{r=A}
                                +\int_{r_0}^A w(r)V(r)\,\dd r .
\end{equation}
We use arrival position as independent variable. Its own
variation contributes nothing since the background momentum
vanishes. The computation in this gauge is intrinsic to the
marked graph and the insertion surface with its labels fixed.
Equivalently, impose wave map gauge by solving the linearized
wave coordinate equations with the given initial labels and
normalization. Uniqueness of the reduced linearized equations
then gives the same response.

\subsection{Varying the momentum at every entry point}

We claim that finitely many choices of $b$ make
$\partial_x L_{t_0} b$ nonzero for at least one choice
at every point of the circle, for all sufficiently small
$t_0$. We use the limit $t_0\downarrow0$ only to choose
these directions. The perturbations are made on a fixed strip.

In this limit replace $V$ in \eqref{eq:normalresponse} by
the convolution $U_r*b$, where the line kernel
\[
          U_r(x)=\frac{\mathbf1_{|x|<r}}{\pi\sqrt{r^2-x^2}}
\]
is periodized, and take zero as the lower limit of integration.
To verify smooth convergence of the outputs, take a Fourier
frequency $\xi$, with input coefficient one. Its solution obeys
\[
 v(r)=\frac{\log(r/r_0)}{\log(A/r_0)}
        -\xi^2\int_{r_0}^r s\log(r/s)v(s)\,\dd s .
\]
Up to $r|\xi|=1$ this gives $|v|\le4/3$ by taking a supremum.
Thereafter the energy $|v'|^2+\xi^2|v|^2$ decreases, starting
at $1/|\xi|$ or $r_0$ if larger, with size $O(\xi^2)$ by
the differentiated formula for $r_0<A/e$. For fixed frequency,
compactness off zero and dominated convergence give the same
integral equation from zero with first term one. Its bounded
solution is unique by the same small-interval estimate and
ordinary uniqueness. It is
$\pi^{-1}\int_0^\pi\cos(r\xi\cos\theta)\,\dd\theta$ by
differentiation and integration by parts. The frequency
bounds, including $v'(A)=O(1+|\xi|)$, justify convergence
in every smooth norm for a fixed smooth input.

Let $L$ be the limiting convolution kernel on the line,
using $e^{-|x|}/2$ for the inverse in \eqref{eq:normalresponse},
and put $D=(1-\partial_x^2)L$. It is supported on $[-A,A]$.
For $0<|x|<A$,
\begin{equation}\label{eq:edgekernel}
 D(x)=-\frac2A U_A(x)+
       \int_{|x|}^A w(r)\left(1-\frac{(A-2)^2}{r^2}\right)
                                                    U_r(x)\,\dd r .
\end{equation}
Indeed use $\partial_x^2 U_r=(\partial_r^2+r^{-1}\partial_r)U_r$
and integrate by parts in distributions away from $x=0$.
The first term diverges at either end and the integral tends
to zero. On each half interval this expression continues
analytically along complex paths avoiding $0,\pm A$. In fact
$I_m(x)=\int_{|x|}^A r^m U_r(x)\,\dd r$ satisfies
$x I_m'=m I_m-A^{m+1}U_A$ by scaling.

The periodized $L$ cannot be constant on an open interval.
Take a subinterval avoiding the translates of $0,\pm A$.
If some translate of \eqref{eq:edgekernel} contributes,
the finite sum of the contributing expressions cannot
be constant there. Indeed continue towards an edge of
one summand in its chosen half interval, detouring around
singularities of the others. No second contributing interval
can have this edge, since their interiors overlap. A
summand centred at the edge stays on one half interval
and is bounded above on approach along the real axis.
For $A\ne2$ its integrand is nonpositive for small $r$,
and for $A=2$ the integral of $r U_r$ stays bounded.
The other summands continue regularly to the chosen
edge. The first one tends to $-\infty$, a contradiction.
If no translate contributes, the periodized $L$ there
is a combination of $e^x,e^{-x}$ with both coefficients
strictly negative. Indeed there are translates on both
sides, and
\[
 \langle D,e^{\pm x}\rangle
    =\frac1\pi\int_0^\pi(\cos\theta-1)e^{A\cos\theta}\,\dd\theta<0
\]
from \eqref{eq:normalresponse}, since the integral term
after applying $1-\partial_x^2$ pairs to zero. Thus the
kernel is again nonconstant. This proves the claim in the limit
by testing against functions supported in any open gap.
Choose finitely many witnesses by compactness, and use smooth
convergence.

\subsection{Averaging in phase space}

Apply \eqref{eq:manyshears} with all three sets of witnesses,
$\delta=R_1^{-1}$ and parameter $a$ in a closed cube.
The prescribed data satisfy the estimates there by the
first-slice argument of Theorem~\ref{thm:curve}.
At the insertion surface the normals from the CMC mark
form a graph $p=p_a(X)$ in the variables of
\eqref{eq:smallmomentum}, by the diffeomorphism in
Theorem~\ref{thm:near}. These graphs converge smoothly
in $(X,a)$ to graphs affine in $a$. Indeed the unscaled
momenta vanish at the background and the strip and graph
equations admit the first variation in \eqref{eq:manyshears}
with error $O(\delta^2)$ by the estimates of
Theorem~\ref{thm:curve}. Only the prescribed diagonal
momenta vary with $a$ at first order.
By \eqref{eq:normalresponse} and the choice of
witnesses the limiting differential in $a$ has rank three
everywhere, since the coordinate and momentum dilations
are fixed. Thus the image of $\dd X\,\dd a$ under
$(X,a)\mapsto (X,p_a(X))$ has bounded density uniformly
as $R_1$ increases. Use a finite cover by charts in which
three parameters can be replaced by $p$ with bounded
inverse Jacobian.

It remains to show that the integral $A(\gamma)$ is
small for most initial phases. Set $R=R_1$ and work
on a fixed product box $\mathcal B$ in $\zeta$, with
an extra unit of margin in momentum about all the graphs.
The timelike norm in \eqref{eq:smallmomentum} is given
by
\[
  Q=\left(\frac{\mu N}{\delta},\,\nu D^t J^{-t} p\right),
  \qquad J=\mu\Omega(s_-,\mathbf y)\partial_X\mathbf y,
\]
using $D$ of Lemma~\ref{lem:horizon}. This follows by
transforming $e^L\Omega^{-1}$ to $X$. Put
$b(s)=\sup_{\mathcal B}|\partial_\zeta Q|$ and
$r=(s-s_-)/R$. On the first half of the incoming part
of the first window we have
\begin{equation}\label{eq:firstdecay}
 b(s)\lesssim R^{-1}e^{-cr},\qquad
 e^{-Cr}\lesssim H\lesssim1,\qquad
 e(s)+l(s)=O_N(R^{-N})
\end{equation}
for every $N>0$. After that interval $b,e,l$ are smaller
than every inverse power of $s$, uniformly for large $R$,
and $\sup_{\mathcal B}|\log H|$ is polynomially bounded in $s$.

To verify these bounds, first work up to $s=(C_1R)^2$
for fixed large $C_1$. The positive spatial derivatives
of $\mathbf y(X)$ are $O(e^{-cR})$ by the flow construction
and $P_2(s_-)\gtrsim R$, and $J-I$ with derivatives is
smaller than every inverse power by the proof of
Theorem~\ref{thm:curve}. Thus the positive $X$ derivatives
of $\nu,L,U$ are $O(e^{-c'R})$, since label derivatives
cost at most $\exp(C\theta)$ with $\theta=o(\rho)$.
The same holds for $D$, by differentiating the row
equation in Lemma~\ref{lem:horizon}. Its propagator is
bounded from every intermediate time by the same row
estimate. Now use the bounds there for $D$ itself,
$\mu N/\delta\asymp e^{L-L_-}$ and $-\partial_s L\asymp 1/R$
on the initial half interval. Subsequently $L$ continues
to decrease. In \eqref{eq:firstdecay} the small derivatives
of $J$ are multiplied by $D$.

For $s\ge(C_1R)^2$ the factor $\mu\Omega(s_-,\mathbf y)$
and its first two derivatives are bounded by $\exp(C'R)$.
The other factor $e^L\Omega^{-1}$ in $D$ is
$O(e^{-cP_2})$ with derivatives by Lemma~\ref{lem:frameode},
as is $N$. As in Lemma~\ref{lem:horizon} we can choose $C_1$
so that half the decay absorbs $\exp(C'R)$. The bound
for $\log H$ follows from $H\ge\mu N/\delta$.

This proves the integral bound for $e+l$. The momentum
of a protected normal stays in the box by $|p'|\le e$.
Its spatial displacement is $o(1)$. Indeed for $r\le M$
fixed we have $|X'|=|\partial_p H|=O_M(R^{-2})$ since
the spatial part of $Q$ and its momentum derivative are
both $O(1/R)$. The remaining integral of $b$ is
$O(e^{-cM})+o(1)$.

For the averaging step put $H_*=\min_{\mathcal B}H$ at
fixed time. The identity
\[
 \Delta_\zeta H=
 \frac{|\partial_\zeta Q|^2-|\nabla_\zeta H|^2}{H}
                 +\frac{Q}{H}\cdot\Delta_\zeta Q
\]
gives
\[
 \Delta_\zeta\big(H\log(H/H_*)\big)
 \ \ge\ \frac{|\partial_\zeta Q|^2}{H}
             -C(1+\log(H/H_*))l .
\]
Integrate on the box, bounding the boundary flux by
the gradient. It follows that
\[
 \int_{\mathcal B}\frac{|\partial_\zeta Q|^2}{H}\,\dd\zeta
       \lesssim (1+\operatorname{osc}_{\mathcal B}\log H)(l+b).
\]
The time integral of the left side tends to zero. For
$r\le M$ use the direct bound $O_M(R^{-2})$ on the
integrand. For $r>M$ use the right side, bounded in
integral by $C\int_M^\infty(1+r)e^{-cr}\,\dd r+o(1)$.

Hamiltonian flow preserves phase volume. All protected
phases from the graphs stay in $\mathcal B$, and their
flow on this side of the insertion is independent of $a$.
The uniform density bound therefore gives
$\int A(\gamma)\,\dd X\,\dd a=o(1)$ on the protected
entries. Almost every such pair has $\pi^*_3\ne0$
by Proposition~\ref{prop:endpoint}. Choose $a$ by Fubini
and use the integral estimate and inner regularity to
obtain the asserted compact sets. This proves
Lemma~\ref{lem:normalcontrol}.

\end{document}